\documentclass[11pt, reqno, twoside, letterpaper]{amsart}

\usepackage[
 letterpaper, twoside,
 inner=1.35in, outer=1.40in,
 top=1.25in,  bottom=1.25in,
 headsep=16pt, footskip=30pt,
]{geometry}

\usepackage{amsmath}
\usepackage{mathtools}

\usepackage[T1]{fontenc}
\usepackage{libertinus}
\usepackage{amssymb}
\usepackage{libertinust1math}
\usepackage{mathrsfs}
\DeclareMathAlphabet{\mathcal}{OMS}{cmsy}{m}{n}
\usepackage{microtype}

\makeatletter
\g@addto@macro\normalsize{%
 \setlength\abovedisplayskip{13pt plus 3pt minus 4pt}%
 \setlength\belowdisplayskip{13pt plus 3pt minus 4pt}%
 \setlength\abovedisplayshortskip{0pt plus 3pt}%
 \setlength\belowdisplayshortskip{9pt plus 3.5pt minus 3pt}%
}
\makeatother

\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{etoolbox}
\usepackage{csquotes}    %

\usepackage{cite}

\usepackage{pdflscape}
\usepackage{array}
\usepackage{booktabs}
\usepackage{placeins}    %
\usepackage{ragged2e}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{eso-pic}

\newcolumntype{L}[1]{>{\RaggedRight\arraybackslash}p{#1}}
\newcolumntype{C}[1]{>{\Centering\arraybackslash}p{#1}}
\newcolumntype{Z}{>{\RaggedRight\arraybackslash}X}

\usepackage{fancyhdr}
\fancypagestyle{landscapetable}{%
  \fancyhf{}
  \fancyfoot[C]{\thepage}
  
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{X}{X}[section]
\newtheorem{theorem}[X]{Theorem}
\newtheorem{lemma}[X]{Lemma}
\newtheorem{corollary}[X]{Corollary}
\newtheorem{proposition}[X]{Proposition}
\newtheorem*{theorem*}{Theorem}

\newtheorem*{conjecture*}{Conjecture}

\newtheorem*{hypothesis*}{Hypothesis}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[X]{Remark}
\newtheorem*{remark*}{Remark}

\makeatletter
\pretocmd{\@thm}{%
  \setlength{\parindent}{\z@}%
  \setlength{\parskip}{4pt plus 1pt}%
}{}{\PackageWarning{preamble}{Could not patch \string\@thm}}
\makeatother

\usepackage{footnotehyper}   %

\makeatletter
\newbox\Kept@box
\newdimen\Kept@room
\def\Kept@where{}
\newcommand{\KeepTogether}[1]{%
  \AddToHook{env/#1/before}{\par\Kept@measure\savenotes\setbox\Kept@box\vbox\bgroup}%
  \AddToHook{env/#1/after}{\egroup\Kept@place{#1}\spewnotes}%
}
\def\Kept@measure{%
  \ifinner\else
    \addpenalty\@beginparpenalty
    \ifdim\pagegoal=\maxdimen
      \global\Kept@room=\maxdimen
    \else
      \global\Kept@room=\dimexpr\pagegoal-\pagetotal-\pagedepth\relax
    \fi
    \xdef\Kept@where{%
      \ifx\CurrentFile\@empty\jobname.tex\else
        \ifx\CurrentFilePath\@empty\else\CurrentFilePath/\fi\CurrentFile
      \fi\space
      \the\inputlineno\space\the\c@page}%
  \fi}
\def\Kept@place#1{%
  \ifinner
    \box\Kept@box
  \else
    \edef\Kept@note{\write-1{postdoc kept: #1 \Kept@where\space
      \the\dimexpr\ht\Kept@box+\dp\Kept@box\relax\space\the\Kept@room\space
      \the\textheight\space\the\baselineskip\space\noexpand\the\noexpand\c@page}}%
    \box\Kept@box
    \Kept@note
  \fi}
\makeatother
\KeepTogether{theorem}
\KeepTogether{theorem*}
\KeepTogether{lemma}
\KeepTogether{corollary}
\KeepTogether{proposition}
\KeepTogether{definition}
\KeepTogether{conjecture}
\KeepTogether{conjecture*}
\KeepTogether{hypothesis}
\KeepTogether{hypothesis*}

\makeatletter
\let\@aideclaration\@empty
\newcommand{\aideclaration}[1]{\gdef\@aideclaration{#1}}
\apptocmd{\@adminfootnotes}{%
  \ifx\@empty\@aideclaration\else\@footnotetext{\@aideclaration}\fi
}{}{\PackageWarning{preamble}{Could not patch \protect\@adminfootnotes}}
\makeatother

\allowdisplaybreaks[1]

\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\newcommand{\proofstep}[1]{%
 \par\medskip
 \noindent\emph{#1.}%
}

\makeatletter
\renewcommand{\paragraph}{%
  \@startsection{paragraph}{4}{\z@}{\medskipamount}{-\fontdimen2\font}%
  {\normalfont\itshape}}
\makeatother

\makeatletter
\apptocmd{\thebibliography}{%
 \raggedright
 \@rightskip=\z@ \@plus 3em
 \rightskip=\@rightskip
 \parfillskip=\z@ \@plus 1fil
 \frenchspacing
}{}{\PackageWarning{preamble}{Could not patch thebibliography}}
\makeatother

\makeatletter
\patchcmd{\@tocline}
 {\hfil}
 {\leaders\hbox{$\m@th\mkern 4.5mu\hbox{.}\mkern 4.5mu$}\hfill}
 {}{\PackageWarning{preamble}{Could not patch \string\@tocline}}
\makeatother

\usepackage{hyperref}
\hypersetup{
 unicode=true,
 pdfstartview={FitH},
 pdfmenubar=false,
 pdffitwindow=false,
 pdfnewwindow=true,
 bookmarksnumbered=true,
 linktoc=all,
 colorlinks=true,
 linkcolor={black},
 citecolor={black},
 filecolor={black},
 urlcolor={black},
}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\ARXIVabs}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ARXIVdoi}[1]{\href{https://doi.org/10.48550/arXiv.#1}{arXiv:#1}}
\ExplSyntaxOn
\cs_new_protected:Npn \postdoc_arxiv:n #1
  { \regex_match:nnTF { v[0-9]+\Z } {#1} { \ARXIVabs {#1} } { \ARXIVdoi {#1} } }
\cs_new_eq:NN \ARXIVlink \postdoc_arxiv:n
\ExplSyntaxOff
\newcommand{\ARXIV}[1]{\ARXIVlink{#1}}

\title[Averaging the singular series]{Averaging the singular series of the prime tuples conjecture}
\author[T. Freiberg]{Tristan Freiberg}
\hypersetup{pdftitle={Averaging the singular series of the prime tuples conjecture}, pdfauthor={Tristan Freiberg}}
\aideclaration{The use of AI in this paper is described in Appendix~\ref{app-ai-declaration}.}
\date{December 22, 2026}

\begin{document}

\begin{abstract}
The prime $k$-tuples conjecture of Hardy and Littlewood attaches to each set $\mathcal{H}$ of $k$ integers a singular series $\mathfrak{S}(\mathcal{H})$, and its averages over $\mathcal{H}$ govern the distribution of primes in short intervals. We survey what is known about the sum $S_{k}(H)$ of $\mathfrak{S}(\mathcal{H})$ over the $k$-element subsets of $\{1, \ldots, H\}$, and about its variant $S_{0, k}(H)$ for the sets $\{0\} \cup \mathcal{H}$, with complete proofs in a common notation. These include the asymptotic formula $S_{k}(H) \sim \binom{H}{k}$ by the methods of Gallagher, Ford, Pintz, and Kurlberg; the secondary term of Montgomery and Soundararajan; and the results of Kuperberg, de la Bret\`eche, and Goldston and Suriajaya on the error term. We aim to be nearly self-contained, so most of the proofs are those of the original papers, rewritten. Apart from standard facts, the only results we use without proof are two estimates of Walfisz, from the method of Vinogradov and Korobov; properties of the Riemann zeta function; and a numerical value computed by Goldston and Suriajaya. Along the way we make the dependence on $k$ explicit in some of the error terms, and we combine the asymptotic formula of de la Bret\`eche for the third centered sum with that of Montgomery and Soundararajan for the fourth to obtain the next term in the expansion of $S_{k}(H)$.
\end{abstract}

\maketitle
\clearpage

\tableofcontents
\clearpage

 \part{Introduction and basic results}
 \label{part-introduction-and-basic-results}

\section{Introduction}
\label{sec-introduction}

\subsection{The singular series and its averages}
\label{subsec-the-singular-series-and-its-averages}

Let $k$ be a nonnegative integer. For a finite set $\mathcal{H}$ of integers and a prime $p$, let
\begin{equation*}
\nu_{p}(\mathcal{H}) := \#\{h \bmod p : h \in \mathcal{H}\}
\end{equation*}
be the number of residue classes modulo $p$ that contain an element of $\mathcal{H}$. The \emph{singular series} of a set $\mathcal{H}$ of $k$ distinct integers is
\begin{equation}
\label{eq-def-singular-series-product}
\mathfrak{S}(\mathcal{H}) := \prod_{p} \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k}.
\end{equation}
Its partial products converge, and the limit is nonnegative, as we show in Proposition~\ref{prop-singular-series-converges}. The name comes from the way Hardy and Littlewood first wrote it, as a multiple series over moduli, which equals the product \eqref{eq-def-singular-series-product}; Section~\ref{sec-the-series-of-hardy-and-littlewood} gives the series and proves the equality, for $k \ge 1$.

For a positive integer $H$ we write $[H] := \{1, \ldots, H\}$. The central object of this study is the sum
\begin{equation*}
S_{k}(H) := \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}(\mathcal{H}),
\end{equation*}
together with the sum over sets with one element fixed at zero,
\begin{equation*}
S_{0, k}(H) := \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}(\{0\} \cup \mathcal{H}).
\end{equation*}
The sets $\{0\} \cup \mathcal{H}$ in the second sum have $k + 1$ elements, since $0 \notin [H]$.

\subsection{Primes in short intervals}
\label{subsec-primes-in-short-intervals}

The singular series is $1$ on average, in the sense that for each fixed $k \ge 0$,
\begin{equation*}
S_{k}(H) \sim \binom{H}{k} \qquad (H \to \infty).
\end{equation*}
Gallagher~\cite[\S 2]{GAL1976} proved this in a more precise form (see Section~\ref{sec-gallagher-proof}), and deduced~\cite[Theorem~1]{GAL1976}, by the method of moments, that on a uniform form of the prime $k$-tuples conjecture of Hardy and Littlewood (Subsection~\ref{subsec-where-the-singular-series-comes-from}), the number of primes in a short interval has a Poisson distribution: for fixed real $\lambda > 0$ and integer $m \ge 0$,
\begin{equation*}
\frac{1}{N} \#\{1 \le n \le N : \pi(n + H) - \pi(n) = m\} \sim e^{-\lambda} \frac{\lambda^{m}}{m!} \qquad (N \to \infty, \ H \sim \lambda \log N).
\end{equation*}
Here $\pi(x)$ is the number of primes $p \le x$. By inclusion--exclusion instead of moments, the author~\cite{FRE2018} showed that the same hypothesis gives the joint distribution of the numbers of primes in any fixed number $r$ of consecutive intervals
\begin{equation*}
(n, n + H_{1}], \quad (n + H_{1}, n + H_{1} + H_{2}], \quad \ldots, \quad (n + H_{1} + \cdots + H_{r - 1}, n + H_{1} + \cdots + H_{r}],
\end{equation*}
with $H_{j} \sim \lambda_{j} \log N$ for fixed $\lambda_{1}, \ldots, \lambda_{r} > 0$: they are asymptotically independent Poisson variables with parameters $\lambda_{j}$, so that on the scale $\log N$ the primes look like a Poisson process.

Tao~\cite{TAO2024} showed, on a quantitative form of the conjecture in which $k$ may grow with $N$, that the series $\sum_{n} (-1)^{n} n/p_{n}$ converges, where $p_{n}$ is the $n$th prime. The proof needs the sums $S_{k}(H)$ with $H = \lambda \log N$ and $k$ as large as $(\log_{2} N)^{4.5}$, and bounds an alternating sum of them over $k$ by means of a random model of the sifted integers, in place of an estimate for each~\cite[(3.5)]{TAO2024}.

Kowalski~\cite{KOW2011} put Gallagher's theorem in a wider setting, and the title of his paper names the theme: the ubiquity of the Poisson distribution. On a uniform form of the conjecture of Bateman and Horn~\cite[(1)]{BH1962}, the number of integers $n$ in a short interval at which a suitable family of polynomials takes only prime values again has a Poisson distribution~\cite[Theorem~1.3]{KOW2011}.

He also studied the distribution of the singular series itself. For fixed positive integers $k$ and $m$, the mean of $\mathfrak{S}(\mathcal{H})^{m}$ over $k$-tuples of distinct integers in $[H]$ tends to a limit $\mu_{k}(m)$ as $H \to \infty$, with $\mu_{k}(m) = \mu_{m}(k)$, and $\mathfrak{S}(\mathcal{H})$ has a limiting distribution as $H \to \infty$~\cite[Theorems~1.1 and~1.2]{KOW2011}. The case $m = 1$ is Gallagher's mean value. Kowalski's proofs make precise the heuristic that the local factors of the product~\eqref{eq-def-singular-series-product} behave like independent random variables, so that the mean of the product is the product of the local means.

The Poisson law is what Cram\'er's model predicts. Cram\'er~\cite{CRA1936} modeled the primes by independent events: $n \ge 3$ is ``prime'' with probability $1/\log n$. For most $n \le N$, the number of primes in $(n, n + H]$ is then a sum of $H$ independent indicators, each equal to $1$ with probability about $1/\log N$, and for $H \sim \lambda \log N$ its distribution tends to the Poisson distribution with parameter $\lambda$.

But the model is wrong in a basic way, as it ignores divisibility by small primes. It predicts about $N/(\log N)^{2}$ integers $n \le N$ with $n$ and $n + 1$ both prime, where there is only one, and the same number with $n$ and $n + 2$ both prime, where Hardy and Littlewood predict $2 C_{2} N/(\log N)^{2}$, with
\begin{equation*}
C_{2} = \prod_{p \, > \, 2} \left(1 - \frac{1}{(p - 1)^{2}}\right) = 0.6601\ldots.
\end{equation*}
For more on the model and its limitations see Granville~\cite{GRA1995} and Soundararajan~\cite{SOU2007}.

\subsection{Where the singular series comes from}
\label{subsec-where-the-singular-series-comes-from}

The prime $k$-tuples conjecture of Hardy and Littlewood~\cite[p.~61]{HL1923} states that, for every set $\mathcal{H}$ of $k$ distinct integers with $\mathfrak{S}(\mathcal{H}) \ne 0$,
\begin{equation*}
\#\{1 \le n \le N : n + h \text{ is prime for every } h \in \mathcal{H}\} \sim \mathfrak{S}(\mathcal{H}) \, \frac{N}{(\log N)^{k}} \qquad (N \to \infty).
\end{equation*}
Hardy and Littlewood found $\mathfrak{S}(\mathcal{H})$ by the circle method, as the series of Section~\ref{sec-the-series-of-hardy-and-littlewood}. The product~\eqref{eq-def-singular-series-product} comes out of a refinement of Cram\'er's model that takes the small primes into account, described by Granville~\cite[pp.~23--24]{GRA1995}; compare P\'olya's heuristic~\cite{POL1959}, and that of Bateman and Horn~\cite[pp.~363--364]{BH1962}, which is the same argument for the prime values of several polynomials. 

Fix a cutoff $z$. An integer $n$ with a prime factor $p \le z$ is never ``prime'', and an integer $n$ with no prime factor $p \le z$ is ``prime'' with probability $c_{z}/\log n$, independently of the other integers, where
\begin{equation*}
c_{z} := \prod_{p \, \le \, z} \left(1 - \frac{1}{p}\right)^{-1}.
\end{equation*}
We take $n$ large enough that $c_{z}/\log n \le 1$. As a proportion $1/c_{z}$ of the integers have no prime factor $p \le z$, the ``primes'' near $n$ still have density
\begin{equation*}
\frac{1}{c_{z}} \cdot \frac{c_{z}}{\log n} = \frac{1}{\log n},
\end{equation*}
as in Cram\'er's model. By the Chinese remainder theorem, a proportion
\begin{equation*}
\prod_{p \, \le \, z} \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right)
\end{equation*}
of the integers $n$ are such that no $n + h$ with $h \in \mathcal{H}$ has a prime factor $p \le z$ (Proposition~\ref{prop-coprime-residue-count}). So in this model, for $n$ chosen at random among the integers near a given large number, the $k$ integers $n + h$ are all ``prime'' with probability about
\begin{equation*}
\prod_{p \, \le \, z} \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \cdot \frac{c_{z}^{k}}{(\log n)^{k}} = \prod_{p \, \le \, z} \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k} \cdot \frac{1}{(\log n)^{k}},
\end{equation*}
a partial product of~\eqref{eq-def-singular-series-product} times $(\log n)^{-k}$, and as $z \to \infty$ these partial products tend to $\mathfrak{S}(\mathcal{H})$ (Proposition~\ref{prop-singular-series-converges}). 

The singular series thus measures how far the small primes make the events ``$n + h$ is prime'' depend on one another. That the larger primes do not, so that the model is right for some $z$ tending to infinity with $n$, is the assumption, and $z$ cannot be too large. With $z = n^{1/2}$, an $n$ with no prime factor $p \le z$ is prime, while by Mertens' theorem the model gives it probability
\begin{equation*}
\frac{c_{z}}{\log n} \to \frac{e^{\gamma}}{2} = 0.89\ldots;
\end{equation*}
Granville takes $z$ to be at least a power of $\log n$, but far smaller than $n^{1/2}$.

Cram\'er's model amounts to taking $\mathfrak{S}(\mathcal{H}) = 1$ for every $\mathcal{H}$. That is false already for pairs, as $\mathfrak{S}(\{0, 1\}) = 0$ and $\mathfrak{S}(\{0, 2\}) = 2 C_{2}$, but it is true on average, which is all that Gallagher's argument needs. The $r$th moment of $\pi(n + H) - \pi(n)$ over $n \le N$ is $1/N$ times a sum over $r$-tuples in $[H]$ of the counts in the conjecture. Grouping the tuples by their sets of entries, on the uniform form of the conjecture it depends on the singular series, to leading order, only through the sums $S_{k}(H)$ with $k \le r$, and $S_{k}(H) \sim \binom{H}{k}$ makes them the moments that Cram\'er's model gives. In this sense the mean value of the singular series reconciles the model of Cram\'er with the conjecture of Hardy and Littlewood, for intervals of length comparable to $\log N$.

\subsection{Beyond the mean value}
\label{subsec-beyond-the-mean-value}

For intervals longer than $\log N$, the agreement between Cram\'er's model and the conjecture depends on the terms of $S_{k}(H)$ beyond the first, and this is one reason to estimate them precisely. Montgomery and Soundararajan~\cite{MS2004} studied $\psi(n + H) - \psi(n)$ for $n \le N$ with $H = o(N)$ and $H/\log N \to \infty$, where
\begin{equation*}
\psi(x) := \sum_{\substack{p^{j} \, \le \, x \\ j \, \ge \, 1}} \log p
\end{equation*}
is Chebyshev's function, which counts the primes, and their powers, with the weight $\log p$. Cram\'er's model predicts that its distribution is approximately normal with mean $\sim H$ and variance $\sim H \log N$. Assuming a strong form of the conjecture, they showed that this holds when $\log H = o(\log N)$, and they gave evidence that for $N^{\delta} \le H \le N^{1 - \delta}$ the variance is instead $\sim H \log(N/H)$. The difference comes from the second term of the pair sum,
\begin{equation*}
S_{2}(H) = \binom{H}{2} - \frac{1}{2} L(H) + O(H^{1/2} \log H),
\end{equation*}
with $L(H) \sim H \log H$ (Theorem~\ref{thm-pair-sums}). This term lowers the variance $H \log N$ by about $H \log H$; the higher moments need more of $S_{k}(H)$ than its leading term, and this is the subject of the theorem of Montgomery and Soundararajan (Section~\ref{sec-the-theorem-of-montgomery-and-soundararajan}). Montgomery~\cite[\S\S 2 and 4--6]{MON2010} gives an account of the combinatorics of these moment calculations, for $H$ of order $\log N$ and for $H$ a power of $N$.

The terms beyond the first matter even on the scale $\log N$: assuming a uniform form of the conjecture, the author~\cite{FRE2026d} used the estimates of Montgomery and Soundararajan to find the next term in Gallagher's Poisson law, which differs from the one that Cram\'er's model gives and predicts a stronger bias toward counts near the mean. At the other extreme, for much longer intervals, de la Bret\`eche and Fiorilli~\cite[Theorem~1.2]{DF2021} proved, on the Riemann hypothesis, lower bounds for weighted even moments that agree with the conjecture of Montgomery and Soundararajan~\cite[Conjecture~1]{MS2004}, by which the moments are those of a normal distribution with variance $\sim H \log(N/H)$; their proof works with the zeros of the Riemann zeta function, and the singular series does not enter it.

\subsection{Outline}
\label{subsec-outline}

The paper is about $S_{k}(H)$ and $S_{0, k}(H)$, and every section of Parts~\ref{part-first-order-estimates-from-the-product} and~\ref{part-higher-order-estimates-from-the-series} opens with the estimates for them that it proves; Table~\ref{tab-main-results} lists these estimates. The rest of each section proves them.

\begin{table}[p]
\centering
\small
\renewcommand{\arraystretch}{1.6}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{3.1cm}l@{}}
\toprule
Sum & Estimate & After & Result \\
\midrule
$S_{k}$, $S_{0, k}$ & $\binom{H}{k} (1 + O(k^{2} (\log_{2} H)^{-2}))$ & Ford~\cite{FOR2016} & \ref{thm-mean-one-loglog-error}, \ref{thm-anchored-mean-one-loglog-error} \\
ratio & $1 + O(\log(k + 2)/\log_{2} H)$ & Pintz~\cite{PIN2010} & \ref{thm-mean-of-singular-series-ratio} \\
$S_{k}$, $S_{0, k}$ & $\binom{H}{k} + O_{k, \epsilon}(H^{k - 1/2 + \epsilon})$ & Gallagher~\cite{GAL1976} & \ref{thm-mean-one-power-saving}, \ref{thm-anchored-mean-one-power-saving} \\
$S_{k}$, $S_{0, k}$ & $\binom{H}{k} + O_{k}(H^{k - 1} (\log H)^{B_{k}})$ & Kurlberg~\cite{KR1999, FKR2017} & \ref{thm-mean-one-log-power-error}, \ref{thm-anchored-mean-one-log-power-error} \\
\midrule
$S_{2}$ & $\binom{H}{2} - \frac{1}{2} L(H) + O(H^{1/2} \log H)$ & Selberg, Goldston~\cite{GOL1984} & \ref{thm-pair-sums}(a) \\
$S_{0, 1}$ & $H - \frac{1}{2} \log H + O((\log H)^{2/3})$ & Friedlander, Goldston~\cite{FG1995} & \ref{thm-pair-sums}(b) \\
$S_{k}$ & $\binom{H}{k} - \frac{1}{2} \binom{H - 2}{k - 2} L(H) + O_{k}(H^{k - 3/2} (\log H)^{7})$ & Montgomery, Soundararajan~\cite{MS2004} & \ref{thm-montgomery-soundararajan}, \ref{cor-montgomery-soundararajan-fixed-k} \\
$S_{0, k}$ & $\binom{H}{k} - \frac{k H^{k - 1} \log H}{2 (k - 1)!} + O_{k}(H^{k - 1} (\log H)^{2/3})$ & Kuperberg~\cite{KUP2025} & \ref{thm-anchored-secondary-term}, \ref{cor-anchored-secondary-term-fixed-k} \\
$E_{k}$ & $\binom{H - 2}{k - 2} E_{2}(H) + \frac{k H^{k - 2} (\log H)^{2}}{8 (k - 3)!} + O_{k}(H^{k - 2} \log H \, (\log_{2} H)^{10})$ & de la Bret\`eche~\cite{DEL2026}, Montgomery, Soundararajan~\cite{MS2004} & \ref{thm-third-order-term}, \ref{cor-third-order-term-fixed-k} \\
$E_{k}$ & $\binom{H - 2}{k - 2} E_{2}(H) + O_{k}(H^{k - 2} (\log H)^{5})$ & Kuperberg~\cite{KUP2025}; Montgomery, Soundararajan~\cite{MS2004} & \ref{thm-error-term-from-pairs} \\
$E_{k}$ & $\Omega_{\pm}(H^{k - 7/4})$ & Goldston, Suriajaya~\cite{GS2021} & \ref{cor-error-term-omega} \\
\bottomrule
\end{tabularx}
\caption[The main results]{The main results, for fixed $k$ in the range of the result named in each row (Theorems~\ref{thm-montgomery-soundararajan}, \ref{thm-third-order-term}, and~\ref{thm-anchored-secondary-term} are uniform in $k$). Here $E_{k}(H)$ is the error term in the theorem of Montgomery and Soundararajan, defined in~\eqref{eq-def-montgomery-soundararajan-error} by
\begin{equation*}
E_{k}(H) = S_{k}(H) - \binom{H}{k} + \frac{1}{2} \binom{H - 2}{k - 2} L(H),
\end{equation*}
where
\begin{equation*}
L(H) = H \log H - (2 - \gamma - \log(2\pi)) H;
\end{equation*}
``ratio'' is $1/H$ times the sum of $\mathfrak{S}(\mathcal{H} \cup \{h\})/\mathfrak{S}(\mathcal{H})$ over $h \in [H] \setminus \mathcal{H}$, for an admissible set $\mathcal{H} \subseteq [H]$ with $k$ elements, and $B_{k}$ depends only on $k$ (for $S_{0, k}$ it is the $B_{0, k}$ of Theorem~\ref{thm-anchored-mean-one-log-power-error}). The column ``After'' names the authors whose argument the proof follows, or whose result it uses (Kuperberg's bound and de la Bret\`eche's asymptotic formula for $R_{3}(H)$, Montgomery and Soundararajan's for $R_{4}(H)$, and the theorem of Goldston and Suriajaya); ``Result'' gives the number of the theorem or corollary. The first four rows and the two rows for pairs use the product only, the others the series.}
\label{tab-main-results}
\end{table}

Part~\ref{part-introduction-and-basic-results} ends with the basic properties of the singular series (Section~\ref{sec-basic-properties-of-the-singular-series}): the convergence of the product~\eqref{eq-def-singular-series-product}, the extreme values of $\mathfrak{S}$, and the relations between $S_{k}(H)$, $S_{0, k}(H)$, and their variants.

Part~\ref{part-first-order-estimates-from-the-product} gives four proofs that the singular series is $1$ on average, each working with the product~\eqref{eq-def-singular-series-product} alone. They are the proofs of Ford (Section~\ref{sec-ford-proof}), Pintz (Section~\ref{sec-pintz-proof}), Gallagher (Section~\ref{sec-gallagher-proof}), and Kurlberg (Section~\ref{sec-kurlberg-proof}). The relative errors run from a negative power of $\log_{2} H$ to $O_{k}(H^{-1} (\log H)^{B_{k}})$, and for $k \ge 2$ the last is best possible up to the power of $\log H$.

Part~\ref{part-interlude-the-series-of-hardy-and-littlewood} is an interlude. Section~\ref{sec-the-series-of-hardy-and-littlewood} gives the series of Hardy and Littlewood and proves that it equals the product. Section~\ref{sec-reduction-to-centered-sums} reduces $S_{k}(H)$ and $S_{0, k}(H)$, exactly, to sums $R_{r}(H)$ and $R_{0, r}(H)$ of a centered singular series, and says which of these sums give the terms of each order (Table~\ref{tab-order-of-each-term}).

Part~\ref{part-higher-order-estimates-from-the-series} finds the terms beyond the first. Section~\ref{sec-sums-over-pairs} treats the sums over pairs, $S_{2}(H)$ and $S_{0, 1}(H)$. Section~\ref{sec-the-theorem-of-montgomery-and-soundararajan} proves the theorem of Montgomery and Soundararajan, the second-order term of $S_{k}(H)$, uniformly in $k$. Section~\ref{sec-beyond-montgomery-and-soundararajan} quotes de la Bret\`eche's asymptotic formula for $R_{3}(H)$ and Montgomery and Soundararajan's for $R_{4}(H)$, which Appendices~\ref{app-the-asymptotic-formula-for-the-third-centered-sum} and~\ref{app-the-fourth-centered-sum} prove (the first with one input cited, and with $(\log_{2} H)^{10}$ in its error term where de la Bret\`eche has $(\log_{2} H)^{12}$), and with them finds the third-order term of $S_{k}(H)$, relative to the pair sum $S_{2}(H)$, which must be kept exact. With Kuperberg's bound for $R_{3}(H)$, which Appendix~\ref{app-the-third-centered-sum} proves, it also finds the second-order term of $S_{0, k}(H)$, and shows that the error term in the theorem of Montgomery and Soundararajan is, up to an error $O_{k}(H^{k - 2} (\log H)^{5})$, $\binom{H - 2}{k - 2}$ times that of the pair sum.

\FloatBarrier

\section{Notation}
\label{sec-notation}

\paragraph{Integers and primes.}
\label{par-integers-and-primes}
We write $\mathbb{Z}$ for the integers. For integers $a$ and $b$, $(a, b)$ is their greatest common divisor, and $a \mid b$ means that $a$ divides $b$; $\# T$ is the cardinality of a finite set $T$. For positive integers $q_{1}, \ldots, q_{k}$ we write $[q_{1}, \ldots, q_{k}]$ for their least common multiple; where $[a, b]$ is a closed interval instead, the context makes this clear. For a positive integer $N$ we write $[N] = \{1, \ldots, N\}$, and $[N]^{k}$ for the set of $k$-tuples of its elements. For integers $n$ and $m$, the binomial coefficient $\binom{n}{m}$ is $0$ unless $0 \le m \le n$. The letter $p$ always denotes a prime, and a sum or product indexed by $p$ runs over primes. The letters $q$, $r$, and $d$ usually denote positive integers, often squarefree; where a proof uses one of them otherwise, for a remainder $r \ge 0$ say, its definition there makes this clear. For a condition $A$, $\mathbf{1}_{A}$ is $1$ if $A$ holds and $0$ otherwise.

\paragraph{Arithmetic functions.}
\label{par-arithmetic-functions}
We write $\phi$ for Euler's totient function, $\mu$ for the M\"obius function, $\omega(n)$ for the number of distinct prime factors of $n$, and $\tau(n)$ for the number of its positive divisors, and we put $\kappa(n) = n/\phi(n)$. For $x \ge 1$, $\pi(x)$ is the number of primes $p \le x$, and
\begin{equation*}
\theta(x) = \sum_{p \, \le \, x} \log p
\end{equation*}
is Chebyshev's function. The product of the primes up to $y$ is denoted by
\begin{equation*}
P(y) = \prod_{p \, \le \, y} p,
\end{equation*}
so that $P(y) = e^{\theta(y)}$. All logarithms are natural, and $\log_{j}$ is the $j$th iterate of the logarithm, so that $\log_{2} x = \log \log x$ (never the logarithm to base $2$); we take $x$ large enough for the iterates in use to be defined and positive. The Euler--Mascheroni constant is denoted by $\gamma = 0.577215\ldots$.

\paragraph{Real numbers and the circle.}
\label{par-real-numbers-and-the-circle}
For real $u$, $\lfloor u \rfloor$ is the largest integer at most $u$, $\lceil u \rceil$ is the least integer at least $u$, $\{u\} = u - \lfloor u \rfloor$ is the fractional part of $u$, and $\|u\|$ is the distance from $u$ to the nearest integer. For real $x$ we write
\begin{equation*}
e(x) = e^{2\pi i x}.
\end{equation*}
The circle $\mathbb{T} = \mathbb{R}/\mathbb{Z}$ is the group of real numbers modulo $1$; since $\|x\|$ and $e(x)$ depend only on $x$ modulo $1$, they are defined for $x \in \mathbb{T}$ as well.

\paragraph{The singular series.}
\label{par-the-singular-series}
Throughout, $k$ is a nonnegative integer and $H$ a positive integer (a proof that uses $k$ for another integer says so), and $\mathcal{H}$ is a set of $k$ integers, usually a subset of $[H]$. Its elements are denoted by $h$, or by $h_{1}, \ldots, h_{k}$. The quantities $\nu_{p}(\mathcal{H})$, $\mathfrak{S}(\mathcal{H})$, $S_{k}(H)$, and $S_{0, k}(H)$ are defined in the introduction. We call $S_{0, k}(H)$ an anchored sum, since all its sets contain the fixed element $0$; when a quantity has two subscripts, a first subscript $0$ marks its anchored version. Section~\ref{sec-basic-properties-of-the-singular-series} defines admissible sets, the Vandermonde product $\Delta(\mathcal{H})$, the local deviations $a_{p}(\mathcal{H})$, and the partial products $\mathfrak{S}_{\le x}(\mathcal{H})$ and $\mathfrak{S}_{> y}(\mathcal{H})$, which are used throughout. The functions $L(H)$ and $E_{k}(H)$ are defined in the introduction; Section~\ref{sec-reduction-to-centered-sums} defines the centered singular series and the centered sums $R_{r}(H)$ and $R_{0, r}(H)$, and Section~\ref{sec-the-theorem-of-montgomery-and-soundararajan} the subgroups $\mathcal{C}(q)$ and the sets $\mathcal{R}(q)$ of $\mathbb{T}$, the exponential sum $E$, and the majorant $F$, which the later sections and the appendices use again. A $k$-tuple $(h_{1}, \ldots, h_{k})$ need not have distinct entries; if an entry repeats, its set of entries $\{h_{1}, \ldots, h_{k}\}$ has fewer than $k$ elements (Section~\ref{sec-basic-properties-of-the-singular-series}). Where we follow a source, we translate its notation into ours: the shifts are always $h$ or $h_{i}$, the interval is always $[H]$, and the set of shifts is always $\mathcal{H}$.

\paragraph{Landau notation.}
\label{par-landau-notation}
For functions $f$ and $g$, with $g$ nonnegative in the range under consideration, we write $f = O(g)$, or equivalently $f \ll g$, if $|f| \le Cg$ throughout that range for some constant $C > 0$. The notation $g \gg f$ has the same meaning. For positive functions, $f \asymp g$ means that $f \ll g$ and $g \ll f$. Implied constants are absolute unless a subscript lists the parameters they depend on: the constant implied by $O_{k}$ depends only on $k$, and that implied by $O_{k, \epsilon}$ only on $k$ and $\epsilon$. An estimate stated for a range of a variable holds throughout that range, not only for large values of the variable. We write $f = o(g)$ if $f/g \to 0$, and $f \sim g$ if $f/g \to 1$; unless another limit is specified, the variable tending to infinity is $H$, with $k$ fixed. For real $f$ and positive $g$, we write $f = \Omega_{+}(g)$ if $\limsup f/g > 0$, and $f = \Omega_{-}(g)$ if $\liminf f/g < 0$, so that $f \ge c g$, respectively $f \le -c g$, for some $c > 0$ and arbitrarily large values of the variable; $f = \Omega_{\pm}(g)$ means that both hold. In heuristic remarks only, $f \approx g$ means that $f$ and $g$ are of roughly the same size; it is never used in a proof.

\paragraph{Constants and small quantities.}
\label{par-constants-and-small-quantities}
The letter $\epsilon$ denotes an arbitrarily small positive number: a statement involving $\epsilon$ holds for every $\epsilon > 0$, unless a value of $\epsilon$ is fixed where stated (as in $\epsilon = 1/56$), and an implied constant that depends on $\epsilon$ has it as a subscript. Other constants are named where they occur, with what they depend on. Where a passage lets $c$ or $C$ denote a different constant at each occurrence, it says so.

\paragraph{Letters in more than one role.}
\label{par-letters-in-more-than-one-role}
Some letters are used for different things in different places. A symbol defined in a proof is local to that proof, unless a later passage uses it again and says where it was defined. A symbol defined in the statements of a section keeps its meaning throughout that section, and the proofs of Sections~\ref{sec-ford-proof} to~\ref{sec-kurlberg-proof} are self-contained, except that Section~\ref{sec-kurlberg-proof} uses the notation of Section~\ref{sec-gallagher-proof}, so a letter may take a new meaning in a later section. When that happens we say so where the new meaning is introduced. The letters most often reused in this way are $D$, $E$, $F$, $K$, $P$, $S$, $T$, $W$, $\Delta$, $\mathcal{R}$, $\delta$, $\eta$, $\theta$, $\kappa$, $\mu$, $\nu$, $\rho$, $\sigma$, $\tau$, and $\psi$; for instance, $\mu$ is also the Lindel\"of function, $\theta$ a real number of absolute value at most $1$, and $\nu$ a point of $\mathbb{T}$ or a measure, and $T$, $E$, $F$, and $W$ name several different sums and functions. The letter $L$ is used only for the function $L(H)$ of the introduction.

\section{Basic properties of the singular series}
\label{sec-basic-properties-of-the-singular-series}

Throughout this section $\mathcal{H}$ is a finite set of integers and $k = \#\mathcal{H}$, the exponent in \eqref{eq-def-singular-series-product}. If $k \le 1$, then $\nu_{p}(\mathcal{H}) = k$ for every prime $p$, so every factor in \eqref{eq-def-singular-series-product} is $1$ and $\mathfrak{S}(\mathcal{H}) = 1$. In particular, for every $H \ge 1$,
\begin{equation}
\label{eq-singular-series-sum-for-k-at-most-one}
S_{k}(H) = \binom{H}{k} \qquad (k \le 1),
\end{equation}
that is, $S_{0}(H) = 1$ and $S_{1}(H) = H$; and $S_{0, 0}(H) = \mathfrak{S}(\{0\}) = 1$.

For larger sets, the local factors are governed by the \emph{Vandermonde product}
\begin{equation*}
\Delta(\mathcal{H}) := \prod_{\substack{h, \, h' \, \in \, \mathcal{H} \\ h \, < \, h'}} (h' - h),
\end{equation*}
which is $1$ when $k \le 1$. Two elements $h < h'$ of $\mathcal{H}$ lie in the same residue class modulo $p$ if and only if $p \mid h' - h$, and since $p$ is prime, it divides $\Delta(\mathcal{H})$ if and only if it divides one of its factors. Hence, for every prime $p$,
\begin{equation}
\label{eq-distinct-mod-p-condition}
\nu_{p}(\mathcal{H}) \le \min\{k, p\}, \quad 
\nu_{p}(\mathcal{H}) = k \iff p \nmid \Delta(\mathcal{H}).
\end{equation}
We call $\mathcal{H}$ \emph{admissible} if $\nu_{p}(\mathcal{H}) < p$ for every prime $p$. Since $\nu_{p}(\mathcal{H}) \le k$, only the primes $p \le k$ need to be checked.

For a real number $x$, the partial product of \eqref{eq-def-singular-series-product} is the finite product
\begin{equation*}
\mathfrak{S}_{\le x}(\mathcal{H}) := \prod_{p \, \le \, x} \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k},
\end{equation*}
and we take \eqref{eq-def-singular-series-product} to mean the limit of $\mathfrak{S}_{\le x}(\mathcal{H})$ as $x \to \infty$. We write the local factor at $p$ as $1 + a_{p}(\mathcal{H})$, that is,
\begin{equation*}
a_{p}(\mathcal{H}) := \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k} - 1.
\end{equation*}

\begin{proposition}
\label{prop-singular-series-converges}
Let $\mathcal{H}$ be a finite set of integers. The series $\sum_{p} |a_{p}(\mathcal{H})|$ converges, and $\mathfrak{S}_{\le x}(\mathcal{H})$ tends to a limit $\mathfrak{S}(\mathcal{H})$ as $x \to \infty$. Moreover, $\mathfrak{S}(\mathcal{H}) \ge 0$, with strict inequality if and only if $\mathcal{H}$ is admissible.
\end{proposition}

In the usual terminology for infinite products, the product \eqref{eq-def-singular-series-product} converges absolutely, and its value is $0$ precisely when one of its factors is $0$. We have stated the proposition in terms of partial products, so that nothing depends on a convention for infinite products.

\begin{proof}
We use the inequalities
\begin{equation*}
1 - kx \le (1 - x)^{k} \le 1 - kx + \binom{k}{2} x^{2} \qquad (0 \le x \le 1).
\end{equation*}
The first is Bernoulli's inequality. The second is Taylor's theorem with the Lagrange form of the remainder, since the third derivative of $(1 - x)^{k}$ is nonpositive on $[0, 1]$.

Let $p$ be a prime with $p \nmid \Delta(\mathcal{H})$ and $p \ge 2k$. Then $\nu_{p}(\mathcal{H}) = k$ by \eqref{eq-distinct-mod-p-condition}, and $1 - k/p \ge 1/2$. Taking $x = 1/p$, the first inequality gives
\begin{equation*}
1 + a_{p}(\mathcal{H}) = \left(1 - \frac{k}{p}\right) \left(1 - \frac{1}{p}\right)^{-k} \le 1,
\end{equation*}
and the second gives
\begin{equation*}
-a_{p}(\mathcal{H}) = \frac{(1 - 1/p)^{k} - (1 - k/p)}{(1 - 1/p)^{k}} \le \frac{\binom{k}{2} p^{-2}}{1 - k/p} \le \frac{k^{2}}{p^{2}}.
\end{equation*}
Thus
\begin{equation}
\label{eq-local-factor-generic-prime}
1 - \frac{k^{2}}{p^{2}} \le 1 + a_{p}(\mathcal{H}) \le 1 \qquad (p \nmid \Delta(\mathcal{H}), \ p \ge 2k).
\end{equation}
Only finitely many primes divide $\Delta(\mathcal{H})$ or are less than $2k$, so $|a_{p}(\mathcal{H})| \le k^{2}/p^{2}$ for all but finitely many $p$, and $\sum_{p} |a_{p}(\mathcal{H})|$ converges by comparison with $\sum_{n} k^{2}/n^{2}$.

In particular $a_{p}(\mathcal{H}) \to 0$, so we may fix $y_{0} \ge k$ such that $|a_{p}(\mathcal{H})| \le 1/2$ for every $p > y_{0}$. For real $a$ we have
\begin{equation}
\label{eq-log-one-plus-a-bound}
|\log(1 + a)| \le 2|a| \qquad (|a| \le 1/2),
\end{equation}
so the series
\begin{equation*}
\sum_{p \, > \, y_{0}} \log(1 + a_{p}(\mathcal{H}))
\end{equation*}
converges absolutely, again by comparison; let $s$ be its sum. For every $x > y_{0}$ we have the identity of finite products
\begin{equation*}
\mathfrak{S}_{\le x}(\mathcal{H}) = \mathfrak{S}_{\le y_{0}}(\mathcal{H}) \exp\left(\sum_{y_{0} \, < \, p \, \le \, x} \log(1 + a_{p}(\mathcal{H}))\right),
\end{equation*}
which assumes nothing about convergence. As $x \to \infty$ the sum tends to $s$, and since the exponential function is continuous, $\mathfrak{S}_{\le x}(\mathcal{H})$ tends to $\mathfrak{S}_{\le y_{0}}(\mathcal{H}) e^{s}$.

It remains to determine the sign of this limit. Since $e^{s} > 0$, it is the sign of the finite product $\mathfrak{S}_{\le y_{0}}(\mathcal{H})$. Each of its factors is nonnegative, because $\nu_{p}(\mathcal{H}) \le p$, so $\mathfrak{S}(\mathcal{H}) \ge 0$. A factor is $0$ exactly when $\nu_{p}(\mathcal{H}) = p$, which can only happen for $p \le k \le y_{0}$. Hence $\mathfrak{S}_{\le y_{0}}(\mathcal{H}) > 0$ if and only if $\nu_{p}(\mathcal{H}) < p$ for every prime $p$, that is, if and only if $\mathcal{H}$ is admissible.
\end{proof}

For every real number $y$, the products over $y < p \le x$ also converge as $x \to \infty$: with $y_{0}$ as in the proof, for $x > \max\{y, y_{0}\}$ each is a fixed finite product over $y < p \le \max\{y, y_{0}\}$ times a product over $\max\{y, y_{0}\} < p \le x$, and the latter converges by the argument just given. We write
\begin{equation*}
\mathfrak{S}_{> y}(\mathcal{H}) := \lim_{x \, \to \, \infty} \prod_{y \, < \, p \, \le \, x} \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k},
\end{equation*}
so that
\begin{equation*}
\mathfrak{S}(\mathcal{H}) = \mathfrak{S}_{\le y}(\mathcal{H}) \, \mathfrak{S}_{> y}(\mathcal{H}).
\end{equation*}
Once $y \ge \max\{1, 2k\}$ and no prime factor of $\Delta(\mathcal{H})$ exceeds $y$, every factor of $\mathfrak{S}_{> y}(\mathcal{H})$ satisfies \eqref{eq-local-factor-generic-prime}. Since
\begin{equation*}
\prod (1 - t_{p}) \ge 1 - \sum t_{p}
\end{equation*}
for finitely many $t_{p} \in [0, 1]$, hence also in the limit, and
\begin{equation}
\label{eq-reciprocal-squares-tail}
\sum_{n \, > \, y} n^{-2} \le \frac{1}{\lfloor y \rfloor} \le \frac{2}{y}
\end{equation}
for $y \ge 1$, it follows that
\begin{equation}
\label{eq-tail-beyond-vandermonde-primes}
1 - \frac{2k^{2}}{y} \le \mathfrak{S}_{> y}(\mathcal{H}) \le 1.
\end{equation}

The local factors also give upper and lower bounds for $\mathfrak{S}(\mathcal{H})$ itself. For an admissible set, $\nu_{p}(\mathcal{H}) \le \min\{k, p - 1\}$ at every prime, and the product of the smallest local factors this allows is
\begin{equation}
\label{eq-def-admissible-minimum}
m_{k} := \prod_{p} \left(1 - \frac{\min\{k, p - 1\}}{p}\right) \left(1 - \frac{1}{p}\right)^{-k},
\end{equation}
the limit of the partial products over $p \le x$ as $x \to \infty$. The proof of the next proposition shows that this limit exists and is positive.

\begin{proposition}
\label{prop-singular-series-extremes}
Let $\mathcal{H}$ be a finite set of integers with $k = \#\mathcal{H} \ge 1$.

(a) We have
\begin{equation*}
\mathfrak{S}(\mathcal{H}) \le \left(\frac{\Delta(\mathcal{H})}{\phi(\Delta(\mathcal{H}))}\right)^{k - 1}.
\end{equation*}

(b) If $\mathcal{H}$ is admissible, then $\mathfrak{S}(\mathcal{H}) \ge m_{k}$, with equality if and only if $\nu_{p}(\mathcal{H}) = p - 1$ for every prime $p \le k$ and every prime factor of $\Delta(\mathcal{H})$ is at most $k$.
\end{proposition}

\begin{proof}
For a prime $p$ and $0 \le \nu \le p$ put
\begin{equation*}
f_{p}(\nu) = \left(1 - \frac{\nu}{p}\right) \left(1 - \frac{1}{p}\right)^{-k},
\end{equation*}
a strictly decreasing function of $\nu$, so that the local factor of $\mathfrak{S}(\mathcal{H})$ at $p$ is $f_{p}(\nu_{p}(\mathcal{H}))$.

(a) If $p \nmid \Delta(\mathcal{H})$, then $\nu_{p}(\mathcal{H}) = k \le p$ by \eqref{eq-distinct-mod-p-condition}, and $f_{p}(k) \le 1$ by Bernoulli's inequality $(1 - 1/p)^{k} \ge 1 - k/p$. If $p \mid \Delta(\mathcal{H})$, then $\nu_{p}(\mathcal{H}) \ge 1$, so
\begin{equation*}
f_{p}(\nu_{p}(\mathcal{H})) \le f_{p}(1) = \left(1 - \frac{1}{p}\right)^{-(k - 1)}.
\end{equation*}
Since every local factor is nonnegative, for every $x$,
\begin{equation*}
\mathfrak{S}_{\le x}(\mathcal{H}) \le \prod_{\substack{p \, \mid \, \Delta(\mathcal{H}) \\ p \, \le \, x}} \left(1 - \frac{1}{p}\right)^{-(k - 1)} \le \left(\frac{\Delta(\mathcal{H})}{\phi(\Delta(\mathcal{H}))}\right)^{k - 1},
\end{equation*}
and letting $x \to \infty$ gives (a).

(b) Write $\nu_{p}^{*} = \min\{k, p - 1\}$. The factor $f_{p}(\nu_{p}^{*})$ is positive for every $p$:
\begin{equation*}
f_{p}(\nu_{p}^{*}) = \begin{cases} p^{-1} (1 - 1/p)^{-k} & \text{if $p \le k$,} \\[1ex] (1 - k/p)(1 - 1/p)^{-k} & \text{if $p > k$.} \end{cases}
\end{equation*}
For $p \ge 2k$ the latter lies in $[1 - k^{2}/p^{2}, 1]$, by the two inequalities at the start of the proof of Proposition~\ref{prop-singular-series-converges}. The argument of that proof therefore shows that the partial products of \eqref{eq-def-admissible-minimum} converge to a positive limit $m_{k}$.

Now let $\mathcal{H}$ be admissible. Then $\nu_{p}(\mathcal{H}) \le \nu_{p}^{*}$ for every $p$, by \eqref{eq-distinct-mod-p-condition} and the definition of admissibility, so $f_{p}(\nu_{p}(\mathcal{H})) \ge f_{p}(\nu_{p}^{*}) > 0$. The ratio of $\mathfrak{S}_{\le x}(\mathcal{H})$ to the partial product of $m_{k}$ over $p \le x$ is
\begin{equation*}
\prod_{p \, \le \, x} \frac{f_{p}(\nu_{p}(\mathcal{H}))}{f_{p}(\nu_{p}^{*})},
\end{equation*}
a product of factors at least $1$. It is therefore at least $1$ and nondecreasing in $x$, and its limit $\mathfrak{S}(\mathcal{H})/m_{k}$ is at least $1$. If $\nu_{p_{0}}(\mathcal{H}) < \nu_{p_{0}}^{*}$ for some prime $p_{0}$, then the ratio is at least
\begin{equation*}
\frac{f_{p_{0}}(\nu_{p_{0}}(\mathcal{H}))}{f_{p_{0}}(\nu_{p_{0}}^{*})} > 1
\end{equation*}
for every $x \ge p_{0}$, and $\mathfrak{S}(\mathcal{H}) > m_{k}$. Otherwise every factor of the ratio is $1$ and $\mathfrak{S}(\mathcal{H}) = m_{k}$. Finally, $\nu_{p}(\mathcal{H}) = \nu_{p}^{*}$ for every $p$ means that $\nu_{p}(\mathcal{H}) = p - 1$ for $p \le k$ and $\nu_{p}(\mathcal{H}) = k$ for $p > k$, and by \eqref{eq-distinct-mod-p-condition} the latter says that no prime $p > k$ divides $\Delta(\mathcal{H})$.
\end{proof}

Here and in later sections we need an upper bound for Chebyshev's function $\theta$ (Section~\ref{sec-notation}), which also bounds the primorial, since $P(y) = e^{\theta(y)}$. The following bound is classical; we include its short proof.

\begin{lemma}
\label{lem-chebyshev-upper-bound}
For every real number $x \ge 1$ we have $\theta(x) \le x \log 4$. Hence, for real numbers $1 < a < b$, there are at most $(b \log 4)/\log a$ primes in $(a, b]$, and
\begin{equation*}
\sum_{a \, < \, p \, \le \, 2a} \frac{1}{p} \le \frac{4 \log 2}{\log a}.
\end{equation*}
\end{lemma}

\begin{proof}
Since $\theta(x) = \theta(\lfloor x \rfloor)$, it suffices to prove $\theta(n) \le n \log 4$ for integers $n \ge 1$, and we do so by induction on $n$. The cases $n = 1, 2$ are clear. If $n > 2$ is even, then $n$ is not prime, and $\theta(n) = \theta(n - 1) \le (n - 1) \log 4$. If $n = 2m + 1$ with $m \ge 1$, then every prime $p$ with $m + 1 < p \le 2m + 1$ divides the numerator of
\begin{equation*}
\binom{2m + 1}{m} = \frac{(2m + 1)!}{m! \, (m + 1)!}
\end{equation*}
and not its denominator. This binomial coefficient equals $\binom{2m + 1}{m + 1}$, and the two occur in the binomial expansion of $(1 + 1)^{2m + 1}$, so it is at most $2^{2m} = 4^{m}$. Hence
\begin{equation*}
\theta(2m + 1) - \theta(m + 1) \le m \log 4,
\end{equation*}
and since $m + 1 < n$, the induction hypothesis gives 
\begin{equation*}
\theta(2m + 1) \le (m + 1) \log 4 + m \log 4 = n \log 4.
\end{equation*}
Every prime in $(a, b]$ exceeds $a$, so there are at most $\theta(b)/\log a \le (b \log 4)/\log a$ of them. With $b = 2a$, each has $1/p < 1/a$, which gives the last statement.
\end{proof}

Later sections use a few further elementary facts repeatedly, and we prove them here. The first is a weak form of Mertens' theorem, enough for our purposes, with an elementary proof.

\begin{lemma}
\label{lem-mertens-product-elementary}
For $y \ge 3$,
\begin{equation*}
\prod_{p \, \le \, y} \left(1 - \frac{1}{p}\right)^{-1} \le 15 \log y.
\end{equation*}
\end{lemma}

\begin{proof}
Let $N = \lfloor y \rfloor$. Since $\lfloor N/p \rfloor \ge N/(2p)$ for $p \le N$, and
\begin{equation*}
\sum_{p \, \le \, N} \lfloor N/p \rfloor \log p \le \log(N!) \le N \log y,
\end{equation*}
we have
\begin{equation*}
\sum_{p \, \le \, y} \frac{\log p}{p} \le 2 \log y,
\end{equation*}
and therefore
\begin{equation*}
\sum_{p \, \le \, y} \frac{\log p}{p - 1} \le 4 \log y.
\end{equation*}
Let $\delta = 1/(4 \log y)$. For each prime $p$,
\begin{equation*}
\log \frac{1 - p^{-1 - \delta}}{1 - p^{-1}} = \log\left(1 + \frac{1 - p^{-\delta}}{p - 1}\right) \le \frac{1 - p^{-\delta}}{p - 1} \le \frac{\delta \log p}{p - 1},
\end{equation*}
so that, summing over $p \le y$,
\begin{equation*}
\prod_{p \, \le \, y} \left(1 - \frac{1}{p}\right)^{-1} \le e \prod_{p \, \le \, y} \left(1 - p^{-1 - \delta}\right)^{-1} \le e \sum_{n \, \ge \, 1} n^{-1 - \delta} \le e (1 + \delta^{-1}) = e (1 + 4 \log y) \le 15 \log y,
\end{equation*}
the last step because $\log y \ge \log 3 > 1$.
\end{proof}

The second gives upper bounds for $n/\phi(n)$, a crude one and one in terms of the size of $n$.

\begin{lemma}
\label{lem-totient-ratio-bounds}
(a) For every positive integer $n$,
\begin{equation*}
\frac{n}{\phi(n)} \le \omega(n) + 1.
\end{equation*}
In particular, $P(y)/\phi(P(y)) \le \lfloor y \rfloor$ for every real number $y \ge 1$.

(b) For every real number $u \ge 3$ and every positive integer $n \le e^{u}$,
\begin{equation*}
\frac{n}{\phi(n)} \le 15 e^{2} \log u.
\end{equation*}
\end{lemma}

\begin{proof}
(a) If $p_{1} < \cdots < p_{m}$ are the prime factors of $n$, then $p_{i} \ge i + 1$, so
\begin{equation*}
\frac{n}{\phi(n)} = \prod_{i \, = \, 1}^{m} \frac{p_{i}}{p_{i} - 1} \le \prod_{i \, = \, 1}^{m} \frac{i + 1}{i} = \omega(n) + 1.
\end{equation*}
The primes up to $y$ are among $2, \ldots, \lfloor y \rfloor$, so $\omega(P(y)) + 1 = \pi(y) + 1 \le \lfloor y \rfloor$.

(b) If $n$ has $r$ prime factors greater than $u$, then $u^{r} \le n \le e^{u}$, so $r \le u/\log u$. Since $1/u \le 1/3$, \eqref{eq-log-one-plus-a-bound} shows that these primes contribute at most
\begin{equation*}
\left(1 - \frac{1}{u}\right)^{-u/\log u} \le \exp\left(\frac{2}{\log u}\right) \le e^{2}
\end{equation*}
to $n/\phi(n)$. The primes up to $u$ contribute at most $15 \log u$, by Lemma~\ref{lem-mertens-product-elementary}.
\end{proof}

\begin{remark}
\label{rem-singular-series-extremes}
For $k = 2$ and $\mathcal{H} = \{0, h\}$ with $h \ne 0$, the factor at $p = 2$ is $0$ if $h$ is odd and $2$ if $h$ is even, and for odd $p$ the factor is
\begin{equation*}
\begin{cases} \displaystyle 1 - \frac{1}{(p - 1)^{2}} & \text{if $p \nmid h$,} \\[2ex] \displaystyle \frac{p}{p - 1} & \text{if $p \mid h$.} \end{cases}
\end{equation*}
Hence $\mathfrak{S}(\{0, h\}) = 0$ for odd $h$, and for even $h$,
\begin{equation*}
\mathfrak{S}(\{0, h\}) = 2 \prod_{p \, > \, 2} \left(1 - \frac{1}{(p - 1)^{2}}\right) \prod_{\substack{p \, \mid \, h \\ p \, > \, 2}} \frac{p - 1}{p - 2}.
\end{equation*}
The first two factors make up $m_{2}$, and the minimum $m_{2}$ is attained exactly when $|h| = 2^{j}$ with $j \ge 1$. For $k = 3$ the set $\{0, 2, 6\}$ attains $m_{3}$: its differences $2$, $4$, and $6$ have no prime factor greater than $3$, and it meets one class modulo $2$ and two modulo $3$.

In terms of the diameter $D = \max \mathcal{H} - \min \mathcal{H}$, the upper bound of Proposition~\ref{prop-singular-series-extremes}(a) is sharp for fixed $k \ge 2$, up to a factor $(1 + o(1))^{k - 1}$ as $D \to \infty$. Each of the $\binom{k}{2}$ factors of $\Delta(\mathcal{H})$ is at most $D$, so
\begin{equation*}
\log_{2} \Delta(\mathcal{H}) \le \log_{2} D + \log \binom{k}{2}.
\end{equation*}
For an integer $n \ge 21$, split the primes dividing $n$ at $y = \log n$, as in the proof of Lemma~\ref{lem-totient-ratio-bounds}(b): the prime factors greater than $y$ contribute at most $\exp(2/\log_{2} n)$, and Mertens' theorem
\begin{equation*}
\prod_{p \, \le \, y} \left(1 - \frac{1}{p}\right)^{-1} = (e^{\gamma} + o(1)) \log y \qquad (y \to \infty)
\end{equation*}
takes the place of Lemma~\ref{lem-mertens-product-elementary}. Hence
\begin{equation*}
\frac{n}{\phi(n)} \le (e^{\gamma} + o(1)) \log_{2} n \qquad (n \to \infty),
\end{equation*}
and
\begin{equation*}
\mathfrak{S}(\mathcal{H}) \le \left((e^{\gamma} + o(1)) \log_{2} D\right)^{k - 1} \qquad (D \to \infty).
\end{equation*}

Conversely, let $y \ge 2k$ and
\begin{equation*}
\mathcal{H} = \{0, P(y), 2P(y), \ldots, (k - 1) P(y)\}.
\end{equation*}
The differences are $j P(y)$ with $1 \le j < k \le y$, so every prime factor of $\Delta(\mathcal{H})$ is at most $y$; thus $\nu_{p}(\mathcal{H}) = 1$ for $p \le y$ and $\nu_{p}(\mathcal{H}) = k$ for $p > y$. By \eqref{eq-tail-beyond-vandermonde-primes} and Mertens' theorem,
\begin{equation*}
\mathfrak{S}(\mathcal{H}) \ge \left(1 - \frac{2k^{2}}{y}\right) \prod_{p \, \le \, y} \left(1 - \frac{1}{p}\right)^{-(k - 1)} = \left((e^{\gamma} + o(1)) \log y\right)^{k - 1} \qquad (y \to \infty).
\end{equation*}
Here
\begin{equation*}
D = (k - 1) P(y) = (k - 1) e^{\theta(y)} \le k \, 4^{y}
\end{equation*}
by Lemma~\ref{lem-chebyshev-upper-bound}, so $\log_{2} D \le \log y + 1$, and
\begin{equation*}
\mathfrak{S}(\mathcal{H}) \ge ((e^{\gamma} + o(1)) \log_{2} D)^{k - 1} \qquad (y \to \infty).
\end{equation*}
In particular, for $k \ge 2$ there is no upper bound for $\mathfrak{S}(\mathcal{H})$ in terms of $k$ alone.

The lower bound of Proposition~\ref{prop-singular-series-extremes}(b) grows with $k$: for $k \ge 3$,
\begin{equation*}
\log m_{k} = k \log_{2} k + O(k).
\end{equation*}
Indeed, the primes $p \le k$ contribute
\begin{equation*}
-\theta(k) - k \sum_{p \, \le \, k} \log\left(1 - \frac{1}{p}\right)
\end{equation*}
to $\log m_{k}$. By Mertens' theorem the sum is $-\log_{2} k + O(1)$, and $0 \le \theta(k) \le k \log 4$ by Lemma~\ref{lem-chebyshev-upper-bound}, so this contribution is $k \log_{2} k + O(k)$. Each prime $p > k$ contributes $\log f_{p}(k) \le 0$, in the notation of the proof of Proposition~\ref{prop-singular-series-extremes}. For $k < p < 2k$, $f_{p}(k) \ge 1 - k/p \ge 1/p$, so $\log f_{p}(k) \ge -\log(2k)$, and by Lemma~\ref{lem-chebyshev-upper-bound} there are at most $(2k \log 4)/\log k$ such primes; their total is $O(k)$. For $p \ge 2k$, $f_{p}(k) \ge 1 - k^{2}/p^{2} \ge 3/4$, so $\log f_{p}(k) \ge -2k^{2}/p^{2}$, and these primes contribute at least
\begin{equation*}
-2k^{2} \sum_{n \, \ge \, 2k} n^{-2} \ge -2k.
\end{equation*}
Thus every admissible set of $k$ elements has
\begin{equation*}
\mathfrak{S}(\mathcal{H}) \ge \exp(k \log_{2} k + O(k)).
\end{equation*}
Since $S_{k}(H)$ is at least $m_{k}$ times the number of admissible $k$-element subsets of $[H]$, and $S_{k}(H) \sim \binom{H}{k}$, at most a proportion $(1 + o(1))/m_{k}$ of these subsets are admissible as $H \to \infty$.
\end{remark}

We defined $\nu_{p}(\mathcal{H})$ as the number of residue classes modulo $p$ that meet $\mathcal{H}$. For an integer $a$ we write
\begin{equation*}
\begin{gathered}
a + \mathcal{H} = \{a + h : h \in \mathcal{H}\}, \\
-\mathcal{H} = \{-h : h \in \mathcal{H}\}.
\end{gathered}
\end{equation*}
Translation by $a$ and the map $h \mapsto -h$ permute the residue classes modulo every prime $p$, so
\begin{equation}
\label{eq-nu-p-translation-reflection-invariance}
\nu_{p}(a + \mathcal{H}) = \nu_{p}(-\mathcal{H}) = \nu_{p}(\mathcal{H}).
\end{equation}
In particular $\nu_{p}(\mathcal{H})$ is also the number of classes that meet $-\mathcal{H}$, that is,
\begin{equation*}
\nu_{p}(\mathcal{H}) = \#\left\{n \bmod p : \textstyle\prod_{h \, \in \, \mathcal{H}} (n + h) \equiv 0 \bmod p\right\}.
\end{equation*}
Counting the complementary residues over several primes at once gives the following identity, which is the starting point for Ford's proof that the singular series is $1$ on average.

\begin{proposition}
\label{prop-coprime-residue-count}
Let $d$ be a positive squarefree integer and let $\mathcal{H}$ be a finite set of integers. Then
\begin{equation*}
\prod_{p \, \mid \, d} (p - \nu_{p}(\mathcal{H})) = \#\{0 \le n < d : (n + h, d) = 1 \text{ for every } h \in \mathcal{H}\}.
\end{equation*}
\end{proposition}

\begin{proof}
Since $d$ is squarefree, $(n + h, d) = 1$ for every $h \in \mathcal{H}$ if and only if, for each prime $p \mid d$, the residue of $n$ modulo $p$ is none of the $\nu_{p}(\mathcal{H})$ classes $-h \bmod p$ with $h \in \mathcal{H}$. That leaves $p - \nu_{p}(\mathcal{H})$ allowed residues modulo each $p \mid d$. By the Chinese remainder theorem, the integers $0 \le n < d$ correspond one-to-one to the choices of a residue modulo each prime $p \mid d$, so the number of $n$ counted is the product of these numbers.
\end{proof}

Averaging over one further element instead gives a second identity, used in later sections in several forms. In it the exponent is the length of the tuple, even when its entries repeat, and for $k = 0$ the set $\{h_{1}, \ldots, h_{k}\}$ is empty, with $\nu_{p}(\emptyset) = 0$.

\begin{lemma}
\label{lem-local-factor-mean-over-a-new-element}
Let $p$ be a prime, let $k \ge 0$, and let $h_{1}, \ldots, h_{k}$ be integers, not necessarily distinct. Then
\begin{equation*}
\frac{1}{p} \sum_{h \, = \, 1}^{p} \left(1 - \frac{\nu_{p}(\{h_{1}, \ldots, h_{k}, h\})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k - 1} = \left(1 - \frac{\nu_{p}(\{h_{1}, \ldots, h_{k}\})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k}.
\end{equation*}
\end{lemma}

\begin{proof}
Let $\nu = \nu_{p}(\{h_{1}, \ldots, h_{k}\})$. As $h$ runs over the residues modulo $p$,
\begin{equation*}
\nu_{p}(\{h_{1}, \ldots, h_{k}, h\}) = \begin{cases} \nu & \text{for the $\nu$ residues in occupied classes,} \\[1ex] \nu + 1 & \text{for the other $p - \nu$ residues,} \end{cases}
\end{equation*}
so the mean of $1 - \nu_{p}(\{h_{1}, \ldots, h_{k}, h\})/p$ is
\begin{equation*}
1 - \frac{\nu}{p} - \frac{p - \nu}{p^{2}} = \left(1 - \frac{\nu}{p}\right) \left(1 - \frac{1}{p}\right).
\end{equation*}
Multiplying by $(1 - 1/p)^{-k - 1}$ gives the lemma.
\end{proof}

In words, averaging the local factor at $p$ of a tuple over its last entry gives the local factor of the shorter tuple. Averaging over the entries one at a time, the local factor of a $k$-tuple therefore has mean $1$ over $(\mathbb{Z}/p\mathbb{Z})^{k}$, the local factor of the empty tuple.

We turn to the sums $S_{k}(H)$ and $S_{0, k}(H)$. A $k$-element subset of $[H]$ is the same thing as an increasing $k$-tuple $1 \le h_{1} < \cdots < h_{k} \le H$, so $S_{k}(H)$ is the sum of $\mathfrak{S}(\{h_{1}, \ldots, h_{k}\})$ over these tuples.

By \eqref{eq-nu-p-translation-reflection-invariance}, the partial products of $\mathfrak{S}(a + \mathcal{H})$, $\mathfrak{S}(-\mathcal{H})$, and $\mathfrak{S}(\mathcal{H})$ coincide, and so do their limits:
\begin{equation}
\label{eq-singular-series-translation-reflection-invariance}
\mathfrak{S}(a + \mathcal{H}) = \mathfrak{S}(-\mathcal{H}) = \mathfrak{S}(\mathcal{H}).
\end{equation}

Sums over tuples with repeated entries also occur, in moment calculations for instance. To an integer $k$-tuple $(h_{1}, \ldots, h_{k})$ we attach $\mathfrak{S}(\{h_{1}, \ldots, h_{k}\})$, the singular series of its set of entries. Let $j = \#\{h_{1}, \ldots, h_{k}\}$. If $(h_{1}, \ldots, h_{k})$ has a repeated entry, then $j < k$, and the exponent in \eqref{eq-def-singular-series-product} is $j$, not $k$. If in addition $\{h_{1}, \ldots, h_{k}\}$ is admissible, the exponent $k$ would make the product diverge: it would multiply the partial products by
\begin{equation*}
\prod_{p \, \le \, x} \left(1 - \frac{1}{p}\right)^{-(k - j)},
\end{equation*}
and
\begin{equation*}
\prod_{p \, \le \, x} \left(1 - \frac{1}{p}\right)^{-1} \ge \sum_{n \, \le \, x} \frac{1}{n},
\end{equation*}
which tends to infinity. (Expand each factor as a geometric series: every $n \le x$ is a product of primes at most $x$, so $1/n$ occurs in the expansion.)

We write $\genfrac{\{}{\}}{0pt}{}{k}{j}$ for the number of partitions of $\{1, \ldots, k\}$ into $j$ nonempty blocks (a Stirling number of the second kind), so that $j! \genfrac{\{}{\}}{0pt}{}{k}{j}$ is the number of maps from $\{1, \ldots, k\}$ onto a set of $j$ elements.

\begin{proposition}
\label{prop-variants-of-the-sum}
Let $k$ and $H$ be positive integers.

(a) The sum over the $k$-element subsets of a translate of $[H]$ is $S_{k}(H)$: for every integer $a$,
\begin{equation*}
\sum_{\substack{\mathcal{H} \, \subseteq \, a \, + \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}(\mathcal{H}) = S_{k}(H).
\end{equation*}
In particular, the sum over the $k$-element subsets of $\{0, \ldots, H\}$ is $S_{k}(H + 1)$.

(b) The sum over the sets that contain $0$ is a difference of two sums over subsets:
\begin{equation*}
S_{0, k}(H) = S_{k + 1}(H + 1) - S_{k + 1}(H).
\end{equation*}

(c) The sum over ordered $k$-tuples of distinct elements of $[H]$ is
\begin{equation*}
\sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \mathfrak{S}(\{h_{1}, \ldots, h_{k}\}) = k! \, S_{k}(H).
\end{equation*}

(d) The sum over nondecreasing $k$-tuples of elements of $[H]$ is
\begin{equation*}
\sum_{1 \, \le \, h_{1} \, \le \, \cdots \, \le \, h_{k} \, \le \, H} \mathfrak{S}(\{h_{1}, \ldots, h_{k}\}) = \sum_{j \, = \, 1}^{k} \binom{k - 1}{j - 1} S_{j}(H).
\end{equation*}

(e) The sum over all $k$-tuples of elements of $[H]$ is
\begin{equation*}
\sum_{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H} \mathfrak{S}(\{h_{1}, \ldots, h_{k}\}) = \sum_{j \, = \, 1}^{k} j! \genfrac{\{}{\}}{0pt}{}{k}{j} S_{j}(H).
\end{equation*}
\end{proposition}

\begin{proof}
(a) The map $\mathcal{H} \mapsto a + \mathcal{H}$ is a bijection from the $k$-element subsets of $[H]$ onto those of $a + [H]$, and it preserves $\mathfrak{S}$ by \eqref{eq-singular-series-translation-reflection-invariance}. For the second statement take $a = -1$ and $H + 1$ in place of $H$.

(b) Split the $(k + 1)$-element subsets of $\{0, \ldots, H\}$ according to whether they contain $0$. Those that do are the sets $\{0\} \cup \mathcal{H}$ with $\mathcal{H} \subseteq [H]$ and $\#\mathcal{H} = k$; those that do not are the $(k + 1)$-element subsets of $[H]$. By (a),
\begin{equation*}
S_{k + 1}(H + 1) = S_{0, k}(H) + S_{k + 1}(H).
\end{equation*}

(c), (d), (e) Group the tuples $(h_{1}, \ldots, h_{k})$ according to their set of entries $\mathcal{J} = \{h_{1}, \ldots, h_{k}\}$, and let $j = \#\mathcal{J}$, so that $1 \le j \le k$; every tuple in the group has $\mathfrak{S}(\{h_{1}, \ldots, h_{k}\}) = \mathfrak{S}(\mathcal{J})$. We count the tuples of each kind with a given set of entries $\mathcal{J}$. A tuple with distinct entries has $j = k$, and there are $k!$ of them, one for each ordering of $\mathcal{J}$. A nondecreasing tuple is determined by the multiplicities $m_{1}, \ldots, m_{j} \ge 1$ with which the elements of $\mathcal{J}$, in increasing order, occur in it, and these satisfy $m_{1} + \cdots + m_{j} = k$; there are $\binom{k - 1}{j - 1}$ such choices. An arbitrary tuple is a map $i \mapsto h_{i}$ from $\{1, \ldots, k\}$ onto $\mathcal{J}$, and there are $j! \genfrac{\{}{\}}{0pt}{}{k}{j}$ of these. In each case the count depends only on $j$, and summing $\mathfrak{S}(\mathcal{J})$ over the $j$-element sets $\mathcal{J} \subseteq [H]$ gives $S_{j}(H)$.
\end{proof}

Identity (b) expresses the sum with one element fixed at $0$ as a difference of two of the sums $S_{k + 1}$. The main terms combine exactly, since
\begin{equation*}
\binom{H + 1}{k + 1} - \binom{H}{k + 1} = \binom{H}{k},
\end{equation*}
but the error terms need not cancel. As $\binom{H}{k} \asymp_{k} H^{k}$ for $H \ge k$, an estimate of $S_{k + 1}(H)$ with only an upper bound for
\begin{equation*}
\left|S_{k + 1}(H) - \binom{H}{k + 1}\right|
\end{equation*}
yields an asymptotic formula for $S_{0, k}(H)$, when it is inserted in (b), only if that bound is $o(H^{k})$, that is, only if the relative error is $o(1/H)$. None of the estimates of Sections~\ref{sec-ford-proof} to~\ref{sec-kurlberg-proof} is this precise. Nor can any estimate of this shape be: by Corollary~\ref{cor-montgomery-soundararajan-fixed-k}, $S_{k + 1}(H) - \binom{H}{k + 1}$ has exact order $H^{k} \log H$ for $k \ge 1$. That corollary, which identifies this secondary term, is precise enough to give $S_{0, k}(H) \sim \binom{H}{k}$, but not the secondary term of $S_{0, k}(H)$, which Theorem~\ref{thm-anchored-secondary-term} finds. In Sections~\ref{sec-ford-proof} to~\ref{sec-kurlberg-proof} we instead apply each method to $S_{0, k}(H)$ directly, and each of them gives an estimate of the same form for $S_{0, k}(H)$ as for $S_{k}(H)$: Theorems~\ref{thm-anchored-mean-one-loglog-error}, \ref{thm-anchored-mean-one-power-saving}, and~\ref{thm-anchored-mean-one-log-power-error}, and Corollary~\ref{cor-anchored-mean-one-uniform-in-k}.

To invert (c), (d), and (e) we name their left-hand sides: $D_{k}(H)$ is the sum over ordered $k$-tuples of distinct elements of $[H]$, $N_{k}(H)$ the sum over nondecreasing $k$-tuples, and $T_{k}(H)$ the sum over all $k$-tuples. Thus $D_{k}(H) = k! \, S_{k}(H)$, and
\begin{equation*}
\begin{aligned}
N_{k}(H) &= \sum_{j \, = \, 1}^{k} \binom{k - 1}{j - 1} S_{j}(H), \\
T_{k}(H) &= \sum_{j \, = \, 1}^{k} \genfrac{\{}{\}}{0pt}{}{k}{j} D_{j}(H).
\end{aligned}
\end{equation*}
In both relations the coefficients form a lower-triangular array with $1$ on the diagonal, so they can be inverted. Binomial inversion gives
\begin{equation*}
S_{k}(H) = \sum_{j \, = \, 1}^{k} (-1)^{k - j} \binom{k - 1}{j - 1} N_{j}(H).
\end{equation*}
Let $\genfrac{[}{]}{0pt}{}{k}{j}$ be the number of permutations of $\{1, \ldots, k\}$ with $j$ cycles (a Stirling number of the first kind). The inverse of the array of Stirling numbers of the second kind is the array $(-1)^{k - j} \genfrac{[}{]}{0pt}{}{k}{j}$~\cite[Proposition~1.9.1]{STA2012}, so
\begin{equation*}
k! \, S_{k}(H) = \sum_{j \, = \, 1}^{k} (-1)^{k - j} \genfrac{[}{]}{0pt}{}{k}{j} T_{j}(H).
\end{equation*}
This is M\"obius inversion on the lattice of partitions of $\{1, \ldots, k\}$. The coefficients $j! \genfrac{\{}{\}}{0pt}{}{k}{j}$ in (e) are those of Gallagher's reduction of the moments of $\pi(n + H) - \pi(n)$ to sums of the singular series~\cite[\S 1]{GAL1976}; see also~\cite[(4)]{MON2010}.

Finally, two elementary inequalities serve later in the ranges of uniformity in $k$, where $\log H$ is required to be at least a constant multiple of $k 2^{k}$.

\begin{lemma}
\label{lem-uniformity-bookkeeping}
(a) For integers $0 \le r < k \le H$,
\begin{equation*}
\binom{H - r - 1}{k - r - 1} = \frac{k - r}{H - r} \binom{H - r}{k - r} \le \frac{k}{H} \binom{H - r}{k - r}.
\end{equation*}

(b) Let $a \ge 1$ and $C \ge \max\{200, 12(1 + \log a)\}$. For every integer $k \ge 1$ and every real number $X \ge C k 2^{k}$,
\begin{equation*}
\frac{X}{2} \ge \log(4k) + 2^{k + 1} \log(a(k + 1)) + 2^{k + 1} \log X.
\end{equation*}
\end{lemma}

\begin{proof}
(a) The identity is that of the binomial coefficients, and $(k - r)/(H - r) \le k/H$ because $H \ge k$.

(b) We show that each of the three terms on the right is at most $X/6$. Since $X \ge 2Ck$ and $C \ge 12$, the first is at most $4k \le X/6$. The second is at most $2^{k + 1} (\log a + k) \le 2^{k + 1} k (1 + \log a)$, which is at most $C k 2^{k}/6 \le X/6$. For the third, $X/\log X$ increases for $X \ge e$, and
\begin{equation*}
\log(C k 2^{k}) \le (\log C + 2) k,
\end{equation*}
so
\begin{equation*}
\frac{X}{\log X} \ge \frac{C 2^{k}}{\log C + 2} \ge 12 \cdot 2^{k},
\end{equation*}
as $C \ge 200$.
\end{proof}

 \part{First-order estimates from the product}
 \label{part-first-order-estimates-from-the-product}

\section{Ford's proof}
\label{sec-ford-proof}

In this section we prove the following estimate by Ford's argument~\cite{FOR2016}.

\begin{theorem}
\label{thm-mean-one-loglog-error}
There is an absolute constant $C$ such that for all integers $k \ge 0$ and $H \ge 3$ with $k \le \log_{2} H$,
\begin{equation*}
\left|S_{k}(H) - \binom{H}{k}\right| \le \frac{C k^{2}}{(\log_{2} H)^{2}} \binom{H}{k}.
\end{equation*}
In particular, for each nonnegative integer $k$ and every integer $H \ge 3$,
\begin{equation*}
S_{k}(H) = \binom{H}{k} \left(1 + O_{k}\left(\frac{1}{(\log_{2} H)^{2}}\right)\right).
\end{equation*}
\end{theorem}

The same argument gives an estimate of the same form for the anchored average.

\begin{theorem}
\label{thm-anchored-mean-one-loglog-error}
There is an absolute constant $C$ such that for all integers $k \ge 0$ and $H \ge 3$ with $k + 1 \le \log_{2} H$,
\begin{equation*}
\left|S_{0, k}(H) - \binom{H}{k}\right| \le \frac{C (k + 1)^{2}}{(\log_{2} H)^{2}} \binom{H}{k}.
\end{equation*}
In particular, for each nonnegative integer $k$ and every integer $H \ge 3$,
\begin{equation*}
S_{0, k}(H) = \binom{H}{k} \left(1 + O_{k}\left(\frac{1}{(\log_{2} H)^{2}}\right)\right).
\end{equation*}
\end{theorem}

Ford takes a cutoff $y$ of the order of $\log H$, which gives the relative error $O_{k}(1/\log_{2} H)$. The argument allows $y$ to be as large as a small multiple of $\log H \log_{2} H$, and this gives the error above; Gallagher's is much sharper (Section~\ref{sec-gallagher-proof}).

Ford's argument splits
\begin{equation*}
\mathfrak{S}(\mathcal{H}) = \mathfrak{S}_{\le y}(\mathcal{H}) \, \mathfrak{S}_{> y}(\mathcal{H})
\end{equation*}
at a small cutoff $y$, and treats the two factors in opposite ways. The large primes are bounded for each set $\mathcal{H}$ separately: at a prime $p > y$ the local factor is $1 + O(k^{2}/p^{2})$ unless $p \mid \Delta(\mathcal{H})$, and since $\Delta(\mathcal{H}) \le H^{\binom{k}{2}}$, its prime factors greater than $y$ are few, even when each $p$ is counted $k - \nu_{p}(\mathcal{H})$ times. The small primes are averaged over $\mathcal{H}$ exactly: by Proposition~\ref{prop-coprime-residue-count}, $\mathfrak{S}_{\le y}(\mathcal{H})$ is a normalized count of residues $n$ modulo the primorial $P(y)$ (Section~\ref{sec-notation}) for which every $n + h$ with $h \in \mathcal{H}$ is coprime to $P(y)$, and summed over $\mathcal{H}$ this becomes a sieve problem in an interval. Because $\mathfrak{S}_{\le y}(\mathcal{H}) \ge 0$, the two estimates combine. We prove each for every $y \ge 2k$, and choose $y$ at the end.

\begin{lemma}
\label{lem-ford-large-primes}
Let $k \ge 1$, $H \ge 2$, and $y \ge 2k$. For every $\mathcal{H} \subseteq \{0\} \cup [H]$ with $\#\mathcal{H} = k$, we have $\mathfrak{S}_{> y}(\mathcal{H}) > 0$ and
\begin{equation*}
\left|\log \mathfrak{S}_{> y}(\mathcal{H})\right| \le \eta_{k}(H, y) := \frac{k^{2} \log H}{y \log y} + \frac{4k^{2}}{y}.
\end{equation*}
\end{lemma}

\begin{proof}
Let $p > y$, put $d_{p} = k - \nu_{p}(\mathcal{H})$, and let $\mathcal{H}_{p} \subseteq \mathcal{H}$ consist of one element from each of the $\nu_{p}(\mathcal{H})$ residue classes modulo $p$ that meet $\mathcal{H}$. The elements of $\mathcal{H}_{p}$ are distinct modulo $p$, so $\nu_{p}(\mathcal{H}_{p}) = \#\mathcal{H}_{p} = \nu_{p}(\mathcal{H})$ and $p \nmid \Delta(\mathcal{H}_{p})$, by \eqref{eq-distinct-mod-p-condition}; and $p > 2k \ge 2 \#\mathcal{H}_{p}$. We have
\begin{equation*}
1 + a_{p}(\mathcal{H}) = \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k} = \left(1 + a_{p}(\mathcal{H}_{p})\right) \left(1 - \frac{1}{p}\right)^{-d_{p}},
\end{equation*}
and \eqref{eq-local-factor-generic-prime}, applied to $\mathcal{H}_{p}$, gives $|a_{p}(\mathcal{H}_{p})| \le k^{2}/p^{2} < 1/4$. Hence $1 + a_{p}(\mathcal{H}) > 0$, and by \eqref{eq-log-one-plus-a-bound}
\begin{equation*}
\left|\log(1 + a_{p}(\mathcal{H}))\right| \le \left|\log(1 + a_{p}(\mathcal{H}_{p}))\right| + d_{p} \left|\log\left(1 - \frac{1}{p}\right)\right| \le \frac{2k^{2}}{p^{2}} + \frac{2 d_{p}}{p}.
\end{equation*}

We bound the weights $d_{p}$ by the size of $\Delta(\mathcal{H})$. If the residue classes modulo $p$ that meet $\mathcal{H}$ contain $b_{1}, \ldots, b_{\nu}$ of its elements, where $\nu = \nu_{p}(\mathcal{H})$, then, since $b - 1 \le \binom{b}{2}$ for every integer $b \ge 1$,
\begin{equation*}
d_{p} = \sum_{1 \, \le \, i \, \le \, \nu} (b_{i} - 1) \le \sum_{1 \, \le \, i \, \le \, \nu} \binom{b_{i}}{2},
\end{equation*}
and the right side is the number of pairs $h < h'$ in $\mathcal{H}$ with $p \mid h' - h$. Each such pair gives a factor of $\Delta(\mathcal{H})$ divisible by $p$, so $p^{d_{p}} \mid \Delta(\mathcal{H})$; in particular $d_{p} = 0$ unless $p \mid \Delta(\mathcal{H})$. The differences $h' - h$ with $h < h'$ in $\mathcal{H}$ lie in $[1, H]$, so
\begin{equation*}
1 \le \Delta(\mathcal{H}) \le H^{\binom{k}{2}},
\end{equation*}
and since the product of the $p^{d_{p}}$ over $p > y$ divides $\Delta(\mathcal{H})$,
\begin{equation*}
\sum_{p \, > \, y} d_{p} \log p \le \log \Delta(\mathcal{H}) \le \binom{k}{2} \log H,
\end{equation*}
the sum having only finitely many nonzero terms. As $t \log t$ increases for $t \ge 1$ and $p > y \ge 2$, we have $1/p \le (\log p)/(y \log y)$, so
\begin{equation*}
\sum_{p \, > \, y} \frac{2 d_{p}}{p} \le \frac{2}{y \log y} \sum_{p \, > \, y} d_{p} \log p \le \frac{k^{2} \log H}{y \log y},
\end{equation*}
and by \eqref{eq-reciprocal-squares-tail}
\begin{equation*}
\sum_{p \, > \, y} \frac{2k^{2}}{p^{2}} \le 2k^{2} \sum_{n \, > \, y} n^{-2} \le \frac{4k^{2}}{y}.
\end{equation*}
Hence $\sum_{p > y} \log(1 + a_{p}(\mathcal{H}))$ converges absolutely, and its absolute value is at most $\eta_{k}(H, y)$. For $x > y$, the product over $y < p \le x$ is the exponential of the corresponding partial sum, so letting $x \to \infty$ we get
\begin{equation*}
\mathfrak{S}_{> y}(\mathcal{H}) = \exp\left(\sum_{p \, > \, y} \log(1 + a_{p}(\mathcal{H}))\right),
\end{equation*}
and the lemma follows.
\end{proof}

For the small primes we work with $k$-tuples $(h_{1}, \ldots, h_{k})$ of integers, which need not be distinct. For $y \ge 2$ we put $P = P(y)$ and
\begin{equation*}
g_{y}(h_{1}, \ldots, h_{k}) := \prod_{p \, \le \, y} \left(1 - \frac{\nu_{p}(\{h_{1}, \ldots, h_{k}\})}{p}\right) = \frac{1}{P} \, \#\{0 \le n < P : (n + h_{i}, P) = 1 \text{ for } 1 \le i \le k\},
\end{equation*}
the equality being Proposition~\ref{prop-coprime-residue-count} with $d = P$ and $\mathcal{H} = \{h_{1}, \ldots, h_{k}\}$. Thus $0 \le g_{y}(h_{1}, \ldots, h_{k}) \le 1$, and when $h_{1}, \ldots, h_{k}$ are distinct,
\begin{equation*}
\mathfrak{S}_{\le y}(\{h_{1}, \ldots, h_{k}\}) = \left(\frac{P}{\phi(P)}\right)^{k} g_{y}(h_{1}, \ldots, h_{k}).
\end{equation*}

\begin{lemma}
\label{lem-ford-small-primes}
Let $k \ge 1$, $H \ge 1$, and $y \ge 2$, and put $P = P(y)$. Then

(a) we have
\begin{equation*}
\Biggl|k! \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\mathcal{H}) - H^{k}\Biggr| \le \left(k \, 2^{\pi(y)} + k^{2}\right) \left(\frac{P}{\phi(P)}\right)^{k} H^{k - 1};
\end{equation*}

(b) we have
\begin{equation*}
\Biggl|k! \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\{0\} \cup \mathcal{H}) - H^{k}\Biggr| \le \left(k \, 2^{\pi(y)} + k^{2}\right) \left(\frac{P}{\phi(P)}\right)^{k} H^{k - 1}.
\end{equation*}
\end{lemma}

\begin{proof}
(a) Each set in the sum is $\{h_{1}, \ldots, h_{k}\}$ for exactly $k!$ tuples $(h_{1}, \ldots, h_{k})$ of distinct elements of $[H]$, so the sum on the left, times $k!$, is $(P/\phi(P))^{k}$ times the sum of $g_{y}(h_{1}, \ldots, h_{k})$ over these tuples. We add the tuples with a repeated entry: there are at most $\binom{k}{2} H^{k - 1}$ of them, and $0 \le g_{y}(h_{1}, \ldots, h_{k}) \le 1$ for each, so
\begin{equation*}
\Biggl|k! \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\mathcal{H}) - \left(\frac{P}{\phi(P)}\right)^{k} \sum_{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H} g_{y}(h_{1}, \ldots, h_{k})\Biggr| \le \binom{k}{2} \left(\frac{P}{\phi(P)}\right)^{k} H^{k - 1}.
\end{equation*}
Inserting the count for $g_{y}(h_{1}, \ldots, h_{k})$ and taking the sum over $n$ outside, the sum over all tuples factorizes:
\begin{equation*}
\sum_{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H} g_{y}(h_{1}, \ldots, h_{k}) = \frac{1}{P} \sum_{0 \, \le \, n \, < \, P} N(n)^{k},
\end{equation*}
where
\begin{equation*}
N(n) := \#\{h \in [H] : (n + h, P) = 1\}.
\end{equation*}
Detecting the coprimality with the M\"obius function, and noting that the number of $h \in [H]$ with $h \equiv -n \bmod d$ differs from $H/d$ by at most $1$,
\begin{equation*}
N(n) = \sum_{d \, \mid \, P} \mu(d) \, \#\{h \in [H] : h \equiv -n \bmod d\} = \frac{H \phi(P)}{P} + E(n),
\end{equation*}
where $|E(n)| \le 2^{\pi(y)}$. Both $N(n)$ and $H \phi(P)/P$ lie in $[0, H]$, so
\begin{equation*}
\left|N(n)^{k} - \left(\frac{H \phi(P)}{P}\right)^{k}\right| \le k H^{k - 1} |E(n)|,
\end{equation*}
and therefore
\begin{equation*}
\left|\left(\frac{P}{\phi(P)}\right)^{k} \sum_{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H} g_{y}(h_{1}, \ldots, h_{k}) - H^{k}\right| \le k \, 2^{\pi(y)} \left(\frac{P}{\phi(P)}\right)^{k} H^{k - 1}.
\end{equation*}
Part (a) follows from the last two estimates, since $\binom{k}{2} \le k^{2}$.

(b) For a tuple $(h_{1}, \ldots, h_{k})$ of distinct elements of $[H]$, the elements $0, h_{1}, \ldots, h_{k}$ are distinct, so the sum on the left of (b), times $k!$, is $(P/\phi(P))^{k + 1}$ times the sum of $g_{y}(0, h_{1}, \ldots, h_{k})$ over these tuples. Adding the tuples with a repeated entry costs at most
\begin{equation*}
\binom{k}{2} \left(\frac{P}{\phi(P)}\right)^{k} H^{k - 1},
\end{equation*}
as in (a), now with $g_{y}(0, h_{1}, \ldots, h_{k}) \le \phi(P)/P$ for each tuple: the entry $0$ adds the condition $(n, P) = 1$ to the count defining $g_{y}$. For the same reason,
\begin{equation*}
\sum_{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H} g_{y}(0, h_{1}, \ldots, h_{k}) = \frac{1}{P} \sum_{\substack{0 \, \le \, n \, < \, P \\ (n, P) \, = \, 1}} N(n)^{k}.
\end{equation*}
There are $\phi(P)$ such $n$, and for each of them $N(n)^{k}$ differs from $(H \phi(P)/P)^{k}$ by at most $k H^{k - 1} 2^{\pi(y)}$, as shown in (a). Hence the sum over all tuples is
\begin{equation*}
\frac{\phi(P)}{P} \left(\frac{H \phi(P)}{P}\right)^{k} + \theta \, \frac{\phi(P)}{P} \, k H^{k - 1} 2^{\pi(y)} \qquad (|\theta| \le 1),
\end{equation*}
where $\theta$ is a real number, not Chebyshev's function, and multiplying by $(P/\phi(P))^{k + 1}$ gives $H^{k}$ with an error of at most
\begin{equation*}
k \, 2^{\pi(y)} \left(\frac{P}{\phi(P)}\right)^{k} H^{k - 1}.
\end{equation*}
Part (b) follows, since $\binom{k}{2} \le k^{2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-mean-one-loglog-error}]
For $k \le 1$ the result follows at once, because $S_{k}(H) = \binom{H}{k}$ exactly (see \eqref{eq-singular-series-sum-for-k-at-most-one}). We therefore assume $k \ge 2$. Let $y \ge 2k$ and $H \ge 2$. Every factor of $\mathfrak{S}_{\le y}(\mathcal{H})$ is nonnegative, and by Lemma~\ref{lem-ford-large-primes},
\begin{equation*}
e^{-\eta_{k}(H, y)} \le \mathfrak{S}_{> y}(\mathcal{H}) \le e^{\eta_{k}(H, y)}
\end{equation*}
for every $\mathcal{H}$ in the sum. Multiplying and summing,
\begin{equation}
\label{eq-ford-sandwich}
e^{-\eta_{k}(H, y)} \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\mathcal{H}) \le S_{k}(H) \le e^{\eta_{k}(H, y)} \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\mathcal{H}).
\end{equation}

Now put $\ell = \log_{2} H$, suppose that $\ell \ge 8$ and $k \le \ell$, and let $y = (\ell \log H)/8$. As $\ell \ge 8$, we have $\log y = \ell + \log(\ell/8) \ge \ell$, $\log H = e^{\ell} \ge 32 \ell$, and $\log H \ge \ell^{2}$. So
\begin{equation*}
y \ge \log H \ge \ell^{2} \ge 2 \ell \ge 2k,
\end{equation*}
and
\begin{equation*}
\eta_{k}(H, y) \le \frac{k^{2} \log H}{y \log y} + \frac{4 k^{2}}{y} \le \frac{8 k^{2}}{\ell^{2}} + \frac{32 k^{2}}{\ell \log H} \le \frac{9 k^{2}}{\ell^{2}},
\end{equation*}
since $32 \ell \le \log H$. In particular $\eta_{k}(H, y) \le 9$, and since $|e^{t} - 1| \le e^{9} |t|$ for $|t| \le 9$,
\begin{equation*}
e^{\pm \eta_{k}(H, y)} = 1 + O\left(\frac{k^{2}}{\ell^{2}}\right).
\end{equation*}

For the small primes it suffices that $2^{\pi(y)} \le H^{c}$ for some $c < 1/2$, and Chebyshev's elementary bound (Lemma~\ref{lem-chebyshev-upper-bound}) gives this with $c = 1/3$. By that lemma the number of primes in $(y^{1/2}, y]$ is at most $(2 y \log 4)/\log y$, and $y/\log y \le y/\ell = (\log H)/8$, so
\begin{equation*}
\pi(y) \le y^{1/2} + \frac{\log 4}{4} \log H \le \left(\frac{1}{8} + \frac{\log 4}{4}\right) \log H,
\end{equation*}
as $y^{1/2} \le (\log H)/8$ (because $\ell \le (\log H)/8$). Since $(\log 2)(1/8 + (\log 4)/4) = 0.3268\ldots$ is less than $1/3$,
\begin{equation*}
2^{\pi(y)} \le H^{1/3}.
\end{equation*}
Also
\begin{equation*}
\frac{P}{\phi(P)} \le \lfloor y \rfloor \le (\log H)^{2},
\end{equation*}
by Lemma~\ref{lem-totient-ratio-bounds}(a), so
\begin{equation*}
\left(\frac{P}{\phi(P)}\right)^{k} \le e^{2 k \ell} \le H^{1/6},
\end{equation*}
because $2 k \ell \le 2 \ell^{2} \le (\log H)/6$ for $\ell \ge 8$. By Lemma~\ref{lem-ford-small-primes}(a),
\begin{equation*}
k! \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\mathcal{H}) = H^{k} \left(1 + \theta \left(k H^{1/3} + k^{2}\right) H^{1/6 - 1}\right) = H^{k} \left(1 + 2 \theta' k^{2} H^{-1/2}\right),
\end{equation*}
with real numbers $\theta$ and $\theta'$ such that $|\theta|, |\theta'| \le 1$ (again, $\theta$ is not Chebyshev's function). Next, $k^{2} \le \ell^{2} \le H$, and
\begin{equation*}
1 \ge \frac{k!}{H^{k}} \binom{H}{k} = \prod_{0 \, \le \, j \, < \, k} \left(1 - \frac{j}{H}\right) \ge 1 - \frac{k^{2}}{2H} \ge \frac{1}{2},
\end{equation*}
so
\begin{equation*}
\frac{H^{k}}{k!} = \binom{H}{k} \left(1 + \theta'' \frac{k^{2}}{H}\right)
\end{equation*}
with $0 \le \theta'' \le 1$. Hence the sum of $\mathfrak{S}_{\le y}(\mathcal{H})$ over the sets $\mathcal{H}$ is
\begin{equation*}
\binom{H}{k} \left(1 + O\left(k^{2} H^{-1/2}\right)\right),
\end{equation*}
and $k^{2} H^{-1/2} \le k^{2}/\ell^{2}$, as $H^{1/2} \ge \ell^{2}$. Inserting this and the estimate for $e^{\pm \eta_{k}(H, y)}$ in~\eqref{eq-ford-sandwich} proves the bound of the theorem when $\ell \ge 8$, with an absolute constant.

If $\ell < 8$, the conditions $k \ge 2$ and $k \le \ell$ leave finitely many pairs $(H, k)$, with $H \ge e^{e^{2}}$ and $k \le 7$. For each of them $\binom{H}{k} > 0$, and $(S_{k}(H)/\binom{H}{k} - 1) \ell^{2}/k^{2}$ is a number; enlarging $C$ covers them. Finally, for fixed $k$ the integers $H \ge 3$ with $k > \ell$ are finitely many, and for each of them either $H < k$, and then $S_{k}(H) = \binom{H}{k} = 0$, or $S_{k}(H)/\binom{H}{k} - 1$ is a number depending only on $k$ and $H$; this gives the second statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-anchored-mean-one-loglog-error}]
For $k = 0$, $S_{0, 0}(H) = \binom{H}{0} = 1$. Let $k \ge 1$. We follow the proof of Theorem~\ref{thm-mean-one-loglog-error}, with the sets $\{0\} \cup \mathcal{H}$, which have $k + 1$ elements, in place of $\mathcal{H}$. Let $y \ge 2(k + 1)$ and $H \ge 2$. Lemma~\ref{lem-ford-large-primes}, applied to the subsets $\{0\} \cup \mathcal{H}$ of $\{0\} \cup [H]$ with $k + 1$ in place of $k$, bounds $|\log \mathfrak{S}_{> y}(\{0\} \cup \mathcal{H})|$ by $\eta_{k + 1}(H, y)$, and as in \eqref{eq-ford-sandwich}
\begin{equation*}
e^{-\eta_{k + 1}(H, y)} \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\{0\} \cup \mathcal{H}) \le S_{0, k}(H) \le e^{\eta_{k + 1}(H, y)} \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\{0\} \cup \mathcal{H}).
\end{equation*}
Now let $\ell = \log_{2} H \ge 8$ with $k + 1 \le \ell$, and $y = (\ell \log H)/8$. As before, with $k + 1$ in place of $k$, we have
\begin{equation*}
\begin{aligned}
y &\ge 2(k + 1), \\
\eta_{k + 1}(H, y) &\le \frac{9 (k + 1)^{2}}{\ell^{2}} \le 9, \\
2^{\pi(y)} &\le H^{1/3}, \\
\left(\frac{P}{\phi(P)}\right)^{k + 1} &\le H^{1/6},
\end{aligned}
\end{equation*}
and Lemma~\ref{lem-ford-small-primes}(b) gives
\begin{equation*}
k! \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, k}} \mathfrak{S}_{\le y}(\{0\} \cup \mathcal{H}) = H^{k} \left(1 + O\left(k^{2} H^{-1/2}\right)\right).
\end{equation*}
The rest of the proof, including the finitely many pairs $(H, k)$ with $\ell < 8$ and the second statement, is as before.
\end{proof}

\begin{remark}
\label{rem-comparison-with-ford}
Ford sums over ordered $k$-tuples of distinct integers in $\{0, \ldots, H\}$ and compares the sum with $H^{k}$. By translation invariance his sum is $k! \, S_{k}(H + 1)$, so his statement is Theorem~\ref{thm-mean-one-loglog-error} with the relative error $O_{k}(1/\log_{2} H)$ that his cutoff $y \asymp \log H$ gives. Two details differ from his account. He bounds the number of all distinct prime factors of $\Delta(\mathcal{H})$, by $O_{k}((\log H)/\log_{2} H)$; we need only those greater than $y$, each counted $k - \nu_{p}(\mathcal{H})$ times, and with this weighting the error depends on $k$ only through the factor $k^{2}$. And Chebyshev's bound for $\pi(y)$ and the trivial bound $P(y)/\phi(P(y)) \le y$ (Lemma~\ref{lem-totient-ratio-bounds}(a)) take the place of the estimates $P(y) = H^{1/2 + o(1)}$ and $O_{k}(H^{k - 1 + o(1)})$ in his last step, so that the proof uses nothing about the distribution of the primes beyond Chebyshev's elementary bound.
\end{remark}

\begin{remark}
\label{rem-where-precision-is-lost}
The error term comes from the large primes alone. Lemma~\ref{lem-ford-small-primes} gives a power saving, while Lemma~\ref{lem-ford-large-primes} charges every set $\mathcal{H}$ as if $\Delta(\mathcal{H})$ were as large as $H^{\binom{k}{2}}$ and its prime factors greater than $y$ were all close to $y$. That uniform bound is the first step that loses precision. One expects a typical $\mathcal{H}$ to be far from this; we do not pursue this here. As the argument stands, the cutoff cannot be much larger than $\log H \log_{2} H$, since the bound of Lemma~\ref{lem-ford-small-primes} is of use only when $2^{\pi(y)} < H$, and $\pi(y) \gg y/\log y$ by Chebyshev's lower bound; so the power $(\log_{2} H)^{-2}$ in the relative error is the limit of the argument.
\end{remark}

\section{Pintz's proof}
\label{sec-pintz-proof}

Pintz~\cite{PIN2010} averages the singular series over the sets that contain a fixed set $\mathcal{H}$ and one further element. Let $\mathcal{H} \subseteq [H]$ be admissible, with $\#\mathcal{H} = k$, so that $\mathfrak{S}(\mathcal{H}) > 0$ by Proposition~\ref{prop-singular-series-converges}. In this section we prove the following estimate by Pintz's argument.

\begin{theorem}
\label{thm-mean-of-singular-series-ratio}
Let $k$ be a nonnegative integer, let $H \ge e^{8(k + 1)}$, and let $\mathcal{H} \subseteq [H]$ be an admissible set with $\#\mathcal{H} = k$. Then
\begin{equation*}
\frac{1}{H} \sum_{h \, \in \, [H] \setminus \mathcal{H}} \frac{\mathfrak{S}(\mathcal{H} \cup \{h\})}{\mathfrak{S}(\mathcal{H})} = \exp\left(O\left(\frac{\log(k + 2)}{\log_{2} H}\right)\right),
\end{equation*}
where the implied constant is absolute. In particular, the left-hand side is
\begin{equation*}
1 + O\left(\frac{\log(k + 2)}{\log_{2} H}\right).
\end{equation*}
\end{theorem}

The second statement follows from the first because 
\begin{equation*}
\frac{\log(k + 2)}{\log_{2} H} \le \frac{\log(k + 2)}{\log(8k + 8)} \le 1
\end{equation*}
in the range of the theorem. Pintz states the result as $1 + O(\epsilon)$ for $H \ge \exp(k^{1/\epsilon})$~\cite[Theorem~1]{PIN2010}, which for $k \ge 2$ is essentially the same estimate, since $H \ge \exp(k^{1/\epsilon})$ means that $\epsilon \ge (\log k)/\log_{2} H$.

The theorem is a statement about each admissible set $\mathcal{H}$ separately. Summing over $\mathcal{H}$ recovers the mean value of the singular series, with an implied constant whose dependence on $k$ is explicit.

\begin{corollary}
\label{cor-mean-one-uniform-in-k}
Let $k$ be a positive integer and let $H \ge e^{8k}$. Then
\begin{equation*}
S_{k}(H) = \binom{H}{k} \exp\left(O\left(\frac{k \log(k + 1)}{\log_{2} H}\right)\right),
\end{equation*}
where the implied constant is absolute.
\end{corollary}

Summing instead over the sets that contain a fixed element gives the same estimate for the anchored average $S_{0, k}(H)$, in the range $H \ge e^{8(k + 1)}$.

\begin{corollary}
\label{cor-anchored-mean-one-uniform-in-k}
Let $k$ be a positive integer and let $H \ge e^{8(k + 1)}$. Then
\begin{equation*}
S_{0, k}(H) = \binom{H}{k} \exp\left(O\left(\frac{k \log(k + 1)}{\log_{2} H}\right)\right),
\end{equation*}
where the implied constant is absolute.
\end{corollary}

The idea is that of Ford's proof, applied to the ratio $\mathfrak{S}(\mathcal{H} \cup \{h\})/\mathfrak{S}(\mathcal{H})$ in place of $\mathfrak{S}(\mathcal{H})$. Its local factor at $p$ depends only on whether $h$ is congruent modulo $p$ to an element of $\mathcal{H}$. At the primes $p > y$ we bound it for each $h$ separately: it is $1 + O(k/p^{2})$ unless $p$ divides
\begin{equation*}
\prod_{h' \, \in \, \mathcal{H}} (h - h'),
\end{equation*}
and the reciprocals of the prime factors of this product greater than $y$ have a small sum. At the primes $p \le y$ the product of the local factors is periodic in $h$ with period $P(y)$, and its mean over a period is exactly $1$. Because the local factors at the small primes are nonnegative, the two estimates combine, as in~\eqref{eq-ford-sandwich}.

Corollary~\ref{cor-mean-one-uniform-in-k} builds the average up one element at a time, starting from the empty set; Corollary~\ref{cor-anchored-mean-one-uniform-in-k} starts from $\{0\}$, translated to $\{1\}$ so that the sets stay in an interval $[H + 1]$. If $\mathcal{H} = \{h_{1}, \ldots, h_{k}\}$ is admissible, then so is each of the sets
\begin{equation*}
\mathcal{H}_{j} = \{h_{1}, \ldots, h_{j}\},
\end{equation*}
since $\nu_{p}(\mathcal{H}_{j}) \le \nu_{p}(\mathcal{H})$, and since $\mathfrak{S}(\emptyset) = 1$,
\begin{equation*}
\mathfrak{S}(\mathcal{H}) = \prod_{j \, = \, 1}^{k} \frac{\mathfrak{S}(\mathcal{H}_{j})}{\mathfrak{S}(\mathcal{H}_{j - 1})}.
\end{equation*}
The theorem says that each factor has mean close to $1$ over the new element $h_{j}$, whatever the earlier elements are, and it is this uniformity that allows the $k$ steps to be chained.

For fixed $k$, the estimate of Corollary~\ref{cor-mean-one-uniform-in-k} is weaker in $H$ than that of Theorem~\ref{thm-mean-one-loglog-error}, whose relative error is $O(k^{2}/(\log_{2} H)^{2})$. But it holds for all $H \ge e^{8k}$, far beyond the range $k \le \log_{2} H$ of that theorem, and the exponent in its error factor grows only like $k \log(k + 1)/\log_{2} H$.

Compared with Ford's proof, the small primes are averaged over one variable $h$ at a time instead of over all $k$ at once. There are no tuples with repeated entries to remove and no $k$th powers $N(n)^{k}$, and $k$ enters mainly through the prime factors of $\prod_{h' \in \mathcal{H}} (h - h')$. This is why the dependence on $k$ is so mild.

Kuperberg~\cite[Theorem~1.1]{KUP2023} proved an asymptotic formula with a power saving in a range of $k$ that grows like a power of $\log H$. Following Gallagher's proof, with the primes $p \le k$ treated separately, she showed that for each $\delta > 1/2$ there is a number $\beta > 0$, depending only on $\delta$, such that
\begin{equation*}
k! \, S_{k}(H) = H^{k} + O\left(H^{k - \beta}\right)
\end{equation*}
whenever $k = O((\log H)^{1 - \delta})$. This range contains that of Theorem~\ref{thm-mean-one-loglog-error}, and in it the estimate is sharper than those of Theorem~\ref{thm-mean-one-loglog-error} and Corollary~\ref{cor-mean-one-uniform-in-k}; the corollary applies in the larger range $k \le (\log H)/8$. For all positive integers $k$ and $H$ she also proved~\cite[Theorem~1.2]{KUP2023} that
\begin{equation*}
k! \, S_{k}(H) \ll H^{k} \prod_{p \, \le \, k^{3}} \left(1 - \frac{1}{p}\right)^{-k},
\end{equation*}
and the right-hand side is $H^{k} \exp(O(k \log_{2} k))$ for $k \ge 3$.

The next lemma replaces one of Pintz's appeals to the prime number theorem (Remark~\ref{rem-comparison-with-pintz}).

\begin{lemma}
\label{lem-reciprocals-of-large-prime-factors}
Let $y \ge 2$ and $K \ge 1$, and let $n$ be a positive integer with $n \le e^{K y}$. Then
\begin{equation*}
\sum_{\substack{p \, \mid \, n \\ p \, > \, y}} \frac{1}{p} \le \frac{4 (1 + \log K)}{\log y}.
\end{equation*}
\end{lemma}

\begin{proof}
Let $z = K y$. If $n$ has $r$ distinct prime factors greater than $z$, then $z^{r} \le n \le e^{K y}$, so $r \le K y/\log z$, and these primes contribute to the sum at most
\begin{equation*}
\frac{r}{z} \le \frac{1}{\log z} \le \frac{1}{\log y}.
\end{equation*}
Let $I \ge 0$ be the least integer with $2^{I} \ge K$, so that $I \le 1 + (\log K)/\log 2$, and the interval $(y, z]$ is covered by the intervals $(a, 2a]$ with $a = 2^{i} y$ and $0 \le i < I$. By Lemma~\ref{lem-chebyshev-upper-bound}, the sum of $1/p$ over the primes in $(a, 2a]$ is at most $(4 \log 2)/\log a \le (4 \log 2)/\log y$. Summing over $0 \le i < I$, the primes in $(y, z]$ contribute at most
\begin{equation*}
\frac{4 \log 2 + 4 \log K}{\log y}.
\end{equation*}
The lemma follows, since $4 \log 2 + 1 < 4$.
\end{proof}

From now on let $\mathcal{H}$ be admissible, with $\#\mathcal{H} = k \ge 1$. For an integer $h$ and a prime $p$ we put
\begin{equation*}
r_{p}(h) := \frac{1 - \nu_{p}(\mathcal{H} \cup \{h\})/p}{\left(1 - \nu_{p}(\mathcal{H})/p\right) \left(1 - 1/p\right)},
\end{equation*}
where the denominator is positive because $\nu_{p}(\mathcal{H}) < p$. For $h \notin \mathcal{H}$ the set $\mathcal{H} \cup \{h\}$ has $k + 1$ elements, so $r_{p}(h)$ is the ratio of the local factors of $\mathfrak{S}(\mathcal{H} \cup \{h\})$ and $\mathfrak{S}(\mathcal{H})$ at $p$, and
\begin{equation*}
\prod_{p \, \le \, x} r_{p}(h) = \frac{\mathfrak{S}_{\le x}(\mathcal{H} \cup \{h\})}{\mathfrak{S}_{\le x}(\mathcal{H})}
\end{equation*}
for every $x$. We also put
\begin{equation*}
\Delta_{\mathcal{H}}(h) := \prod_{h' \, \in \, \mathcal{H}} |h - h'|,
\end{equation*}
which is a positive integer when $h \notin \mathcal{H}$. In that case every pair of elements of $\mathcal{H} \cup \{h\}$ either lies in $\mathcal{H}$ or contains $h$, so
\begin{equation*}
\Delta(\mathcal{H} \cup \{h\}) = \Delta(\mathcal{H}) \, \Delta_{\mathcal{H}}(h),
\end{equation*}
and $\Delta_{\mathcal{H}}(h)$ is the factor that $h$ adds to the Vandermonde product. It is the absolute value of Pintz's $\Delta$~\cite[(2.1)]{PIN2010}.

\begin{lemma}
\label{lem-pintz-local-ratio}
Let $p$ be a prime, write $\nu_{p}$ for $\nu_{p}(\mathcal{H})$, and let $h$ be an integer. If $h$ is congruent modulo $p$ to an element of $\mathcal{H}$, then $r_{p}(h) = (1 - 1/p)^{-1}$; otherwise
\begin{equation*}
r_{p}(h) = 1 - \frac{\nu_{p}}{(p - \nu_{p})(p - 1)}.
\end{equation*}
In either case
\begin{equation*}
0 \le r_{p}(h) \le \left(1 - \frac{1}{p}\right)^{-1},
\end{equation*}
and
\begin{equation*}
\frac{1}{p} \sum_{h \, = \, 1}^{p} r_{p}(h) = 1.
\end{equation*}
If $h \notin \mathcal{H}$, then $h$ is congruent modulo $p$ to an element of $\mathcal{H}$ if and only if $p \mid \Delta_{\mathcal{H}}(h)$.
\end{lemma}

\begin{proof}
If $h$ is congruent to an element of $\mathcal{H}$, then $\nu_{p}(\mathcal{H} \cup \{h\}) = \nu_{p}$, and the numerator and the first factor of the denominator of $r_{p}(h)$ cancel. Otherwise $\nu_{p}(\mathcal{H} \cup \{h\}) = \nu_{p} + 1$, and
\begin{equation*}
r_{p}(h) = \frac{(p - \nu_{p} - 1) p}{(p - \nu_{p})(p - 1)} = 1 - \frac{\nu_{p}}{(p - \nu_{p})(p - 1)},
\end{equation*}
since the numerator falls short of the denominator by exactly $\nu_{p}$. This lies in $[0, 1]$ because $\nu_{p} + 1 \le p$, and $1 \le (1 - 1/p)^{-1}$. Dividing the identity of Lemma~\ref{lem-local-factor-mean-over-a-new-element}, with the elements of $\mathcal{H}$ as the entries of the tuple, by $(1 - \nu_{p}/p)(1 - 1/p)^{-k}$, which is positive, shows that the mean of $r_{p}(h)$ over $h$ modulo $p$ is $1$. The last statement holds because $p$ is prime: it divides $\Delta_{\mathcal{H}}(h)$ if and only if it divides one of the factors $h - h'$.
\end{proof}

Let $h \notin \mathcal{H}$. Since $\mathfrak{S}(\mathcal{H}) > 0$, letting $x \to \infty$ in the ratio of partial products shows that $\prod_{p \le x} r_{p}(h)$ tends to $\mathfrak{S}(\mathcal{H} \cup \{h\})/\mathfrak{S}(\mathcal{H})$. For $y \ge 2$ we split this product at $y$, and put
\begin{equation*}
\begin{aligned}
R_{\le y}(h) &:= \prod_{p \, \le \, y} r_{p}(h), \\
R_{> y}(h) &:= \lim_{x \, \to \, \infty} \prod_{y \, < \, p \, \le \, x} r_{p}(h),
\end{aligned}
\end{equation*}
the second whenever the limit exists. When it does,
\begin{equation*}
\frac{\mathfrak{S}(\mathcal{H} \cup \{h\})}{\mathfrak{S}(\mathcal{H})} = R_{\le y}(h) \, R_{> y}(h).
\end{equation*}
The finite product $R_{\le y}(h)$ is defined for every integer $h$, including the elements of $\mathcal{H}$, and it depends only on the residue of $h$ modulo $P(y)$.

\begin{lemma}
\label{lem-pintz-large-primes}
Let $k \ge 1$, let $\mathcal{H} \subseteq [H]$ be admissible with $\#\mathcal{H} = k$, and let $y$ be a real number with
\begin{equation*}
2k + 2 \le y \le \log H.
\end{equation*}
For every $h \in [H] \setminus \mathcal{H}$ the limit $R_{> y}(h)$ exists, and
\begin{equation*}
-\frac{16 k}{y} \le \log R_{> y}(h) \le \frac{8}{\log y} \left(1 + \log\left(\frac{k \log H}{y}\right)\right).
\end{equation*}
\end{lemma}

\begin{proof}
Let $p > y$. Then $p > 2k + 2$, so $\nu_{p}(\mathcal{H}) \le k < p/2$ and $p - 1 \ge p/2$. If $p \nmid \Delta_{\mathcal{H}}(h)$, Lemma~\ref{lem-pintz-local-ratio} gives $r_{p}(h) = 1 - t_{p}$ with
\begin{equation*}
0 \le t_{p} = \frac{\nu_{p}(\mathcal{H})}{(p - \nu_{p}(\mathcal{H}))(p - 1)} \le \frac{4k}{p^{2}} < \frac{4k}{(2k + 2)^{2}} \le \frac{1}{4},
\end{equation*}
and by \eqref{eq-log-one-plus-a-bound}
\begin{equation*}
-\frac{8k}{p^{2}} \le \log r_{p}(h) \le 0.
\end{equation*}
If $p \mid \Delta_{\mathcal{H}}(h)$, then $r_{p}(h) = (1 - 1/p)^{-1}$, and
\begin{equation*}
0 \le \log r_{p}(h) \le \frac{2}{p}.
\end{equation*}

There are only finitely many primes of the second kind, and $\sum_{p} 8k/p^{2}$ converges, so $\sum_{p > y} \log r_{p}(h)$ converges absolutely. As in the proof of Lemma~\ref{lem-ford-large-primes}, $R_{> y}(h)$ exists and is the exponential of this sum. The primes of the first kind contribute, by \eqref{eq-reciprocal-squares-tail}, at least
\begin{equation*}
-8k \sum_{n \, > \, y} \frac{1}{n^{2}} \ge -\frac{8k}{\lfloor y \rfloor} \ge -\frac{16k}{y},
\end{equation*}
and those of the second kind contribute at most twice the sum of $1/p$ over the prime factors $p > y$ of $\Delta_{\mathcal{H}}(h)$. The factors $|h - h'|$ of $\Delta_{\mathcal{H}}(h)$ lie in $[1, H - 1]$, so
\begin{equation*}
\Delta_{\mathcal{H}}(h) \le H^{k} = e^{K y},
\end{equation*}
where $K = (k \log H)/y \ge 1$, and Lemma~\ref{lem-reciprocals-of-large-prime-factors} completes the proof.
\end{proof}

\begin{lemma}
\label{lem-pintz-small-primes}
Let $k \ge 1$, $H \ge 1$, and $y \ge 2$, and put $P = P(y)$. Let $\mathcal{H} \subseteq [H]$ be admissible with $\#\mathcal{H} = k$. Then $0 \le R_{\le y}(h) \le y$ for every integer $h$, and
\begin{equation*}
\Biggl|\sum_{h \, \in \, [H] \setminus \mathcal{H}} R_{\le y}(h) - H\Biggr| \le P + k y.
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem-pintz-local-ratio},
\begin{equation*}
0 \le R_{\le y}(h) \le \prod_{p \, \le \, y} \frac{p}{p - 1} = \frac{P}{\phi(P)} \le y,
\end{equation*}
the last step by Lemma~\ref{lem-totient-ratio-bounds}(a). Each $r_{p}(h)$ depends only on the residue of $h$ modulo $p$. By the Chinese remainder theorem, as $h$ runs over a complete set of residues modulo $P$, the residues of $h$ modulo the primes $p \le y$ run independently over complete sets of residues, so by Lemma~\ref{lem-pintz-local-ratio}
\begin{equation*}
\frac{1}{P} \sum_{h \, = \, 1}^{P} R_{\le y}(h) = \prod_{p \, \le \, y} \left(\frac{1}{p} \sum_{h \, = \, 1}^{p} r_{p}(h)\right) = 1.
\end{equation*}
Write $H = MP + r$ with integers $M \ge 0$ and $0 \le r < P$. The integers $1 \le h \le MP$ form $M$ complete sets of residues modulo $P$, so their terms sum to $MP = H - r$, and the remaining $r$ terms, which are nonnegative and belong to one further complete set of residues, sum to a number in $[0, P]$. Hence the sum over $h \in [H]$ differs from $H$ by at most $P$. Removing the $k$ terms with $h \in \mathcal{H}$ changes the sum by at most $k y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-mean-of-singular-series-ratio}]
For $k = 0$ we have $\mathcal{H} = \emptyset$, and every term of the sum is $\mathfrak{S}(\{h\}) = 1$, so the left-hand side is exactly $1$. We therefore assume $k \ge 1$.

Let $y = (1/4) \log H$, so that $y \ge 2k + 2$, and write
\begin{equation*}
\lambda = \frac{\log(k + 2)}{\log_{2} H}.
\end{equation*}
Since $\log H \ge 16$, we have
\begin{equation*}
\log y = \log_{2} H - \log 4 \ge \frac{1}{2} \log_{2} H.
\end{equation*}
By Lemma~\ref{lem-pintz-large-primes}, with $(k \log H)/y = 4k$,
\begin{equation*}
e^{-\eta_{-}} \le R_{> y}(h) \le e^{\eta_{+}}
\end{equation*}
for every $h \in [H] \setminus \mathcal{H}$, where
\begin{equation*}
\begin{aligned}
\eta_{-} &:= \frac{64 k}{\log H}, \\
\eta_{+} &:= \frac{16 (1 + \log(4k))}{\log_{2} H}.
\end{aligned}
\end{equation*}
Since $1 + \log(4k) \ll \log(k + 2)$, we have $\eta_{+} \ll \lambda$. For $\eta_{-}$, put $u = \log H \ge 8k + 8$. The function $t \mapsto (\log t)/t$ decreases for $t \ge e$, so
\begin{equation*}
\frac{k}{u} = \frac{k}{\log u} \cdot \frac{\log u}{u} \le \frac{k}{\log u} \cdot \frac{\log(8k + 8)}{8k + 8} \le \frac{\log(8k + 8)}{8 \log u} \ll \lambda,
\end{equation*}
and $\eta_{-} \ll \lambda$ as well.

Since $R_{> y}(h)$ exists, the ratio $\mathfrak{S}(\mathcal{H} \cup \{h\})/\mathfrak{S}(\mathcal{H})$ is $R_{\le y}(h) \, R_{> y}(h)$, and $R_{\le y}(h) \ge 0$. Multiplying the bounds for $R_{> y}(h)$ by $R_{\le y}(h)$ and summing over $h \in [H] \setminus \mathcal{H}$ gives
\begin{equation*}
e^{-\eta_{-}} \sum_{h \, \in \, [H] \setminus \mathcal{H}} R_{\le y}(h) \le \sum_{h \, \in \, [H] \setminus \mathcal{H}} \frac{\mathfrak{S}(\mathcal{H} \cup \{h\})}{\mathfrak{S}(\mathcal{H})} \le e^{\eta_{+}} \sum_{h \, \in \, [H] \setminus \mathcal{H}} R_{\le y}(h).
\end{equation*}

By Lemma~\ref{lem-chebyshev-upper-bound},
\begin{equation*}
P(y) \le 4^{y} = H^{(\log 4)/4} \le H^{2/5}.
\end{equation*}
Since also $k \le y \le \log H$, Lemma~\ref{lem-pintz-small-primes} shows that the sum of $R_{\le y}(h)$ is $H(1 + \delta)$ with
\begin{equation*}
|\delta| \le \frac{P + k y}{H} \le \frac{2 \log H}{H^{3/5}}.
\end{equation*}
The right-hand side decreases for $\log H \ge 2$, and $\log H \ge 16$, so $|\delta| \le 1/2$; hence
\begin{equation*}
|\log(1 + \delta)| \le 2|\delta| \ll \frac{1}{\log_{2} H} \le \lambda.
\end{equation*}
Dividing the sandwich by $H$ and taking logarithms, the logarithm of the left-hand side of the theorem lies between $-\eta_{-} - 2|\delta|$ and $\eta_{+} + 2|\delta|$, so it is $O(\lambda)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-mean-one-uniform-in-k}]
Let $0 \le j < k$, so that $H \ge e^{8(j + 1)}$. Each $(j + 1)$-element subset of $[H]$ is $\mathcal{H} \cup \{h\}$ for exactly $j + 1$ pairs $(\mathcal{H}, h)$ with $\mathcal{H} \subseteq [H]$, $\#\mathcal{H} = j$, and $h \in [H] \setminus \mathcal{H}$, one for each choice of the element $h$. Hence
\begin{equation*}
(j + 1) \, S_{j + 1}(H) = \sum_{\substack{\mathcal{H} \, \subseteq \, [H] \\ \#\mathcal{H} \, = \, j}} \ \sum_{h \, \in \, [H] \setminus \mathcal{H}} \mathfrak{S}(\mathcal{H} \cup \{h\}).
\end{equation*}
If $\mathcal{H}$ is not admissible, then neither is $\mathcal{H} \cup \{h\}$, since $\nu_{p}(\mathcal{H} \cup \{h\}) \ge \nu_{p}(\mathcal{H})$; both singular series vanish, and the inner sum is $0 = H \mathfrak{S}(\mathcal{H})$. If $\mathcal{H}$ is admissible, Theorem~\ref{thm-mean-of-singular-series-ratio} gives an absolute constant $C$ such that the inner sum lies between $H \mathfrak{S}(\mathcal{H}) e^{-C \lambda_{j}}$ and $H \mathfrak{S}(\mathcal{H}) e^{C \lambda_{j}}$, where
\begin{equation*}
\lambda_{j} = \frac{\log(j + 2)}{\log_{2} H}.
\end{equation*}
Since $\mathfrak{S}(\mathcal{H}) \ge 0$, summing over $\mathcal{H}$ gives
\begin{equation*}
H S_{j}(H) e^{-C \lambda_{j}} \le (j + 1) \, S_{j + 1}(H) \le H S_{j}(H) e^{C \lambda_{j}}.
\end{equation*}
Starting from $S_{0}(H) = 1$ and applying this for $j = 0, 1, \ldots, k - 1$, we obtain
\begin{equation*}
\begin{gathered}
S_{k}(H) = \frac{H^{k}}{k!} \exp\left(O\left(\sum_{j \, = \, 0}^{k - 1} \lambda_{j}\right)\right), \\
\sum_{j \, = \, 0}^{k - 1} \log(j + 2) = \log((k + 1)!) \le k \log(k + 1).
\end{gathered}
\end{equation*}
Finally,
\begin{equation*}
\binom{H}{k} = \frac{H^{k}}{k!} \prod_{0 \, \le \, j \, < \, k} \left(1 - \frac{j}{H}\right).
\end{equation*}
Here $j/H \le k/H \le 1/2$, so $|\log(1 - j/H)| \le 2j/H$ by \eqref{eq-log-one-plus-a-bound}, and the product is $\exp(O(k^{2}/H))$. Since $k \le \log H$ and $(\log H)^{2} \le H$ for $H \ge e^{8}$, we have
\begin{equation*}
\frac{k^{2}}{H} \le \frac{k \log H}{H} \le \frac{k}{\log H} \le \frac{k}{\log_{2} H},
\end{equation*}
which is $O(k \log(k + 1)/\log_{2} H)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-anchored-mean-one-uniform-in-k}]
Translating by $1$, by \eqref{eq-singular-series-translation-reflection-invariance}, gives $S_{0, k}(H) = A_{k}$, where
\begin{equation*}
A_{j} := \sum_{\substack{\mathcal{H} \, \subseteq \, [H + 1] \\ 1 \, \in \, \mathcal{H}, \ \#\mathcal{H} \, = \, j + 1}} \mathfrak{S}(\mathcal{H}) \qquad (j \ge 0),
\end{equation*}
and $A_{0} = \mathfrak{S}(\{1\}) = 1$. Let $0 \le j < k$. Each $(j + 2)$-element subset of $[H + 1]$ that contains $1$ is $\mathcal{H} \cup \{h\}$ for exactly $j + 1$ pairs $(\mathcal{H}, h)$ with $\mathcal{H} \subseteq [H + 1]$, $1 \in \mathcal{H}$, $\#\mathcal{H} = j + 1$, and $h \in [H + 1] \setminus \mathcal{H}$, one for each choice of the element $h \ne 1$. Hence
\begin{equation*}
(j + 1) \, A_{j + 1} = \sum_{\substack{\mathcal{H} \, \subseteq \, [H + 1] \\ 1 \, \in \, \mathcal{H}, \ \#\mathcal{H} \, = \, j + 1}} \ \sum_{h \, \in \, [H + 1] \setminus \mathcal{H}} \mathfrak{S}(\mathcal{H} \cup \{h\}).
\end{equation*}
Since $H + 1 \ge e^{8(j + 2)}$, Theorem~\ref{thm-mean-of-singular-series-ratio} applies with $H + 1$ in place of $H$ and $j + 1$ in place of $k$, and the argument of the proof of Corollary~\ref{cor-mean-one-uniform-in-k} gives an absolute constant $C$ such that
\begin{equation*}
(H + 1) A_{j} e^{-C \lambda_{j}'} \le (j + 1) \, A_{j + 1} \le (H + 1) A_{j} e^{C \lambda_{j}'},
\end{equation*}
where
\begin{equation*}
\lambda_{j}' = \frac{\log(j + 3)}{\log_{2}(H + 1)}.
\end{equation*}
Starting from $A_{0} = 1$ and applying this for $j = 0, 1, \ldots, k - 1$, we obtain
\begin{equation*}
\begin{gathered}
S_{0, k}(H) = \frac{(H + 1)^{k}}{k!} \exp\left(O\left(\sum_{j \, = \, 0}^{k - 1} \lambda_{j}'\right)\right), \\
\sum_{j \, = \, 0}^{k - 1} \log(j + 3) \le k \log(k + 2) \le 2k \log(k + 1),
\end{gathered}
\end{equation*}
and $\log_{2}(H + 1) \ge \log_{2} H$. Finally, $(1 + 1/H)^{k} = \exp(O(k/H))$, and $(H + 1)^{k}/k!$ differs from $\binom{H}{k}$ by the factor
\begin{equation*}
\left(1 + \frac{1}{H}\right)^{k} \prod_{0 \, \le \, j \, < \, k} \left(1 - \frac{j}{H}\right)^{-1},
\end{equation*}
which is $\exp(O(k^{2}/H))$ as in the proof of Corollary~\ref{cor-mean-one-uniform-in-k}, where $k^{2}/H$ was shown to be
\begin{equation*}
O\left(\frac{k \log(k + 1)}{\log_{2} H}\right).
\end{equation*}
\end{proof}

\begin{remark}
\label{rem-comparison-with-pintz}
Pintz writes the average as
\begin{equation*}
\frac{1}{H} \sum_{h \, = \, 1}^{H} \frac{\mathfrak{S}(\mathcal{H} \cup \{h\})}{\mathfrak{S}(\mathcal{H})}
\end{equation*}
over all $h \le H$. We take $\mathcal{H}$ admissible, so that the ratio is defined, and $h \notin \mathcal{H}$, as in his formula for the ratio~\cite[(2.2)]{PIN2010}. For $h \in \mathcal{H}$ the set $\mathcal{H} \cup \{h\}$ is $\mathcal{H}$ itself; including these $k$ terms, with ratio $1$, would change the average by $k/H$.

Pintz takes $y = (5/6) \log H$ and uses the prime number theorem twice: for $P(y) = H^{5/6 + o(1)}$, and to bound the sum of $1/p$ over the prime factors $p > y$ of $\Delta_{\mathcal{H}}(h)$ by the sum over the smallest primes greater than $y$ whose logarithms add up to at most a bound for $\log \Delta_{\mathcal{H}}(h)$~\cite[(2.5)]{PIN2010}. Lemmas~\ref{lem-chebyshev-upper-bound} and~\ref{lem-reciprocals-of-large-prime-factors} replace both uses, at the cost of the smaller cutoff $y = (1/4) \log H$; the proof then uses nothing about the distribution of the primes beyond Chebyshev's upper bound. Pintz derives Gallagher's mean value for fixed $k$ from his theorem in one sentence, ``by induction on $k$''~\cite[(1.5)]{PIN2010}; the proof of Corollary~\ref{cor-mean-one-uniform-in-k} carries out this induction with the error kept.
\end{remark}

\begin{remark}
\label{rem-pintz-lower-bounds}
Only the upper bound for $R_{> y}(h)$ uses the prime factors of $\Delta_{\mathcal{H}}(h)$; the lower bound $R_{> y}(h) \ge e^{-16k/y}$ holds for every integer $h \notin \mathcal{H}$ and every $y \ge 2k + 2$. Pintz states lower bounds for the average, which are what most applications to small gaps between primes need, in a wider range, namely, for $k \ge 2$, $1 + O(\epsilon)$ from below if $H \ge \exp(\epsilon^{-1} k/\log k)$, and $\ge c_{1}$ if $H \ge \exp(c_{2} k/\log k)$, for absolute constants $c_{1}, c_{2} > 0$~\cite[Theorem~1$'$]{PIN2010}. We have not checked these ranges against our cutoff.
\end{remark}

\section{Gallagher's proof}
\label{sec-gallagher-proof}

In this section we prove the following estimate by Gallagher's argument~\cite[\S 2]{GAL1976}.

\begin{theorem}
\label{thm-mean-one-power-saving}
For each nonnegative integer $k$, each $\epsilon > 0$, and every integer $H \ge 1$,
\begin{equation*}
S_{k}(H) = \binom{H}{k} + O_{k, \epsilon}\left(H^{k - 1/2 + \epsilon}\right).
\end{equation*}
\end{theorem}

Since $\binom{H}{k} \gg_{k} H^{k}$ for $H \ge 2k$, the relative error is $O_{k, \epsilon}(H^{-1/2 + \epsilon})$, a power of $H$, where the proofs of Ford and Pintz save only a power of $\log_{2} H$. The same argument, with one element fixed at $0$, gives the same estimate for the anchored average.

\begin{theorem}
\label{thm-anchored-mean-one-power-saving}
For each nonnegative integer $k$, each $\epsilon > 0$, and every integer $H \ge 1$,
\begin{equation*}
S_{0, k}(H) = \binom{H}{k} + O_{k, \epsilon}\left(H^{k - 1/2 + \epsilon}\right).
\end{equation*}
\end{theorem}

Gallagher expands the singular series as an absolutely convergent series $\sum_{q} a_{q}(\mathcal{H})$ over squarefree $q$, whose terms are products of the local deviations $a_{p}(\mathcal{H})$, $p \mid q$. The term $a_{q}(\mathcal{H})$ depends only on the residues of the elements of $\mathcal{H}$ modulo $q$, and, once it is extended to tuples with repeated entries, its sum over all $k$-tuples of residues modulo $q$ vanishes for every $q > 1$: this is the decisive cancellation. We truncate the series at $q \le x$. The terms with $q > x$ are bounded for each set $\mathcal{H}$ separately, using the size of $a_{q}(\mathcal{H})$ and the prime factors of $\Delta(\mathcal{H})$. For each $q \le x$ we sum over $\mathcal{H}$, and the cancellation leaves only a boundary term, from the part of the cube $[H]^{k}$ that is not a union of complete residue systems, and a diagonal term, from tuples with repeated entries. The two errors are balanced by the choice $x = H^{1/2}$.

The cancellation is a statement about $k$-tuples of residues, which need not be distinct, so we work with ordered tuples, as Gallagher does; by Proposition~\ref{prop-variants-of-the-sum}(c), the sum of $\mathfrak{S}(\{h_{1}, \ldots, h_{k}\})$ over the tuples of distinct elements of $[H]$ is $k! \, S_{k}(H)$. For integers $h_{1}, \ldots, h_{k}$, not necessarily distinct, and a prime $p$ we put
\begin{equation*}
\alpha_{p}(h_{1}, \ldots, h_{k}) := \left(1 - \frac{\nu_{p}(\{h_{1}, \ldots, h_{k}\})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k} - 1,
\end{equation*}
and for squarefree $q$ we put
\begin{equation*}
\alpha_{q} := \prod_{p \, \mid \, q} \alpha_{p},
\end{equation*}
so that $\alpha_{1} = 1$. The exponent is the length $k$ of the tuple even when its entries repeat; this makes $\alpha_{p}$ a function on $(\mathbb{Z}/p\mathbb{Z})^{k}$ with mean $0$ (Lemma~\ref{lem-gallagher-mean-zero}). When $h_{1}, \ldots, h_{k}$ are distinct,
\begin{equation*}
\alpha_{p}(h_{1}, \ldots, h_{k}) = a_{p}(\{h_{1}, \ldots, h_{k}\}).
\end{equation*}

\begin{lemma}
\label{lem-gallagher-local-bounds}
Let $k \ge 1$ and put $c_{k} = 4k^{2}(2^{k} + 1)$. For every prime $p$ and all integers $h_{1}, \ldots, h_{k}$,
\begin{equation*}
|\alpha_{p}(h_{1}, \ldots, h_{k})| \le \frac{c_{k}}{p},
\end{equation*}
and if $h_{1}, \ldots, h_{k}$ lie in distinct residue classes modulo $p$, then
\begin{equation*}
|\alpha_{p}(h_{1}, \ldots, h_{k})| \le \frac{c_{k}}{p^{2}}.
\end{equation*}
\end{lemma}

\begin{proof}
Write $\nu_{p}$ for $\nu_{p}(\{h_{1}, \ldots, h_{k}\})$, so that $1 \le \nu_{p} \le \min\{k, p\}$. If $p < 2k$, then
\begin{equation*}
|\alpha_{p}| \le 1 + \left(1 - \frac{1}{p}\right)^{-k} \le 1 + 2^{k} \le \frac{c_{k}}{p^{2}}.
\end{equation*}
Let $p \ge 2k$. If the $h_{i}$ lie in distinct residue classes, then they are distinct, $\nu_{p} = k$, and \eqref{eq-local-factor-generic-prime} gives $|\alpha_{p}| \le k^{2}/p^{2}$. In general, $1 + \alpha_{p}$ is the product of $1 - \nu_{p}/p$, which is nonnegative because $\nu_{p} \le p$, and $(1 - 1/p)^{-k} \ge 1$, so
\begin{equation*}
1 + \alpha_{p} \ge 1 - \frac{\nu_{p}}{p} \ge 1 - \frac{k}{p}.
\end{equation*}
In the other direction, by \eqref{eq-log-one-plus-a-bound}, and since $e^{u} \le 1 + 2u$ for $0 \le u \le 1$,
\begin{equation*}
\left(1 - \frac{1}{p}\right)^{-k} \le e^{2k/p} \le 1 + \frac{4k}{p},
\end{equation*}
and $1 + \alpha_{p} \le 1 + 4k/p$. Hence $|\alpha_{p}| \le 4k/p$. Both bounds are at most the claimed ones, since $k^{2} \le c_{k}$ and $4k \le c_{k}$.
\end{proof}

\begin{lemma}
\label{lem-gallagher-mean-zero}
Let $k \ge 1$ and let $q > 1$ be squarefree. Then $\alpha_{q}(h_{1}, \ldots, h_{k})$ depends only on the residues of $h_{1}, \ldots, h_{k}$ modulo $q$, and

(a) we have
\begin{equation*}
\sum_{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, q} \alpha_{q}(h_{1}, \ldots, h_{k}) = 0;
\end{equation*}

(b) for every integer $h_{0}$, with $\alpha_{q}$ taken for tuples of length $k + 1$,
\begin{equation*}
\sum_{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, q} \alpha_{q}(h_{0}, h_{1}, \ldots, h_{k}) = 0.
\end{equation*}
\end{lemma}

\begin{proof}
The number $\nu_{p}(\{h_{1}, \ldots, h_{k}\})$ depends only on the residues of the $h_{i}$ modulo $p$, so $\alpha_{p}$ is a function on $(\mathbb{Z}/p\mathbb{Z})^{k}$, and $\alpha_{q}$ depends only on the residues modulo $q$. By the Chinese remainder theorem, as $(h_{1}, \ldots, h_{k})$ runs over $[q]^{k}$, its reductions modulo the primes $p \mid q$ run independently over $(\mathbb{Z}/p\mathbb{Z})^{k}$, so each sum in the lemma is the product over $p \mid q$ of the corresponding sums of $\alpha_{p}$ over $(\mathbb{Z}/p\mathbb{Z})^{k}$. It suffices to show that one of these vanishes; we show that all do, that is, that the mean of $1 + \alpha_{p}$ is $1$.

By Lemma~\ref{lem-local-factor-mean-over-a-new-element}, averaging $1 + \alpha_{p}$ over the last entry of the tuple gives $1 + \alpha_{p}$ of the tuple without it. Averaging in this way over $h_{k}, h_{k - 1}, \ldots, h_{1}$ in turn, the mean in (a) is the value at the empty tuple, which is $1$, and the mean in (b) is the value at the tuple $(h_{0})$, which is $(1 - 1/p)(1 - 1/p)^{-1} = 1$.
\end{proof}

For the large $q$ we need a crude bound for $(1 + c)^{\omega(n)}$, where $\omega(n)$ is the number of distinct prime factors of $n$.

\begin{lemma}
\label{lem-power-of-omega}
Let $c \ge 0$ and $\epsilon > 0$. For every positive integer $n$ we have
\begin{equation*}
(1 + c)^{\omega(n)} \le C n^{\epsilon},
\end{equation*}
where
\begin{equation*}
C = (1 + c)^{(1 + c)^{1/\epsilon}}.
\end{equation*}
\end{lemma}

\begin{proof}
Put $z = (1 + c)^{1/\epsilon}$. The prime factors $p \le z$ of $n$ contribute at most $(1 + c)^{z}$ to the product $\prod_{p \mid n} (1 + c)$, and each prime factor $p > z$ contributes $1 + c < p^{\epsilon}$. The product of these $p^{\epsilon}$ is at most $n^{\epsilon}$.
\end{proof}

\begin{lemma}
\label{lem-gallagher-series-and-tail}
Let $k \ge 1$, $H \ge 1$, and $\epsilon \in (0, 1)$, and let $h_{1}, \ldots, h_{k}$ be distinct elements of $\{0\} \cup [H]$. Then
\begin{equation*}
\mathfrak{S}(\{h_{1}, \ldots, h_{k}\}) = \sum_{q} \alpha_{q}(h_{1}, \ldots, h_{k}),
\end{equation*}
the sum running over the squarefree positive integers $q$ and converging absolutely, and for every $x \ge 1$
\begin{equation*}
\sum_{q \, > \, x} |\alpha_{q}(h_{1}, \ldots, h_{k})| \ll_{k, \epsilon} x^{\epsilon - 1} H^{k^{2} \epsilon}.
\end{equation*}
\end{lemma}

\begin{proof}
Let $\mathcal{H} = \{h_{1}, \ldots, h_{k}\}$, so that $\alpha_{p} = a_{p}(\mathcal{H})$ for every $p$. For every $y$ the finite product
\begin{equation*}
\mathfrak{S}_{\le y}(\mathcal{H}) = \prod_{p \, \le \, y} (1 + a_{p}(\mathcal{H}))
\end{equation*}
expands as the sum of $\alpha_{q}$ over the squarefree $q$ whose prime factors are at most $y$. By Proposition~\ref{prop-singular-series-converges}, $\sum_{p} |a_{p}(\mathcal{H})|$ converges, so the partial sums of $\sum_{q} |\alpha_{q}|$ are bounded by
\begin{equation*}
\prod_{p} (1 + |a_{p}(\mathcal{H})|) \le \exp\left(\sum_{p} |a_{p}(\mathcal{H})|\right),
\end{equation*}
and the series $\sum_{q} \alpha_{q}$ converges absolutely. The terms that it has and $\mathfrak{S}_{\le y}(\mathcal{H})$ lacks all have $q > y$, so $\mathfrak{S}_{\le y}(\mathcal{H})$ differs from $\sum_{q} \alpha_{q}$ by at most $\sum_{q > y} |\alpha_{q}|$, which tends to $0$ as $y \to \infty$. This gives the expansion.

For the tail, let $\Delta = \Delta(\mathcal{H})$. Its factors $h_{j} - h_{i}$ are nonzero and at most $H$ in absolute value, so $\Delta$ is a positive integer at most $H^{\binom{k}{2}} \le H^{k^{2}}$. By \eqref{eq-distinct-mod-p-condition}, a prime $p \nmid \Delta$ has $\nu_{p}(\mathcal{H}) = k$, so the $h_{i}$ lie in distinct residue classes modulo $p$. Lemma~\ref{lem-gallagher-local-bounds} gives
\begin{equation*}
\begin{aligned}
|\alpha_{p}| &\le \frac{c_{k}}{p^{2}} && \text{if } p \nmid \Delta, \\
|\alpha_{p}| &\le \frac{c_{k}}{p} = \frac{c_{k} p}{p^{2}} && \text{if } p \mid \Delta,
\end{aligned}
\end{equation*}
so for squarefree $q$
\begin{equation*}
|\alpha_{q}| \le \frac{c_{k}^{\omega(q)} \, (q, \Delta)}{q^{2}}.
\end{equation*}
For $q > x$ we have $1 < (q/x)^{1 - \epsilon}$, so
\begin{equation*}
\sum_{q \, > \, x} |\alpha_{q}| \le x^{\epsilon - 1} \sum_{q} \frac{\mu(q)^{2} \, c_{k}^{\omega(q)} \, (q, \Delta)}{q^{1 + \epsilon}} = x^{\epsilon - 1} \prod_{p \, \nmid \, \Delta} \left(1 + \frac{c_{k}}{p^{1 + \epsilon}}\right) \prod_{p \, \mid \, \Delta} \left(1 + \frac{c_{k}}{p^{\epsilon}}\right).
\end{equation*}
The first product is at most
\begin{equation*}
\exp\left(c_{k} \sum_{n} n^{-1 - \epsilon}\right),
\end{equation*}
which depends only on $k$ and $\epsilon$. The second is at most
\begin{equation*}
(1 + c_{k})^{\omega(\Delta)} \le C \Delta^{\epsilon} \le C H^{k^{2} \epsilon}
\end{equation*}
by Lemma~\ref{lem-power-of-omega}, with $C$ depending only on $k$ and $\epsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-mean-one-power-saving}]
For $k \le 1$ the result follows at once, because $S_{k}(H) = \binom{H}{k}$ exactly (see \eqref{eq-singular-series-sum-for-k-at-most-one}). We therefore assume $k \ge 2$. Let $\delta \in (0, 1)$ and $x \ge 1$, to be chosen; we apply Lemmas~\ref{lem-power-of-omega} and~\ref{lem-gallagher-series-and-tail} with $\delta$ in place of $\epsilon$, keeping $\epsilon$ for the theorem. Summing Lemma~\ref{lem-gallagher-series-and-tail} over the tuples of distinct elements of $[H]$, of which there are at most $H^{k}$, and using Proposition~\ref{prop-variants-of-the-sum}(c),
\begin{equation*}
k! \, S_{k}(H) = \sum_{\substack{q \, \le \, x \\ q \text{ squarefree}}} \ \sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \alpha_{q}(h_{1}, \ldots, h_{k}) + O_{k, \delta}\left(x^{\delta - 1} H^{k + k^{2} \delta}\right).
\end{equation*}
For $q = 1$ the inner sum is the number of tuples of distinct elements of $[H]$, which is $k! \binom{H}{k}$.

Let $q > 1$ be squarefree. We first sum over all tuples in $[H]^{k}$, and write $H = Mq + r$ with integers $M \ge 0$ and $0 \le r < q$. The cube $[Mq]^{k}$, empty if $M = 0$, is the union of $M^{k}$ translates of $[q]^{k}$, each a complete set of residues modulo $q$ in every coordinate, so by Lemma~\ref{lem-gallagher-mean-zero}(a) the sum of $\alpha_{q}$ over it is $0$. The remaining tuples of $[H]^{k}$ have at least one entry in $(Mq, H]$, so there are at most $k r H^{k - 1} \le k q H^{k - 1}$ of them, and by Lemma~\ref{lem-gallagher-local-bounds} each has $|\alpha_{q}| \le c_{k}^{\omega(q)}/q$. Hence the sum of $\alpha_{q}$ over $[H]^{k}$ is at most
\begin{equation*}
k c_{k}^{\omega(q)} H^{k - 1}
\end{equation*}
in absolute value. Removing the tuples with a repeated entry, of which there are at most $\binom{k}{2} H^{k - 1} \le k^{2} H^{k - 1}$, changes the sum by at most
\begin{equation*}
\frac{k^{2} c_{k}^{\omega(q)} H^{k - 1}}{q}.
\end{equation*}
Therefore
\begin{equation*}
\Biggl|\sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \alpha_{q}(h_{1}, \ldots, h_{k})\Biggr| \le 2k^{2} c_{k}^{\omega(q)} H^{k - 1} \qquad (q > 1).
\end{equation*}
By Lemma~\ref{lem-power-of-omega}, $c_{k}^{\omega(q)} \ll_{k, \delta} q^{\delta}$, so the terms with $1 < q \le x$ contribute $O_{k, \delta}(x^{1 + \delta} H^{k - 1})$, and
\begin{equation*}
k! \, S_{k}(H) = k! \binom{H}{k} + O_{k, \delta}\left(x^{1 + \delta} H^{k - 1} + x^{\delta - 1} H^{k + k^{2} \delta}\right).
\end{equation*}
Taking $x = H^{1/2}$, both error terms are
\begin{equation*}
O_{k, \delta}\left(H^{k - 1/2 + (k^{2} + 1) \delta}\right).
\end{equation*}
We may assume $\epsilon < 1$. Choosing $\delta = \epsilon/(k^{2} + 1)$ and dividing by $k!$ proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-anchored-mean-one-power-saving}]
For $k = 0$ both sides are $1$. Let $k \ge 1$. We follow the proof of Theorem~\ref{thm-mean-one-power-saving}, with the tuples $(0, h_{1}, \ldots, h_{k})$ of length $k + 1$ in place of $(h_{1}, \ldots, h_{k})$; only the following changes. Each $k$-element set $\mathcal{H} \subseteq [H]$ gives $k!$ tuples $(h_{1}, \ldots, h_{k})$ of distinct elements of $[H]$, and for each of them $0, h_{1}, \ldots, h_{k}$ are distinct elements of $\{0\} \cup [H]$, so Lemma~\ref{lem-gallagher-series-and-tail}, with $k + 1$ in place of $k$, gives
\begin{equation*}
k! \, S_{0, k}(H) = \sum_{\substack{q \, \le \, x \\ q \text{ squarefree}}} \ \sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \alpha_{q}(0, h_{1}, \ldots, h_{k}) + O_{k, \delta}\left(x^{\delta - 1} H^{k + (k + 1)^{2} \delta}\right).
\end{equation*}
For $q = 1$ the inner sum is again $k! \binom{H}{k}$. For $q > 1$, the cube $[Mq]^{k}$ is the union of $M^{k}$ translates of $[q]^{k}$, and the sum of $\alpha_{q}(0, h_{1}, \ldots, h_{k})$ over each is $0$ by Lemma~\ref{lem-gallagher-mean-zero}(b) with $h_{0} = 0$. The boundary and the tuples with a repeated entry are counted as before, there being at most $k q H^{k - 1}$ and $k^{2} H^{k - 1}$ of them, and Lemma~\ref{lem-gallagher-local-bounds} gives $|\alpha_{q}| \le c_{k + 1}^{\omega(q)}/q$ for tuples of length $k + 1$. So the inner sum is at most
\begin{equation*}
2k^{2} c_{k + 1}^{\omega(q)} H^{k - 1}
\end{equation*}
in absolute value, and
\begin{equation*}
k! \, S_{0, k}(H) = k! \binom{H}{k} + O_{k, \delta}\left(x^{1 + \delta} H^{k - 1} + x^{\delta - 1} H^{k + (k + 1)^{2} \delta}\right).
\end{equation*}
Taking $x = H^{1/2}$ and $\delta = \epsilon/((k + 1)^{2} + 1)$, with $\epsilon < 1$, proves the theorem.
\end{proof}

\begin{remark}
\label{rem-comparison-with-gallagher}
Gallagher sums over ordered tuples of distinct integers in $[1, h]$ (his $h$ is our $H$), which by Proposition~\ref{prop-variants-of-the-sum}(c) is $k!$ times the sum over sets, and his expansion~\cite[(8)]{GAL1976}, tail bound and truncation~\cite[(9)]{GAL1976}, and choice $x = h^{1/2}$ are those above. He treats the sum over $[H]^{k}$ for $q \le x$ differently. He groups the tuples by the vector $(\nu_{p})_{p \mid q}$ of the numbers of classes they occupy, counts the tuples in each group by a lattice-point argument valid for $q \le h$, and expresses the counts through the numbers $\sigma(k, \nu)$ of maps from $\{1, \ldots, k\}$ onto a set of $\nu$ elements. The cancellation~\cite[p.~7, $A(q) = 0$]{GAL1976} then needs the identities~\cite[\S 3, (i), (ii)]{GAL1976}
\begin{equation*}
\begin{aligned}
\sum_{\nu} \binom{p}{\nu} \sigma(k, \nu) &= p^{k}, \\
\sum_{\nu} \nu \binom{p}{\nu} \sigma(k, \nu) &= p^{k + 1} - p(p - 1)^{k}.
\end{aligned}
\end{equation*}
Lemma~\ref{lem-gallagher-mean-zero} replaces both: where the second identity counts the pairs (tuple, occupied class), Lemma~\ref{lem-local-factor-mean-over-a-new-element} averages over one entry at a time; and splitting $[H]$ at $Mq$ replaces the lattice-point count. Gallagher bounds the terms with $\phi(q)$ in place of $q$; since $q/\phi(q) \le 2^{\omega(q)}$, this changes only the constant in the factors $c_{k}^{\omega(q)}$. He describes his proof of the mean value as closer to an argument of Hooley than to the proof of Bombieri and Davenport for $k = 2$, which starts from the series representation of the singular series~\cite[p.~5]{GAL1976}.
\end{remark}

\begin{remark}
\label{rem-gallagher-where-precision-is-lost}
Both error terms come from bounding $|\alpha_{q}|$ by its largest possible size. On the boundary of the cube we used $|\alpha_{q}| \le c_{k}^{\omega(q)}/q$, which holds for every tuple, although modulo each prime $p \mid q$ at most $\binom{k}{2} p^{k - 1}$ of the $p^{k}$ tuples of residues have two equal entries, and the others have $|\alpha_{p}| \le c_{k}/p^{2}$; and the tail bound is proved for each set $\mathcal{H}$ separately, so it must allow for the sets for which $(q, \Delta(\mathcal{H}))$ is large. Section~\ref{sec-kurlberg-proof} averages these bounds over the tuples.
\end{remark}

\section{Kurlberg's proof}
\label{sec-kurlberg-proof}

The argument of this section refines Gallagher's. Its method is that of Kurlberg and Rudnick~\cite{KR1999}, developed for the spacing statistics of quadratic residues. Freiberg, Kurlberg, and Rosenzweig~\cite{FKR2017} use it to prove the analogue of Gallagher's theorem for sums of two squares: on an analogue of the prime $k$-tuples conjecture, their gaps are again Poisson distributed. Kurlberg proposed there applying it to sums of a singular series, and for the Hardy--Littlewood singular series it is carried out in~\cite[Theorem~3.4]{FRE2018}. We follow the latter, for the cube $[H]^{k}$ only, and prove the following estimate.

\begin{theorem}
\label{thm-mean-one-log-power-error}
For each nonnegative integer $k$ there is a number $B_{k}$, depending only on $k$, such that for every integer $H \ge 3$,
\begin{equation*}
S_{k}(H) = \binom{H}{k} + O_{k}\left(H^{k - 1} (\log H)^{B_{k}}\right).
\end{equation*}
\end{theorem}

For $H \ge 2k$ the relative error is $O_{k}(H^{-1} (\log H)^{B_{k}})$. For $k \ge 2$, apart from the power of $\log H$, this is best possible (Remark~\ref{rem-kurlberg-sharpness}). The same argument, with one element fixed at $0$, gives the anchored average; this case is also contained in~\cite[Theorem~3.4]{FRE2018}, for $k \ge 1$.

\begin{theorem}
\label{thm-anchored-mean-one-log-power-error}
For each nonnegative integer $k$ there is a number $B_{0, k}$, depending only on $k$, such that for every integer $H \ge 3$,
\begin{equation*}
S_{0, k}(H) = \binom{H}{k} + O_{k}\left(H^{k - 1} (\log H)^{B_{0, k}}\right).
\end{equation*}
\end{theorem}

The skeleton is that of Gallagher's proof: the expansion $\mathfrak{S} = \sum_{q} \alpha_{q}$, the vanishing of $\alpha_{q}$, for $q > 1$, on average over complete residue systems, and a separate treatment of the terms with large $q$. Gallagher loses a power of $H$ at two places, because he bounds $|\alpha_{q}|$ by its largest possible size there (Remark~\ref{rem-gallagher-where-precision-is-lost}). Both bounds can be averaged over the tuples. On the boundary of the cube, a tuple whose entries lie in distinct residue classes modulo $p$ has $|\alpha_{p}| \ll_{k} 1/p^{2}$, and the other tuples are rare, so the boundary costs $H^{k - 1}/q$ instead of $H^{k - 1}$, each times a factor $C^{\omega(q)}$ with $C$ depending only on $k$ (Lemma~\ref{lem-kurlberg-row-sums}). In the tail, the factor $(q, \Delta(\mathcal{H}))$ is large only for few sets $\mathcal{H}$ (Lemma~\ref{lem-tuples-with-divisible-vandermonde-product}). With both savings the series can be truncated at $q \le H$ instead of $q \le H^{1/2}$, and every error term becomes $H^{k - 1}$ times a power of $\log H$.

We use the notation of Section~\ref{sec-gallagher-proof}: $\alpha_{p}(h_{1}, \ldots, h_{k})$, $\alpha_{q} = \prod_{p \mid q} \alpha_{p}$ for squarefree $q$, and the constant $c_{k} = 4k^{2}(2^{k} + 1)$ of Lemma~\ref{lem-gallagher-local-bounds}. For a tuple $(h_{1}, \ldots, h_{k})$ of distinct integers,
\begin{equation*}
\prod_{i \, < \, j} (h_{j} - h_{i}) = \pm \Delta(\{h_{1}, \ldots, h_{k}\}),
\end{equation*}
and we write $\Delta(h_{1}, \ldots, h_{k})$ for the absolute value of this product. As in the proof of Lemma~\ref{lem-gallagher-series-and-tail}, for every squarefree $q$,
\begin{equation*}
|\alpha_{q}(h_{1}, \ldots, h_{k})| \le \frac{c_{k}^{\omega(q)} \, (q, \Delta(h_{1}, \ldots, h_{k}))}{q^{2}}.
\end{equation*}

We need some sums over squarefree integers. The bounds of the next lemma are crude in their constants, and use nothing about the primes beyond Lemma~\ref{lem-mertens-product-elementary}.

\begin{lemma}
\label{lem-squarefree-sums}
Let $C > 0$.

(a) For $x \ge 3$,
\begin{equation*}
\sum_{p \, \le \, x} \frac{1}{p} \le \log_{2} x + \log 15.
\end{equation*}

(b) For $x \ge 3$, the sum of $\mu(n)^{2} C^{\omega(n)}/n$ over the positive integers $n$ whose prime factors are all at most $x$ is at most
\begin{equation*}
(15 \log x)^{C}.
\end{equation*}
In particular, the same bound holds for the sum over $n \le x$.

(c) For $z > 0$,
\begin{equation*}
\sum_{n \, > \, z} \frac{\mu(n)^{2} \, C^{\omega(n)}}{n^{2}} \ll_{C} \frac{(\log(z + 3))^{C}}{\max\{1, z\}}.
\end{equation*}
\end{lemma}

\begin{proof}
(a) Since $1/p \le -\log(1 - 1/p)$, the sum is at most the logarithm of the product in Lemma~\ref{lem-mertens-product-elementary}, which is at most $\log(15 \log x) = \log_{2} x + \log 15$.

(b) The sum is the finite product
\begin{equation*}
\prod_{p \, \le \, x} \left(1 + \frac{C}{p}\right) \le \exp\left(C \sum_{p \, \le \, x} \frac{1}{p}\right),
\end{equation*}
and (a) applies.

(c) If $z < 1$, the sum is at most
\begin{equation*}
\prod_{p} \left(1 + \frac{C}{p^{2}}\right) \le \exp\left(C \sum_{n} n^{-2}\right).
\end{equation*}
Let $z \ge 1$ and $j \ge 0$. The terms with $2^{j} z < n \le 2^{j + 1} z$ have
\begin{equation*}
\frac{1}{n^{2}} < \frac{1}{2^{j} z n},
\end{equation*}
so by (b), applied with $x = \max\{3, 2^{j + 1} z\}$, they contribute at most
\begin{equation*}
\frac{15^{C}}{2^{j} z} \left(\log\left(2^{j + 1} (z + 3)\right)\right)^{C} \le \frac{15^{C} (j + 2)^{C}}{2^{j} z} (\log(z + 3))^{C},
\end{equation*}
since $\log 2 < \log(z + 3)$. Summing over $j \ge 0$ gives the claim, because $\sum_{j} (j + 2)^{C} 2^{-j}$ converges.
\end{proof}

The next lemma is the average form of the tail bound. It is the count~\cite[(3.19)]{FRE2018} in the proof of~\cite[Lemma~3.5]{FRE2018}, for ordered tuples instead of increasing ones, and with or without the element $0$.

\begin{lemma}
\label{lem-tuples-with-divisible-vandermonde-product}
Let $H \ge 1$, and let $m$ be a squarefree positive integer.

(a) Let $k \ge 2$. The number of tuples $(h_{1}, \ldots, h_{k})$ of distinct elements of $[H]$ with $m \mid \Delta(h_{1}, \ldots, h_{k})$ is at most
\begin{equation*}
k^{2 \omega(m)} \left(\frac{H^{k}}{m} + 2^{k - 1} H^{k - 1}\right),
\end{equation*}
and it is $0$ if $m$ has a prime factor $p \ge H$.

(b) Let $k \ge 1$. The number of tuples $(h_{1}, \ldots, h_{k})$ of distinct elements of $[H]$ with $m \mid \Delta(0, h_{1}, \ldots, h_{k})$ is at most
\begin{equation*}
(k + 1)^{2 \omega(m)} \left(\frac{H^{k}}{m} + 2^{k} H^{k - 1}\right),
\end{equation*}
and it is $0$ if $m$ has a prime factor $p > H$.
\end{lemma}

\begin{proof}
(a) The differences $h_{j} - h_{i}$ are nonzero and less than $H$ in absolute value, so every prime factor of $\Delta(h_{1}, \ldots, h_{k})$ is less than $H$. This proves the second statement. For the first, let $m \mid \Delta(h_{1}, \ldots, h_{k})$. Each prime $p \mid m$ divides one of the factors $h_{j} - h_{i}$ with $i < j$; assigning each $p$ to one such pair $(i, j)$ writes
\begin{equation*}
m = \prod_{i \, < \, j} m_{ij}
\end{equation*}
with pairwise coprime $m_{ij}$ and $m_{ij} \mid h_{j} - h_{i}$. There are at most $\binom{k}{2}^{\omega(m)} \le k^{2 \omega(m)}$ such factorizations, and we count the tuples for one of them. Put
\begin{equation*}
m_{j} = \prod_{i \, < \, j} m_{ij},
\end{equation*}
so that $m = m_{2} \cdots m_{k}$. Choose $h_{1} \in [H]$ freely. Once $h_{1}, \ldots, h_{j - 1}$ are chosen, the conditions $m_{ij} \mid h_{j} - h_{i}$ for $i < j$ confine $h_{j}$ to one residue class modulo $m_{j}$, by the Chinese remainder theorem, and that class contains at most $H/m_{j} + 1$ elements of $[H]$. The number of tuples is therefore at most
\begin{equation*}
H \prod_{j \, = \, 2}^{k} \left(\frac{H}{m_{j}} + 1\right) = \sum_{S \, \subseteq \, \{2, \ldots, k\}} H \prod_{j \, \in \, S} \frac{H}{m_{j}}.
\end{equation*}
The term with $S = \{2, \ldots, k\}$ is $H^{k}/m$, and each of the other $2^{k - 1} - 1$ terms is at most $H^{k - 1}$.

(b) Put $h_{0} = 0$. The factors $h_{j} - h_{i}$ with $0 \le i < j \le k$ are nonzero and at most $H$ in absolute value, which proves the second statement. For the first we argue as in (a), with the pairs $0 \le i < j \le k$, of which there are $\binom{k + 1}{2} \le (k + 1)^{2}$, and with the fixed entry $h_{0} = 0$ in place of the free choice of $h_{1}$. Now each $h_{j}$ with $1 \le j \le k$ is confined to one residue class modulo
\begin{equation*}
m_{j} = \prod_{0 \, \le \, i \, < \, j} m_{ij},
\end{equation*}
where $m = m_{1} \cdots m_{k}$, and the number of tuples for one factorization is at most
\begin{equation*}
\prod_{j \, = \, 1}^{k} \left(\frac{H}{m_{j}} + 1\right) = \sum_{S \, \subseteq \, \{1, \ldots, k\}} \ \prod_{j \, \in \, S} \frac{H}{m_{j}}.
\end{equation*}
The term with $S = \{1, \ldots, k\}$ is $H^{k}/m$, and each of the other $2^{k} - 1$ terms is at most $H^{k - 1}$.
\end{proof}

The next lemma is the average form of the boundary bound. We state it for the tuples with one coordinate fixed, which is how the boundary of the cube is made up.

\begin{lemma}
\label{lem-kurlberg-row-sums}
Let $H \ge 1$, let $q \le H$ be squarefree, and put $\tilde{c}_{k} = (k^{2} + 1) c_{k}$ for $k \ge 1$.

(a) Let $k \ge 2$. For every $i \in \{1, \ldots, k\}$ and every integer $t$,
\begin{equation*}
\sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ h_{i} \, = \, t}} |\alpha_{q}(h_{1}, \ldots, h_{k})| \le \frac{2^{k - 1} \tilde{c}_{k}^{\omega(q)} H^{k - 1}}{q^{2}}.
\end{equation*}

(b) Let $k \ge 1$. For every $i \in \{1, \ldots, k\}$ and every integer $t$,
\begin{equation*}
\sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ h_{i} \, = \, t}} |\alpha_{q}(0, h_{1}, \ldots, h_{k})| \le \frac{2^{k - 1} \tilde{c}_{k + 1}^{\omega(q)} \, (q, t) \, H^{k - 1}}{q^{2}}.
\end{equation*}
\end{lemma}

\begin{proof}
(a) Let $p$ be a prime and consider the $p^{k - 1}$ tuples of residues modulo $p$ with $i$th entry $t$. Those whose $k$ entries lie in distinct classes have $|\alpha_{p}| \le c_{k}/p^{2}$, by Lemma~\ref{lem-gallagher-local-bounds}. For each of the $\binom{k}{2}$ pairs of positions, at most $p^{k - 2}$ of the tuples have equal entries in those positions, and each tuple has $|\alpha_{p}| \le c_{k}/p$. Hence the sum of $|\alpha_{p}|$ over the $p^{k - 1}$ tuples is at most
\begin{equation*}
p^{k - 1} \frac{c_{k}}{p^{2}} + k^{2} p^{k - 2} \frac{c_{k}}{p} = \tilde{c}_{k} \, p^{k - 3}.
\end{equation*}
Since $|\alpha_{q}| = \prod_{p \mid q} |\alpha_{p}|$, the Chinese remainder theorem shows that the sum of $|\alpha_{q}|$ over the tuples of residues modulo $q$ with $i$th entry $t$ is at most $\tilde{c}_{k}^{\omega(q)} q^{k - 3}$. Let $M = \lceil H/q \rceil$, so that $M \le 2H/q$ because $q \le H$. Enlarging the range of the other $k - 1$ coordinates from $[H]$ to $[Mq]$, which is a union of $M$ complete residue systems modulo $q$, the sum in the lemma is at most
\begin{equation*}
M^{k - 1} \tilde{c}_{k}^{\omega(q)} q^{k - 3} \le \frac{2^{k - 1} \tilde{c}_{k}^{\omega(q)} H^{k - 1}}{q^{2}}.
\end{equation*}

(b) Now the tuples $(0, h_{1}, \ldots, h_{k})$ have length $k + 1$ and two fixed entries, $0$ and $t$. Let $p$ be a prime and consider the $p^{k - 1}$ tuples of residues modulo $p$ with entries $0$ and $t$ in these two positions. If $p \nmid t$, the argument of (a) applies, with the $\binom{k + 1}{2} - 1 \le (k + 1)^{2}$ pairs of positions other than the two fixed ones, and $c_{k + 1}$ in place of $c_{k}$; the sum of $|\alpha_{p}|$ is at most $\tilde{c}_{k + 1} \, p^{k - 3}$. If $p \mid t$, each of the $p^{k - 1}$ tuples has $|\alpha_{p}| \le c_{k + 1}/p$, and the sum is at most $c_{k + 1} \, p^{k - 2} \le \tilde{c}_{k + 1} \, p \, p^{k - 3}$. In both cases the sum is at most
\begin{equation*}
\tilde{c}_{k + 1} \, (p, t) \, p^{k - 3},
\end{equation*}
and the Chinese remainder theorem gives at most $\tilde{c}_{k + 1}^{\omega(q)} \, (q, t) \, q^{k - 3}$ for the tuples of residues modulo $q$. Enlarging the range of the other $k - 1$ coordinates as in (a) proves (b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-mean-one-log-power-error}]
For $k \le 1$ the result follows at once, because $S_{k}(H) = \binom{H}{k}$ exactly (see \eqref{eq-singular-series-sum-for-k-at-most-one}). We therefore assume $k \ge 2$, and we show that we may take $B_{k} = \tilde{c}_{k}$. By Proposition~\ref{prop-variants-of-the-sum}(c) and Lemma~\ref{lem-gallagher-series-and-tail},
\begin{equation*}
k! \, S_{k}(H) = \sum_{\substack{q \, \le \, H \\ q \text{ squarefree}}} \ \sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \alpha_{q}(h_{1}, \ldots, h_{k}) + \sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \ \sum_{\substack{q \, > \, H \\ q \text{ squarefree}}} \alpha_{q}(h_{1}, \ldots, h_{k}).
\end{equation*}
As in the proof of Theorem~\ref{thm-mean-one-power-saving}, the term $q = 1$ is $k! \binom{H}{k}$.

\emph{The terms with $1 < q \le H$.} Write $H = Mq + r$ with integers $M \ge 1$ and $0 \le r < q$. By Lemma~\ref{lem-gallagher-mean-zero}(a), the sum of $\alpha_{q}$ over $[Mq]^{k}$ is $0$. Every other tuple in $[H]^{k}$ has some coordinate $h_{i} = t$ with $Mq < t \le H$; there are fewer than $kq$ such pairs $(i, t)$, and by Lemma~\ref{lem-kurlberg-row-sums}(a) the tuples belonging to each contribute at most
\begin{equation*}
\frac{2^{k - 1} \tilde{c}_{k}^{\omega(q)} H^{k - 1}}{q^{2}}
\end{equation*}
to the sum of $|\alpha_{q}|$. Removing the tuples with a repeated entry costs at most
\begin{equation*}
\frac{k^{2} c_{k}^{\omega(q)} H^{k - 1}}{q},
\end{equation*}
as in the proof of Theorem~\ref{thm-mean-one-power-saving}. Since $c_{k} \le \tilde{c}_{k}$ and $k 2^{k - 1} + k^{2} \le k^{2} 2^{k}$,
\begin{equation*}
\Biggl|\sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \alpha_{q}(h_{1}, \ldots, h_{k})\Biggr| \le \frac{k^{2} 2^{k} \tilde{c}_{k}^{\omega(q)} H^{k - 1}}{q} \qquad (1 < q \le H).
\end{equation*}
By Lemma~\ref{lem-squarefree-sums}(b), the sum of $\tilde{c}_{k}^{\omega(q)}/q$ over squarefree $q \le H$ is at most $(15 \log H)^{\tilde{c}_{k}}$, so these terms contribute $O_{k}(H^{k - 1} (\log H)^{\tilde{c}_{k}})$.

\emph{The terms with $q > H$.} For each tuple, $(q, \Delta(h_{1}, \ldots, h_{k}))$ is a divisor $m$ of $q$ with $m \mid \Delta(h_{1}, \ldots, h_{k})$. Writing $N(m)$ for the number of tuples of distinct elements of $[H]$ with $m \mid \Delta(h_{1}, \ldots, h_{k})$ and changing the order of summation, the absolute value of the second sum is at most
\begin{equation*}
\sum_{q \, > \, H} \frac{\mu(q)^{2} \, c_{k}^{\omega(q)}}{q^{2}} \sum_{m \, \mid \, q} m \, N(m) = \sum_{m} m \, N(m) \frac{c_{k}^{\omega(m)}}{m^{2}} \sum_{\substack{b \, > \, H/m \\ (b, m) \, = \, 1}} \frac{\mu(b)^{2} \, c_{k}^{\omega(b)}}{b^{2}},
\end{equation*}
where we wrote $q = mb$, and $m$ runs over the squarefree integers whose prime factors are less than $H$, since $N(m) = 0$ for the other squarefree $m$ by Lemma~\ref{lem-tuples-with-divisible-vandermonde-product}(a). By Lemma~\ref{lem-squarefree-sums}(c), the inner sum is
\begin{equation*}
\ll_{k} \frac{(\log(H/m + 3))^{c_{k}}}{\max\{1, H/m\}} \le (\log(4H))^{c_{k}} \min\left\{1, \frac{m}{H}\right\}.
\end{equation*}
Inserting the bound of Lemma~\ref{lem-tuples-with-divisible-vandermonde-product}(a) for $N(m)$, and using $\min\{1, m/H\} \le m/H$ with the term $H^{k}/m$ and $\min\{1, m/H\} \le 1$ with the term $2^{k - 1} H^{k - 1}$, the tail is
\begin{equation*}
\ll_{k} (1 + 2^{k - 1}) H^{k - 1} (\log(4H))^{c_{k}} \sum_{m} \frac{\mu(m)^{2} (k^{2} c_{k})^{\omega(m)}}{m},
\end{equation*}
the sum running over $m$ whose prime factors are less than $H$. By Lemma~\ref{lem-squarefree-sums}(b) this sum is at most $(15 \log H)^{k^{2} c_{k}}$. Since $\log(4H) \le 3 \log H$ and $c_{k} + k^{2} c_{k} = \tilde{c}_{k}$, the tail is $O_{k}(H^{k - 1} (\log H)^{\tilde{c}_{k}})$.

Combining the two parts,
\begin{equation*}
k! \, S_{k}(H) = k! \binom{H}{k} + O_{k}\left(H^{k - 1} (\log H)^{\tilde{c}_{k}}\right),
\end{equation*}
and dividing by $k!$ proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-anchored-mean-one-log-power-error}]
For $k = 0$ both sides are $1$. Let $k \ge 1$; we show that we may take $B_{0, k} = 2\tilde{c}_{k + 1}$. We follow the proof of Theorem~\ref{thm-mean-one-log-power-error}, with the tuples $(0, h_{1}, \ldots, h_{k})$ in place of $(h_{1}, \ldots, h_{k})$ as in the proof of Theorem~\ref{thm-anchored-mean-one-power-saving}, and give only the changes. By Lemma~\ref{lem-gallagher-series-and-tail}, applied to the $k + 1$ distinct elements $0, h_{1}, \ldots, h_{k}$ of $\{0\} \cup [H]$,
\begin{equation*}
k! \, S_{0, k}(H) = \sum_{\substack{q \, \le \, H \\ q \text{ squarefree}}} \ \sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \alpha_{q}(0, h_{1}, \ldots, h_{k}) + \sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \ \sum_{\substack{q \, > \, H \\ q \text{ squarefree}}} \alpha_{q}(0, h_{1}, \ldots, h_{k}),
\end{equation*}
and the term $q = 1$ is $k! \binom{H}{k}$.

\emph{The terms with $1 < q \le H$.} With $H = Mq + r$ as before, the sum of $\alpha_{q}(0, h_{1}, \ldots, h_{k})$ over $[Mq]^{k}$ is $0$ by Lemma~\ref{lem-gallagher-mean-zero}(b). Every other tuple in $[H]^{k}$ has some coordinate $h_{i} = t$ with $Mq < t \le H$, and by Lemma~\ref{lem-kurlberg-row-sums}(b) these tuples contribute at most
\begin{equation*}
\sum_{i \, = \, 1}^{k} \ \sum_{Mq \, < \, t \, \le \, H} \frac{2^{k - 1} \tilde{c}_{k + 1}^{\omega(q)} \, (q, t) \, H^{k - 1}}{q^{2}}
\end{equation*}
to the sum of $|\alpha_{q}|$. Here $t$ runs over fewer than $q$ consecutive integers, of which at most $q/d + 1 \le 2q/d$ are divisible by a given $d \mid q$, and $(q, t)$ is at most the sum of the divisors $d$ of $q$ that divide $t$, so
\begin{equation*}
\sum_{Mq \, < \, t \, \le \, H} (q, t) \le \sum_{d \, \mid \, q} d \cdot \frac{2q}{d} = 2^{\omega(q) + 1} q.
\end{equation*}
The boundary therefore contributes at most
\begin{equation*}
\frac{k 2^{k} (2\tilde{c}_{k + 1})^{\omega(q)} H^{k - 1}}{q},
\end{equation*}
and the tuples with a repeated entry, as before, at most
\begin{equation*}
\frac{k^{2} c_{k + 1}^{\omega(q)} H^{k - 1}}{q}.
\end{equation*}
Since $c_{k + 1} \le 2\tilde{c}_{k + 1}$,
\begin{equation*}
\Biggl|\sum_{\substack{1 \, \le \, h_{1}, \ldots, h_{k} \, \le \, H \\ \text{distinct}}} \alpha_{q}(0, h_{1}, \ldots, h_{k})\Biggr| \le \frac{k^{2} 2^{k + 1} (2\tilde{c}_{k + 1})^{\omega(q)} H^{k - 1}}{q} \qquad (1 < q \le H),
\end{equation*}
and Lemma~\ref{lem-squarefree-sums}(b), with $C = 2\tilde{c}_{k + 1}$, shows that these terms contribute $O_{k}(H^{k - 1} (\log H)^{2\tilde{c}_{k + 1}})$.

\emph{The terms with $q > H$.} The argument is the one for Theorem~\ref{thm-mean-one-log-power-error}, with $\Delta(0, h_{1}, \ldots, h_{k})$ in place of $\Delta(h_{1}, \ldots, h_{k})$ and $c_{k + 1}$ in place of $c_{k}$, and with Lemma~\ref{lem-tuples-with-divisible-vandermonde-product}(b) in place of (a); now $m$ runs over the squarefree integers whose prime factors are at most $H$. The tail is
\begin{equation*}
\ll_{k} (1 + 2^{k}) H^{k - 1} (\log(4H))^{c_{k + 1}} \sum_{m} \frac{\mu(m)^{2} ((k + 1)^{2} c_{k + 1})^{\omega(m)}}{m} \ll_{k} H^{k - 1} (\log H)^{\tilde{c}_{k + 1}},
\end{equation*}
by Lemma~\ref{lem-squarefree-sums}(b).

Combining the two parts,
\begin{equation*}
k! \, S_{0, k}(H) = k! \binom{H}{k} + O_{k}\left(H^{k - 1} (\log H)^{2\tilde{c}_{k + 1}}\right),
\end{equation*}
and dividing by $k!$ proves the theorem.
\end{proof}

\begin{remark}
\label{rem-kurlberg-sharpness}
By the theorem of Montgomery and Soundararajan~\cite[(17)]{MS2004}, in the form of Corollary~\ref{cor-montgomery-soundararajan-fixed-k},
\begin{equation*}
S_{k}(H) - \binom{H}{k} = -\binom{k}{2} \frac{H^{k - 1} \log H}{k!} + O_{k}(H^{k - 1}) \qquad (k \ge 2).
\end{equation*}
Thus, for $k \ge 2$, the error term in Theorem~\ref{thm-mean-one-log-power-error} can be improved only in the exponent $B_{k}$: the theorem holds with $B_{k} = 1$, and with no smaller exponent.
\end{remark}

\begin{remark}
\label{rem-comparison-with-fre2018}
The proof of~\cite[Theorem~3.4]{FRE2018} sums over $y\mathcal{K} \cap \mathbb{Z}^{k}$ for a bounded convex set $\mathcal{K}$ in $\{0 < x_{1} < \cdots < x_{k}\}$, and allows a fixed element $0$ in the sets, as in Theorem~\ref{thm-anchored-mean-one-log-power-error}. It tiles $\mathbb{R}^{k}$ by cubes of side $q$, applies the cancellation~\cite[Lemma~3.7]{FRE2018} on the cubes inside $y\mathcal{K}$, and bounds the boundary cubes, of which there are $O_{k, \mathcal{K}}((y/q)^{k - 1})$ for $q \le y$, with the count~\cite[(3.19)]{FRE2018} of the tuples with $m \mid \Delta$. For the cube $[H]^{k}$ the tiling is the split of $[H]$ at $Mq$, and on the boundary we have used the count of residues in Lemma~\ref{lem-kurlberg-row-sums} instead, which is shorter. In~\cite{FRE2018} the bound of Lemma~\ref{lem-squarefree-sums}(b) is deduced from Mertens' theorem, the tail bound~\cite[Proposition~3.3(b)]{FRE2018} is left to the reader, and so is the bound for $\alpha_{q}$~\cite[Proposition~3.3(a)]{FRE2018}. The exponent $B_{k} = (k^{2} + 1) c_{k}$ obtained here for $k \ge 2$ is far from the truth, which is $1$ by Remark~\ref{rem-kurlberg-sharpness}; we have not tried to improve it.
\end{remark}

 \part{Interlude: the series of Hardy and Littlewood}
 \label{part-interlude-the-series-of-hardy-and-littlewood}

\section{The series of Hardy and Littlewood}
\label{sec-the-series-of-hardy-and-littlewood}

This section is an interlude between the proofs that the singular series is $1$ on average and the more precise result of Montgomery and Soundararajan. It explains the name: Hardy and Littlewood found the singular series as a multiple series over moduli, from a heuristic application of the circle method~\cite[\S 5.62, (5.625)]{HL1923}, and showed that it equals the Euler product~\cite[\S\S 5.63--5.66]{HL1923}. The series is also the starting point of the next sections, as it is for Montgomery and Soundararajan~\cite[(2), Lemma~3]{MS2004}.

In this section we define the series, prove that it converges absolutely and equals $\mathfrak{S}(\mathcal{H})$, and bound the error made by truncating it, keeping the dependence on $k$ explicit. We follow the proof of~\cite[Lemma~3]{MS2004}, which follows that of Hardy and Littlewood. Throughout the section $k \ge 1$, $(h_{1}, \ldots, h_{k})$ is a tuple of distinct integers, and $\mathcal{H} = \{h_{1}, \ldots, h_{k}\}$.

\subsection{The series}
\label{subsec-the-series}

For positive integers $q_{1}, \ldots, q_{k}$ let
\begin{equation}
\label{eq-def-hardy-littlewood-coefficient}
A(q_{1}, \ldots, q_{k}) := \sum_{\substack{a_{1} \bmod q_{1}, \, \ldots, \, a_{k} \bmod q_{k} \\ (a_{i}, q_{i}) = 1 \\ a_{1}/q_{1} + \cdots + a_{k}/q_{k} \, \in \, \mathbb{Z}}} e\left(\frac{a_{1} h_{1}}{q_{1}} + \cdots + \frac{a_{k} h_{k}}{q_{k}}\right),
\end{equation}
where each $a_{i}$ runs over a reduced residue system modulo $q_{i}$ (for $q_{i} = 1$ this is the single residue $0$). The summand and the condition depend only on the residues $a_{i} \bmod q_{i}$, so $A(q_{1}, \ldots, q_{k})$ is well defined. It depends also on the tuple $(h_{1}, \ldots, h_{k})$, which we suppress from the notation. We put
\begin{equation*}
T(q_{1}, \ldots, q_{k}) := \frac{\mu(q_{1}) \cdots \mu(q_{k})}{\phi(q_{1}) \cdots \phi(q_{k})} \, A(q_{1}, \ldots, q_{k}),
\end{equation*}
which vanishes unless every $q_{i}$ is squarefree; it is not the sum $T_{k}(H)$ of Section~\ref{sec-basic-properties-of-the-singular-series}. Recall that $\mathfrak{S}_{\le y}(\mathcal{H})$ is the partial product of $\mathfrak{S}(\mathcal{H})$ over $p \le y$ (Section~\ref{sec-basic-properties-of-the-singular-series}).

\begin{theorem}
\label{thm-hardy-littlewood-series}
(a) The series
\begin{equation*}
\sum_{q_{1}, \ldots, q_{k} \, \ge \, 1} |T(q_{1}, \ldots, q_{k})|
\end{equation*}
converges.

(b) For every real $y$,
\begin{equation*}
\sum_{q_{1}, \ldots, q_{k} \, \mid \, P(y)} T(q_{1}, \ldots, q_{k}) = \mathfrak{S}_{\le y}(\mathcal{H}).
\end{equation*}

(c) We have
\begin{equation}
\label{eq-hardy-littlewood-series}
\mathfrak{S}(\mathcal{H}) = \sum_{q_{1}, \ldots, q_{k} \, \ge \, 1} T(q_{1}, \ldots, q_{k}).
\end{equation}
\end{theorem}

By (a), the series \eqref{eq-hardy-littlewood-series} may be summed in any order. Before the proof we relate it to forms found elsewhere. For a positive integer $q$ and an integer $n$, let
\begin{equation*}
c_{q}(n) := \sum_{\substack{a \bmod q \\ (a, q) = 1}} e\left(\frac{a n}{q}\right)
\end{equation*}
be Ramanujan's sum, which has nothing to do with the constants $c_{k}$ of Section~\ref{sec-gallagher-proof}. For a prime $p$,
\begin{equation*}
c_{p}(n) = \begin{cases} p - 1 & \text{if $p \mid n$,} \\[1ex] -1 & \text{otherwise.} \end{cases}
\end{equation*}

\begin{remark}
\label{rem-hardy-littlewood-series-other-forms}
(i) If $k = 2$, the condition $a_{1}/q_{1} + a_{2}/q_{2} \in \mathbb{Z}$ with $(a_{i}, q_{i}) = 1$ forces $q_{1} = q_{2}$ and $a_{2} \equiv -a_{1} \bmod q_{1}$, so $A(q_{1}, q_{2}) = 0$ unless $q_{1} = q_{2} = q$, and then
\begin{equation*}
A(q, q) = c_{q}(h_{1} - h_{2}).
\end{equation*}
Thus
\begin{equation*}
\mathfrak{S}(\{h_{1}, h_{2}\}) = \sum_{q \, \ge \, 1} \frac{\mu(q)^{2}}{\phi(q)^{2}} \, c_{q}(h_{1} - h_{2}),
\end{equation*}
the form used by Bombieri and Davenport~\cite[(34)]{BD1966}.

(ii) Hardy and Littlewood take the shifts to be $0, a_{1}, \ldots, a_{m}$ and sum only over the moduli of the nonzero shifts~\cite[(5.625)]{HL1923}; their $a_{j}$ are shifts, not the residues $a_{i}$ of~\eqref{eq-def-hardy-littlewood-coefficient}. This is \eqref{eq-hardy-littlewood-series} with $k = m + 1$ and $h_{1} = 0$, after the sum over $q_{1}$ and $a_{1}$ is carried out: the shift $h_{1} = 0$ contributes $e(0) = 1$, and the condition in \eqref{eq-def-hardy-littlewood-coefficient} determines $a_{1}/q_{1}$ modulo $1$ as
\begin{equation*}
-\left(\frac{a_{2}}{q_{2}} + \cdots + \frac{a_{k}}{q_{k}}\right),
\end{equation*}
so that $q_{1}$ is the denominator of this fraction in lowest terms, and the factor $\mu(q_{1})/\phi(q_{1})$ is their $\chi(Q)$.

(iii) Grouping the terms of \eqref{eq-hardy-littlewood-series} by the least common multiple $q = [q_{1}, \ldots, q_{k}]$ gives the expansion of Gallagher's proof: by Lemma~\ref{lem-hardy-littlewood-local-factor}(a) below and Lemma~\ref{lem-hardy-littlewood-multiplicative}, the sum of $T(q_{1}, \ldots, q_{k})$ over the tuples with $[q_{1}, \ldots, q_{k}] = q$ is $\alpha_{q}(h_{1}, \ldots, h_{k})$ for squarefree $q$ (Section~\ref{sec-gallagher-proof}). The series \eqref{eq-hardy-littlewood-series} refines Gallagher's.
\end{remark}

\subsection{Multiplicativity}
\label{subsec-multiplicativity}

The coefficients $A$ and $T$ factor over coprime moduli, so that a sum of $T$ over the tuples of divisors of a squarefree number is a product of local factors, one for each prime.

\begin{lemma}
\label{lem-hardy-littlewood-multiplicative}
Let $q_{i} = q_{i}' q_{i}''$ for $1 \le i \le k$, where $q_{1}' \cdots q_{k}'$ and $q_{1}'' \cdots q_{k}''$ are coprime. Then
\begin{equation*}
A(q_{1}, \ldots, q_{k}) = A(q_{1}', \ldots, q_{k}') \, A(q_{1}'', \ldots, q_{k}''),
\end{equation*}
and the same holds for $T$.
\end{lemma}

\begin{proof}
Since $(q_{i}', q_{i}'') = 1$, the Chinese remainder theorem gives a bijection from pairs of reduced residues $a_{i}' \bmod q_{i}'$ and $a_{i}'' \bmod q_{i}''$ to reduced residues $a_{i} \bmod q_{i}$, with
\begin{equation*}
\frac{a_{i}}{q_{i}} \equiv \frac{a_{i}'}{q_{i}'} + \frac{a_{i}''}{q_{i}''} \bmod 1.
\end{equation*}
Under it the summand of \eqref{eq-def-hardy-littlewood-coefficient} factors as
\begin{equation*}
e\left(\sum_{i} \frac{a_{i}' h_{i}}{q_{i}'}\right) e\left(\sum_{i} \frac{a_{i}'' h_{i}}{q_{i}''}\right).
\end{equation*}
It remains to see that the condition factors. Write
\begin{equation*}
\begin{aligned}
\sum_{i} \frac{a_{i}'}{q_{i}'} &= \frac{u}{Q'}, \\
\sum_{i} \frac{a_{i}''}{q_{i}''} &= \frac{v}{Q''},
\end{aligned}
\end{equation*}
where $Q'$ and $Q''$ are the least common multiples of the $q_{i}'$ and of the $q_{i}''$; these are coprime. Then
\begin{equation*}
\frac{u}{Q'} + \frac{v}{Q''} = \frac{u Q'' + v Q'}{Q' Q''}
\end{equation*}
is an integer if and only if $Q' \mid u Q''$ and $Q'' \mid v Q'$, that is, if and only if $u/Q'$ and $v/Q''$ are both integers. This proves the identity for $A$, and the one for $T$ follows, since $\mu$ and $\phi$ are multiplicative.
\end{proof}

For squarefree $Q$, a tuple $(q_{1}, \ldots, q_{k})$ of divisors of $Q$ corresponds to the family of tuples $((q_{1}, p), \ldots, (q_{k}, p))$ indexed by the primes $p \mid Q$, and every family of tuples of divisors of the primes $p \mid Q$ arises once. By Lemma~\ref{lem-hardy-littlewood-multiplicative}, $T(q_{1}, \ldots, q_{k})$ is the product of the values of $T$ at these tuples, so expanding a product gives
\begin{equation}
\label{eq-hardy-littlewood-sum-as-product}
\sum_{q_{1}, \ldots, q_{k} \, \mid \, Q} T(q_{1}, \ldots, q_{k}) = \prod_{p \, \mid \, Q} \sum_{q_{1}, \ldots, q_{k} \, \mid \, p} T(q_{1}, \ldots, q_{k}),
\end{equation}
and likewise with $|T|$ in place of $T$ on both sides.

\subsection{The local factors}
\label{subsec-the-local-factors}

At a single prime the coefficients can be computed. For a prime $p$ and a set of indices $\mathcal{I} \subseteq \{1, \ldots, k\}$, we write $A_{p}(\mathcal{I})$ for $A(q_{1}, \ldots, q_{k})$ with $q_{i} = p$ for $i \in \mathcal{I}$ and $q_{i} = 1$ otherwise.

\begin{lemma}
\label{lem-hardy-littlewood-local-factor}
Let $p$ be a prime.

(a) We have
\begin{equation*}
\sum_{q_{1}, \ldots, q_{k} \, \mid \, p} T(q_{1}, \ldots, q_{k}) = \left(1 - \frac{\nu_{p}(\mathcal{H})}{p}\right) \left(1 - \frac{1}{p}\right)^{-k}.
\end{equation*}

(b) Let $\mathcal{I} \subseteq \{1, \ldots, k\}$ and $j = \#\mathcal{I}$. Then
\begin{equation*}
\begin{aligned}
A_{p}(\emptyset) &= 1, \\
A_{p}(\mathcal{I}) &= 0 && \text{if } j = 1, \\
|A_{p}(\mathcal{I})| &\le (p - 1)^{j - 1} && \text{if } j \ge 1.
\end{aligned}
\end{equation*}
If the $h_{i}$ with $i \in \mathcal{I}$ are distinct modulo $p$, then
\begin{equation*}
A_{p}(\mathcal{I}) = (-1)^{j - 1} (j - 1).
\end{equation*}
\end{lemma}

\begin{proof}
If every $q_{i}$ divides $p$, then
\begin{equation*}
\sum_{i} \frac{a_{i}}{q_{i}} = \frac{b}{p}
\end{equation*}
for an integer $b$, and $b/p \in \mathbb{Z}$ if and only if $p \mid b$. Detecting this by
\begin{equation*}
\frac{1}{p} \sum_{r \bmod p} e\left(-\frac{r b}{p}\right)
\end{equation*}
separates the variables:
\begin{equation}
\label{eq-hardy-littlewood-local-orthogonality}
A(q_{1}, \ldots, q_{k}) = \frac{1}{p} \sum_{r \bmod p} \prod_{i \, = \, 1}^{k} \sum_{\substack{a_{i} \bmod q_{i} \\ (a_{i}, q_{i}) = 1}} e\left(\frac{a_{i} (h_{i} - r)}{q_{i}}\right).
\end{equation}
The inner sum is $1$ if $q_{i} = 1$ and $c_{p}(h_{i} - r)$ if $q_{i} = p$.

(a) Multiply \eqref{eq-hardy-littlewood-local-orthogonality} by
\begin{equation*}
\prod_{i} \frac{\mu(q_{i})}{\phi(q_{i})}
\end{equation*}
and sum over $q_{1}, \ldots, q_{k} \mid p$. For each $r$ the sum over the $q_{i}$ factors, and the left-hand side of (a) is
\begin{equation*}
\frac{1}{p} \sum_{r \bmod p} \prod_{i \, = \, 1}^{k} \left(1 - \frac{c_{p}(h_{i} - r)}{p - 1}\right).
\end{equation*}
The $i$th factor is $0$ if $r \equiv h_{i} \bmod p$ and $p/(p - 1)$ otherwise. The residues $r$ congruent to no $h_{i}$ number $p - \nu_{p}(\mathcal{H})$, and for each of them the product is $(p/(p - 1))^{k}$. This gives (a).

(b) The first two statements are clear, since $a/p \notin \mathbb{Z}$ when $p \nmid a$. If $j \ge 1$, the condition in \eqref{eq-def-hardy-littlewood-coefficient} determines $a_{i} \bmod p$ for one $i \in \mathcal{I}$ from the others, so at most $(p - 1)^{j - 1}$ terms occur, each of modulus $1$. Now suppose that the $h_{i}$ with $i \in \mathcal{I}$ are distinct modulo $p$. By \eqref{eq-hardy-littlewood-local-orthogonality},
\begin{equation*}
A_{p}(\mathcal{I}) = \frac{1}{p} \sum_{r \bmod p} \prod_{i \, \in \, \mathcal{I}} c_{p}(h_{i} - r).
\end{equation*}
For the $j$ residues $r$ congruent to some $h_{i}$ with $i \in \mathcal{I}$, exactly one factor is $p - 1$ and the other $j - 1$ are $-1$; for the remaining $p - j$ residues all $j$ factors are $-1$. Hence
\begin{equation*}
A_{p}(\mathcal{I}) = \frac{(-1)^{j - 1} j (p - 1) + (-1)^{j} (p - j)}{p} = (-1)^{j - 1} (j - 1). \qedhere
\end{equation*}
\end{proof}

For a prime $p$ let
\begin{equation*}
U_{p} := \sum_{q_{1}, \ldots, q_{k} \, \mid \, p} |T(q_{1}, \ldots, q_{k})| = \sum_{\mathcal{I} \, \subseteq \, \{1, \ldots, k\}} \frac{|A_{p}(\mathcal{I})|}{(p - 1)^{\#\mathcal{I}}}.
\end{equation*}

\begin{lemma}
\label{lem-hardy-littlewood-local-absolute}
For every prime $p$,
\begin{equation*}
U_{p} \le 1 + \frac{2^{k} - k - 1}{p - 1}.
\end{equation*}
If $p > k$ and $p \nmid \Delta(\mathcal{H})$, then
\begin{equation*}
U_{p} \le 1 + \frac{k^{2}}{(p - 1)^{2}}.
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem-hardy-littlewood-local-factor}(b), the term for $\mathcal{I} = \emptyset$ is $1$, the $k$ terms with $\#\mathcal{I} = 1$ vanish, and each of the other $2^{k} - k - 1$ terms is at most $1/(p - 1)$. If $p \nmid \Delta(\mathcal{H})$, the $h_{i}$ are distinct modulo $p$ by \eqref{eq-distinct-mod-p-condition}, so the terms with $\#\mathcal{I} = j \ge 1$ equal $(j - 1)/(p - 1)^{j}$. Put $x = k/(p - 1)$, so that $x \le 1$. Since
\begin{equation*}
\binom{k}{j} \le \frac{k^{j}}{j!},
\end{equation*}
we have
\begin{equation*}
U_{p} = 1 + \sum_{j \, = \, 2}^{k} \binom{k}{j} \frac{j - 1}{(p - 1)^{j}} \le 1 + \sum_{j \, \ge \, 2} \frac{j - 1}{j!} x^{j} \le 1 + x^{2} \sum_{j \, \ge \, 2} \frac{j - 1}{j!} = 1 + x^{2},
\end{equation*}
since
\begin{equation*}
\sum_{j \, \ge \, 2} \frac{j - 1}{j!} = \sum_{j \, \ge \, 2} \left(\frac{1}{(j - 1)!} - \frac{1}{j!}\right) = 1. \qedhere
\end{equation*}
\end{proof}

\subsection{Absolute convergence, and the product}
\label{subsec-absolute-convergence-and-the-product}

We can now prove Theorem~\ref{thm-hardy-littlewood-series}, from~\eqref{eq-hardy-littlewood-sum-as-product} and the local factors of Subsection~\ref{subsec-the-local-factors}.

\begin{proof}[Proof of Theorem~\ref{thm-hardy-littlewood-series}]
(b) Apply \eqref{eq-hardy-littlewood-sum-as-product} with $Q = P(y)$, and evaluate each factor by Lemma~\ref{lem-hardy-littlewood-local-factor}(a).

(a) The terms with some $q_{i}$ not squarefree vanish, and every tuple of squarefree integers divides $P(y)$ for all large $y$. The partial sums of $|T|$ over the tuples dividing $P(y)$ are therefore nondecreasing in $y$ with limit the whole series, and by \eqref{eq-hardy-littlewood-sum-as-product} with $|T|$ they equal
\begin{equation*}
\prod_{p \, \le \, y} U_{p}.
\end{equation*}
By Lemma~\ref{lem-hardy-littlewood-local-absolute}, with the primes $p \le k$ and the prime factors of $\Delta(\mathcal{H})$ set apart,
\begin{equation*}
\sum_{q_{1}, \ldots, q_{k} \, \ge \, 1} |T(q_{1}, \ldots, q_{k})| \le \prod_{\substack{p \, \le \, k \text{ or } p \, \mid \, \Delta(\mathcal{H})}} \left(1 + \frac{2^{k} - k - 1}{p - 1}\right) \prod_{p \, > \, k} \left(1 + \frac{k^{2}}{(p - 1)^{2}}\right),
\end{equation*}
which is finite: the first product has finitely many factors, and since
\begin{equation*}
\sum_{n \, \ge \, k} n^{-2} \le \frac{2}{k},
\end{equation*}
the second is at most $e^{2k}$.

(c) By (a), the sum of the series is the limit as $y \to \infty$ of its partial sums over the tuples dividing $P(y)$: the difference is at most the sum of $|T|$ over the tuples not dividing $P(y)$, which tends to $0$. By (b) these partial sums are $\mathfrak{S}_{\le y}(\mathcal{H})$, whose limit is $\mathfrak{S}(\mathcal{H})$ by definition.
\end{proof}

The proof of (a) shows again that the product $\mathfrak{S}(\mathcal{H})$ converges (Proposition~\ref{prop-singular-series-converges}), since for $y < y'$ the difference
\begin{equation*}
|\mathfrak{S}_{\le y}(\mathcal{H}) - \mathfrak{S}_{\le y'}(\mathcal{H})|
\end{equation*}
is at most the sum of $|T|$ over the tuples dividing $P(y')$ but not $P(y)$.

\subsection{Truncation}
\label{subsec-truncation}

By Theorem~\ref{thm-hardy-littlewood-series}(b), truncating the series to the moduli composed of primes $p \le y$ is the same as truncating the product at $y$. For shifts in $[H]$ and $y \ge H$ the error is $O_{k}((\log H)^{k - 1}/y)$, and the following lemma makes the dependence on $k$ explicit.

\begin{lemma}
\label{lem-hardy-littlewood-truncation}
Let $H \ge 3$, let $\mathcal{H} \subseteq [H]$ have $k \ge 1$ elements, and let $y \ge H$. Then
\begin{equation*}
0 \le \sum_{q_{1}, \ldots, q_{k} \, \mid \, P(y)} T(q_{1}, \ldots, q_{k}) - \mathfrak{S}(\mathcal{H}) \le \frac{2k^{2}}{y} \left(k^{2} \log H\right)^{k - 1}.
\end{equation*}
\end{lemma}

\begin{proof}
By Theorem~\ref{thm-hardy-littlewood-series}(b), the difference is
\begin{equation*}
\mathfrak{S}_{\le y}(\mathcal{H}) \left(1 - \mathfrak{S}_{> y}(\mathcal{H})\right).
\end{equation*}
The differences of elements of $\mathcal{H}$ are less than $H \le y$ in absolute value, so every prime factor of $\Delta(\mathcal{H})$ is less than $y$. It follows that
\begin{equation*}
0 \le 1 - \mathfrak{S}_{> y}(\mathcal{H}) \le \frac{2k^{2}}{y}.
\end{equation*}
Indeed, if $y \ge 2k$ this is \eqref{eq-tail-beyond-vandermonde-primes}. If $y < 2k$, then $2k^{2}/y > k \ge 1$, while $0 \le \mathfrak{S}_{> y}(\mathcal{H}) \le 1$: no prime $p > y$ divides $\Delta(\mathcal{H})$, so each local factor of $\mathfrak{S}_{> y}(\mathcal{H})$ is nonnegative and at most $1$, as in the proof of Proposition~\ref{prop-singular-series-extremes}(a). That proof also gives
\begin{equation*}
\mathfrak{S}_{\le y}(\mathcal{H}) \le \left(\frac{n}{\phi(n)}\right)^{k - 1}
\end{equation*}
with $n = \Delta(\mathcal{H})$, and $n/\phi(n) \le \omega(n) + 1$ by Lemma~\ref{lem-totient-ratio-bounds}(a). Since
\begin{equation*}
2^{\omega(n)} \le n \le H^{k(k - 1)/2},
\end{equation*}
we have
\begin{equation*}
\omega(n) + 1 \le 1 + \frac{k(k - 1) \log H}{2 \log 2} \le k^{2} \log H,
\end{equation*}
the last step because $\log H \ge 1$ and $1/(2 \log 2) < 3/4$.
\end{proof}

This is a form of~\cite[(44)]{MS2004}, where the error is $O_{k}((\log y)^{k - 2}/y)$; our bound is larger by a factor of order $\log H$ when $y$ is a power of $H$, but it is one-sided and its dependence on $k$ is explicit. A sharper bound for $n/\phi(n)$ would improve the factor $(k^{2} \log H)^{k - 1}$, but this factor is harmless in what follows, where $y$ is a large power of $H$.

\section{Reduction to centered sums}
\label{sec-reduction-to-centered-sums}

Every estimate of $S_{k}(H)$ and $S_{0, k}(H)$ in Part~\ref{part-higher-order-estimates-from-the-series}, apart from those for pairs (Section~\ref{sec-sums-over-pairs}), starts from two exact identities. For all integers $k \ge 0$ and $H \ge 1$,
\begin{equation*}
\begin{aligned}
S_{k}(H) &= \sum_{r \, = \, 0}^{k} \binom{H - r}{k - r} R_{r}(H), \\
S_{0, k}(H) &= S_{k}(H) + \sum_{r \, = \, 1}^{k} \binom{H - r}{k - r} R_{0, r}(H)
\end{aligned}
\end{equation*}
(Lemmas~\ref{lem-sum-in-terms-of-centred-sums} and~\ref{lem-anchored-sum-in-terms-of-centred-sums}). Here $R_{r}(H)$ and $R_{0, r}(H)$ are the sums of $\mathfrak{S}_{0}(\mathcal{R})$ and of $\mathfrak{S}_{0}(\{0\} \cup \mathcal{R})$ over the $r$-element subsets $\mathcal{R}$ of $[H]$, where the centered singular series $\mathfrak{S}_{0}$ is defined below by inclusion and exclusion so that $\mathfrak{S}(\mathcal{H})$ is the sum of $\mathfrak{S}_{0}$ over the subsets of $\mathcal{H}$; the centered series vanishes on sets of one element. In this way the estimation of $S_{k}(H)$ and $S_{0, k}(H)$ becomes the estimation of finitely many sums $R_{r}(H)$ and $R_{0, r}(H)$, one $r$ at a time, and the binomial coefficients carry the dependence on $k$ exactly. The last subsection says which sums give which terms, and so serves as a map of Part~\ref{part-higher-order-estimates-from-the-series}.

\subsection{The centered singular series}
\label{subsec-the-centered-singular-series}

Montgomery and Soundararajan subtract from $\mathfrak{S}$ the contributions of its proper subsets. For a finite set $\mathcal{H}$ of integers we put
\begin{equation}
\label{eq-def-centred-singular-series}
\mathfrak{S}_{0}(\mathcal{H}) := \sum_{\mathcal{J} \, \subseteq \, \mathcal{H}} (-1)^{\#\mathcal{H} - \#\mathcal{J}} \mathfrak{S}(\mathcal{J}),
\end{equation}
where $\mathfrak{S}(\emptyset) = 1$ (Section~\ref{sec-basic-properties-of-the-singular-series}). The subscript $0$ here means centered; in $S_{0, k}(H)$ it marks the anchored sum, over sets that contain $0$. Thus
\begin{equation*}
\begin{aligned}
\mathfrak{S}_{0}(\emptyset) &= 1, \\
\mathfrak{S}_{0}(\{h\}) &= \mathfrak{S}(\{h\}) - 1 = 0,
\end{aligned}
\end{equation*}
and, for $h \ne h'$,
\begin{equation*}
\mathfrak{S}_{0}(\{h, h'\}) = \mathfrak{S}(\{h, h'\}) - 1.
\end{equation*}
The definition inverts as follows.

\begin{lemma}
\label{lem-singular-series-as-sum-of-centred}
For every finite set $\mathcal{H}$ of integers,
\begin{equation*}
\mathfrak{S}(\mathcal{H}) = \sum_{\mathcal{J} \, \subseteq \, \mathcal{H}} \mathfrak{S}_{0}(\mathcal{J}).
\end{equation*}
\end{lemma}

\begin{proof}
By \eqref{eq-def-centred-singular-series}, the right-hand side is
\begin{equation*}
\sum_{\mathcal{I} \, \subseteq \, \mathcal{H}} \mathfrak{S}(\mathcal{I}) \sum_{\mathcal{I} \, \subseteq \, \mathcal{J} \, \subseteq \, \mathcal{H}} (-1)^{\#\mathcal{J} - \#\mathcal{I}}.
\end{equation*}
The inner sum is $(1 - 1)^{\#\mathcal{H} - \#\mathcal{I}}$, which is $0$ unless $\mathcal{I} = \mathcal{H}$, when it is $1$.
\end{proof}

The centered series is that of Montgomery and Soundararajan~\cite{MS2004}, and Lemma~\ref{lem-singular-series-as-sum-of-centred} is their~(6); see also~\cite[(35)]{MON2010} and~\cite[Exercise~8]{SOU2007}.

The centered series has a probabilistic meaning. Montgomery and Soundararajan write the prime $k$-tuples conjecture in terms of $\Lambda_{0}(n) = \Lambda(n) - 1$, the von Mangoldt function less its mean: in that form it predicts that the average of
\begin{equation*}
\Lambda_{0}(n + h_{1}) \cdots \Lambda_{0}(n + h_{k})
\end{equation*}
over the positive integers $n \le x$ tends to $\mathfrak{S}_{0}(\{h_{1}, \ldots, h_{k}\})$ as $x \to \infty$, for distinct nonnegative integers $h_{1}, \ldots, h_{k}$~\cite[(4)]{MS2004}. This is conjectural, and we do not use it.

For integers $r \ge 0$ and $H \ge 1$ we put
\begin{equation*}
R_{r}(H) := \sum_{\substack{\mathcal{R} \, \subseteq \, [H] \\ \#\mathcal{R} \, = \, r}} \mathfrak{S}_{0}(\mathcal{R}).
\end{equation*}
Thus
\begin{equation*}
\begin{aligned}
R_{0}(H) &= 1, \\
R_{1}(H) &= 0, \\
R_{2}(H) &= S_{2}(H) - \binom{H}{2}.
\end{aligned}
\end{equation*}
These $R_{r}(H)$ are unrelated to the products $R_{\le y}(h)$ and $R_{> y}(h)$ of Section~\ref{sec-pintz-proof}. Our $R_{r}(H)$ is the sum over sets, and the quantity $R_{r}(h)$ of~\cite[(8)]{MS2004} and~\cite[(37)]{MON2010}, a sum over ordered tuples of distinct elements of $[h]$ (their $h$ is our $H$), is $r!$ times our $R_{r}(H)$.

\begin{lemma}
\label{lem-sum-in-terms-of-centred-sums}
For all integers $k \ge 0$ and $H \ge 1$,
\begin{equation*}
S_{k}(H) = \sum_{r \, = \, 0}^{k} \binom{H - r}{k - r} R_{r}(H).
\end{equation*}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem-singular-series-as-sum-of-centred} to each $\mathcal{H}$ in the sum $S_{k}(H)$ and interchange the sums. A set $\mathcal{R} \subseteq [H]$ of $r \le k$ elements lies in $\binom{H - r}{k - r}$ of the $k$-element subsets of $[H]$.
\end{proof}

Montgomery~\cite[the display before~(37)]{MON2010} gives this reduction, with the same proof.

\subsection{Anchored centered sums}
\label{subsec-anchored-centered-sums}

For integers $r \ge 0$ and $H \ge 1$ we put
\begin{equation*}
R_{0, r}(H) := \sum_{\substack{\mathcal{R} \, \subseteq \, [H] \\ \#\mathcal{R} \, = \, r}} \mathfrak{S}_{0}(\{0\} \cup \mathcal{R}).
\end{equation*}
Thus $R_{0, 0}(H) = \mathfrak{S}_{0}(\{0\}) = 0$, and, since $\mathfrak{S}_{0}(\{0, m\}) = \mathfrak{S}(\{0, m\}) - 1$ for $m \ne 0$,
\begin{equation*}
R_{0, 1}(H) = \sum_{m \, \le \, H} \left(\mathfrak{S}(\{0, m\}) - 1\right) = S_{0, 1}(H) - H.
\end{equation*}

\begin{lemma}
\label{lem-anchored-sum-in-terms-of-centred-sums}
For all integers $k \ge 0$ and $H \ge 1$,
\begin{equation*}
S_{0, k}(H) = S_{k}(H) + \sum_{r \, = \, 1}^{k} \binom{H - r}{k - r} R_{0, r}(H).
\end{equation*}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem-singular-series-as-sum-of-centred} to each set $\{0\} \cup \mathcal{H}$ in the sum $S_{0, k}(H)$. A subset of $\{0\} \cup \mathcal{H}$ is either a subset $\mathcal{R}$ of $\mathcal{H}$ or a set $\{0\} \cup \mathcal{R}$ with $\mathcal{R} \subseteq \mathcal{H}$. Summed over $\mathcal{H}$, the first kind gives $S_{k}(H)$, as in the proof of Lemma~\ref{lem-sum-in-terms-of-centred-sums}, and the second gives the sum over $r$, since a set $\mathcal{R} \subseteq [H]$ of $r \le k$ elements lies in $\binom{H - r}{k - r}$ of the $k$-element subsets of $[H]$; the term $r = 0$ vanishes.
\end{proof}

\begin{lemma}
\label{lem-anchored-centred-sums-as-increments}
For all integers $r \ge 0$ and $H \ge 1$,
\begin{equation*}
R_{r + 1}(H + 1) = R_{r + 1}(H) + R_{0, r}(H).
\end{equation*}
\end{lemma}

\begin{proof}
The centered singular series is translation invariant, since by~\eqref{eq-def-centred-singular-series} it is a combination of values of $\mathfrak{S}$ at subsets, each translation invariant by~\eqref{eq-singular-series-translation-reflection-invariance}. An $(r + 1)$-element subset of $[H + 1]$ either does not contain $1$, and is then $1 + \mathcal{R}$ with $\mathcal{R} \subseteq [H]$ of $r + 1$ elements, or contains $1$, and is then $1 + (\{0\} \cup \mathcal{R})$ with $\mathcal{R} \subseteq [H]$ of $r$ elements. The two kinds give $R_{r + 1}(H)$ and $R_{0, r}(H)$.
\end{proof}

Averaging Lemma~\ref{lem-anchored-centred-sums-as-increments} over $H$ turns a bound for $R_{r + 1}$ into a bound for $R_{0, r}$, provided $R_{0, r}$ does not change too fast. Its increments, which are not the sums $D_{k}(H)$ of Section~\ref{sec-basic-properties-of-the-singular-series}, are
\begin{equation*}
D_{r}(n) := R_{0, r}(n) - R_{0, r}(n - 1) = \sum_{\substack{\mathcal{G} \, \subseteq \, [n - 1] \\ \#\mathcal{G} \, = \, r - 1}} \mathfrak{S}_{0}(\{0, n\} \cup \mathcal{G}) \qquad (r \ge 1, \ n \ge 2),
\end{equation*}
since the $r$-element subsets of $[n]$ that are not subsets of $[n - 1]$ are the sets $\{n\} \cup \mathcal{G}$.

\begin{lemma}
\label{lem-anchored-averaging}
For all integers $r \ge 1$, $H \ge 1$, and $Y \ge 1$,
\begin{equation*}
|R_{0, r}(H)| \le \frac{|R_{r + 1}(H + Y) - R_{r + 1}(H)|}{Y} + \frac{Y - 1}{2} \max_{H \, < \, n \, \le \, H + Y} |D_{r}(n)|.
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem-anchored-centred-sums-as-increments},
\begin{equation*}
\sum_{0 \, \le \, j \, < \, Y} R_{0, r}(H + j) = R_{r + 1}(H + Y) - R_{r + 1}(H),
\end{equation*}
and $R_{0, r}(H + j)$ differs from $R_{0, r}(H)$ by the sum of $D_{r}(n)$ over $H < n \le H + j$, which has $j$ terms. Hence
\begin{equation*}
Y R_{0, r}(H) = R_{r + 1}(H + Y) - R_{r + 1}(H) - \sum_{0 \, \le \, j \, < \, Y} \ \sum_{H \, < \, n \, \le \, H + j} D_{r}(n),
\end{equation*}
and the double sum has $Y(Y - 1)/2$ terms.
\end{proof}

\subsection{The order of each term}
\label{subsec-the-order-of-each-term}

The term $r$ of the first identity is $R_{r}(H)$ times the binomial coefficient, which for $H \ge k$ satisfies
\begin{equation*}
\binom{H - r}{k - r} \asymp_{k} H^{k - r} \qquad (H \ge k).
\end{equation*}
The term $r = 0$ is the main term $\binom{H}{k}$, and the term $r = 1$ vanishes. For $r \ge 2$ and $H$ large in terms of $r$, the size of $R_{r}(H)$ is known, or expected, to be
\begin{equation*}
|R_{r}(H)| \asymp_{r} H^{\lfloor r/2 \rfloor} (\log H)^{\lceil r/2 \rceil}.
\end{equation*}
For even $r$ this is a theorem of Montgomery and Soundararajan~\cite[Theorem~2]{MS2004}, an asymptotic formula with a constant multiple of $L(H)^{r/2}$ as its main term. For $r = 3$ it is a theorem of de la Bret\`eche~\cite[Th\'eor\`eme~1.1]{DEL2026}, also an asymptotic formula. For odd $r \ge 5$ it is a conjecture~\cite[(1.2) and Conjecture~1.2]{DEL2026}. So the terms $r = 2j - 1$ and $r = 2j$ with $2 \le r \le k$ are of order $H^{k - j} (\log H)^{j}$, and they make up the term of that order in $S_{k}(H)$, once the terms of the earlier orders, those with smaller $r$, are kept exact. Table~\ref{tab-order-of-each-term} lists the first four orders for $S_{k}(H)$ and the first three for $S_{0, k}(H)$, the sums that give them, whether the term of that order is exact, proved, conjectural, or open, and where it is treated.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllll@{}}
\toprule
Order & Size & Sums & Status & Where \\
\midrule
First & $H^{k}$ & $R_{0}$ & exact & Part~\ref{part-first-order-estimates-from-the-product} \\
Second & $H^{k - 1} \log H$ & $R_{2}$ & proved & Sections~\ref{sec-sums-over-pairs} and~\ref{sec-the-theorem-of-montgomery-and-soundararajan} \\
Third & $H^{k - 2} (\log H)^{2}$ & $R_{3}$, $R_{4}$ & proved & Section~\ref{sec-beyond-montgomery-and-soundararajan} \\
Fourth & $H^{k - 3} (\log H)^{3}$ & $R_{5}$, $R_{6}$ & conjectural & --- \\
\midrule
First & $H^{k}$ & $R_{0}$ & exact & Part~\ref{part-first-order-estimates-from-the-product} \\
Second & $H^{k - 1} \log H$ & $R_{2}$, $R_{0, 1}$ & proved & Sections~\ref{sec-sums-over-pairs} and~\ref{sec-beyond-montgomery-and-soundararajan} \\
Third & $H^{k - 2} (\log H)^{2}$ & $R_{3}$, $R_{4}$, $R_{0, 2}$, $R_{0, 3}$ & open & --- \\
\bottomrule
\end{tabular}
\caption{The terms of $S_{k}(H)$ (above the middle rule) and of $S_{0, k}(H)$ (below it), with the centered sums that give them; a sum $R_{r}$ or $R_{0, r}$ occurs only if $r \le k$.}
\label{tab-order-of-each-term}
\end{table}

The anchored sums are increments: by Lemma~\ref{lem-anchored-centred-sums-as-increments},
\begin{equation*}
R_{0, r}(H) = R_{r + 1}(H + 1) - R_{r + 1}(H),
\end{equation*}
so one expects $R_{0, r}(H)$ to be of the size of the derivative of the main term of $R_{r + 1}(H)$. This is a heuristic: an asymptotic formula for $R_{r + 1}(H)$ does not by itself give the size of its individual increments unless its error term is smaller than they are. For $r = 2$ and $r = 3$ it holds on average: summed over $H < n \le 2H$, the sums $R_{0, r}(n)$ telescope to $R_{r + 1}(2H + 1) - R_{r + 1}(H + 1)$, and the asymptotic formulas for $R_{3}$ and $R_{4}$ of de la Bret\`eche~\cite[Th\'eor\`eme~1.1]{DEL2026} and of Montgomery and Soundararajan~\cite[Theorem~2]{MS2004}, proved in Appendices~\ref{app-the-asymptotic-formula-for-the-third-centered-sum} and~\ref{app-the-fourth-centered-sum}, give
\begin{equation*}
\frac{1}{H} \sum_{H \, < \, n \, \le \, 2H} R_{0, 2}(n) \sim \frac{3}{8} (\log H)^{2}, \qquad \frac{1}{H} \sum_{H \, < \, n \, \le \, 2H} R_{0, 3}(n) \sim \frac{3}{8} H (\log H)^{2}.
\end{equation*}
By the heuristic, the terms $r = 2$ and $r = 3$ of the second identity are of order $H^{k - 2} (\log H)^{2}$, and the terms $r \ge 4$ are smaller. To find the third-order term of $S_{0, k}(H)$ one $r$ at a time, with the terms of the earlier orders kept exact, we would need asymptotic formulas for $R_{0, 2}(H)$ and, if $k \ge 3$, for $R_{0, 3}(H)$, which we do not know.

 \part{Higher-order estimates from the series}
 \label{part-higher-order-estimates-from-the-series}

\section{Sums over pairs}
\label{sec-sums-over-pairs}

The sums $S_{2}(H)$ and $S_{0, 1}(H)$ are sums of $\mathfrak{S}$ over pairs, the simplest cases of $S_{k}(H)$ and $S_{0, k}(H)$. In both, the secondary term is smaller than the main term by a factor of order $(\log H)/H$, but the errors differ: the weights $H - m$ that $S_{2}(H)$ carries smooth the sum, while the unweighted sum $S_{0, 1}(H)$ depends on the fractional parts of the numbers $H/n$. The secondary term of $S_{2}(H)$, and of every $S_{k}(H)$ with $k \ge 2$, involves the function
\begin{equation}
\label{eq-def-secondary-term}
L(H) := H \log H - (2 - \gamma - \log(2\pi)) H \qquad (H \ge 1).
\end{equation}
Since $2 - \gamma - \log(2\pi) = -0.4150\ldots$, we have
\begin{equation*}
L(H) = H \log H + (0.4150\ldots) H > 0.
\end{equation*}

\begin{theorem}
\label{thm-pair-sums}
For every integer $H \ge 3$:

(a) we have
\begin{equation*}
S_{2}(H) = \binom{H}{2} - \frac{1}{2} L(H) + O\left(H^{1/2} \log H\right);
\end{equation*}

(b) we have
\begin{equation*}
S_{0, 1}(H) = H - \frac{1}{2} \log H + O\left((\log H)^{2/3}\right).
\end{equation*}
\end{theorem}

Part~(a) is the case $k = 2$ of the theorem of Montgomery and Soundararajan (Theorem~\ref{thm-montgomery-soundararajan}), and part~(b) the case $k = 1$ of Theorem~\ref{thm-anchored-secondary-term}; in the notation of Section~\ref{sec-reduction-to-centered-sums} they say that
\begin{equation}
\label{eq-pair-sums-as-centred-sums}
\begin{aligned}
R_{2}(H) &= -\frac{1}{2} L(H) + O\left(H^{1/2} \log H\right), \\
R_{0, 1}(H) &= -\frac{1}{2} \log H + O\left((\log H)^{2/3}\right).
\end{aligned}
\end{equation}
Since $R_{0, 1}(H) = R_{2}(H + 1) - R_{2}(H)$ and $L(H + 1) - L(H) = \log H + O(1)$, the second line says that this increment is of the size of the derivative of the main term $-L(H)/2$ of $R_{2}(H)$, as the heuristic of Section~\ref{sec-reduction-to-centered-sums} predicts. The first line does not give this, since its error term is larger than the increments of $R_{2}$; part~(b) is proved directly. Part~(a) is proved in Subsections~\ref{subsec-a-factorization}--\ref{subsec-proof-of-part-a}, part~(b) in Subsection~\ref{subsec-the-unweighted-pair-sum-and-part-b}, and Subsection~\ref{subsec-a-second-proof-of-part-a-by-contour-integration} gives a second proof of~(a) with a slightly weaker error.

For $m \ge 1$ we write $\mathfrak{S}(m) = \mathfrak{S}(\{0, m\})$. Since $\mathfrak{S}(\{h, h'\}) = \mathfrak{S}(\{0, h' - h\})$ by \eqref{eq-singular-series-translation-reflection-invariance}, and $m = h' - h$ takes each value $1 \le m < H$ exactly $H - m$ times, $S_{2}(H) = T(H)$, where
\begin{equation*}
T(H) := \sum_{m \, < \, H} (H - m) \, \mathfrak{S}(m),
\end{equation*}
and we prove the following estimate, for real $H$. This $T(H)$ is not the term $T(q_{1}, \ldots, q_{k})$ of Section~\ref{sec-the-series-of-hardy-and-littlewood}.

\begin{proposition}
\label{prop-weighted-pair-sum}
For every real $H \ge 3$,
\begin{equation*}
T(H) = \frac{H^{2}}{2} - \frac{H \log H}{2} + \frac{1 - \gamma - \log(2\pi)}{2} H + O\left(H^{1/2} \log H\right).
\end{equation*}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm-pair-sums}(a)]
For integers $H \ge 3$ we have $S_{2}(H) = T(H)$, and
\begin{equation*}
\begin{aligned}
\binom{H}{2} &= \frac{H^{2}}{2} - \frac{H}{2}, \\
-\frac{1}{2} H \log H + \frac{1}{2}(2 - \gamma - \log(2\pi)) H &= -\frac{1}{2} L(H),
\end{aligned}
\end{equation*}
so this is Proposition~\ref{prop-weighted-pair-sum}.
\end{proof}

Goldston states Proposition~\ref{prop-weighted-pair-sum} with the error $O_{\epsilon}(H^{1/2 + \epsilon})$~\cite[(33)]{GOL1990}, without proof, saying that the proof uses standard methods. The weaker form with error $O(H)$ is due to Selberg, and Goldston gives its proof~\cite[Lemma~3]{GOL1984}. Tao~\cite[p.~89]{TAO2024} gives another account of this history: the estimate $2 T(H) = H^{2} + O(H \log H)$ is in~\cite[Lemma~2]{MON1970}, and the form with the error $O(H)$ is due to Montgomery, unpublished, with a full proof by Croft~\cite{CRO1975}. Montgomery and Soundararajan sketch a proof of Goldston's form by contour integration~\cite[proof of the Theorem]{MS2002}, as do Friedlander and Goldston~\cite[Proposition~2 and the remarks after Lemma~2.1]{FG1995}, and Soundararajan leaves it as an exercise~\cite[Lecture~1, Exercise~4]{SOU2007}.

Vaughan, in a study of a variance for primes in arithmetic progressions~\cite{VAU2001}, proves the estimate with the error
\begin{equation*}
O\left(H^{1/2} \exp\left(-c (\log H)^{3/5} (\log_{2} H)^{-1/5}\right)\right)
\end{equation*}
for some $c > 0$, and, on the Riemann hypothesis, with the error $O_{\epsilon}(H^{5/12 + \epsilon})$; both results are as reported by Goldston, Ziegler Hunts, and Ngotiaoco~\cite[Lemma~5]{GZN2017} and by Goldston and Suriajaya~\cite[Section~1]{GS2021}. Goldston and Suriajaya themselves prove, unconditionally, that the error is $\Omega_{\pm}(H^{1/4})$~\cite[Theorem~1]{GS2021}, so it cannot be $o(H^{1/4})$ (see also Remark~\ref{rem-pair-sum-numerics}); we prove this in Appendix~\ref{app-the-size-of-the-error-term-for-pairs}. In a sequel~\cite{GS2021b} they replace the weight $H - m$ by $(H - m)^{j}$ with $j \ge 2$. For these smoother sums the error term is a sum over the zeros of $\zeta$, to within $O_{j, \epsilon}(H^{j - 1 + \epsilon})$~\cite[Theorem~1]{GS2021b}; it is $O_{j, \epsilon}(H^{j - 3/4 + \epsilon})$ on the Riemann hypothesis~\cite[Theorem~2]{GS2021b}, and $\Omega_{\pm}(H^{j - 3/4})$ unconditionally, for every $j \ge 1$~\cite[Theorem~4]{GS2021b}.

Goldston, Ziegler Hunts, and Ngotiaoco~\cite{GZN2017} cut the series for $\mathfrak{S}(m)$ of Remark~\ref{rem-hardy-littlewood-series-other-forms}(i) at a modulus $y$. For $1 \le y \le H$, the terms with $q > y$, summed over $m < H$ with the weight $H - m$, contribute $-(1/2) H \log(H/y) + O(H)$~\cite[Theorem~3]{GZN2017}; so, up to $O(H)$, the secondary term $-(1/2) H \log H$ of $T(H)$ comes from the terms with $q \le y$ and from those with $q > y$ in the proportion $\log y$ to $\log(H/y)$. For $1 \le y \le H^{1/2}$ they also find asymptotic formulas, with the weight $(H - m)^{2}$, for the mean square of the sum of the terms with $q > y$~\cite[Theorems~1 and~2]{GZN2017}, and on the way for the mean square of $\mathfrak{S}(m)$ itself~\cite[Theorem~4]{GZN2017}.

For analogues of both parts of Theorem~\ref{thm-pair-sums} in which $\mathfrak{S}(nm)$, for a prime power $n$ and $m$ coprime to $n$, takes the place of $\mathfrak{S}(m)$, see Fazzari and Gerspach~\cite[Section~2.4]{FG2024}.

We give two proofs. The first is elementary: it is Selberg's argument carried one step further. Selberg writes $\mathfrak{S}(m)$ as a convolution of the constant function with an arithmetic function $g$ for which $\sum_{n} |g(n)|/n$ converges. Splitting off one more factor, we write $\mathfrak{S}(m)$ as a convolution of an absolutely convergent function $k$ with
\begin{equation*}
\sigma_{-1}(n) = \sum_{d \, \mid \, n} \frac{1}{d},
\end{equation*}
whose weighted sums can be evaluated with error $O(H^{1/2})$; the constant $\log(2\pi)$ enters through Stirling's formula. In terms of Dirichlet series, the factorization is
\begin{equation*}
\sum_{m} \mathfrak{S}(m) m^{-s} = \zeta(s) \zeta(s + 1) K(s) \qquad (\operatorname{Re} s > 1),
\end{equation*}
where $s$ is a complex variable and $\operatorname{Re} s$ its real part. This is the starting point of the second proof, by contour integration. We give it in full in Subsection~\ref{subsec-a-second-proof-of-part-a-by-contour-integration}.

\subsection{A factorization}
\label{subsec-a-factorization}

By Remark~\ref{rem-singular-series-extremes}, the local factor of $\mathfrak{S}(m)$ at $p$ is
\begin{equation*}
\begin{cases} \displaystyle \frac{p}{p - 1} & \text{if $p \mid m$,} \\[2ex] \displaystyle \frac{p(p - 2)}{(p - 1)^{2}} = 1 - \frac{1}{(p - 1)^{2}} & \text{if $p \nmid m$.} \end{cases}
\end{equation*}
For a prime $p$ let
\begin{equation*}
\begin{aligned}
\kappa_{p}(0) &= 1 - \frac{1}{(p - 1)^{2}}, \\
\kappa_{p}(1) &= \frac{2}{(p - 1)^{2}}, \\
\kappa_{p}(2) &= -\frac{1}{(p - 1)^{2}},
\end{aligned}
\end{equation*}
and $\kappa_{p}(j) = 0$ for $j \ge 3$ (these numbers $\kappa_{p}(j)$ are not values of the function $\kappa(n) = n/\phi(n)$ of Section~\ref{sec-notation}), so that
\begin{equation*}
\sum_{j \, \ge \, 0} \kappa_{p}(j) x^{j} = 1 - \frac{(1 - x)^{2}}{(p - 1)^{2}}.
\end{equation*}
Note that $\kappa_{2}(0) = 0$ and $|\kappa_{p}(0)| \le 1$. For a positive integer $b$ let
\begin{equation*}
k(b) := \prod_{p \, \mid \, b} \kappa_{p}(v_{p}(b)) \prod_{p \, \nmid \, b} \kappa_{p}(0),
\end{equation*}
where $v_{p}(b)$ is the exponent of $p$ in $b$; the second product converges absolutely, since the series $\sum_{p} (p - 1)^{-2}$ converges. Thus $k(b) = 0$ unless $b$ is even and cubefree. Here $k$ is a function, not the number $k$ of shifts.

\begin{lemma}
\label{lem-pair-singular-series-convolution}
For every $m \ge 1$,
\begin{equation*}
\mathfrak{S}(m) = \sum_{b d \, = \, m} k(b) \, \sigma_{-1}(d).
\end{equation*}
\end{lemma}

\begin{proof}
Since $\sigma_{-1}$ is multiplicative, for $b \mid m$ we have
\begin{equation*}
k(b) \, \sigma_{-1}(m/b) = \prod_{p \, \mid \, m} \kappa_{p}(v_{p}(b)) \, \sigma_{-1}\left(p^{v_{p}(m) - v_{p}(b)}\right) \prod_{p \, \nmid \, m} \kappa_{p}(0).
\end{equation*}
Summing over the divisors $b$ of $m$, that is, over the choices of $0 \le v_{p}(b) \le v_{p}(m)$ for $p \mid m$, gives
\begin{equation*}
\prod_{p \, \mid \, m} \lambda_{p}(v_{p}(m)) \prod_{p \, \nmid \, m} \kappa_{p}(0),
\end{equation*}
where
\begin{equation*}
\lambda_{p}(v) = \sum_{0 \, \le \, j \, \le \, v} \kappa_{p}(j) \sigma_{-1}(p^{v - j}).
\end{equation*}
Since
\begin{equation*}
\sum_{i \, \ge \, 0} \sigma_{-1}(p^{i}) x^{i} = (1 - x)^{-1} (1 - x/p)^{-1}
\end{equation*}
for $|x| < 1$, we have
\begin{equation*}
\sum_{v \, \ge \, 0} \lambda_{p}(v) x^{v} = \frac{1 - (1 - x)^{2}/(p - 1)^{2}}{(1 - x)(1 - x/p)} = \frac{1}{(1 - x)(1 - x/p)} - \frac{1 - x}{(p - 1)^{2} (1 - x/p)}.
\end{equation*}
For $v \ge 1$ the coefficient of $x^{v}$ is
\begin{equation*}
\frac{p}{p - 1}(1 - p^{-v - 1}) - \frac{p^{-v} (1 - p)}{(p - 1)^{2}} = \frac{p}{p - 1}.
\end{equation*}
Thus the sum is
\begin{equation*}
\prod_{p \, \mid \, m} \frac{p}{p - 1} \prod_{p \, \nmid \, m} \kappa_{p}(0),
\end{equation*}
which is $\mathfrak{S}(m)$.
\end{proof}

\begin{lemma}
\label{lem-pair-convolution-coefficient-sums}
(a) For every real $\alpha < 1/2$ the series $\sum_{b} |k(b)| \, b^{\alpha}$ converges, and
\begin{equation*}
\begin{aligned}
\sum_{b \, \ge \, 1} k(b) &= 1, \\
\sum_{b \, \ge \, 1} \frac{k(b)}{b} &= \prod_{p} \left(1 - \frac{1}{p^{2}}\right) = \frac{1}{\zeta(2)}, \\
\sum_{b \, \ge \, 1} k(b) \log b &= 0.
\end{aligned}
\end{equation*}

(b) There is an absolute constant $C$ such that
\begin{equation*}
\sum_{b \, \le \, x} |k(b)| \, b^{1/2} \le C \log x
\end{equation*}
for $x \ge 3$.

(c) For complex $s$ with $\operatorname{Re} s > -1/2$, the series
\begin{equation*}
K(s) := \sum_{b} k(b) b^{-s}
\end{equation*}
converges absolutely, and
\begin{equation*}
K(s) = \prod_{p} K_{p}(p^{-s}),
\end{equation*}
where
\begin{equation*}
K_{p}(x) = 1 - \frac{(1 - x)^{2}}{(p - 1)^{2}}
\end{equation*}
and the product converges absolutely. Thus $K$ is holomorphic in $\operatorname{Re} s > -1/2$ and bounded in $\operatorname{Re} s \ge -1/2 + \delta$ for each $\delta > 0$, and
\begin{equation*}
\begin{aligned}
K(0) &= 1, \\
K'(0) &= 0, \\
K(1) &= \frac{1}{\zeta(2)}.
\end{aligned}
\end{equation*}
\end{lemma}

\begin{proof}
Let $y \ge 2$ and let $s$ be complex with $\operatorname{Re} s \ge -\alpha$. The integers $b$ whose prime factors are at most $y$ are the products of powers $p^{j_{p}}$ of the primes $p \le y$, and for these
\begin{equation*}
k(b) = \prod_{p \, \le \, y} \kappa_{p}(j_{p}) \prod_{p \, > \, y} \kappa_{p}(0).
\end{equation*}
Hence
\begin{equation}
\label{eq-pair-convolution-partial-euler-product}
\sum_{p \, \mid \, b \, \Rightarrow \, p \, \le \, y} |k(b) \, b^{-s}| \le \prod_{p \, \le \, y} \sum_{j \, = \, 0}^{2} |\kappa_{p}(j)| \, p^{-j \operatorname{Re} s} \le \prod_{p \, \le \, y} \left(1 + \frac{2 p^{\alpha} + p^{2\alpha}}{(p - 1)^{2}}\right),
\end{equation}
which is bounded in $y$ when $\alpha < 1/2$. This gives the convergence in (a), and also that of $\sum_{b} |k(b)| \log b$. The same expansion without absolute values shows that
\begin{equation*}
\sum_{b} k(b) b^{-s} = \prod_{p} K_{p}(p^{-s})
\end{equation*}
for $\operatorname{Re} s > -1/2$, since $\prod_{p > y} \kappa_{p}(0) \to 1$; the product converges absolutely, and uniformly in $\operatorname{Re} s \ge -\alpha$, because
\begin{equation*}
|K_{p}(p^{-s}) - 1| \le \frac{(1 + p^{\alpha})^{2}}{(p - 1)^{2}}
\end{equation*}
there. This gives the holomorphy and the boundedness in (c). At $s = 0$ every factor is $K_{p}(1) = 1$, and at $s = 1$ it is $K_{p}(1/p) = 1 - 1/p^{2}$; this gives the values in (a) and in (c). Each factor $K_{p}(p^{-s})$ has derivative $0$ at $s = 0$, because $1 - p^{-s}$ vanishes there to first order, and by uniform convergence the logarithmic derivative of the product is the sum of those of the factors, so $K'(0) = 0$. Finally, since $\log b$ is the sum of $v_{p}(b) \log p$ over the primes $p \mid b$, we group the terms by $p$ and by $j = v_{p}(b)$: with $q$ running over the primes other than $p$,
\begin{equation*}
\sum_{b} k(b) \log b = \sum_{p} (\log p) (\kappa_{p}(1) + 2 \kappa_{p}(2)) \prod_{q \, \ne \, p} K_{q}(1) = 0,
\end{equation*}
because $\kappa_{p}(1) + 2\kappa_{p}(2) = 0$; the rearrangement is justified by absolute convergence.

(b) Every $b \le x$ has its prime factors at most $x$, so by \eqref{eq-pair-convolution-partial-euler-product} with $\alpha = 1/2$ and $s = -1/2$ (its derivation does not use $\alpha < 1/2$), the sum is at most
\begin{equation*}
\prod_{p \, \le \, x} \left(1 + \frac{2 p^{1/2} + p}{(p - 1)^{2}}\right).
\end{equation*}
Multiplying the factor at $p$ by $1 - 1/p$ gives
\begin{equation*}
1 + \frac{1}{p(p - 1)} + \frac{2}{p^{1/2} (p - 1)},
\end{equation*}
whose product over all $p$ converges. The sum is therefore at most a constant times
\begin{equation*}
\prod_{p \, \le \, x} \left(1 - \frac{1}{p}\right)^{-1},
\end{equation*}
and Lemma~\ref{lem-mertens-product-elementary} completes the proof.
\end{proof}

\subsection{A weighted divisor sum}
\label{subsec-a-weighted-divisor-sum}

For real $x > 0$ let
\begin{equation*}
V(x) := \sum_{n \, < \, x} (x - n) \, \sigma_{-1}(n),
\end{equation*}
so that $V(x) = 0$ for $x \le 1$. Let
\begin{equation*}
P(u) = \{u\}(1 - \{u\}),
\end{equation*}
where $\{u\}$ is the fractional part of $u$; this $P(u)$ is not the primorial $P(y)$ of Section~\ref{sec-notation}. Then $0 \le P(u) \le 1/4$, $P$ is continuous, and its total variation on each interval $[n, n + 1]$ is $1/2$.

\begin{lemma}
\label{lem-weighted-divisor-sum}
For real $x \ge 1$,
\begin{equation*}
V(x) = \frac{\zeta(2)}{2} x^{2} - \frac{x \log x}{2} + \frac{1 - \gamma - \log(2\pi)}{2} x + O\left(x^{1/2}\right).
\end{equation*}
\end{lemma}

\begin{proof}
Write $n = bj$ with $b \mid n$. Then
\begin{equation*}
V(x) = \sum_{b \, \ge \, 1} W(x/b),
\end{equation*}
where, for real $u \ge 0$,
\begin{equation*}
W(u) := \sum_{1 \, \le \, j \, < \, u} (u - j).
\end{equation*}
With $N = \lfloor u \rfloor$, so that $u = N + \{u\}$, we have
\begin{equation*}
W(u) = Nu - \frac{N(N + 1)}{2} = \frac{u^{2}}{2} - \frac{u}{2} + \frac{P(u)}{2}
\end{equation*}
(all three expressions are $0$ for $0 \le u < 1$). Hence
\begin{equation*}
V(x) = \frac{x^{2}}{2} \sum_{b \, \le \, x} \frac{1}{b^{2}} - \frac{x}{2} \sum_{b \, \le \, x} \frac{1}{b} + \frac{1}{2} \sum_{b \, \le \, x} P\left(\frac{x}{b}\right).
\end{equation*}
For the first two sums we use
\begin{equation*}
\begin{aligned}
\sum_{b \, > \, x} b^{-2} &= \frac{1}{x} + O(x^{-2}), \\
\sum_{b \, \le \, x} b^{-1} &= \log x + \gamma + O\left(\frac{1}{x}\right).
\end{aligned}
\end{equation*}

For the third, let $Y = x^{1/2}$. The terms with $b \le Y$ contribute at most $Y/4$. On $[Y, x]$ the function $t \mapsto P(x/t)$ is continuous, and as $t$ increases from $Y$ to $x$, $x/t$ decreases from $Y$ to $1$, so its total variation is at most $(Y + 1)/2$. A sum of a function over the integers in an interval differs from its integral over the interval by at most its total variation plus twice the supremum of its absolute value, so
\begin{equation*}
\sum_{Y \, < \, b \, \le \, x} P\left(\frac{x}{b}\right) = \int_{Y}^{x} P\left(\frac{x}{t}\right) dt + O(Y) = x \int_{1}^{Y} \frac{P(u)}{u^{2}} \, du + O(Y) = x \int_{1}^{\infty} \frac{P(u)}{u^{2}} \, du + O(Y),
\end{equation*}
since
\begin{equation*}
\int_{Y}^{\infty} \frac{P(u)}{u^{2}} \, du \le \frac{1}{4Y}.
\end{equation*}
On $[n, n + 1]$ we have
\begin{equation*}
P(u) = -u^{2} + (2n + 1) u - n(n + 1),
\end{equation*}
so
\begin{equation*}
\int_{n}^{n + 1} \frac{P(u)}{u^{2}} \, du = (2n + 1) \log\left(1 + \frac{1}{n}\right) - 2,
\end{equation*}
and summing over $1 \le n \le N$ gives
\begin{equation*}
(2N + 1) \log(N + 1) - 2 \log(N!) - 2N.
\end{equation*}
By Stirling's formula,
\begin{equation*}
\log(N!) = N \log N - N + \frac{1}{2} \log N + \frac{1}{2} \log(2\pi) + o(1),
\end{equation*}
so this tends to
\begin{equation*}
\lim (2N + 1) \log\left(1 + \frac{1}{N}\right) - \log(2\pi) = 2 - \log(2\pi).
\end{equation*}
Collecting terms, the coefficient of $x$ is
\begin{equation*}
-\frac{1}{2} - \frac{\gamma}{2} + \frac{1}{2}(2 - \log(2\pi)) = \frac{1}{2}(1 - \gamma - \log(2\pi)).
\end{equation*}
\end{proof}

\subsection{Proof of part (a)}
\label{subsec-proof-of-part-a}

We now combine the factorization of Lemma~\ref{lem-pair-singular-series-convolution} with the weighted divisor sum of Lemma~\ref{lem-weighted-divisor-sum} to prove Proposition~\ref{prop-weighted-pair-sum}, and with it Theorem~\ref{thm-pair-sums}(a).

\begin{proof}[Proof of Proposition~\ref{prop-weighted-pair-sum}]
By Lemma~\ref{lem-pair-singular-series-convolution}, writing $m = bd$,
\begin{equation*}
T(H) = \sum_{b \, < \, H} k(b) \sum_{d \, < \, H/b} (H - bd) \, \sigma_{-1}(d) = \sum_{b \, \le \, H} b \, k(b) \, V(H/b).
\end{equation*}
For $b \le H$ we have $H/b \ge 1$, and Lemma~\ref{lem-weighted-divisor-sum} gives, with
\begin{equation*}
\beta = \frac{1 - \gamma - \log(2\pi)}{2},
\end{equation*}
the expansion
\begin{equation*}
T(H) = \frac{\zeta(2) H^{2}}{2} \sum_{b \, \le \, H} \frac{k(b)}{b} - \frac{H}{2} \sum_{b \, \le \, H} k(b) \log \frac{H}{b} + \beta H \sum_{b \, \le \, H} k(b) + O\left(H^{1/2} \sum_{b \, \le \, H} |k(b)| \, b^{1/2}\right).
\end{equation*}
The error term is $O(H^{1/2} \log H)$ by Lemma~\ref{lem-pair-convolution-coefficient-sums}(b). We complete the three sums to $b \ge 1$, where they are $1/\zeta(2)$, $\log H$, and $1$ by Lemma~\ref{lem-pair-convolution-coefficient-sums}(a), so that the main terms are
\begin{equation*}
\frac{H^{2}}{2} - \frac{1}{2} H \log H + \beta H.
\end{equation*}

On the range $2^{j} H < b \le 2^{j + 1} H$, with $j \ge 0$, Lemma~\ref{lem-pair-convolution-coefficient-sums}(b) gives
\begin{equation*}
\sum |k(b)| b^{1/2} \le C \log(2^{j + 1} H) \le C (j + 2) \log H,
\end{equation*}
while
\begin{equation*}
\begin{aligned}
b^{-3/2} &\le (2^{j} H)^{-3/2}, \\
b^{-1/2} &\le (2^{j} H)^{-1/2}, \\
\log(b/H) &\le (j + 1) \log 2.
\end{aligned}
\end{equation*}
Summing over $j$,
\begin{equation*}
\begin{aligned}
\sum_{b \, > \, H} \frac{|k(b)|}{b} &\ll \frac{\log H}{H^{3/2}}, \\
\sum_{b \, > \, H} |k(b)| &\ll \frac{\log H}{H^{1/2}}, \\
\sum_{b \, > \, H} |k(b)| \log \frac{b}{H} &\ll \frac{\log H}{H^{1/2}}.
\end{aligned}
\end{equation*}
Since
\begin{equation*}
\sum_{b} k(b) \log \frac{H}{b} = \log H,
\end{equation*}
completing the second sum costs
\begin{equation*}
\frac{H}{2} \sum_{b \, > \, H} |k(b)| \log(b/H),
\end{equation*}
and the costs of completing the other two are
\begin{equation*}
\begin{gathered}
\frac{\zeta(2) H^{2}}{2} \sum_{b \, > \, H} \frac{|k(b)|}{b}, \\
|\beta| H \sum_{b \, > \, H} |k(b)|.
\end{gathered}
\end{equation*}
All three are $O(H^{1/2} \log H)$.
\end{proof}

\subsection{The unweighted pair sum, and part (b)}
\label{subsec-the-unweighted-pair-sum-and-part-b}

The weighted sum $T(H)$ of Proposition~\ref{prop-weighted-pair-sum} has an error that is a power of $H$ smaller than its secondary term. The unweighted sum is harder: its secondary term is $-(1/2) \log H$, and the error depends on the fractional parts of $H/n$. Friedlander and Goldston~\cite[(1.13)]{FG1995} proved the following estimate. Their proof expands the product
\begin{equation*}
\prod_{\substack{p \, \mid \, n \\ p \, > \, 2}} \frac{p - 1}{p - 2}
\end{equation*}
as a divisor sum and reduces the error, by three further divisor-sum expansions, to an estimate of Walfisz. We start from Lemma~\ref{lem-pair-singular-series-convolution} instead, which reaches Walfisz's estimate in one step and replaces their contour-integration lemma~\cite[Lemma~2.1]{FG1995} by Lemma~\ref{lem-pair-convolution-coefficient-sums}(a).

For real $t$ let
\begin{equation*}
\psi(t) = t - \lfloor t \rfloor - \frac{1}{2},
\end{equation*}
which is not Chebyshev's function $\psi(x)$ of the introduction, and for real $y \ge 1$ put
\begin{equation*}
W(y) := \sum_{e \, \le \, y} \frac{1}{e} \, \psi\left(\frac{y}{e}\right).
\end{equation*}
This $W$ is not the function $W(u)$ of the proof of Lemma~\ref{lem-weighted-divisor-sum}. By the methods of Vinogradov and Korobov for exponential sums, Walfisz proved~\cite[Chapter~III, \S 2, Satz~3]{WAL1963} that
\begin{equation}
\label{eq-walfisz-estimate}
W(y) \ll (\log y)^{2/3} \qquad (y \ge 2).
\end{equation}
His $\psi$ is ours~\cite[Chapter~I, (1.1)]{WAL1963}, and Friedlander and Goldston quote the estimate as~\cite[(2.7)]{FG1995}. Apart from standard facts such as Stirling's formula, it is the one ingredient of Theorem~\ref{thm-pair-sums} that we quote without proof. Since $|\psi| \le 1/2$, we have $|W(y)| \le 1/2$ for $1 \le y < 2$, so
\begin{equation*}
W(y) \ll (\log(2y))^{2/3} \qquad (y \ge 1).
\end{equation*}

\begin{lemma}
\label{lem-divisor-reciprocal-sum}
For real $y \ge 1$,
\begin{equation*}
\sum_{d \, \le \, y} \sigma_{-1}(d) = \zeta(2) y - \frac{1}{2} \log y - W(y) + O(1).
\end{equation*}
\end{lemma}

\begin{proof}
Writing $\sigma_{-1}(d) = \sum_{e f = d} 1/e$ and summing over $f$ first,
\begin{equation*}
\sum_{d \, \le \, y} \sigma_{-1}(d) = \sum_{e \, \le \, y} \frac{1}{e} \left\lfloor \frac{y}{e} \right\rfloor = y \sum_{e \, \le \, y} \frac{1}{e^{2}} - \frac{1}{2} \sum_{e \, \le \, y} \frac{1}{e} - W(y),
\end{equation*}
since $\lfloor t \rfloor = t - 1/2 - \psi(t)$. The first sum is $\zeta(2)$ minus a tail at most $2/y$, by \eqref{eq-reciprocal-squares-tail}, and the second is $\log y + O(1)$.
\end{proof}

\begin{proposition}
\label{prop-unweighted-pair-sum}
For every real $H \ge 2$,
\begin{equation*}
\sum_{m \, \le \, H} \mathfrak{S}(m) = H - \frac{1}{2} \log H + O\left((\log H)^{2/3}\right).
\end{equation*}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem-pair-singular-series-convolution}, summing over $d$ first, and by Lemma~\ref{lem-divisor-reciprocal-sum} with $y = H/b$,
\begin{equation*}
\sum_{m \, \le \, H} \mathfrak{S}(m) = \sum_{b \, \le \, H} k(b) \sum_{d \, \le \, H/b} \sigma_{-1}(d) = \sum_{b \, \le \, H} k(b) \left(\frac{\zeta(2) H}{b} - \frac{1}{2} \log \frac{H}{b} - W\left(\frac{H}{b}\right) + O(1)\right).
\end{equation*}
By Lemma~\ref{lem-pair-convolution-coefficient-sums}(a), the series $\sum_{b} |k(b)| b^{1/4}$ converges; hence so do $\sum_{b} |k(b)|$ and $\sum_{b} |k(b)| \log b$, since $\log b \le 4 b^{1/4}$. We take the terms in turn. Since $W(H/b) \ll (\log(2H))^{2/3}$ for $b \le H$, the last two terms contribute $O((\log H)^{2/3})$. By the same lemma,
\begin{equation*}
\begin{aligned}
\sum_{b} \frac{k(b)}{b} &= \frac{1}{\zeta(2)}, \\
\sum_{b} k(b) &= 1,
\end{aligned}
\end{equation*}
and
\begin{equation*}
H \sum_{b \, > \, H} \frac{|k(b)|}{b} \le \sum_{b \, > \, H} |k(b)| \le H^{-1/4} \sum_{b} |k(b)| \, b^{1/4},
\end{equation*}
so the first term is $H + O(1)$, and the second is $-(1/2) \log H + O(1)$, since $H^{-1/4} \log H \ll 1$ and $\sum_{b \le H} |k(b)| \log b \ll 1$.
\end{proof}

\begin{remark}
\label{rem-unweighted-pair-sum-weyl}
The proof gives the error
\begin{equation*}
O\left(\sup_{1 \, \le \, y \, \le \, H} |W(y)| + 1\right),
\end{equation*}
so any bound $W(y) = o(\log y)$ keeps the secondary term $-(1/2) \log H$. Such a bound needs much less than~\eqref{eq-walfisz-estimate}. The terms with $e > y^{1/2}$ contribute $O(1)$ to $W(y)$, by the Euler summation formula alone~\cite[Chapter~III, \S 2, Hilfssatz~3]{WAL1963}, and Weyl's method for exponential sums, applied to the terms with $e \le y^{1/2}$, gives
\begin{equation*}
W(y) \ll \frac{\log y}{\log_{2} y} \qquad (y \ge 16)
\end{equation*}
\cite[Chapter~III, \S 2, Satz~1]{WAL1963}. With this bound in place of~\eqref{eq-walfisz-estimate}, Proposition~\ref{prop-unweighted-pair-sum} and Theorem~\ref{thm-anchored-secondary-term} hold with the errors $O((\log H)/\log_{2} H)$ and $O_{k}(H^{k - 1} (\log H)/\log_{2} H)$. Without some cancellation in $W(y)$ the secondary term is lost: the trivial bound $|W(y)| \le (1 + \log y)/2$ is of the same order as $(1/2) \log y$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm-pair-sums}(b)]
By definition $S_{0, 1}(H)$ is the sum of $\mathfrak{S}(m)$ over $m \le H$, so this is Proposition~\ref{prop-unweighted-pair-sum}.
\end{proof}

The leading term alone, $S_{0, 1}(H) \sim H$, has a short elementary proof, by inclusion--exclusion over the odd prime factors of $m$; van de Bult and Korevaar sketch it~\cite[Proposition~4.1]{VK2008}. On heuristic and numerical grounds they conjecture that the same holds for the pairs of polynomials $n$ and $n^{2} + 2r$, and likewise with any higher power of $n$: suitably normalized, the constants of the conjecture of Bateman and Horn~\cite{BH1962} for these pairs have mean value one as $r$ varies~\cite[Metatheorem~1.2]{VK2008}.

\subsection{A second proof of part (a), by contour integration}
\label{subsec-a-second-proof-of-part-a-by-contour-integration}

We now give the second proof, with the error $O_{\delta}(H^{1/2 + \delta})$. It needs the following standard facts about $\zeta$. We write $s = \sigma + it$ with $\sigma$ and $t$ real; this $\sigma$ has nothing to do with the function $\sigma_{-1}$.

\begin{lemma}
\label{lem-zeta-facts}
(a) The function $\zeta(s)$ continues to a meromorphic function on $\mathbb{C}$ whose only pole is a simple pole at $s = 1$ with residue $1$, and $\zeta(\bar{s}) = \overline{\zeta(s)}$. Near $s = 0$,
\begin{equation*}
\zeta(1 + s) = \frac{1}{s} + \gamma + O(|s|).
\end{equation*}
Moreover
\begin{equation*}
\begin{aligned}
\zeta(0) &= -\frac{1}{2}, \\
\zeta'(0) &= -\frac{1}{2} \log(2\pi).
\end{aligned}
\end{equation*}

(b) (Functional equation.) We have
\begin{equation*}
\zeta(s) = \chi(s) \zeta(1 - s),
\end{equation*}
where
\begin{equation*}
\chi(s) = 2^{s} \pi^{s - 1} \sin(\pi s/2) \Gamma(1 - s),
\end{equation*}
and
\begin{equation*}
|\chi(\sigma + it)| \asymp |t|^{1/2 - \sigma} \qquad (-1 \le \sigma \le 2, \ |t| \ge 1),
\end{equation*}
the implied constants being absolute.

(c) For $-1/2 \le \sigma \le 3$ and $|t| \ge 2$,
\begin{equation*}
\begin{aligned}
\zeta(\sigma + it) &\ll |t| \log |t|, \\
\zeta(\sigma + it) &\ll |t|^{1/2} \log |t| && \text{if moreover } \sigma \ge 1/2;
\end{aligned}
\end{equation*}
the implied constants are absolute.

(d) (Mean square.) For fixed $\sigma > 1/2$ and $V \ge 2$ (a number, not the function $V(x)$ of Subsection~\ref{subsec-a-weighted-divisor-sum}),
\begin{equation*}
\int_{V}^{2V} |\zeta(\sigma + it)|^{2} \, dt \ll_{\sigma} V.
\end{equation*}
\end{lemma}

\begin{proof}
For (a), see~\cite[Theorem~2.1, (2.1.16), (2.4.3)]{TIT1986}; $\zeta(\bar{s}) = \overline{\zeta(s)}$ holds for $\sigma > 1$ by the series, and then everywhere by continuation. For (b), see~\cite[(2.1.9), (2.1.10), (4.12.3)]{TIT1986}: the last gives
\begin{equation*}
|\chi(\sigma + it)| = \left(\frac{|t|}{2\pi}\right)^{1/2 - \sigma} \left(1 + O\left(\frac{1}{|t|}\right)\right)
\end{equation*}
uniformly for $-1 \le \sigma \le 2$, which gives the bound for $|t| \ge t_{0}$, with $t_{0}$ an absolute constant; on the compact set where $-1 \le \sigma \le 2$ and $1 \le |t| \le t_{0}$, $\chi$ is continuous and does not vanish. For $\zeta'(0)$: near $s = 0$ we have
\begin{equation*}
\begin{aligned}
\sin\frac{\pi s}{2} &= \frac{\pi s}{2} (1 + O(|s|^{2})), \\
(2\pi)^{s} &= 1 + s \log(2\pi) + O(|s|^{2}), \\
\Gamma(1 - s) &= 1 + \gamma s + O(|s|^{2}),
\end{aligned}
\end{equation*}
the last since $\Gamma'(1) = -\gamma$, and, by (a),
\begin{equation*}
\zeta(1 - s) = -s^{-1}(1 - \gamma s + O(|s|^{2})).
\end{equation*}
Multiplying,
\begin{equation*}
\zeta(s) = \chi(s) \zeta(1 - s) = -\frac{1}{2}(1 + s \log(2\pi) + O(|s|^{2})),
\end{equation*}
which gives $\zeta(0)$ and $\zeta'(0)$.

For (c), by~\cite[Theorem~4.11]{TIT1986} with $x = |t|$, uniformly for $1/4 \le \sigma \le 3$ and $|t| \ge 2$,
\begin{equation*}
|\zeta(\sigma + it)| \le \sum_{n \, \le \, |t|} n^{-\sigma} + \frac{|t|^{1 - \sigma}}{|1 - s|} + O(|t|^{-\sigma}) \ll |t|^{\max\{1 - \sigma, 0\}} \log |t|,
\end{equation*}
because
\begin{equation*}
\sum_{n \, \le \, x} n^{-\sigma} \le 1 + \frac{x^{1 - \sigma} - 1}{1 - \sigma} \le 1 + x^{1 - \sigma} \log x
\end{equation*}
for $0 \le \sigma < 1$ and $x \ge 1$, while $\sum_{n \, \le \, x} n^{-\sigma} \le 1 + \log x$ for $\sigma \ge 1$. This gives (c) for $\sigma \ge 1/4$. For $-1/2 \le \sigma < 1/4$ we have $3/4 < 1 - \sigma \le 3/2$, and (b) gives
\begin{equation*}
|\zeta(\sigma + it)| \ll |t|^{1/2 - \sigma} |\zeta(1 - \sigma - it)|,
\end{equation*}
while
\begin{equation*}
|\zeta(1 - \sigma - it)| \ll |t|^{\max\{\sigma, 0\}} \log |t|,
\end{equation*}
so
\begin{equation*}
|\zeta(\sigma + it)| \ll |t|^{1/2 + \max\{-\sigma, 0\}} \log |t| \le |t| \log |t|.
\end{equation*}

Finally, (d) follows from~\cite[Theorem~7.2]{TIT1986}, which says that
\begin{equation*}
T^{-1} \int_{1}^{T} |\zeta(\sigma + it)|^{2} \, dt \to \zeta(2\sigma)
\end{equation*}
for $\sigma > 1/2$.
\end{proof}

\begin{proposition}
\label{prop-weighted-pair-sum-contour}
For every real $H \ge 1$ and every $0 < \delta < 1/4$,
\begin{equation*}
T(H) = \frac{H^{2}}{2} - \frac{H \log H}{2} + \frac{1 - \gamma - \log(2\pi)}{2} H + O_{\delta}\left(H^{1/2 + \delta}\right).
\end{equation*}
\end{proposition}

\begin{proof}
\proofstep{The kernel} For $y > 0$ and $c > 0$, writing $\int_{(c)}$ for the integral upward along the vertical line $\operatorname{Re} s = c$,
\begin{equation}
\label{eq-riesz-kernel}
\frac{1}{2\pi i} \int_{(c)} \frac{y^{s + 1}}{s (s + 1)} \, ds = \max\{y - 1, 0\},
\end{equation}
the integral converging absolutely. If $y > 1$, move the line of integration to $\operatorname{Re} s = -R$ with $R \ge 2$: the residues at $s = 0$ and $s = -1$ are $y$ and $-1$, the integrals over the horizontal segments at height $\pm U$ are $O_{c, y, R}(U^{-2})$, and the integral over the new line is $O(y^{1 - R})$, which tends to $0$ as $R \to \infty$. If $y \le 1$, move the line to $\operatorname{Re} s = R$ instead, where there are no poles and the integral is at most
\begin{equation*}
y^{R + 1} \int_{\mathbb{R}} \frac{dt}{R^{2} + t^{2}} = \frac{\pi y^{R + 1}}{R},
\end{equation*}
which tends to $0$.

\proofstep{The integral} Since
\begin{equation*}
0 \le \mathfrak{S}(m) \le \prod_{p \, \mid \, m} \frac{p}{p - 1} \le \tau(m),
\end{equation*}
the series
\begin{equation*}
F(s) := \sum_{m} \mathfrak{S}(m) m^{-s}
\end{equation*}
converges absolutely for $\operatorname{Re} s > 1$. Apply \eqref{eq-riesz-kernel} with $c = 2$ and $y = H/m$, multiply by $m \, \mathfrak{S}(m)$, and sum over $m$; since
\begin{equation*}
m \max\{H/m - 1, 0\} = \max\{H - m, 0\},
\end{equation*}
this gives
\begin{equation*}
T(H) = \frac{1}{2\pi i} \int_{(2)} I(s) \, ds,
\end{equation*}
where
\begin{equation*}
I(s) := \frac{F(s) H^{s + 1}}{s (s + 1)},
\end{equation*}
the interchange of sum and integral being justified by
\begin{equation*}
\sum_{m} m \, \mathfrak{S}(m) \int_{(2)} \frac{|(H/m)^{s + 1}| \, |ds|}{|s (s + 1)|} \le H^{3} \sum_{m} \mathfrak{S}(m) m^{-2} \int_{\mathbb{R}} \frac{dt}{4 + t^{2}} < \infty.
\end{equation*}
By Lemma~\ref{lem-pair-singular-series-convolution}, $F$ is the Dirichlet series of the convolution of $k$ with $\sigma_{-1}$, so for $\operatorname{Re} s > 1$,
\begin{equation*}
F(s) = \zeta(s) \zeta(s + 1) K(s),
\end{equation*}
with $K$ as in Lemma~\ref{lem-pair-convolution-coefficient-sums}(c). This continues $F$ meromorphically to $\operatorname{Re} s > -1/2$, where its only poles are at $s = 1$ and $s = 0$, both simple.

\proofstep{The residues} At $s = 1$, $\zeta(s)$ has residue $1$ and $\zeta(2) K(1) = 1$, so $I$ has residue $H^{2}/2$. At $s = 0$, $I$ has a double pole. By Lemma~\ref{lem-zeta-facts}(a) and Lemma~\ref{lem-pair-convolution-coefficient-sums}(c), as $s \to 0$,
\begin{equation*}
\frac{s^{2} I(s)}{H} = \left(-\frac{1}{2} - \frac{\log(2\pi)}{2} s\right) (1 + \gamma s) \, (1 + O(|s|^{2})) \, (1 + (\log H - 1) s) + O_{H}(|s|^{2}),
\end{equation*}
the four factors coming from $\zeta(s)$, $s \zeta(s + 1)$, $K(s)$, and $H^{s}/(1 + s)$. The coefficient of $s$ is
\begin{equation*}
-\frac{1}{2}(\log(2\pi) + \gamma + \log H - 1),
\end{equation*}
so the residue of $I$ at $s = 0$ is
\begin{equation*}
-\frac{1}{2} H \log H + \frac{1}{2}(1 - \gamma - \log(2\pi)) H.
\end{equation*}
The kernel's other pole, at $s = -1$, lies to the left of the line $\operatorname{Re} s = -1/2 + \delta$ to which we now move.

\proofstep{Moving the line} Let $b = -1/2 + \delta$, let $U \ge 2$, and apply the residue theorem to the rectangle with vertices $b \pm iU$ and $2 \pm iU$. On its horizontal sides, by Lemma~\ref{lem-zeta-facts}(c), since $\operatorname{Re}(s + 1) \ge 1/2$,
\begin{equation*}
\begin{aligned}
\zeta(s) &\ll U \log U, \\
\zeta(s + 1) &\ll U^{1/2} \log U;
\end{aligned}
\end{equation*}
moreover
\begin{equation*}
\begin{aligned}
K(s) &\ll_{\delta} 1, \\
|H^{s + 1}| &\le H^{3}, \\
|s (s + 1)| &\ge U^{2}.
\end{aligned}
\end{equation*}
So the integrals over those sides are $O_{\delta}(H^{3} U^{-1/2} (\log U)^{2})$, which tends to $0$ as $U \to \infty$. Provided the integral over $\operatorname{Re} s = b$ converges absolutely, which we show next, we obtain
\begin{equation*}
T(H) = \frac{H^{2}}{2} - \frac{H \log H}{2} + \frac{1 - \gamma - \log(2\pi)}{2} H + \frac{1}{2\pi i} \int_{(b)} I(s) \, ds.
\end{equation*}

\proofstep{The new line} On $\operatorname{Re} s = b$ we have $|H^{s + 1}| = H^{1/2 + \delta}$ and $K(s) \ll_{\delta} 1$. For $|t| \le 2$, the function
\begin{equation*}
\frac{\zeta(s) \zeta(s + 1)}{s (s + 1)}
\end{equation*}
is continuous on the segment, so this part contributes $O_{\delta}(H^{1/2 + \delta})$. Let $V \ge 2$. For $V \le t \le 2V$, Lemma~\ref{lem-zeta-facts}(b) gives
\begin{equation*}
|\zeta(b + it)| \ll V^{1/2 - b} |\zeta(1 - b - it)| \le V^{1 - \delta} \zeta(5/4),
\end{equation*}
since $1 - b \ge 5/4$. By Cauchy's inequality and Lemma~\ref{lem-zeta-facts}(d),
\begin{equation*}
\int_{V}^{2V} |\zeta(1/2 + \delta + it)| \, dt \le V^{1/2} \left(\int_{V}^{2V} |\zeta(1/2 + \delta + it)|^{2} \, dt\right)^{1/2} \ll_{\delta} V.
\end{equation*}
As $|s (s + 1)| \ge V^{2}$ there, the integral of $|I|$ over $V \le t \le 2V$ is
\begin{equation*}
\ll_{\delta} H^{1/2 + \delta} V^{1 - \delta} \cdot V \cdot V^{-2} = H^{1/2 + \delta} V^{-\delta},
\end{equation*}
and the same holds for $-2V \le t \le -V$, because $|I(\bar{s})| = |I(s)|$. Summing over $V = 2, 4, 8, \ldots$ shows that the integral over $\operatorname{Re} s = b$ converges absolutely and is $O_{\delta}(H^{1/2 + \delta})$.
\end{proof}

\begin{remark}
\label{rem-pair-sum-contour-remarks}
(i) For small $\delta$, pointwise bounds do not suffice on the new line. The convexity bounds~\cite[(5.1.3), (5.1.4)]{TIT1986} are
\begin{equation*}
\begin{aligned}
\mu(\sigma) &= \frac{1}{2} - \sigma && \text{for } \sigma \le 0, \\
\mu(\sigma) &\le \frac{1 - \sigma}{2} && \text{for } 0 < \sigma < 1,
\end{aligned}
\end{equation*}
where $\zeta(\sigma + it) \ll_{\sigma, \eta} |t|^{\mu(\sigma) + \eta}$ for $|t| \ge 1$ and every $\eta > 0$; here $\mu$ is the Lindel\"of function, not the M\"obius function. They bound $\zeta(s) \zeta(s + 1)/(s (s + 1))$ there by $|t|^{-3/4 - 3\delta/2 + 2\eta}$, which is integrable only when $\delta > 1/6$; on its own it gives the error $O_{\epsilon}(H^{2/3 + \epsilon})$. The functional equation and the mean square are what reach $H^{1/2 + \delta}$.

(ii) Keeping track of $\delta$ and taking $\delta = 1/\log H$, for $H \ge e^{5}$, one can show that the error improves to a power of $\log H$ times $H^{1/2}$; we do not prove the two bounds below. With the bound $K(s) \ll \delta^{-1}$ for $\operatorname{Re} s \ge -1/2 + \delta$ and the form of Lemma~\ref{lem-zeta-facts}(d) that is uniform in $1/2 < \sigma \le 2$, namely
\begin{equation*}
\int_{1}^{T} |\zeta(\sigma + it)|^{2} \, dt \ll T \min\{\log T, (\sigma - 1/2)^{-1}\}
\end{equation*}
\cite[Theorem~7.2(A)]{TIT1986}, where $T$ is a height, not the sum $T(H)$, one can show the error $O(H^{1/2} (\log H)^{5/2})$. One does better by writing, as one checks factor by factor,
\begin{equation}
\label{eq-pair-factor-reciprocal-zeta}
\begin{aligned}
K(s) &= \frac{J(s)}{\zeta(2s + 2)}, \\
J(s) &= \prod_{p} \frac{K_{p}(p^{-s})}{1 - p^{-2 - 2s}},
\end{aligned}
\end{equation}
where the product for $J$ converges absolutely for $\operatorname{Re} s > -1$ and is bounded in $\operatorname{Re} s \ge -1/2$ (Lemma~\ref{lem-pair-factor-continuation}), and using a bound for the mean square of $1/\zeta(1 + 2\delta + 2it)$ that is uniform in $\delta$, together with that of $\zeta(1/2 + \delta + it)$; in this way one can show the error $O(H^{1/2} (\log H)^{3/2})$. The elementary proof gives $O(H^{1/2} \log H)$, and Vaughan's stronger error is mentioned at the start of this section.

(iii) The values $K(0) = 1$, $K'(0) = 0$, and $\zeta(2) K(1) = 1$ appear, in the normalization of Montgomery and Soundararajan~\cite{MS2002}, as the identities $T(1) = U(0) = 2/c$ and $U'(0) = 0$, which they call fortuitous (their $T$, $U$, and $c$, not our $T(H)$). Here they hold factor by factor:
\begin{equation*}
K_{p}(x) - 1 = -\frac{(1 - x)^{2}}{(p - 1)^{2}}
\end{equation*}
vanishes to second order at $x = 1$, and $K_{p}(1/p) = 1 - p^{-2}$. The second expresses the fact that the local factor of $\mathfrak{S}(m)$ at $p$ has mean $1$ over $m \bmod p$, which is Lemma~\ref{lem-local-factor-mean-over-a-new-element} for the tuple $(0)$; the first expresses this together with the value $p/(p - 1)$ of that factor when $p \mid m$.

(iv) The elementary proof uses no property of $\zeta$ beyond the Euler product for $\zeta(2)$, and Stirling's formula there plays the part of $\zeta'(0) = -(1/2) \log(2\pi)$.
\end{remark}

\begin{remark}
\label{rem-pair-sum-numerics}
Numerically the error is much smaller than $H^{1/2}$. For each integer $H$ in the range $16 \le H \le 10^{7}$, the computed difference between $T(H)$ and the three main terms of Proposition~\ref{prop-weighted-pair-sum} is at most $101$ in absolute value, and at most $2.2 H^{1/4}$; for instance it is $13.06$ at $H = 10^{6}$ and $-14.81$ at $H = 10^{7}$. (Computed in double precision, and at these two points also with more precision.)

The size $H^{1/4}$ is attained, by the theorem of Goldston and Suriajaya recalled after Proposition~\ref{prop-weighted-pair-sum}. It comes from the zeros $s = \rho/2 - 1$ of $\zeta(2s + 2)$ in \eqref{eq-pair-factor-reciprocal-zeta}, where $\rho$ runs over the nontrivial zeros of $\zeta$.
\end{remark}

\section{The theorem of Montgomery and Soundararajan}
\label{sec-the-theorem-of-montgomery-and-soundararajan}

Montgomery and Soundararajan~\cite[(17)]{MS2004} found, for $k \ge 2$, the secondary term of $S_{k}(H)$, of exact order $H^{k - 1} \log H$, with an error smaller by a factor $H^{-1/2 + \epsilon}$; it shows that the error term of Section~\ref{sec-kurlberg-proof} is best possible up to the power of $\log H$ (Remark~\ref{rem-kurlberg-sharpness}). In this section we state their result in the form in which we prove it, with the dependence on $k$ explicit, and we reduce it, by Lemma~\ref{lem-sum-in-terms-of-centred-sums}, to two estimates for the centered sums $R_{r}(H)$. The estimate for $r = 2$ is Theorem~\ref{thm-pair-sums}(a). The rest of the section proves the bound for $r \ge 3$, starting from the series of Section~\ref{sec-the-series-of-hardy-and-littlewood}; its main tool is the fundamental lemma of Montgomery and Vaughan, in Subsection~\ref{subsec-the-fundamental-lemma-of-montgomery-and-vaughan}.

The secondary term involves the function $L(H)$ of~\eqref{eq-def-secondary-term}. For integers $k \ge 2$ and $H \ge 2$ we write
\begin{equation}
\label{eq-def-montgomery-soundararajan-error}
E_{k}(H) := S_{k}(H) - \binom{H}{k} + \frac{1}{2} \binom{H - 2}{k - 2} L(H)
\end{equation}
for the error term in the theorem of Montgomery and Soundararajan; thus $E_{2}(H)$ is the error term in Theorem~\ref{thm-pair-sums}(a).

\begin{theorem}
\label{thm-montgomery-soundararajan}
Let $c = 32$. For all integers $k \ge 2$ and $H \ge 3$,
\begin{equation*}
S_{k}(H) = \binom{H}{k} - \frac{1}{2} \binom{H - 2}{k - 2} L(H) + E_{k}(H),
\end{equation*}
where
\begin{equation}
\label{eq-montgomery-soundararajan-error}
E_{k}(H) = O\left(\binom{H - 2}{k - 2} H^{1/2} \log H\right) + O\left(\sum_{r \, = \, 3}^{k} \binom{H - r}{k - r} (c r \log H)^{2^{r} - 1} H^{r/2}\right),
\end{equation}
the implied constants being absolute.
\end{theorem}

For fixed $k$ this is the estimate of Montgomery and Soundararajan, in a slightly different form and with $(\log H)^{7}$ in place of their $H^{\epsilon}$; for $k = 2$ the factor is $\log H$.

\begin{corollary}
\label{cor-montgomery-soundararajan-fixed-k}
For all integers $k \ge 2$ and $H \ge 3$, we have
\begin{equation*}
E_{k}(H) = O_{k}\left(H^{k - 3/2} (\log H)^{7}\right).
\end{equation*}
Equivalently, the sum of $\mathfrak{S}(\{h_{1}, \ldots, h_{k}\})$ over the ordered $k$-tuples of distinct elements of $[H]$ is
\begin{equation*}
H^{k} - \binom{k}{2} H^{k - 1} \log H + \binom{k}{2} (1 - \gamma - \log(2\pi)) H^{k - 1} + O_{k}\left(H^{k - 3/2} (\log H)^{7}\right).
\end{equation*}
\end{corollary}

The binomial coefficients in Theorem~\ref{thm-montgomery-soundararajan} carry the dependence on $k$ exactly, and, apart from the power $H^{r/2}$, the error terms grow with $r$ only through the factor $(c r \log H)^{2^{r} - 1}$. This factor comes from the sum over moduli of Lemma~\ref{lem-sum-over-moduli}, in the proof of the bound for $R_{r}(H)$ below, and it decides the range of uniformity.

\begin{corollary}
\label{cor-montgomery-soundararajan-uniform}
There is an absolute constant $C$ such that, for all integers $k \ge 2$ and $H$ with $\log H \ge C k 2^{k}$,
\begin{equation*}
E_{k}(H) = O\left(k \binom{H - 2}{k - 2} H^{1/2} (\log H)^{7}\right),
\end{equation*}
the implied constant being absolute.
\end{corollary}

In this range, therefore, the secondary term
\begin{equation*}
-\frac{1}{2} \binom{H - 2}{k - 2} L(H)
\end{equation*}
is known with relative error $O(k H^{-1/2} (\log H)^{6})$.

\subsection{Two estimates, and the deduction of the theorem}
\label{subsec-two-estimates-and-the-deduction-of-the-theorem}

By Lemma~\ref{lem-sum-in-terms-of-centred-sums}, the term $r = 0$ gives the main term $\binom{H}{k}$, the term $r = 1$ vanishes, and the term $r = 2$ gives the secondary term. Theorem~\ref{thm-montgomery-soundararajan} follows from two estimates. The first is the case $k = 2$ of the theorem, Theorem~\ref{thm-pair-sums}(a), which for the centered sum $R_{2}(H) = S_{2}(H) - \binom{H}{2}$ is the first line of \eqref{eq-pair-sums-as-centred-sums}. It follows from an estimate for a weighted sum of $\mathfrak{S}(\{0, m\})$, Proposition~\ref{prop-weighted-pair-sum}, which Montgomery and Soundararajan use in a weaker form~\cite[(47)]{MS2004}; Section~\ref{sec-sums-over-pairs} gives its history. The second bounds the terms $r \ge 3$.

\begin{proposition}
\label{prop-centred-sum-bound}
For all integers $r \ge 3$ and $H \ge 3$,
\begin{equation*}
|R_{r}(H)| \le (32 r \log H)^{2^{r} - 1} H^{r/2}.
\end{equation*}
\end{proposition}

We prove Proposition~\ref{prop-centred-sum-bound} in Subsections~\ref{subsec-the-fundamental-lemma-of-montgomery-and-vaughan}--\ref{subsec-proof-of-prop-centred-sum-bound}. The theorem of Montgomery and Soundararajan~\cite[Theorem~2]{MS2004} gives an asymptotic formula for $R_{r}(H)$, with main term $0$ when $r$ is odd, and so the bound
\begin{equation*}
r! \, R_{r}(H) \ll_{r, \epsilon} H^{r/2 + \epsilon}.
\end{equation*}
We need only an upper bound of this kind, and the proof of Proposition~\ref{prop-centred-sum-bound} follows their argument~\cite[pp.~604--606]{MS2004}, with the dependence on $r$ kept explicit and a power of $\log H$ in place of $H^{\epsilon}$.

Kuperberg~\cite[Theorems~1.2 and~1.6]{KUP2025b} extended the theorem of Montgomery and Soundararajan, by the same method, in two directions: to tuples whose entries lie in prescribed residue classes modulo a fixed integer, with the primes dividing that integer left out of the singular series, and to tuples weighted by smooth functions. The main term is again a sum over pairings of the entries, and the error term has the same exponent $r/2 - 1/(7r) + \epsilon$; in the first case the pairings of entries in the same residue class give its leading part.

\begin{proof}[Proof of Theorem~\ref{thm-montgomery-soundararajan}]
By Lemma~\ref{lem-sum-in-terms-of-centred-sums} and the values $R_{0}(H) = 1$ and $R_{1}(H) = 0$,
\begin{equation*}
S_{k}(H) = \binom{H}{k} + \binom{H - 2}{k - 2} R_{2}(H) + \sum_{r \, = \, 3}^{k} \binom{H - r}{k - r} R_{r}(H).
\end{equation*}
Theorem~\ref{thm-pair-sums}(a), in the form~\eqref{eq-pair-sums-as-centred-sums}, gives the second term, with the first error term of \eqref{eq-montgomery-soundararajan-error}, and Proposition~\ref{prop-centred-sum-bound} bounds the sum.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-montgomery-soundararajan-fixed-k}]
We have
\begin{equation*}
\binom{H - r}{k - r} \le H^{k - r}.
\end{equation*}
So in \eqref{eq-montgomery-soundararajan-error} the first term is $O(H^{k - 3/2} \log H)$, and the term $r = 3$ of the sum is
\begin{equation*}
O\left(H^{k - 3/2} (\log H)^{7}\right),
\end{equation*}
while for $4 \le r \le k$ the term $r$ is
\begin{equation*}
O_{k}\left(H^{k - 2} (\log H)^{2^{k} - 1}\right),
\end{equation*}
which is smaller.

For the second statement, the sum over ordered tuples is $k! \, S_{k}(H)$ by Proposition~\ref{prop-variants-of-the-sum}(c). Expanding the falling factorials,
\begin{equation*}
\begin{aligned}
k! \binom{H}{k} &= H^{k} - \binom{k}{2} H^{k - 1} + O_{k}(H^{k - 2}), \\
\frac{k!}{2} \binom{H - 2}{k - 2} &= \binom{k}{2} H^{k - 2} + O_{k}(H^{k - 3}),
\end{aligned}
\end{equation*}
and $L(H) \ll H \log H$, so $k! \, S_{k}(H)$ is
\begin{equation*}
H^{k} - \binom{k}{2} H^{k - 1} - \binom{k}{2} L(H) H^{k - 2} + O_{k}\left(H^{k - 3/2} (\log H)^{7}\right).
\end{equation*}
Substituting \eqref{eq-def-secondary-term} for $L(H)$ gives the stated expansion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-montgomery-soundararajan-uniform}]
For $k = 2$ the sum in \eqref{eq-montgomery-soundararajan-error} is empty. Let $k \ge 3$, and for $3 \le r \le k$ let $\tau_{r}$ be the term $r$ of that sum. Suppose that $H \ge 2k$. For $3 \le r < k$ we have $(k - r)/(H - r) \le 2k/H$ by Lemma~\ref{lem-uniformity-bookkeeping}(a), and, since
\begin{equation*}
1 \le c r \log H \le c (r + 1) \log H \le c k \log H
\end{equation*}
and $2^{r + 1} \le 2^{k}$,
\begin{equation*}
\frac{\tau_{r + 1}}{\tau_{r}} = \frac{k - r}{H - r} \, H^{1/2} \, \frac{(c (r + 1) \log H)^{2^{r + 1} - 1}}{(c r \log H)^{2^{r} - 1}} \le \frac{2k (c k \log H)^{2^{k} - 1}}{H^{1/2}}.
\end{equation*}
If moreover
\begin{equation}
\label{eq-uniformity-condition}
H^{1/2} \ge 4k (c k \log H)^{2^{k} - 1},
\end{equation}
then $\tau_{r + 1} \le \tau_{r}/2$ for $3 \le r < k$, and the sum is at most $2\tau_{3}$. As $\binom{H - 3}{k - 3} \le (2k/H) \binom{H - 2}{k - 2}$, by Lemma~\ref{lem-uniformity-bookkeeping}(a) again,
\begin{equation*}
2\tau_{3} \le 4k \binom{H - 2}{k - 2} (3c \log H)^{7} H^{1/2},
\end{equation*}
and the first term of \eqref{eq-montgomery-soundararajan-error} is smaller.

It remains to check that $\log H \ge C k 2^{k}$ implies $H \ge 2k$ and \eqref{eq-uniformity-condition} when $C$ is a large enough absolute constant. Write $X = \log H$; then $H \ge 2k$ is clear. The condition \eqref{eq-uniformity-condition} reads
\begin{equation*}
\frac{X}{2} \ge \log(4k) + (2^{k} - 1) \log(c k) + (2^{k} - 1) \log X,
\end{equation*}
and its right-hand side is at most that of Lemma~\ref{lem-uniformity-bookkeeping}(b) with $a = c$, so it holds once $C \ge 200$.
\end{proof}

\subsection{The fundamental lemma of Montgomery and Vaughan}
\label{subsec-the-fundamental-lemma-of-montgomery-and-vaughan}

When the summand of~\eqref{eq-def-hardy-littlewood-coefficient}, with $r$ in place of $k$, is summed over all tuples $(h_{1}, \ldots, h_{r}) \in [H]^{r}$, repeated shifts included, each shift contributes an exponential sum
\begin{equation*}
\sum_{h \, \le \, H} e(h a_{i}/q_{i}),
\end{equation*}
and these are coupled only through the condition
\begin{equation*}
\frac{a_{1}}{q_{1}} + \cdots + \frac{a_{r}}{q_{r}} \in \mathbb{Z}.
\end{equation*}
Montgomery and Vaughan~\cite[Lemma~1]{MV1986} found a bound for such coupled sums in terms of the mean squares of the factors, and Montgomery and Soundararajan use it in exactly this way~\cite[Lemma~1]{MS2004}. We state it and give its proof, which is that of~\cite{MV1986}.

For a positive integer $q$ let
\begin{equation*}
\mathcal{C}(q) = \{a/q : a \in \mathbb{Z}\}/\mathbb{Z},
\end{equation*}
the subgroup of $\mathbb{T}$ of order $q$, and let $\mathcal{R}(q) \subseteq \mathcal{C}(q)$ consist of the classes $a/q$ with $(a, q) = 1$; these sets $\mathcal{R}(q)$ of classes are not to be confused with the sets $\mathcal{R} \subseteq [H]$ of Section~\ref{sec-reduction-to-centered-sums}.

\begin{lemma}
\label{lem-montgomery-vaughan-fundamental}
Let $r \ge 1$, let $q_{1}, \ldots, q_{r}$ be squarefree positive integers, let $q = [q_{1}, \ldots, q_{r}]$, and suppose that every prime factor of $q$ divides at least two of the $q_{i}$. For $1 \le i \le r$ let $G_{i}$ be a complex-valued function on $\mathcal{C}(q_{i})$. Then
\begin{equation*}
\left| \sum_{\substack{\rho_{i} \, \in \, \mathcal{C}(q_{i}) \ (1 \, \le \, i \, \le \, r) \\ \rho_{1} + \cdots + \rho_{r} \, = \, 0}} G_{1}(\rho_{1}) \cdots G_{r}(\rho_{r}) \right| \le \frac{1}{q} \prod_{i \, = \, 1}^{r} \left(q_{i} \sum_{\rho \, \in \, \mathcal{C}(q_{i})} |G_{i}(\rho)|^{2}\right)^{1/2}.
\end{equation*}
\end{lemma}

The hypothesis on the prime factors of $q$ costs nothing in our applications, where each $G_{i}$ vanishes off $\mathcal{R}(q_{i})$. If a prime $p$ divides $q_{1}$ but none of $q_{2}, \ldots, q_{r}$, then
\begin{equation*}
\rho_{1} = -(\rho_{2} + \cdots + \rho_{r}) \in \mathcal{C}(q_{1}/p),
\end{equation*}
which does not meet $\mathcal{R}(q_{1})$, so the sum is $0$. For a function on $\mathcal{R}(q_{i})$ only, such as the factor $e(a_{i} h_{i}/q_{i})$ of the summand of \eqref{eq-def-hardy-littlewood-coefficient}, we extend it by $0$ to $\mathcal{C}(q_{i})$.

\begin{proof}
Replacing each $G_{i}$ by $|G_{i}|$ can only increase the left-hand side, so we may assume that $G_{i} \ge 0$. We induct on $r$. If $r = 1$, every prime factor of $q_{1}$ would have to divide two of the $q_{i}$, so $q_{1} = 1$, and both sides equal $G_{1}(0)$. If $r = 2$, then $q_{1} = q_{2} = q$, the condition is $\rho_{2} = -\rho_{1}$, and the bound is Cauchy's inequality.

Let $r \ge 3$. Put $d = (q_{1}, q_{2})$ and $s = (d, q_{3} \cdots q_{r})$, and write
\begin{equation*}
\begin{aligned}
d &= st, \\
q_{1} &= d q_{1}', \\
q_{2} &= d q_{2}',
\end{aligned}
\end{equation*}
so that $(t, q_{3} \cdots q_{r}) = 1$. As the $q_{i}$ are squarefree, $q_{1}'$, $q_{2}'$, and $d$ are pairwise coprime. By the Chinese remainder theorem each $\rho_{1} \in \mathcal{C}(q_{1})$ is uniquely
\begin{equation*}
\rho_{1} = \rho_{1}' + \delta \qquad (\rho_{1}' \in \mathcal{C}(q_{1}'), \ \delta \in \mathcal{C}(d)),
\end{equation*}
and similarly $\rho_{2} = \rho_{2}' + \delta_{2}$. Suppose that $\rho_{1} + \cdots + \rho_{r} = 0$. Then
\begin{equation*}
\rho_{1} + \rho_{2} = -(\rho_{3} + \cdots + \rho_{r}) \in \mathcal{C}([q_{3}, \ldots, q_{r}]),
\end{equation*}
whose order is prime to $t$, so the component of $\delta + \delta_{2}$ in $\mathcal{C}(t)$ is $0$, that is, $\sigma := \delta + \delta_{2}$ lies in $\mathcal{C}(s)$. Hence
\begin{equation*}
\rho_{1} + \rho_{2} = \rho_{1}' + \rho_{2}' + \sigma \in \mathcal{C}(q^{*}),
\end{equation*}
where $q^{*} = q_{1}' q_{2}' s$, and each $\rho^{*} \in \mathcal{C}(q^{*})$ is uniquely of the form $\rho_{1}' + \rho_{2}' + \sigma$ with $\rho_{i}' \in \mathcal{C}(q_{i}')$ and $\sigma \in \mathcal{C}(s)$. Put
\begin{equation*}
G^{*}(\rho^{*}) = \sum_{\delta \, \in \, \mathcal{C}(d)} G_{1}(\rho_{1}' + \delta) \, G_{2}(\rho_{2}' + \sigma - \delta).
\end{equation*}
The pairs $(\rho_{1}, \rho_{2})$ with $\rho_{1} + \rho_{2} = \rho^{*}$ are exactly the pairs $(\rho_{1}' + \delta, \rho_{2}' + \sigma - \delta)$ with $\delta \in \mathcal{C}(d)$, so the sum in the lemma equals
\begin{equation*}
\sum_{\substack{\rho^{*} \, \in \, \mathcal{C}(q^{*}), \ \rho_{i} \, \in \, \mathcal{C}(q_{i}) \ (3 \, \le \, i \, \le \, r) \\ \rho^{*} + \rho_{3} + \cdots + \rho_{r} \, = \, 0}} G^{*}(\rho^{*}) \, G_{3}(\rho_{3}) \cdots G_{r}(\rho_{r}).
\end{equation*}

The moduli $q^{*}, q_{3}, \ldots, q_{r}$ are squarefree, and their least common multiple is $q/t$. Every prime factor $p$ of $q/t$ divides two of them: if $p \mid s$, then $p$ divides $q^{*}$ and some $q_{j}$ with $j \ge 3$; if $p \mid q_{1}'$ or $p \mid q_{2}'$, then $p$ divides $q^{*}$ and, by the hypothesis, some $q_{j}$ with $j \ge 3$; and if $p \nmid q_{1} q_{2}$, then $p$ divides two of $q_{3}, \ldots, q_{r}$. The primes $p \mid t$ divide neither $q^{*}$ nor any $q_{j}$ with $j \ge 3$. By the inductive hypothesis, the sum is at most
\begin{equation*}
\frac{t}{q} \left(q^{*} \sum_{\rho^{*} \, \in \, \mathcal{C}(q^{*})} G^{*}(\rho^{*})^{2}\right)^{1/2} \prod_{i \, = \, 3}^{r} \left(q_{i} \sum_{\rho \, \in \, \mathcal{C}(q_{i})} G_{i}(\rho)^{2}\right)^{1/2}.
\end{equation*}

By Cauchy's inequality,
\begin{equation*}
G^{*}(\rho^{*})^{2} \le \sum_{\delta} G_{1}(\rho_{1}' + \delta)^{2} \sum_{\delta} G_{2}(\rho_{2}' + \sigma - \delta)^{2}.
\end{equation*}
Summed over $\rho_{1}'$, the first factor gives
\begin{equation*}
\sum_{\rho \, \in \, \mathcal{C}(q_{1})} G_{1}(\rho)^{2};
\end{equation*}
for each $\sigma$, the second factor summed over $\rho_{2}'$ gives
\begin{equation*}
\sum_{\rho \, \in \, \mathcal{C}(q_{2})} G_{2}(\rho)^{2},
\end{equation*}
since $\delta \mapsto \sigma - \delta$ permutes $\mathcal{C}(d)$. Summing over the $s$ values of $\sigma$,
\begin{equation*}
\sum_{\rho^{*} \, \in \, \mathcal{C}(q^{*})} G^{*}(\rho^{*})^{2} \le s \sum_{\rho \, \in \, \mathcal{C}(q_{1})} G_{1}(\rho)^{2} \sum_{\rho \, \in \, \mathcal{C}(q_{2})} G_{2}(\rho)^{2}.
\end{equation*}
Finally
\begin{equation*}
t^{2} q^{*} s = t^{2} s^{2} q_{1}' q_{2}' = q_{1} q_{2},
\end{equation*}
and the lemma follows.
\end{proof}

The bound is sharp: equality holds when every $G_{i}$ is constant, and also in some cases where the $G_{i}$ are paired~\cite[p.~314]{MV1986}. The right-hand side involves only the mean squares of the $G_{i}$, which Parseval's identity controls when the $G_{i}$ are exponential sums, and the factor $1/q$ accounts for the constraint $\rho_{1} + \cdots + \rho_{r} = 0$.

\subsection{The centered series as a series}
\label{subsec-the-centered-series-as-a-series}

Let $r \ge 1$, let $(h_{1}, \ldots, h_{r})$ be a tuple of distinct integers, and let $T(q_{1}, \ldots, q_{r})$ be the terms of the series of Section~\ref{sec-the-series-of-hardy-and-littlewood} for this tuple. Subtracting the proper subsets removes exactly the terms in which some $q_{i}$ is $1$.

\begin{lemma}
\label{lem-centred-series}
With this notation,
\begin{equation*}
\mathfrak{S}_{0}(\{h_{1}, \ldots, h_{r}\}) = \sum_{q_{1}, \ldots, q_{r} \, > \, 1} T(q_{1}, \ldots, q_{r}),
\end{equation*}
the series converging absolutely. Moreover, for every real $y$,
\begin{equation*}
\sum_{\substack{q_{1}, \ldots, q_{r} \, > \, 1 \\ q_{1}, \ldots, q_{r} \, \mid \, P(y)}} T(q_{1}, \ldots, q_{r}) = \sum_{\mathcal{J} \, \subseteq \, \{1, \ldots, r\}} (-1)^{r - \#\mathcal{J}} \, \mathfrak{S}_{\le y}(\{h_{j} : j \in \mathcal{J}\}).
\end{equation*}
\end{lemma}

\begin{proof}
For $\mathcal{J} \subseteq \{1, \ldots, r\}$, the terms $T(q_{1}, \ldots, q_{r})$ with $q_{i} = 1$ for every $i \notin \mathcal{J}$ are the terms of the series for the tuple $(h_{j})_{j \in \mathcal{J}}$: in \eqref{eq-def-hardy-littlewood-coefficient} a modulus $q_{i} = 1$ forces $a_{i} = 0$, and $\mu(1)/\phi(1) = 1$. (For $\mathcal{J} = \emptyset$ the only term is $T(1, \ldots, 1) = 1 = \mathfrak{S}(\emptyset)$.) By Theorem~\ref{thm-hardy-littlewood-series}, their sum is $\mathfrak{S}(\{h_{j} : j \in \mathcal{J}\})$, and their sum over the tuples dividing $P(y)$ is $\mathfrak{S}_{\le y}(\{h_{j} : j \in \mathcal{J}\})$. Insert these into \eqref{eq-def-centred-singular-series} and interchange the sums, which is allowed by absolute convergence. A term $T(q_{1}, \ldots, q_{r})$ with $\mathcal{I} = \{i : q_{i} > 1\}$ occurs for the sets $\mathcal{J} \supseteq \mathcal{I}$, with total coefficient
\begin{equation*}
\sum_{\mathcal{I} \, \subseteq \, \mathcal{J}} (-1)^{r - \#\mathcal{J}} = (1 - 1)^{r - \#\mathcal{I}},
\end{equation*}
which is $1$ if $\mathcal{I} = \{1, \ldots, r\}$ and $0$ otherwise.
\end{proof}

Montgomery~\cite[(34), (35)]{MON2010} takes this series as the definition of $\mathfrak{S}_{0}$; Lemma~\ref{lem-singular-series-as-sum-of-centred} then follows by sorting the terms of the series~\eqref{eq-hardy-littlewood-series} according to the set of indices $i$ with $q_{i} > 1$.

\begin{lemma}
\label{lem-centred-series-truncation}
Let $H \ge 3$, let $h_{1}, \ldots, h_{r}$ be distinct elements of $[H]$, and let $y \ge H$. Then
\begin{equation*}
\left| \mathfrak{S}_{0}(\{h_{1}, \ldots, h_{r}\}) - \sum_{\substack{q_{1}, \ldots, q_{r} \, > \, 1 \\ q_{1}, \ldots, q_{r} \, \mid \, P(y)}} T(q_{1}, \ldots, q_{r}) \right| \le \frac{2^{r + 1} r^{2}}{y} \left(r^{2} \log H\right)^{r - 1}.
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem-centred-series} and \eqref{eq-def-centred-singular-series}, the difference is
\begin{equation*}
\sum_{\mathcal{J}} \pm (\mathfrak{S}(\mathcal{H}_{\mathcal{J}}) - \mathfrak{S}_{\le y}(\mathcal{H}_{\mathcal{J}})),
\end{equation*}
with $\mathcal{H}_{\mathcal{J}} = \{h_{j} : j \in \mathcal{J}\}$. The terms with $\#\mathcal{J} \le 1$ vanish, and by Lemma~\ref{lem-hardy-littlewood-truncation} each of the others is at most
\begin{equation*}
\frac{2j^{2}}{y} \left(j^{2} \log H\right)^{j - 1} \le \frac{2r^{2}}{y} \left(r^{2} \log H\right)^{r - 1}
\end{equation*}
in absolute value, where $j = \#\mathcal{J} \le r$ and $r^{2} \log H \ge 1$. There are $2^{r}$ sets $\mathcal{J}$.
\end{proof}

This is~\cite[(45)]{MS2004}, where the error is $O_{r}((\log y)^{r - 2}/y)$. Only the finite identity of Lemma~\ref{lem-centred-series} and this truncation are used below; the infinite series is not needed.

\subsection{Removing distinctness}
\label{subsec-removing-distinctness}

Summing the centered series over the $r$-element sets $\mathcal{R} \subseteq [H]$ means summing its terms $T(q_{1}, \ldots, q_{r})$ over the tuples of distinct shifts, each set being listed in $r!$ orders, and the condition that the shifts be distinct couples them. Montgomery and Soundararajan remove it by expanding
\begin{equation*}
\prod_{i \, < \, j} (1 - \delta_{ij}),
\end{equation*}
where $\delta_{ij}$ is $1$ if $h_{i} = h_{j}$ and $0$ otherwise~\cite[(52)]{MS2004}. The result is an expansion over set partitions, whose coefficients we need explicitly.

For a partition $\mathcal{P}$ of $\{1, \ldots, r\}$ into blocks and a tuple $(h_{1}, \ldots, h_{r})$, let $D_{\mathcal{P}}(h_{1}, \ldots, h_{r})$ be $1$ if $h_{i} = h_{j}$ whenever $i$ and $j$ lie in the same block, and $0$ otherwise; distinct blocks may take equal values.

\begin{lemma}
\label{lem-distinctness-by-partitions}
For every tuple $(h_{1}, \ldots, h_{r})$,
\begin{equation*}
\mathbf{1}_{h_{1}, \ldots, h_{r} \text{ distinct}} = \sum_{\mathcal{P}} w(\mathcal{P}) D_{\mathcal{P}}(h_{1}, \ldots, h_{r}),
\end{equation*}
the sum being over the partitions $\mathcal{P}$ of $\{1, \ldots, r\}$, where
\begin{equation*}
w(\mathcal{P}) := \prod_{B \, \in \, \mathcal{P}} (-1)^{\#B - 1} (\#B - 1)!.
\end{equation*}
Moreover
\begin{equation*}
\sum_{\mathcal{P}} |w(\mathcal{P})| = r!.
\end{equation*}
\end{lemma}

\begin{proof}
Consider $\sum_{\sigma} \operatorname{sgn} \sigma$ over the permutations $\sigma$ of $\{1, \ldots, r\}$ with $h_{\sigma(i)} = h_{i}$ for every $i$. These permutations form the product of the symmetric groups on the classes of indices with equal $h_{i}$. If some class has at least two elements, multiplying by the transposition of two of them splits the permutations into pairs of opposite sign, and the sum is $0$; otherwise only the identity occurs, and the sum is $1$. Thus the sum is the left-hand side.

Now group the permutations by the partition $\mathcal{P}$ of $\{1, \ldots, r\}$ into the supports of their cycles. A permutation with cycle partition $\mathcal{P}$ fixes $(h_{1}, \ldots, h_{r})$ if and only if each cycle lies in a class of equal values, that is, if and only if $D_{\mathcal{P}}(h_{1}, \ldots, h_{r}) = 1$. There are $\prod_{B} (\#B - 1)!$ permutations with cycle partition $\mathcal{P}$, each of sign $\prod_{B} (-1)^{\#B - 1}$, which gives the identity. Finally $\sum_{\mathcal{P}} |w(\mathcal{P})|$ counts every permutation once.
\end{proof}

This is the M\"obius function of the lattice of partitions~\cite[Example~3.10.4]{STA2012}, already met in the inversion after Proposition~\ref{prop-variants-of-the-sum}, and the lemma is a case of M\"obius inversion~\cite[Proposition~3.7.2]{STA2012}. That the weights $|w(\mathcal{P})|$ add up to exactly $r!$ is what keeps the passage from tuples to sets free of cost.

\subsection{Exponential sums over an interval}
\label{subsec-exponential-sums-over-an-interval}

Let
\begin{equation*}
\begin{aligned}
E(x) &:= \sum_{h \, = \, 1}^{H} e(h x), \\
F(x) &:= \min\{H, 1/\|x\|\},
\end{aligned}
\end{equation*}
where $F(x) = H$ when $x \in \mathbb{Z}$. These are functions on $\mathbb{T}$, and this $E$ has nothing to do with the error term $E_{k}(H)$. Summing the geometric series and using $|\sin \pi x| \ge 2 \|x\|$, we have $|E(x)| \le F(x)$.

\begin{lemma}
\label{lem-interval-exponential-sum-mean-square}
For every integer $q \ge 2$,
\begin{equation*}
\sum_{a \, = \, 1}^{q - 1} F(a/q)^{2} \le 4 q \min\{q, H\}.
\end{equation*}
\end{lemma}

\begin{proof}
Let $m = \min\{q, H\}$. As $\|a/q\| = \|(q - a)/q\|$, and $\|a/q\| = a/q$ for $a \le q/2$, the sum is at most
\begin{equation*}
2 \sum_{n \, \ge \, 1} f(n)
\end{equation*}
with
\begin{equation*}
f(t) = \min\{m, q/t\}^{2};
\end{equation*}
note that $\min\{H, q/n\} = \min\{m, q/n\}$ because $q/n \le q$. Since $f$ is nonincreasing,
\begin{equation*}
\sum_{n \, \ge \, 1} f(n) \le \int_{0}^{\infty} f(t) \, dt = m^{2} \cdot \frac{q}{m} + \int_{q/m}^{\infty} q^{2} t^{-2} \, dt = 2qm.
\end{equation*}
\end{proof}

This is the first bound of~\cite[Lemma~4]{MV1986}, with an explicit constant.

\subsection{The expansion over partitions}
\label{subsec-the-expansion-over-partitions}

We now truncate the centered series, sum it over the subsets of $[H]$, and expand the result over partitions by Lemma~\ref{lem-distinctness-by-partitions}. We do this for any number of shifts and any truncation, since Appendices~\ref{app-the-fourth-centered-sum}, \ref{app-the-third-centered-sum}, and~\ref{app-the-asymptotic-formula-for-the-third-centered-sum} use the expansion again.

Let $r \ge 1$ be an integer and $y$ a real number. For a set $\mathcal{R}$ of $r$ integers, listed in some order as $(h_{1}, \ldots, h_{r})$, let
\begin{equation*}
\mathfrak{S}_{0}^{(y)}(\mathcal{R}) := \sum_{\substack{q_{1}, \ldots, q_{r} \, > \, 1 \\ q_{1}, \ldots, q_{r} \, \mid \, P(y)}} T(q_{1}, \ldots, q_{r}),
\end{equation*}
where $T(q_{1}, \ldots, q_{r})$ are the terms of the series for this tuple, as in Subsection~\ref{subsec-the-centered-series-as-a-series}; the sum is finite, and by Lemma~\ref{lem-centred-series} it does not depend on the order. For an integer $H \ge 1$, the truncated centered sum is
\begin{equation}
\label{eq-def-truncated-centred-sum}
R_{r}^{(y)}(H) := \sum_{\substack{\mathcal{R} \, \subseteq \, [H] \\ \#\mathcal{R} \, = \, r}} \mathfrak{S}_{0}^{(y)}(\mathcal{R}).
\end{equation}
For a partition $\mathcal{P}$ of $\{1, \ldots, r\}$ and positive integers $q_{1}, \ldots, q_{r}$, let
\begin{equation*}
U_{\mathcal{P}}(q_{1}, \ldots, q_{r}) := \sum_{\substack{\rho_{i} \, \in \, \mathcal{R}(q_{i}) \ (1 \, \le \, i \, \le \, r) \\ \rho_{1} + \cdots + \rho_{r} \, = \, 0}} \prod_{B \, \in \, \mathcal{P}} E\left(\sum_{i \, \in \, B} \rho_{i}\right),
\end{equation*}
which depends on $H$ through the exponential sum $E$.

\begin{lemma}
\label{lem-centred-sum-partition-expansion}
Let $r \ge 1$ and $H \ge 1$ be integers and $y$ a real number.

(a) We have
\begin{equation}
\label{eq-centred-sum-partition-expansion}
r! \, R_{r}^{(y)}(H) = \sum_{\mathcal{P}} w(\mathcal{P}) \sum_{\substack{q_{1}, \ldots, q_{r} \, > \, 1 \\ q_{1}, \ldots, q_{r} \, \mid \, P(y)}} \frac{\mu(q_{1}) \cdots \mu(q_{r})}{\phi(q_{1}) \cdots \phi(q_{r})} \, U_{\mathcal{P}}(q_{1}, \ldots, q_{r}),
\end{equation}
the outer sum being over the partitions $\mathcal{P}$ of $\{1, \ldots, r\}$, with the weights $w(\mathcal{P})$ of Lemma~\ref{lem-distinctness-by-partitions}.

(b) Let $\mathcal{P}$ be a partition of $\{1, \ldots, r\}$ with $s$ blocks of one element and $b$ blocks of at least two, and let $q_{1}, \ldots, q_{r} > 1$ be squarefree. If some prime divides exactly one of the $q_{i}$, then $U_{\mathcal{P}}(q_{1}, \ldots, q_{r}) = 0$. In every case,
\begin{equation}
\label{eq-one-partition-bound}
|U_{\mathcal{P}}(q_{1}, \ldots, q_{r})| \le 2^{s} H^{s/2 + b} \, \frac{q_{1} \cdots q_{r}}{[q_{1}, \ldots, q_{r}]} \le 2^{r} H^{r/2} \, \frac{q_{1} \cdots q_{r}}{[q_{1}, \ldots, q_{r}]}.
\end{equation}
\end{lemma}

\begin{proof}
(a) Each set is listed in $r!$ orders, so $r! \, R_{r}^{(y)}(H)$ is the sum of $T(q_{1}, \ldots, q_{r})$ over the ordered tuples of distinct elements of $[H]$ and the moduli $q_{i} > 1$ dividing $P(y)$. (If $r > H$ there are no such tuples, and if $y < 2$ no such moduli; the sums are then empty, and what follows still holds.) Insert \eqref{eq-def-hardy-littlewood-coefficient}, write $\rho_{i} = a_{i}/q_{i} \in \mathcal{R}(q_{i})$, and expand the condition that the $h_{i}$ be distinct by Lemma~\ref{lem-distinctness-by-partitions}. For a partition $\mathcal{P}$,
\begin{equation*}
\sum_{(h_{1}, \ldots, h_{r}) \, \in \, [H]^{r}} D_{\mathcal{P}}(h_{1}, \ldots, h_{r}) \, e(\rho_{1} h_{1} + \cdots + \rho_{r} h_{r}) = \prod_{B \, \in \, \mathcal{P}} E\left(\sum_{i \, \in \, B} \rho_{i}\right),
\end{equation*}
since the shifts are equal within each block and independent across blocks. This gives~\eqref{eq-centred-sum-partition-expansion}; all the sums are finite.

(b) Let $q = [q_{1}, \ldots, q_{r}]$. If a prime $p \mid q$ divides only $q_{i}$, then $U_{\mathcal{P}} = 0$: multiplying $\sum_{j} a_{j}/q_{j} \in \mathbb{Z}$ by $q$ and reducing modulo $p$ leaves $a_{i} q/q_{i} \equiv 0 \bmod p$, which is impossible since $p \nmid a_{i}$ and $p \nmid q/q_{i}$. Otherwise the hypothesis of Lemma~\ref{lem-montgomery-vaughan-fundamental} holds. Bound each factor $E$ of a block with at least two elements by $H$, and each factor $E(\rho_{i})$ of a block $\{i\}$ by $F(\rho_{i})$. Apply Lemma~\ref{lem-montgomery-vaughan-fundamental} with $G_{i}$ equal to $F$ on $\mathcal{R}(q_{i})$ for $i$ in a block $\{i\}$, equal to $1$ on $\mathcal{R}(q_{i})$ for the other $i$, and $0$ off $\mathcal{R}(q_{i})$. As $0 \notin \mathcal{R}(q_{i})$ when $q_{i} > 1$, Lemma~\ref{lem-interval-exponential-sum-mean-square} gives
\begin{equation*}
\begin{aligned}
q_{i} \sum_{\rho \, \in \, \mathcal{R}(q_{i})} F(\rho)^{2} &\le 4 q_{i}^{2} H && \text{in the first case,} \\
q_{i} \phi(q_{i}) &\le q_{i}^{2} && \text{in the second.}
\end{aligned}
\end{equation*}
Hence
\begin{equation*}
|U_{\mathcal{P}}(q_{1}, \ldots, q_{r})| \le H^{b} \cdot \frac{1}{q} \, 2^{s} H^{s/2} q_{1} \cdots q_{r},
\end{equation*}
which is the first bound of~\eqref{eq-one-partition-bound}, and the second follows, since $s \le r$ and $s/2 + b \le r/2$. Equality $s/2 + b = r/2$ holds exactly when every block has one or two elements.
\end{proof}

In~\eqref{eq-centred-sum-partition-expansion} we call the sum over the moduli the \emph{term} of the partition $\mathcal{P}$; it enters with the weight $w(\mathcal{P})$.

\subsection{The sum over moduli}
\label{subsec-the-sum-over-moduli}

In the proof of Proposition~\ref{prop-centred-sum-bound}, the bound for each partition leads to a sum over tuples of moduli, which we estimate here with the dependence on $r$ explicit.

\begin{lemma}
\label{lem-sum-over-moduli}
Let $r \ge 1$ and let $Q$ be a squarefree positive integer. Then
\begin{equation*}
\sum_{q_{1}, \ldots, q_{r} \, \mid \, Q} \frac{1}{[q_{1}, \ldots, q_{r}]} \prod_{i \, = \, 1}^{r} \frac{q_{i}}{\phi(q_{i})} \le \kappa(Q)^{2^{r} - 1}.
\end{equation*}
In particular, for $y \ge 3$ the sum with $Q = P(y)$ is at most $(15 \log y)^{2^{r} - 1}$.
\end{lemma}

\begin{proof}
The summand is a product over the primes $p \mid Q$ of its $p$-parts, as in \eqref{eq-hardy-littlewood-sum-as-product}, so the sum is a product of local factors. At $p$, with $u = p/(p - 1)$, a set of $j \ge 1$ indices $i$ with $p \mid q_{i}$ contributes $u^{j}/p$, and the local factor is
\begin{equation*}
1 + \frac{(1 + u)^{r} - 1}{p}.
\end{equation*}
Since $u \ge 1$, we have $1 + u \le 1 + u^{2^{j}}$ for every $j \ge 0$, so
\begin{equation*}
(1 + u)^{r} \le \prod_{j \, = \, 0}^{r - 1} \left(1 + u^{2^{j}}\right) = \frac{u^{2^{r}} - 1}{u - 1},
\end{equation*}
the product telescoping after multiplication by $u - 1$. As $1/p = (u - 1)/u$, the local factor is at most
\begin{equation*}
1 + \frac{u - 1}{u} \left(\frac{u^{2^{r}} - 1}{u - 1} - 1\right) = 1 + \frac{u^{2^{r}} - u}{u} = u^{2^{r} - 1}.
\end{equation*}
Hence the sum is at most
\begin{equation*}
\prod_{p \, \mid \, Q} \left(1 - \frac{1}{p}\right)^{-(2^{r} - 1)} = \kappa(Q)^{2^{r} - 1}.
\end{equation*}
For $Q = P(y)$ this is at most $(15 \log y)^{2^{r} - 1}$, by Lemma~\ref{lem-mertens-product-elementary}.
\end{proof}

The local bound $u^{2^{r} - 1}$ holds for the small primes, $p \le r$, as well as the large ones, so the sum over moduli with $Q = P(y)$ is at most
\begin{equation*}
\prod_{p \, \le \, y} \left(1 - \frac{1}{p}\right)^{-(2^{r} - 1)},
\end{equation*}
with no further dependence on $r$. The exponent $2^{r} - 1$ is the right one: the local factor at $p$ is $1 + (2^{r} - 1)/p + O_{r}(p^{-2})$, so for fixed $r$ both this product and the sum itself are $\asymp_{r} (\log y)^{2^{r} - 1}$, by Mertens' theorem. Montgomery and Soundararajan bound the same sum by $(\log h)^{2^{k}}$ (their $h$ is our $H$) with an unspecified dependence on $k$~\cite[p.~606]{MS2004}.

\subsection{Proof of Proposition~\ref{prop-centred-sum-bound}}
\label{subsec-proof-of-prop-centred-sum-bound}

The proof puts the pieces together: we truncate the centered series, expand the truncated sum over partitions by Lemma~\ref{lem-centred-sum-partition-expansion}, and sum the bound for each partition over the moduli by Lemma~\ref{lem-sum-over-moduli}.

\begin{proof}[Proof of Proposition~\ref{prop-centred-sum-bound}]
Let $r \ge 3$ and $H \ge 3$; we prove the bound. If $r > H$, then $R_{r}(H) = 0$, so let $r \le H$, and put $y = H^{r + 1}$ and $K = 2^{r} - 1$, so that $2r \le K$.

\proofstep{Truncation} Let $R_{r}^{(y)}(H)$ be the truncated centered sum~\eqref{eq-def-truncated-centred-sum}. By Lemma~\ref{lem-centred-series-truncation}, summed over the $\binom{H}{r} \le H^{r}/r!$ sets,
\begin{equation*}
\left|R_{r}(H) - R_{r}^{(y)}(H)\right| \le \frac{H^{r}}{r!} \cdot \frac{2^{r + 1} r^{2}}{H^{r + 1}} \left(r^{2} \log H\right)^{r - 1} \le \frac{2^{r + 1} r^{2r} (\log H)^{r - 1}}{r!} \le (2 r \log H)^{K},
\end{equation*}
since
\begin{equation*}
2^{r + 1} r^{2r} \le (2r)^{2r} \le (2r)^{K}
\end{equation*}
and $\log H \ge 1$.

\proofstep{Conclusion} By Lemma~\ref{lem-centred-sum-partition-expansion}, Lemma~\ref{lem-distinctness-by-partitions}, and Lemma~\ref{lem-sum-over-moduli}, after allowing $q_{i} = 1$ in the sum over moduli,
\begin{equation*}
|R_{r}^{(y)}(H)| \le \frac{1}{r!} \sum_{\mathcal{P}} |w(\mathcal{P})| \cdot 2^{r} H^{r/2} \sum_{q_{1}, \ldots, q_{r} \, \mid \, P(y)} \frac{1}{[q_{1}, \ldots, q_{r}]} \prod_{i \, = \, 1}^{r} \frac{q_{i}}{\phi(q_{i})} \le 2^{r} H^{r/2} (15 \log y)^{K}.
\end{equation*}
Here
\begin{equation*}
\log y = (r + 1) \log H \le \frac{4}{3} r \log H,
\end{equation*}
so $15 \log y \le 20 r \log H$, and $2^{r} \le 2^{K/2}$ because $2r \le K$; thus
\begin{equation*}
|R_{r}^{(y)}(H)| \le (20 \sqrt{2} \, r \log H)^{K} H^{r/2}.
\end{equation*}
Adding the truncation error, and using $H^{r/2} \ge 1$ and $(20 \sqrt{2})^{K} + 2^{K} \le 32^{K}$, we obtain
\begin{equation*}
|R_{r}(H)| \le (32 r \log H)^{K} H^{r/2}.
\end{equation*}
\end{proof}

The proof gives a little more: the partitions with a block of three or more elements contribute
\begin{equation*}
O\left((c r \log H)^{2^{r} - 1} H^{(r - 1)/2}\right),
\end{equation*}
as Montgomery and Soundararajan observe~\cite[p.~606]{MS2004}, and so, for even $r$, the main contribution comes from partitions into singletons and pairs. Montgomery and Soundararajan evaluate this contribution asymptotically, which gives the Gaussian main term of their Theorem~2~\cite{MS2004}. We carry out this evaluation for $r = 4$ in Appendix~\ref{app-the-fourth-centered-sum}.

\section{Beyond Montgomery and Soundararajan}
\label{sec-beyond-montgomery-and-soundararajan}

The bound of Proposition~\ref{prop-centred-sum-bound} for the triple sum, $R_{3}(H) \ll H^{3/2} (\log H)^{7}$, is what limits Theorem~\ref{thm-montgomery-soundararajan} once the pair sum is kept exact. Kuperberg proved~\cite[Theorem~1.2]{KUP2025} that
\begin{equation}
\label{eq-kuperberg-triple-bound}
R_{3}(H) \ll H (\log H)^{5} \qquad (H \ge 4),
\end{equation}
and de la Bret\`eche~\cite[Th\'eor\`eme~1.1]{DEL2026} that
\begin{equation}
\label{eq-de-la-breteche-triple-asymptotic}
R_{3}(H) = \frac{3}{8} H (\log H)^{2} + O\left(H \log H \, (\log_{2} H)^{10}\right) \qquad (H \ge 3),
\end{equation}
with $(\log_{2} H)^{12}$ in place of $(\log_{2} H)^{10}$ (the exponent $10$ is that of the proof in Appendix~\ref{app-the-asymptotic-formula-for-the-third-centered-sum}); both state their results for the sum over ordered triples, which is $6 R_{3}(H)$, and de la Bret\`eche defines the centered series by the series of Lemma~\ref{lem-centred-series}. For the fourth centered sum, Montgomery and Soundararajan~\cite[Theorem~2]{MS2004} proved an asymptotic formula, which for the sum over ordered quadruples, $24 R_{4}(H)$, reads
\begin{equation*}
3 L(H)^{2} + O_{\epsilon}\left(H^{2 - 1/28 + \epsilon}\right).
\end{equation*}
With $\epsilon = 1/56$,
\begin{equation}
\label{eq-montgomery-soundararajan-quadruple-asymptotic}
R_{4}(H) = \frac{1}{8} L(H)^{2} + O\left(H^{2 - 1/56}\right) \qquad (H \ge 2).
\end{equation}
The implied constants in~\eqref{eq-kuperberg-triple-bound}--\eqref{eq-montgomery-soundararajan-quadruple-asymptotic} are absolute.

All three are proved in the appendices. Appendix~\ref{app-the-third-centered-sum} proves the first, for $H \ge 3$ (Theorem~\ref{thm-third-centred-sum}), following Kuperberg, with a counting argument of Bloom and Kuperberg~\cite[Section~2.2]{BK2025} for the small moduli. Appendix~\ref{app-the-asymptotic-formula-for-the-third-centered-sum} proves the second, following de la Bret\`eche, with one input cited. Appendix~\ref{app-the-fourth-centered-sum} proves the third, for $H \ge 3$, in the stronger forms
\begin{equation*}
\begin{aligned}
R_{4}(H) &= \frac{1}{2} R_{2}(H)^{2} + O_{\epsilon}\left(H^{2 - 1/18 + \epsilon}\right), \\
R_{4}(H) &= \frac{1}{8} L(H)^{2} + O\left(H^{2 - 1/19}\right)
\end{aligned}
\end{equation*}
(Theorem~\ref{thm-fourth-centred-sum}). With them we prove the following.

\begin{theorem}
\label{thm-third-order-term}
For all integers $k \ge 3$ and $H \ge 3$,
\begin{equation*}
\begin{aligned}
S_{k}(H) &= \binom{H}{k} + \binom{H - 2}{k - 2} \left(S_{2}(H) - \binom{H}{2}\right) \\
&\quad + \frac{3}{8} \binom{H - 3}{k - 3} H (\log H)^{2} + \frac{1}{8} \binom{H - 4}{k - 4} L(H)^{2} + E_{k}'(H),
\end{aligned}
\end{equation*}
where
\begin{equation}
\label{eq-third-order-term-error}
\begin{aligned}
E_{k}'(H) &= O\left(\binom{H - 3}{k - 3} H \log H \, (\log_{2} H)^{10} + \binom{H - 4}{k - 4} H^{2 - 1/19}\right) \\
&\quad + O\left(\sum_{r \, = \, 5}^{k} \binom{H - r}{k - r} (32 r \log H)^{2^{r} - 1} H^{r/2}\right),
\end{aligned}
\end{equation}
the implied constants being absolute.
\end{theorem}

\begin{corollary}
\label{cor-third-order-term-fixed-k}
For each integer $k \ge 3$ and every integer $H \ge 3$,
\begin{equation*}
\begin{aligned}
S_{k}(H) &= \binom{H}{k} + \binom{H - 2}{k - 2} \left(S_{2}(H) - \binom{H}{2}\right) \\
&\quad + \frac{k}{8 (k - 3)!} H^{k - 2} (\log H)^{2} + O_{k}\left(H^{k - 2} \log H \, (\log_{2} H)^{10}\right).
\end{aligned}
\end{equation*}
\end{corollary}

\begin{corollary}
\label{cor-third-order-term-uniform}
There is an absolute constant $C$ such that, for all integers $k \ge 3$ and $H$ with $\log H \ge C k 2^{k}$,
\begin{equation*}
E_{k}'(H) = O\left(\binom{H - 3}{k - 3} H \log H \, (\log_{2} H)^{10}\right),
\end{equation*}
the implied constant being absolute.
\end{corollary}

\begin{theorem}
\label{thm-anchored-secondary-term}
For all integers $k \ge 1$ and $H \ge 3$,
\begin{equation*}
S_{0, k}(H) = \binom{H}{k} - \frac{1}{2} \binom{H - 2}{k - 2} L(H) - \frac{1}{2} \binom{H - 1}{k - 1} \log H + E_{0, k}(H),
\end{equation*}
where
\begin{equation}
\label{eq-anchored-secondary-term-error}
\begin{aligned}
E_{0, k}(H) &= E_{k}(H) + O\left(\binom{H - 1}{k - 1} (\log H)^{2/3}\right) + O\left(\binom{H - 2}{k - 2} H^{7/8} + \binom{H - 3}{k - 3} H^{15/8}\right) \\
&\quad + O\left(\sum_{r \, = \, 4}^{k} \binom{H - r}{k - r} (64 (r + 1) \log(2H))^{2^{r + 1} - 1} H^{(r + 1)/2}\right),
\end{aligned}
\end{equation}
with $E_{k}(H)$ the error term of Theorem~\ref{thm-montgomery-soundararajan} for $k \ge 2$ and $E_{1}(H) = 0$, the implied constants being absolute.
\end{theorem}

\begin{corollary}
\label{cor-anchored-secondary-term-fixed-k}
For each positive integer $k$ and every integer $H \ge 3$,
\begin{equation*}
S_{0, k}(H) = \binom{H}{k} - \frac{k}{2 (k - 1)!} H^{k - 1} \log H + O_{k}\left(H^{k - 1} (\log H)^{2/3}\right).
\end{equation*}
\end{corollary}

\begin{corollary}
\label{cor-anchored-secondary-term-uniform}
There is an absolute constant $C$ such that, for all integers $k \ge 1$ and $H$ with $\log H \ge C k 2^{k}$,
\begin{equation*}
E_{0, k}(H) = O\left(\binom{H - 1}{k - 1} (\log H)^{2/3}\right),
\end{equation*}
the implied constant being absolute.
\end{corollary}

Since $L(H) \ge H \log H$ and
\begin{equation*}
\binom{H - 2}{k - 2} = \frac{k - 1}{H - 1} \binom{H - 1}{k - 1},
\end{equation*}
the two secondary terms together have absolute value at least
\begin{equation*}
\frac{k}{2} \binom{H - 1}{k - 1} \log H.
\end{equation*}
In the range of Corollary~\ref{cor-anchored-secondary-term-uniform}, therefore, they are known with relative error $O(k^{-1} (\log H)^{-1/3})$.

\begin{theorem}
\label{thm-error-term-from-pairs}
For all integers $k \ge 2$ and $H \ge 4$,
\begin{equation*}
E_{k}(H) = \binom{H - 2}{k - 2} E_{2}(H) + O_{k}\left(H^{k - 2} (\log H)^{5}\right).
\end{equation*}
\end{theorem}

\begin{corollary}
\label{cor-error-term-omega}
For each integer $k \ge 2$, as $H \to \infty$ through the integers,
\begin{equation*}
E_{k}(H) = \Omega_{\pm}\left(H^{k - 7/4}\right).
\end{equation*}
\end{corollary}

In Theorem~\ref{thm-third-order-term} the pair sum $S_{2}(H)$ is kept exact, and it must be. Its error term
\begin{equation}
\label{eq-pair-error-term}
E_{2}(H) = S_{2}(H) - \binom{H}{2} + \frac{1}{2} L(H) = R_{2}(H) + \frac{1}{2} L(H)
\end{equation}
is $\Omega_{\pm}(H^{1/4})$ (Corollary~\ref{cor-error-term-omega}), so $\binom{H - 2}{k - 2} E_{2}(H)$ is not $O_{k}(H^{k - 2} (\log H)^{2})$, the order of the third-order term. The theorem is therefore an estimate for the following difference, in which the term of order $H^{k - 1} \log H$ cancels, leaving a polynomial main term and the third-order term:
\begin{equation*}
\begin{aligned}
S_{k}(H) - \binom{H - 2}{k - 2} S_{2}(H) &= \binom{H}{k} - \binom{H - 2}{k - 2} \binom{H}{2} \\
&\quad + \frac{k}{8 (k - 3)!} H^{k - 2} (\log H)^{2} + O_{k}\left(H^{k - 2} \log H \, (\log_{2} H)^{10}\right).
\end{aligned}
\end{equation*}

The third-order term comes from the terms $r = 3$ and $r = 4$ of Lemma~\ref{lem-sum-in-terms-of-centred-sums}, which contribute $3/(8 (k - 3)!)$ and, for $k \ge 4$, $1/(8 (k - 4)!)$ to its coefficient; relative to $H^{k}/k!$ they are the two terms on the left of
\begin{equation*}
\frac{9}{4} \binom{k}{3} + 3 \binom{k}{4} = \frac{3k}{4} \binom{k}{3}.
\end{equation*}
The error term is that of~\eqref{eq-de-la-breteche-triple-asymptotic}. The third-order term is beyond what Montgomery and Soundararajan's methods give: their Theorem~2 gives no main term for odd $r$, and the bound
\begin{equation*}
R_{3}(H) \ll_{\epsilon} H^{3/2 - 1/21 + \epsilon}
\end{equation*}
that it gives for $r = 3$ exceeds $H (\log H)^{2}$.

For $S_{k + 1}(H)$ the error term of Corollary~\ref{cor-montgomery-soundararajan-fixed-k} is $O_{k}(H^{k - 1/2} (\log H)^{7})$, and this bound is larger than $H^{k - 1} \log H$. So differencing the theorem of Montgomery and Soundararajan, by Proposition~\ref{prop-variants-of-the-sum}(b), gives the main term of $S_{0, k}(H)$, as noted after that proposition, but not its secondary term; Theorem~\ref{thm-anchored-secondary-term} finds it directly.

For $k = 1$, Theorem~\ref{thm-anchored-secondary-term} is the estimate of Friedlander and Goldston for the unweighted pair sum (Theorem~\ref{thm-pair-sums}(b)). For $k \ge 2$ the secondary term has two sources of equal order: the secondary term of $S_{k}(H)$ in Theorem~\ref{thm-montgomery-soundararajan}, which contributes $1/(2 (k - 2)!)$ to the coefficient $k/(2 (k - 1)!)$ in Corollary~\ref{cor-anchored-secondary-term-fixed-k}, and the unweighted pair sum, which contributes $1/(2 (k - 1)!)$. The error term is that of the unweighted pair sum, and it is not $O_{k}(H^{k - 1})$ (Remark~\ref{rem-anchored-no-third-term}).

The proof decomposes $S_{0, k}(H)$ as $S_{k}(H)$ plus sums of the centered singular series over sets that contain $0$. These anchored centered sums are the increments of the sums $R_{r}(H)$ (Section~\ref{sec-reduction-to-centered-sums}). Averaging over $H$ and bounding the increments of the anchored sums reduces them to bounds for $R_{r}(H)$. The increments are sums of the centered singular series with two fixed elements, $0$ and $n$, and these have a power saving by Gallagher's argument.

Theorem~\ref{thm-error-term-from-pairs} concerns the error term $E_{k}(H)$ of Theorem~\ref{thm-montgomery-soundararajan}. By \eqref{eq-pair-error-term}, $E_{2}(H)$ is the error term of the weighted pair sum, and $E_{2}(H) = O(H^{1/2} \log H)$ by Proposition~\ref{prop-weighted-pair-sum}. For $k = 2$, Corollary~\ref{cor-error-term-omega} is a theorem of Goldston and Suriajaya on the pair sum, recalled in Subsection~\ref{subsec-the-size-of-the-error-term}; it shows that the exponent $k - 3/2$ in Corollary~\ref{cor-montgomery-soundararajan-fixed-k} cannot be lowered below $k - 7/4$.

Subsection~\ref{subsec-the-third-order-term} proves Theorem~\ref{thm-third-order-term} and its corollaries, Subsections~\ref{subsec-sums-with-fixed-elements} and~\ref{subsec-the-anchored-centered-sums-and-the-proof-of-thm-anchored-secondary-term} prove Theorem~\ref{thm-anchored-secondary-term} and its corollaries, and Subsection~\ref{subsec-the-size-of-the-error-term} proves Theorem~\ref{thm-error-term-from-pairs} and its corollary.

\subsection{The third-order term}
\label{subsec-the-third-order-term}

Theorem~\ref{thm-third-order-term} follows from the expansion of $S_{k}(H)$ in centered sums, with~\eqref{eq-de-la-breteche-triple-asymptotic} for $r = 3$, Theorem~\ref{thm-fourth-centred-sum} for $r = 4$, and Proposition~\ref{prop-centred-sum-bound} for $r \ge 5$.

\begin{proof}[Proof of Theorem~\ref{thm-third-order-term}]
By Lemma~\ref{lem-sum-in-terms-of-centred-sums}, since $R_{0}(H) = 1$, $R_{1}(H) = 0$, and $R_{2}(H) = S_{2}(H) - \binom{H}{2}$ (Section~\ref{sec-reduction-to-centered-sums}), we have
\begin{equation*}
S_{k}(H) = \binom{H}{k} + \binom{H - 2}{k - 2} \left(S_{2}(H) - \binom{H}{2}\right) + \sum_{r \, = \, 3}^{k} \binom{H - r}{k - r} R_{r}(H),
\end{equation*}
where the terms with $r > H$ vanish, since then $R_{r}(H) = 0$. The terms $r = 3$ and $r = 4$ are given by~\eqref{eq-de-la-breteche-triple-asymptotic} and by the second estimate of Theorem~\ref{thm-fourth-centred-sum}, with the first two error terms of~\eqref{eq-third-order-term-error}; for $k = 3$ the term $r = 4$ is absent, and so is its error term, since $\binom{H - 4}{-1} = 0$. Proposition~\ref{prop-centred-sum-bound} bounds the terms $r \ge 5$ by the last error term.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-third-order-term-fixed-k}]
For fixed $k$, since $\binom{H - r}{k - r} \le H^{k - r}$ for $r \le \min\{k, H\}$, the error terms of~\eqref{eq-third-order-term-error} are
\begin{equation*}
\begin{aligned}
&O_{k}\left(H^{k - 2} \log H \, (\log_{2} H)^{10}\right), \\
&O_{k}\left(H^{k - 2 - 1/19}\right), \\
&O_{k}\left(H^{k - 5/2} (\log H)^{2^{k} - 1}\right).
\end{aligned}
\end{equation*}
The first of these is positive for each of the finitely many $H$ with $3 \le H < 16$, as $0 < \log_{2} H < 1$ for these $H$; so all three are
\begin{equation*}
O_{k}\left(H^{k - 2} \log H \, (\log_{2} H)^{10}\right).
\end{equation*}
Moreover
\begin{equation*}
\begin{aligned}
\binom{H - 3}{k - 3} &= \frac{H^{k - 3}}{(k - 3)!} + O_{k}\left(H^{k - 4}\right), \\
\binom{H - 4}{k - 4} &= \frac{H^{k - 4}}{(k - 4)!} + O_{k}\left(H^{k - 5}\right) && (k \ge 4), \\
L(H)^{2} &= H^{2} (\log H)^{2} + O(H^{2} \log H).
\end{aligned}
\end{equation*}
So the two terms of order $H^{k - 2} (\log H)^{2}$ in Theorem~\ref{thm-third-order-term} are
\begin{equation*}
\begin{aligned}
&\left(\frac{3}{8 (k - 3)!} + \frac{1}{8 (k - 4)!}\right) H^{k - 2} (\log H)^{2} + O_{k}\left(H^{k - 2} \log H\right) \\
&\qquad = \frac{k}{8 (k - 3)!} H^{k - 2} (\log H)^{2} + O_{k}\left(H^{k - 2} \log H\right),
\end{aligned}
\end{equation*}
where for $k = 3$ the second fraction is absent and the identity still holds.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-third-order-term-uniform}]
Write $X = \log H$ and
\begin{equation*}
B = \binom{H - 3}{k - 3} H \log H.
\end{equation*}
We take $C \ge 200$, so that $k \le X$, $X \ge 400$, $H \ge 2k$, and $\log_{2} H \ge 1$. By Lemma~\ref{lem-uniformity-bookkeeping}(a),
\begin{equation*}
\binom{H - r - 1}{k - r - 1} \le \frac{2k}{H} \binom{H - r}{k - r} \qquad (1 \le r < k).
\end{equation*}
The term with $H^{2 - 1/19}$ is at most
\begin{equation*}
\frac{2k}{H} \binom{H - 3}{k - 3} H^{2 - 1/19} = \frac{2k}{X H^{1/19}} B \le B,
\end{equation*}
since $k \le X$ and $H^{1/19} = e^{X/19} \ge 2$. Let $k \ge 5$, and for $3 \le r \le k$ let $\tau_{r}$ be as in the proof of Corollary~\ref{cor-montgomery-soundararajan-uniform}. That proof shows that $\tau_{r + 1} \le \tau_{r}/2$ for $3 \le r < k$ once~\eqref{eq-uniformity-condition} holds, and it holds when $C$ is at least the constant of that corollary. So the sum in~\eqref{eq-third-order-term-error} is at most $2\tau_{5}$, and
\begin{equation*}
2\tau_{5} \le 2 \left(\frac{2k}{H}\right)^{2} \binom{H - 3}{k - 3} (160 X)^{31} H^{5/2} \le 8 \cdot 160^{31} X^{32} H^{-1/2} B \ll B,
\end{equation*}
since $X \ge 160 C$ when $k \ge 5$, and $X^{32} \le e^{X/2}$ for $X \ge 500$.
\end{proof}

\begin{remark}
\label{rem-third-order-term-inputs}
De la Bret\`eche's asymptotic~\eqref{eq-de-la-breteche-triple-asymptotic} implies Kuperberg's bound~\eqref{eq-kuperberg-triple-bound} with $(\log H)^{2}$ in place of $(\log H)^{5}$. We use Kuperberg's bound where a bound suffices, in Theorems~\ref{thm-anchored-secondary-term} and~\ref{thm-error-term-from-pairs}, because its proof is much shorter.

Theorem~\ref{thm-third-order-term} sharpens Theorem~\ref{thm-error-term-from-pairs} for $k \ge 3$: by \eqref{eq-pair-error-term}, Corollary~\ref{cor-third-order-term-fixed-k} reads
\begin{equation*}
E_{k}(H) = \binom{H - 2}{k - 2} E_{2}(H) + \frac{k}{8 (k - 3)!} H^{k - 2} (\log H)^{2} + O_{k}\left(H^{k - 2} \log H \, (\log_{2} H)^{10}\right).
\end{equation*}
In particular the error term of Theorem~\ref{thm-error-term-from-pairs} is $O_{k}(H^{k - 2} (\log H)^{2})$, and for $k \ge 3$ no smaller power of $\log H$ will do.

The terms $r = 5$ and $r = 6$ would be of order $H^{k - 3} (\log H)^{3}$ (Table~\ref{tab-order-of-each-term}), below the bound $H^{k - 2} \log H \, (\log_{2} H)^{10}$ that Corollary~\ref{cor-third-order-term-fixed-k} gives for the lower-order parts of the terms $r = 3$ and $r = 4$. They need an asymptotic formula for $R_{5}(H)$, which is a conjecture of de la Bret\`eche~\cite[Conjecture~1.2]{DEL2026}, and one for $R_{6}(H)$, which Montgomery and Soundararajan give. Bloom and Kuperberg proved~\cite[Theorem~2]{BK2025} that
\begin{equation}
\label{eq-bloom-kuperberg-odd-bound}
R_{r}(H) \ll_{r} H^{(r - 1)/2} (\log H)^{O_{r}(1)}
\end{equation}
for every odd $r \ge 3$ and $H \ge 2$, stated there for ordered tuples; for $r = 5$ this is of the expected order up to the power of $\log H$, but it would improve only the last error term of~\eqref{eq-third-order-term-error}, which is already small. For $S_{0, k}(H)$ the third-order term would need more, as explained in Subsection~\ref{subsec-the-order-of-each-term}.
\end{remark}

\subsection{Sums with fixed elements}
\label{subsec-sums-with-fixed-elements}

We use the notation $\alpha_{q}$ of Section~\ref{sec-gallagher-proof}, for tuples of any length, and for the empty tuple we put
\begin{equation}
\label{eq-def-gallagher-term-empty-tuple}
\alpha_{q}() = \begin{cases} 1 & \text{if $q = 1$,} \\[1ex] 0 & \text{otherwise.} \end{cases}
\end{equation}
The following lemma is Lemma~\ref{lem-local-factor-mean-over-a-new-element} for squarefree moduli; Lemma~\ref{lem-gallagher-mean-zero} follows from it, applied once for each free entry of the tuple.

\begin{lemma}
\label{lem-mean-over-a-new-element}
Let $k \ge 0$, let $h_{1}, \ldots, h_{k}$ be integers, and let $q$ be squarefree. Then
\begin{equation*}
\sum_{h \, = \, 1}^{q} \alpha_{q}(h_{1}, \ldots, h_{k}, h) = q \, \alpha_{q}(h_{1}, \ldots, h_{k}).
\end{equation*}
\end{lemma}

\begin{proof}
For $q = 1$ both sides are $1$. Let $p$ be a prime. By Lemma~\ref{lem-local-factor-mean-over-a-new-element}, the mean of $1 + \alpha_{p}(h_{1}, \ldots, h_{k}, h)$ over $h$ modulo $p$ is $1 + \alpha_{p}(h_{1}, \ldots, h_{k})$; this holds also for $k = 0$, where both $\alpha_{p}(h)$ and $\alpha_{p}()$ are $0$. So the sum of $\alpha_{p}(h_{1}, \ldots, h_{k}, h)$ over $h$ modulo $p$ is $p \, \alpha_{p}(h_{1}, \ldots, h_{k})$. For squarefree $q > 1$ the lemma follows by the Chinese remainder theorem, as in the proof of Lemma~\ref{lem-gallagher-mean-zero}: the sum is the product over $p \mid q$ of these sums.
\end{proof}

In the rest of this subsection $n \ge 1$, $\mathcal{F} \subseteq \{0\} \cup [n]$ is a set of $f$ elements, $N = \#([n] \setminus \mathcal{F})$, and $\mathcal{F}'$ is a subset of $\mathcal{F}$, with $f' = \#\mathcal{F}'$ elements. The first lemma is Gallagher's estimate with the elements of $\mathcal{F}'$ fixed; for $\mathcal{F} = \mathcal{F}' = \{0\}$ it is Theorem~\ref{thm-anchored-mean-one-power-saving}.

\begin{lemma}
\label{lem-sums-with-fixed-elements}
For every integer $i \ge 0$ and every $\epsilon > 0$,
\begin{equation*}
\sum_{\substack{\mathcal{G} \, \subseteq \, [n] \setminus \mathcal{F} \\ \#\mathcal{G} \, = \, i}} \mathfrak{S}(\mathcal{F}' \cup \mathcal{G}) = \binom{N}{i} \mathfrak{S}(\mathcal{F}') + O_{f, i, \epsilon}\left(n^{i - 1/2 + \epsilon}\right).
\end{equation*}
\end{lemma}

\begin{proof}
For $i = 0$ the two sides are equal. Let $i \ge 1$, let $(g_{1}, \ldots, g_{f'})$ list the elements of $\mathcal{F}'$, let $\delta \in (0, 1)$ and $x \ge 1$, and write $c = c_{f' + i}$, with $c_{k}$ as in Lemma~\ref{lem-gallagher-local-bounds}. The sum, times $i!$, is the sum of $\mathfrak{S}(\mathcal{F}' \cup \{m_{1}, \ldots, m_{i}\})$ over the tuples $(m_{1}, \ldots, m_{i})$ of distinct elements of $[n] \setminus \mathcal{F}$. For each of them the $f' + i$ elements $g_{1}, \ldots, g_{f'}, m_{1}, \ldots, m_{i}$ are distinct elements of $\{0\} \cup [n]$, so by Lemma~\ref{lem-gallagher-series-and-tail} the sum is
\begin{equation*}
\sum_{\substack{q \, \le \, x \\ q \text{ squarefree}}} \ \sum_{\substack{m_{1}, \ldots, m_{i} \, \in \, [n] \setminus \mathcal{F} \\ \text{distinct}}} \alpha_{q}(g_{1}, \ldots, g_{f'}, m_{1}, \ldots, m_{i}) + O_{f, i, \delta}\left(x^{\delta - 1} n^{i + (f + i)^{2} \delta}\right).
\end{equation*}

Fix $q \le x$ and write $n = Mq + r$ with integers $M \ge 0$ and $0 \le r < q$. Over the cube $[Mq]^{i}$, empty if $M = 0$, Lemma~\ref{lem-mean-over-a-new-element}, applied once for each coordinate, gives $(Mq)^{i} \alpha_{q}(g_{1}, \ldots, g_{f'})$. The other tuples in $[n]^{i}$ have an entry in $(Mq, n]$, so there are at most $i q n^{i - 1}$ of them, and $n^{i} - (Mq)^{i} \le i q n^{i - 1}$ as well. Removing the tuples with a repeated entry or an entry in $\mathcal{F}$, at most $(i^{2} + if) n^{i - 1}$ of them, and using $|\alpha_{q}| \le c^{\omega(q)}/q$ (Lemma~\ref{lem-gallagher-local-bounds}) for all these tuples and for $\alpha_{q}(g_{1}, \ldots, g_{f'})$, we obtain
\begin{equation*}
\sum_{\substack{m_{1}, \ldots, m_{i} \, \in \, [n] \setminus \mathcal{F} \\ \text{distinct}}} \alpha_{q}(g_{1}, \ldots, g_{f'}, m_{1}, \ldots, m_{i}) = n^{i} \alpha_{q}(g_{1}, \ldots, g_{f'}) + O\left((i^{2} + if + 2i) \, c^{\omega(q)} n^{i - 1}\right).
\end{equation*}
For $f' = 0$ the bound for $\alpha_{q}()$ holds by~\eqref{eq-def-gallagher-term-empty-tuple}.

By Lemma~\ref{lem-power-of-omega} the error terms sum to $O_{f, i, \delta}(x^{1 + \delta} n^{i - 1})$ over $q \le x$. By Lemma~\ref{lem-gallagher-series-and-tail} again, if $f' \ge 1$, and by~\eqref{eq-def-gallagher-term-empty-tuple} if $f' = 0$,
\begin{equation*}
\begin{aligned}
\sum_{\substack{q \, \le \, x \\ q \text{ squarefree}}} \alpha_{q}(g_{1}, \ldots, g_{f'}) &= \mathfrak{S}(\mathcal{F}') + O_{f, \delta}\left(x^{\delta - 1} n^{f^{2} \delta}\right), \\
\mathfrak{S}(\mathcal{F}') &\ll_{f, \delta} n^{f^{2} \delta},
\end{aligned}
\end{equation*}
the second bound being the case $x = 1$. Taking $x = n^{1/2}$, the sum in the lemma, times $i!$, is
\begin{equation*}
n^{i} \mathfrak{S}(\mathcal{F}') + O_{f, i, \delta}\left(n^{i - 1/2 + ((f + i)^{2} + 1) \delta}\right).
\end{equation*}
Finally
\begin{equation*}
i! \binom{N}{i} = n^{i} + O_{f, i}\left(n^{i - 1}\right),
\end{equation*}
and $n^{i - 1} \mathfrak{S}(\mathcal{F}')$ is smaller than the error term. Choosing $\delta = \epsilon/((f + i)^{2} + 1)$, with $\epsilon < 1$, proves the lemma.
\end{proof}

For the centered series the main terms cancel.

\begin{lemma}
\label{lem-centred-sums-with-fixed-elements}
For every integer $j \ge 1$ and every $\epsilon > 0$,
\begin{equation*}
\sum_{\substack{\mathcal{G} \, \subseteq \, [n] \setminus \mathcal{F} \\ \#\mathcal{G} \, = \, j}} \mathfrak{S}_{0}(\mathcal{F} \cup \mathcal{G}) \ll_{f, j, \epsilon} n^{j - 1/2 + \epsilon}.
\end{equation*}
\end{lemma}

\begin{proof}
The subsets of $\mathcal{F} \cup \mathcal{G}$ are the sets $\mathcal{F}' \cup \mathcal{G}'$ with $\mathcal{F}' \subseteq \mathcal{F}$ and $\mathcal{G}' \subseteq \mathcal{G}$, and a set $\mathcal{G}' \subseteq [n] \setminus \mathcal{F}$ of $i$ elements lies in $\binom{N - i}{j - i}$ of the sets $\mathcal{G}$. So by~\eqref{eq-def-centred-singular-series} the sum in the lemma is
\begin{equation*}
\sum_{\mathcal{F}' \, \subseteq \, \mathcal{F}} (-1)^{f - \#\mathcal{F}'} \sum_{i \, = \, 0}^{j} (-1)^{j - i} \binom{N - i}{j - i} \sum_{\substack{\mathcal{G}' \, \subseteq \, [n] \setminus \mathcal{F} \\ \#\mathcal{G}' \, = \, i}} \mathfrak{S}(\mathcal{F}' \cup \mathcal{G}').
\end{equation*}
By Lemma~\ref{lem-sums-with-fixed-elements}, the innermost sum is $\binom{N}{i} \mathfrak{S}(\mathcal{F}')$ with an error $O_{f, i, \epsilon}(n^{i - 1/2 + \epsilon})$, which contributes $O_{f, j, \epsilon}(n^{j - 1/2 + \epsilon})$ since $\binom{N - i}{j - i} \le n^{j - i}$. The main terms cancel, since
\begin{equation*}
\begin{aligned}
\binom{N}{i} \binom{N - i}{j - i} &= \binom{N}{j} \binom{j}{i}, \\
\sum_{i \, = \, 0}^{j} (-1)^{j - i} \binom{j}{i} &= (1 - 1)^{j} = 0 && (j \ge 1).
\end{aligned}
\end{equation*}
\end{proof}

\subsection{The anchored centered sums, and the proof of Theorem~\ref{thm-anchored-secondary-term}}
\label{subsec-the-anchored-centered-sums-and-the-proof-of-thm-anchored-secondary-term}

By Lemma~\ref{lem-anchored-sum-in-terms-of-centred-sums}, Theorem~\ref{thm-anchored-secondary-term} comes down to estimates for the anchored centered sums $R_{0, r}(H)$, which we now collect.

\begin{proposition}
\label{prop-anchored-centred-sums}
For every integer $H \ge 3$ and every $\epsilon > 0$:

(a) we have
\begin{equation*}
R_{0, 1}(H) = -\frac{1}{2} \log H + O\left((\log H)^{2/3}\right);
\end{equation*}

(b) we have
\begin{equation*}
R_{0, 2}(H) \ll_{\epsilon} H^{3/4 + \epsilon};
\end{equation*}

(c) we have
\begin{equation*}
R_{0, 3}(H) \ll_{\epsilon} H^{7/4 + \epsilon};
\end{equation*}

(d) for every $r \ge 2$,
\begin{equation*}
|R_{0, r}(H)| \le 2 \left(32 (r + 1) \log(2H)\right)^{2^{r + 1} - 1} (2H)^{(r + 1)/2}.
\end{equation*}
\end{proposition}

Part~(b) uses Kuperberg's bound~\eqref{eq-kuperberg-triple-bound}. For the sums $R_{r}(H)$, parts~(c) and~(d) use only Proposition~\ref{prop-centred-sum-bound}.

\begin{proof}
(a) This is Proposition~\ref{prop-unweighted-pair-sum}, since $R_{0, 1}(H) = S_{0, 1}(H) - H$ is the sum of $\mathfrak{S}(m)$ over $m \le H$, less $H$.

(b) By Lemma~\ref{lem-centred-sums-with-fixed-elements}, with $\mathcal{F} = \{0, n\}$ and $j = 1$, so that $[n] \setminus \mathcal{F} = [n - 1]$, we have $D_{2}(n) \ll_{\epsilon} n^{1/2 + \epsilon}$. Let $Y = \lceil H^{1/4} \rceil$, so that $H + Y \le 2H$. Lemma~\ref{lem-anchored-averaging} and Kuperberg's bound, in the form of Theorem~\ref{thm-third-centred-sum}, give, with $\epsilon/2$ in place of $\epsilon$ in the bound for $D_{2}$,
\begin{equation*}
R_{0, 2}(H) \ll_{\epsilon} \frac{H (\log H)^{5}}{H^{1/4}} + H^{1/4} H^{1/2 + \epsilon/2} \ll_{\epsilon} H^{3/4 + \epsilon}.
\end{equation*}

(c) Likewise, by Lemma~\ref{lem-centred-sums-with-fixed-elements} with $j = 2$ and by Proposition~\ref{prop-centred-sum-bound},
\begin{equation*}
\begin{aligned}
D_{3}(n) &\ll_{\epsilon} n^{3/2 + \epsilon}, \\
R_{4}(H') &\ll H'^{2} (\log H')^{15} && (H' \ge 3).
\end{aligned}
\end{equation*}
With $Y = \lceil H^{1/4} \rceil$ and $\epsilon/2$ in place of $\epsilon$, Lemma~\ref{lem-anchored-averaging} gives
\begin{equation*}
R_{0, 3}(H) \ll_{\epsilon} \frac{H^{2} (\log H)^{15}}{H^{1/4}} + H^{1/4} H^{3/2 + \epsilon/2} \ll_{\epsilon} H^{7/4 + \epsilon}.
\end{equation*}

(d) By Lemma~\ref{lem-anchored-centred-sums-as-increments},
\begin{equation*}
|R_{0, r}(H)| \le |R_{r + 1}(H + 1)| + |R_{r + 1}(H)|,
\end{equation*}
and Proposition~\ref{prop-centred-sum-bound} applies to both terms, since $r + 1 \ge 3$ and $H + 1 \le 2H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-anchored-secondary-term}]
In Lemma~\ref{lem-anchored-sum-in-terms-of-centred-sums}, the terms with $r > H$ vanish, since then $R_{0, r}(H) = 0$. For $k \ge 2$, Theorem~\ref{thm-montgomery-soundararajan} gives
\begin{equation*}
S_{k}(H) = \binom{H}{k} - \frac{1}{2} \binom{H - 2}{k - 2} L(H) + E_{k}(H),
\end{equation*}
and this holds also for $k = 1$, since $S_{1}(H) = H$ and $\binom{H - 2}{-1} = 0$. By Proposition~\ref{prop-anchored-centred-sums}(a), the term $r = 1$ of Lemma~\ref{lem-anchored-sum-in-terms-of-centred-sums} is
\begin{equation*}
\binom{H - 1}{k - 1} R_{0, 1}(H) = -\frac{1}{2} \binom{H - 1}{k - 1} \log H + O\left(\binom{H - 1}{k - 1} (\log H)^{2/3}\right).
\end{equation*}
Parts~(b) and~(c) of the proposition, with $\epsilon = 1/8$, bound the terms $r = 2$ and $r = 3$ by the second error term of~\eqref{eq-anchored-secondary-term-error}; with $\epsilon$ fixed, their implied constants are absolute. For $r \ge 4$, part~(d) gives
\begin{equation*}
|R_{0, r}(H)| \le 2 \left(32 (r + 1) \log(2H)\right)^{2^{r + 1} - 1} (2H)^{(r + 1)/2} \le 2 \left(64 (r + 1) \log(2H)\right)^{2^{r + 1} - 1} H^{(r + 1)/2},
\end{equation*}
since $2^{(r + 1)/2} \le 2^{2^{r + 1} - 1}$. Adding the terms proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-anchored-secondary-term-fixed-k}]
For $k = 1$ we have $E_{1}(H) = 0$; for fixed $k \ge 2$, Corollary~\ref{cor-montgomery-soundararajan-fixed-k} gives
\begin{equation*}
E_{k}(H) = O_{k}\left(H^{k - 3/2} (\log H)^{7}\right).
\end{equation*}
Since $\binom{H - r}{k - r} \le H^{k - r}$ for $r \le \min\{k, H\}$, the error terms of~\eqref{eq-anchored-secondary-term-error} are
\begin{equation*}
\begin{aligned}
&O_{k}\left(H^{k - 1} (\log H)^{2/3}\right), \\
&O_{k}\left(H^{k - 9/8}\right), \\
&O_{k}\left(H^{k - 3/2} (\log H)^{2^{k + 1} - 1}\right).
\end{aligned}
\end{equation*}
Moreover
\begin{equation*}
\begin{aligned}
\binom{H - 2}{k - 2} &= \frac{H^{k - 2}}{(k - 2)!} + O_{k}\left(H^{k - 3}\right) && (k \ge 2), \\
L(H) &= H \log H + O(H), \\
\binom{H - 1}{k - 1} &= \frac{H^{k - 1}}{(k - 1)!} + O_{k}\left(H^{k - 2}\right),
\end{aligned}
\end{equation*}
so the two secondary terms of Theorem~\ref{thm-anchored-secondary-term} are
\begin{equation*}
-\frac{H^{k - 1} \log H}{2 (k - 2)!} - \frac{H^{k - 1} \log H}{2 (k - 1)!} + O_{k}\left(H^{k - 1}\right) = -\frac{k}{2 (k - 1)!} H^{k - 1} \log H + O_{k}\left(H^{k - 1}\right),
\end{equation*}
where for $k = 1$ the first term is absent and the identity still holds.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-anchored-secondary-term-uniform}]
Write $X = \log H$ and
\begin{equation*}
A = \binom{H - 1}{k - 1}.
\end{equation*}
We take $C \ge 200$, and larger where needed below; then $X \ge 400 k$, so $k \le X$ and $H \ge 2k$. By Lemma~\ref{lem-uniformity-bookkeeping}(a), applied $r - 1$ times,
\begin{equation*}
\binom{H - r}{k - r} \le \left(\frac{2k}{H}\right)^{r - 1} A \qquad (1 \le r \le k).
\end{equation*}
We bound the terms of Theorem~\ref{thm-anchored-secondary-term} in turn by $O(A X^{2/3})$.

\emph{The term $E_{k}(H)$.} It vanishes for $k = 1$. For $k \ge 2$, Corollary~\ref{cor-montgomery-soundararajan-uniform} applies once $C$ is at least the constant there, and gives
\begin{equation*}
E_{k}(H) \ll k \binom{H - 2}{k - 2} H^{1/2} X^{7} \le 2 k^{2} H^{-1/2} X^{7} A \le 2 X^{9} H^{-1/2} A \ll A,
\end{equation*}
since $X^{9} \le e^{X/2}$ for $X \ge 200$.

\emph{The terms $r = 2$ and $r = 3$.} They are at most
\begin{equation*}
\left(2k H^{-1/8} + 4k^{2} H^{-1/8}\right) A \le 6 X^{2} e^{-X/8} A \ll A.
\end{equation*}

\emph{The terms $r \ge 4$.} Let $k \ge 4$, and for $4 \le r \le k$ let $\tau_{r}$ be the term $r$ of the sum in~\eqref{eq-anchored-secondary-term-error}. For $4 \le r < k$, since $64 (r + 1) \log(2H) \ge 1$, $r + 2 \le k + 1$, and $2^{r + 2} \le 2^{k + 1}$,
\begin{equation*}
\frac{\tau_{r + 1}}{\tau_{r}} = \frac{k - r}{H - r} \, H^{1/2} \, \frac{(64 (r + 2) \log(2H))^{2^{r + 2} - 1}}{(64 (r + 1) \log(2H))^{2^{r + 1} - 1}} \le \frac{2k (64 (k + 1) \log(2H))^{2^{k + 1} - 1}}{H^{1/2}}.
\end{equation*}
This is at most $1/2$ if
\begin{equation*}
\frac{X}{2} \ge \log(4k) + 2^{k + 1} \log(128 (k + 1)) + 2^{k + 1} \log X,
\end{equation*}
using $\log(2H) \le 2X$, and this holds by Lemma~\ref{lem-uniformity-bookkeeping}(b) with $a = 128$, as $X \ge C k 2^{k}$ and $C \ge 200$. Then $\tau_{r + 1} \le \tau_{r}/2$, the sum is at most $2\tau_{4}$, and
\begin{equation*}
2\tau_{4} \le 2 \left(\frac{2k}{H}\right)^{3} (320 \log(2H))^{31} H^{5/2} A \le 16 \cdot 640^{31} X^{34} H^{-1/2} A \ll A,
\end{equation*}
since $X \ge 64 C \ge 12800$ when $k \ge 4$, and $X^{34} \le e^{X/2}$ for $X \ge 500$. Together with the term $O(A X^{2/3})$ of~\eqref{eq-anchored-secondary-term-error}, this proves the corollary.
\end{proof}

\begin{remark}
\label{rem-anchored-no-third-term}
For $H \ge 2$ the sum $R_{0, 1}(H)$ exceeds $R_{0, 1}(H - 1)$ by $\mathfrak{S}(\{0, H\}) - 1$. This is $-1$ for odd $H$, and for even $H$, by Remark~\ref{rem-singular-series-extremes}, it is at least
\begin{equation*}
2 \prod_{p \, > \, 2} \left(1 - \frac{1}{(p - 1)^{2}}\right) - 1 > 0.3.
\end{equation*}
At $H = P(y)$ with $y \ge 3$ it is large. Since $\prod_{p \le y} (1 - 1/p)^{-1} \ge \sum_{n \le y} 1/n \ge \log y$, and since $(p - 1)/(p - 2) > p/(p - 1)$ for $p > 2$, it is at least
\begin{equation*}
\prod_{p \, > \, 2} \left(1 - \frac{1}{(p - 1)^{2}}\right) \log y - 1.
\end{equation*}
As the increments of $R_{0, 1}(H) + (1/2) \log H$ are $\mathfrak{S}(\{0, H\}) - 1 + (1/2) \log(H/(H - 1))$, it is unbounded. By the proofs of Theorem~\ref{thm-anchored-secondary-term} and Corollary~\ref{cor-anchored-secondary-term-fixed-k},
\begin{equation*}
E_{0, k}(H) = \binom{H - 1}{k - 1} \left(R_{0, 1}(H) + \frac{1}{2} \log H\right) + O_{k}\left(H^{k - 9/8}\right),
\end{equation*}
and $\binom{H - 1}{k - 1} \ge H^{k - 1}/(2^{k - 1} (k - 1)!)$ for $H \ge 2k$. So $E_{0, k}(H)$ is not $O_{k}(H^{k - 1})$, and $S_{0, k}(H)$ has no expansion with a term $c H^{k - 1}$, for a constant $c$ depending on $k$, and an error $o(H^{k - 1})$. In this the anchored average differs from $S_{k}(H)$: for $k \ge 2$ its expansion in Theorem~\ref{thm-montgomery-soundararajan} has the term of order $H^{k - 1}$ with a constant coefficient and an error a power of $H$ smaller, and $S_{1}(H) = H$.
\end{remark}

\begin{remark}
\label{rem-anchored-triples}
Apart from Walfisz's estimate~\eqref{eq-walfisz-estimate}, Proposition~\ref{prop-anchored-centred-sums} rests on results proved here, part~(b) through Theorem~\ref{thm-third-centred-sum}; a bound $R_{3}(H) \ll H^{3/2 - \delta}$ for some $\delta > 0$ would do, with a smaller power saving in~(b). Proposition~\ref{prop-centred-sum-bound} gives only $R_{3}(H) \ll H^{3/2} (\log H)^{7}$, and with it Lemma~\ref{lem-anchored-averaging} gives at best $R_{0, 2}(H) \ll_{\epsilon} H^{1 + \epsilon}$ (with $Y \approx H^{1/2}$), which is not enough.

By~\eqref{eq-de-la-breteche-triple-asymptotic}, $R_{3}(H) \sim (3/8) H (\log H)^{2}$. With Lemma~\ref{lem-anchored-centred-sums-as-increments} this gives the mean of $R_{0, 2}$ over long ranges of $H$, but not $R_{0, 2}(H)$ itself; whether
\begin{equation*}
R_{0, 2}(H) \sim \frac{3}{8} (\log H)^{2}
\end{equation*}
we do not know.
\end{remark}

\subsection{The size of the error term}
\label{subsec-the-size-of-the-error-term}

The proof of Theorem~\ref{thm-error-term-from-pairs} uses Kuperberg's bound~\eqref{eq-kuperberg-triple-bound} for $r = 3$ and~\eqref{eq-montgomery-soundararajan-quadruple-asymptotic} for $r = 4$. With only the bound $R_{3}(H) \ll H^{3/2} (\log H)^{7}$ of Proposition~\ref{prop-centred-sum-bound}, the theorem would say no more than Corollary~\ref{cor-montgomery-soundararajan-fixed-k}.

\begin{proof}[Proof of Theorem~\ref{thm-error-term-from-pairs}]
By Lemma~\ref{lem-sum-in-terms-of-centred-sums}, since $R_{0}(H) = 1$ and $R_{1}(H) = 0$,
\begin{equation*}
S_{k}(H) = \binom{H}{k} + \binom{H - 2}{k - 2} R_{2}(H) + \sum_{r \, = \, 3}^{k} \binom{H - r}{k - r} R_{r}(H).
\end{equation*}
Substituting \eqref{eq-pair-error-term} for $R_{2}(H)$ and comparing with Theorem~\ref{thm-montgomery-soundararajan}, we see that
\begin{equation*}
E_{k}(H) - \binom{H - 2}{k - 2} E_{2}(H)
\end{equation*}
is the sum over $r$. For $k = 2$ the sum is empty. In each term we may assume $H \ge r$, since otherwise $R_{r}(H) = 0$, and then $\binom{H - r}{k - r} \le H^{k - r}$. The term $r = 3$ is $O(H^{k - 2} (\log H)^{5})$ by Kuperberg's bound, in the form of Theorem~\ref{thm-third-centred-sum}. Since $L(H) \le 2 H \log H$ for $H \ge 3$, \eqref{eq-montgomery-soundararajan-quadruple-asymptotic} gives $R_{4}(H) \ll H^{2} (\log H)^{2}$, so the term $r = 4$ is $O(H^{k - 2} (\log H)^{2})$. By Proposition~\ref{prop-centred-sum-bound}, the terms $r \ge 5$ are
\begin{equation*}
O\left(H^{k - r} (32 r \log H)^{2^{r} - 1} H^{r/2}\right) = O_{k}\left(H^{k - 5/2} (\log H)^{2^{k} - 1}\right),
\end{equation*}
which is $O_{k}(H^{k - 2})$.
\end{proof}

Goldston and Suriajaya study the sum $T(x)$ of Section~\ref{sec-sums-over-pairs} for real $x \ge 1$, which they call $S(x)$ and write as a sum over $m \le x$ (the term $m = x$ vanishes), and they define
\begin{equation*}
E(x) := T(x) - \frac{x^{2}}{2} + \frac{x \log x}{2} - \frac{1 - \gamma - \log(2\pi)}{2} \, x,
\end{equation*}
that is, $T(x)$ less the three main terms of Proposition~\ref{prop-weighted-pair-sum}~\cite[(1.2), (1.8), (1.10)]{GS2021}. We keep their notation $E(x)$ in what follows; this $E(x)$ is not the exponential sum $E(x)$ of Subsection~\ref{subsec-exponential-sums-over-an-interval}. They prove that $E(x) = \Omega_{\pm}(x^{1/4})$ as $x \to \infty$~\cite[Theorem~1]{GS2021}. More precisely, they prove that $\limsup E(x)/x^{1/4}$ is at least, and $\liminf E(x)/x^{1/4}$ at most the negative of, a positive constant $|c_{1}| = 0.085\ldots$ coming from the first zero of $\zeta$ on the critical line~\cite[Theorem~2]{GS2021}. We prove both in Appendix~\ref{app-the-size-of-the-error-term-for-pairs} (Theorem~\ref{thm-pair-error-omega}).

\begin{proof}[Proof of Corollary~\ref{cor-error-term-omega}]
For an integer $H \ge 2$ we have $T(H) = S_{2}(H)$ (Section~\ref{sec-sums-over-pairs}). Since
\begin{equation*}
\binom{H}{2} - \frac{1}{2} L(H) = \frac{H^{2}}{2} - \frac{H \log H}{2} + \frac{1 - \gamma - \log(2\pi)}{2} \, H,
\end{equation*}
we have $E(H) = E_{2}(H)$.

Between integers, let $N \le x \le N + 1$ with $N \ge 2$ an integer, and write $x = N + t$. On this interval $T$ is linear, since
\begin{equation*}
T(x) = \sum_{m \, \le \, N} (x - m) \, \mathfrak{S}(m) \qquad (N \le x < N + 1)
\end{equation*}
and $T$ is continuous at $N + 1$. The main terms $M(x) = T(x) - E(x)$ satisfy
\begin{equation*}
|M''(x)| = \left|1 - \frac{1}{2x}\right| \le 1 \qquad (x \ge 1),
\end{equation*}
so by the error formula for linear interpolation,
\begin{equation*}
\left|E(x) - (1 - t) E(N) - t E(N + 1)\right| = \left|(1 - t) M(N) + t M(N + 1) - M(x)\right| \le \frac{t (1 - t)}{2} \le \frac{1}{8}.
\end{equation*}
Hence
\begin{equation*}
\begin{aligned}
\max\{E_{2}(N), E_{2}(N + 1)\} &\ge E(x) - \frac{1}{8}, \\
\min\{E_{2}(N), E_{2}(N + 1)\} &\le E(x) + \frac{1}{8}.
\end{aligned}
\end{equation*}

By the theorem of Goldston and Suriajaya there is $c > 0$ such that $E(x) \ge c x^{1/4}$ for arbitrarily large $x$, and so $E_{2}(H) \ge (c/2) H^{1/4}$ for arbitrarily large integers $H$; likewise $E_{2}(H) \le -(c/2) H^{1/4}$ for arbitrarily large integers $H$. This is the case $k = 2$. For $k \ge 3$, since
\begin{equation*}
\binom{H - 2}{k - 2} \ge \frac{H^{k - 2}}{2 (k - 2)!}
\end{equation*}
for $H$ large in terms of $k$, Theorem~\ref{thm-error-term-from-pairs} gives the result, as $H^{k - 2} (\log H)^{5} = o(H^{k - 7/4})$.
\end{proof}

\begin{remark}
\label{rem-error-term-from-pairs}
Theorem~\ref{thm-error-term-from-pairs} puts all of $E_{k}(H)$, to within $O_{k}(H^{k - 2} (\log H)^{5})$, into the pair sum, so bounds for $E_{2}$ transfer to $E_{k}$. The exponent of $H$ in the error term of $E_{2}$ is $1/2$ in Proposition~\ref{prop-weighted-pair-sum}, and Vaughan's error term (Section~\ref{sec-sums-over-pairs}) improves it only by a factor smaller than any power of $H$; the exponent of $H$ in $E_{k}$ is therefore known to lie between $k - 7/4$ and $k - 3/2$. Numerically $|E_{2}(H)| \le 2.2 H^{1/4}$ for $16 \le H \le 10^{7}$ (Remark~\ref{rem-pair-sum-numerics}), which suggests that the lower bound is the truth. Unconditionally we do not know a proof of $E_{2}(H) \ll H^{1/2 - \delta}$ for any $\delta > 0$; on the Riemann hypothesis, Vaughan's bound $E_{2}(H) \ll_{\epsilon} H^{5/12 + \epsilon}$ (Section~\ref{sec-sums-over-pairs}) gives $E_{k}(H) \ll_{k, \epsilon} H^{k - 19/12 + \epsilon}$.

For $k \ge 3$ the terms with $r = 3$ and $r = 4$ together are of exact order $H^{k - 2} (\log H)^{2}$, and Theorem~\ref{thm-third-order-term} finds them (Remark~\ref{rem-third-order-term-inputs}).
\end{remark}

\clearpage

\appendix

\section{The fourth centered sum}
\label{app-the-fourth-centered-sum}

In Section~\ref{sec-beyond-montgomery-and-soundararajan} we quoted the case $k = 4$ of Montgomery and Soundararajan's Theorem~2~\cite{MS2004}. Here we prove it. The argument is theirs, together with the estimates of Montgomery and Vaughan~\cite[Lemmas~3--8]{MV1986} on which it rests, written out for four shifts. Restricted to four shifts the argument gives a better exponent than the one Montgomery and Soundararajan state for general $k$. In this appendix, $C$ denotes an absolute constant, not always the same.

\begin{theorem}
\label{thm-fourth-centred-sum}
For every integer $H \ge 3$ and every $\epsilon > 0$,
\begin{equation*}
R_{4}(H) = \frac{1}{2} R_{2}(H)^{2} + O_{\epsilon}\left(H^{2 - 1/18 + \epsilon}\right),
\end{equation*}
and consequently
\begin{equation*}
R_{4}(H) = \frac{1}{8} L(H)^{2} + O\left(H^{2 - 1/19}\right),
\end{equation*}
where $L(H)$ is defined in~\eqref{eq-def-secondary-term}.
\end{theorem}

The second estimate follows from the first and Theorem~\ref{thm-pair-sums}(a). Since $R_{1}(H) = 0$, we have
\begin{equation*}
R_{2}(H) = S_{2}(H) - \binom{H}{2} = -\frac{1}{2} L(H) + O\left(H^{1/2} \log H\right),
\end{equation*}
and $L(H) \ll H \log H$, so
\begin{equation*}
R_{2}(H)^{2} = \frac{1}{4} L(H)^{2} + O\left(H^{3/2} (\log H)^{2}\right).
\end{equation*}

For the sum over ordered quadruples, $24 R_{4}(H)$, the first estimate reads $3 (2 R_{2}(H))^{2}$ plus the error: the fourth centered sum is, to this accuracy, the fourth moment of a Gaussian whose variance is $|2 R_{2}(H)|$, the absolute value of the second centered sum over ordered pairs. Montgomery and Soundararajan prove~\eqref{eq-montgomery-soundararajan-quadruple-asymptotic}, with the error $O_{\epsilon}(H^{2 - 1/28 + \epsilon})$, as the case $k = 4$ of their Theorem~2, in which the exponent $1/(7k)$ serves every $k \ge 1$ at once.

\subsection{The reduced-residue sums}
\label{subsec-the-reduced-residue-sums}

The main input is an estimate for a finite analogue of the centered sums, in which the shifts are not required to be distinct and the moduli divide a fixed squarefree number. For a squarefree positive integer $q$, a positive integer $r$, and $H \ge 1$, let
\begin{equation*}
V_{r}(q; H) := \sum_{\substack{q_{1}, \ldots, q_{r} \, > \, 1 \\ q_{1}, \ldots, q_{r} \, \mid \, q}} \frac{\mu(q_{1}) \cdots \mu(q_{r})}{\phi(q_{1}) \cdots \phi(q_{r})} \sum_{\substack{\rho_{i} \, \in \, \mathcal{R}(q_{i}) \ (1 \, \le \, i \, \le \, r) \\ \rho_{1} + \cdots + \rho_{r} \, = \, 0}} E(\rho_{1}) \cdots E(\rho_{r}),
\end{equation*}
with $E$ as in Subsection~\ref{subsec-exponential-sums-over-an-interval}. By a lemma of Montgomery and Vaughan~\cite[Lemma~2]{MV1986}, see also~\cite[(10)--(12)]{MS2004},
\begin{equation*}
\sum_{n \, = \, 1}^{q} \left(\#\{1 \le m \le H : (m + n, q) = 1\} - H \, \frac{\phi(q)}{q}\right)^{r} = q \left(\frac{\phi(q)}{q}\right)^{r} V_{r}(q; H),
\end{equation*}
which explains the name; we do not use this identity. Recall from Section~\ref{sec-notation} that $\kappa(q) = q/\phi(q)$.

\begin{theorem}
\label{thm-reduced-residue-fourth-moment}
For every squarefree positive integer $q$, every integer $H \ge 3$, and every $\epsilon > 0$,
\begin{equation*}
V_{4}(q; H) = 3 V_{2}(q; H)^{2} + O_{\epsilon}\left(H^{2 - 1/18 + \epsilon} \kappa(q)^{15}\right).
\end{equation*}
\end{theorem}

This sharpens the case $k = 4$ of~\cite[Theorem~1]{MS2004}, where the error term is $O(H^{2 - 1/28} \kappa(q)^{18})$. In the rest of this subsection we deduce Theorem~\ref{thm-fourth-centred-sum} from Theorem~\ref{thm-reduced-residue-fourth-moment}; the remaining subsections prove Theorem~\ref{thm-reduced-residue-fourth-moment}.

In addition to $\mathcal{C}(q)$ and $\mathcal{R}(q)$ of Subsection~\ref{subsec-the-fundamental-lemma-of-montgomery-and-vaughan} we use
\begin{equation*}
\mathcal{N}(q) := \mathcal{C}(q) \setminus \{0\},
\end{equation*}
and for $\beta \in \mathbb{T}$ we let $\mathrm{ord}(\beta)$ be its order in $\mathbb{T}$, when it is finite. The sum over a block of two shifts in the expansion~\eqref{eq-centred-sum-partition-expansion} is governed by the following weight. For a squarefree positive integer $Q$ and $\beta \in \mathbb{T}$, let
\begin{equation*}
\Theta_{Q}(\beta) := \sum_{\substack{q_{1}, q_{2} \, > \, 1 \\ q_{1}, q_{2} \, \mid \, Q}} \frac{\mu(q_{1}) \mu(q_{2})}{\phi(q_{1}) \phi(q_{2})} \, \#\left\{(\rho_{1}, \rho_{2}) \in \mathcal{R}(q_{1}) \times \mathcal{R}(q_{2}) : \rho_{1} + \rho_{2} = \beta\right\}.
\end{equation*}
Then $\Theta_{Q}(-\beta) = \Theta_{Q}(\beta)$, since $(\rho_{1}, \rho_{2}) \mapsto (-\rho_{1}, -\rho_{2})$ is a bijection. At $\beta = 0$ only $q_{1} = q_{2}$ contributes, with $\phi(q_{1})$ pairs, so
\begin{equation*}
\Theta_{Q}(0) = \sum_{\substack{d \, > \, 1 \\ d \, \mid \, Q}} \frac{1}{\phi(d)}.
\end{equation*}

\begin{lemma}
\label{lem-pair-block-weight}
Let $Q$ be a squarefree positive integer and $\beta \in \mathbb{T}$ with $\beta \ne 0$. Then $\Theta_{Q}(\beta) = 0$ unless $\beta \in \mathcal{C}(Q)$, and if $\mathrm{ord}(\beta) = r$, then
\begin{equation*}
|\Theta_{Q}(\beta)| \le \frac{3^{\omega(r)}}{r} \, \kappa(Q).
\end{equation*}
\end{lemma}

\begin{proof}
If $\rho_{1} + \rho_{2} = \beta$ with $\rho_{i} \in \mathcal{R}(q_{i})$ and $q_{i} \mid Q$, then $\beta \in \mathcal{C}(Q)$, so let $\beta \in \mathcal{C}(Q)$, of order $r > 1$; thus $r \mid Q$ and $\beta \in \mathcal{R}(r)$. By the Chinese remainder theorem, each element of $\mathcal{C}(Q)$ is the sum of its components in $\mathcal{C}(p)$, $p \mid Q$, and an element of $\mathcal{C}(q_{i})$ lies in $\mathcal{R}(q_{i})$ exactly when its component at every $p \mid q_{i}$ is nonzero and its other components vanish. Suppose that $(\rho_{1}, \rho_{2})$ is counted. At a prime $p \nmid r$ the components satisfy $\rho_{1, p} = -\rho_{2, p}$, so $p$ divides both or neither of $q_{1}, q_{2}$; at a prime $p \mid r$ the component $\beta_{p}$ is nonzero, so $p$ divides $q_{1}$ or $q_{2}$. Hence $q_{1} = s_{1} t$ and $q_{2} = s_{2} t$ with $[s_{1}, s_{2}] = r$ and $t \mid Q/r$. Given such $q_{1}, q_{2}$, a counted pair is determined by $\rho_{1, p}$ for $p \mid t$, which has $p - 1$ values, and for $p \mid (s_{1}, s_{2})$, which has at most $p - 1$ values; for $p$ dividing exactly one of $s_{1}, s_{2}$ the components are determined by $\beta_{p}$. So the number of pairs is at most $\phi(t) \phi((s_{1}, s_{2}))$. Since $\phi(s_{1}) \phi(s_{2}) = \phi(r) \phi((s_{1}, s_{2}))$, we obtain
\begin{equation*}
|\Theta_{Q}(\beta)| \le \sum_{[s_{1}, s_{2}] \, = \, r} \frac{1}{\phi(r)} \sum_{t \, \mid \, Q/r} \frac{1}{\phi(t)} = \frac{3^{\omega(r)}}{\phi(r)} \prod_{p \, \mid \, Q/r} \frac{p}{p - 1} = \frac{3^{\omega(r)}}{r} \prod_{p \, \mid \, Q} \frac{p}{p - 1},
\end{equation*}
since $r$ is squarefree, so that there are $3^{\omega(r)}$ pairs $(s_{1}, s_{2})$ with $[s_{1}, s_{2}] = r$, and
\begin{equation*}
\frac{1}{\phi(r)} = \frac{1}{r} \prod_{p \, \mid \, r} \frac{p}{p - 1}. \qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-fourth-centred-sum}]
Let $H \ge 3$, $y = H^{5}$, and $Q = P(y)$, and put $\kappa = \kappa(Q)$, which is at most $15 \log y = 75 \log H$ by Lemma~\ref{lem-mertens-product-elementary}. For $r \in \{2, 4\}$ let $R_{r}^{(y)}(H)$ be the truncated centered sum~\eqref{eq-def-truncated-centred-sum}. By Lemma~\ref{lem-centred-series-truncation}, summed over the $\binom{H}{r} \le H^{r}$ sets,
\begin{equation*}
\left|R_{r}(H) - R_{r}^{(y)}(H)\right| \le H^{r} \cdot \frac{2^{r + 1} r^{2}}{H^{5}} \left(r^{2} \log H\right)^{r - 1} \ll \frac{(\log H)^{3}}{H} \qquad (r \in \{2, 4\}).
\end{equation*}
We evaluate $R_{4}^{(y)}(H)$ and $R_{2}^{(y)}(H)$ by Lemma~\ref{lem-centred-sum-partition-expansion}(a). Write $V_{r} = V_{r}(Q; H)$ and
\begin{equation*}
N := H \, \Theta_{Q}(0) = H \sum_{\substack{d \, > \, 1 \\ d \, \mid \, Q}} \frac{1}{\phi(d)}.
\end{equation*}

\proofstep{Two shifts} The partition of $\{1, 2\}$ into singletons has weight $1$, and its term in~\eqref{eq-centred-sum-partition-expansion} is $V_{2}$. The partition $\{\{1, 2\}\}$ has weight $-1$; its exponential sum is $E(\rho_{1} + \rho_{2}) = E(0) = H$, and the condition $\rho_{1} + \rho_{2} = 0$ forces $q_{1} = q_{2}$ and leaves $\phi(q_{1})$ pairs, so its term is $N$. Hence
\begin{equation*}
2 R_{2}^{(y)}(H) = V_{2} - N.
\end{equation*}

\proofstep{Four shifts} The fifteen partitions of $\{1, 2, 3, 4\}$ are of four kinds. The partition into singletons has weight $1$ and its term is $V_{4}$. The four partitions with a block of three and the one with a single block have weights $2$ and $-6$, and by~\eqref{eq-one-partition-bound} each of them satisfies
\begin{equation*}
|U_{\mathcal{P}}| \le 16 H^{3/2} \, \frac{q_{1} \cdots q_{4}}{[q_{1}, \ldots, q_{4}]};
\end{equation*}
by Lemma~\ref{lem-sum-over-moduli} their total contribution is at most
\begin{equation*}
14 \cdot 16 H^{3/2} (15 \log y)^{15} \ll H^{3/2} (\log H)^{15}.
\end{equation*}

The six partitions with one block of two elements and two singletons have weight $-1$, and they all contribute the same amount, as the sum over $q_{1}, \ldots, q_{4}$ and $\rho_{1}, \ldots, \rho_{4}$ is symmetric. For $\mathcal{P} = \{\{1, 2\}, \{3\}, \{4\}\}$, group the terms by $\beta = \rho_{1} + \rho_{2}$: the sum over $q_{1}, q_{2}$ and $\rho_{1}, \rho_{2}$ produces $\Theta_{Q}(\beta)$, so the term of $\mathcal{P}$ is
\begin{equation*}
\sum_{\substack{q_{3}, q_{4} \, > \, 1 \\ q_{3}, q_{4} \, \mid \, Q}} \frac{\mu(q_{3}) \mu(q_{4})}{\phi(q_{3}) \phi(q_{4})} \sum_{\substack{\beta \, \in \, \mathcal{C}(Q), \ \rho_{3} \, \in \, \mathcal{R}(q_{3}), \ \rho_{4} \, \in \, \mathcal{R}(q_{4}) \\ \beta + \rho_{3} + \rho_{4} \, = \, 0}} \Theta_{Q}(\beta) E(\beta) E(\rho_{3}) E(\rho_{4}) = N V_{2} + M_{1},
\end{equation*}
where $N V_{2}$ is the contribution of $\beta = 0$ and $M_{1}$ that of $\beta \ne 0$.

Group the terms of $M_{1}$ by $r = \mathrm{ord}(\beta)$ (from here on in this proof, $r$ is this order, not the index $r \in \{2, 4\}$), so that $1 < r \mid Q$ and $\beta \in \mathcal{R}(r)$. If a prime divides exactly one of $r, q_{3}, q_{4}$, there are no terms, as in the proof of~\eqref{eq-one-partition-bound}; otherwise we apply Lemma~\ref{lem-montgomery-vaughan-fundamental} to the moduli $r, q_{3}, q_{4}$, with the functions $|\Theta_{Q} E|$ on $\mathcal{R}(r)$ and $|E|$ on $\mathcal{R}(q_{3})$ and $\mathcal{R}(q_{4})$, extended by $0$. By Lemma~\ref{lem-pair-block-weight}, $|E| \le F$ and Lemma~\ref{lem-interval-exponential-sum-mean-square},
\begin{equation*}
\begin{aligned}
r \sum_{\beta \, \in \, \mathcal{R}(r)} |\Theta_{Q}(\beta) E(\beta)|^{2} &\le r \left(\frac{3^{\omega(r)} \kappa}{r}\right)^{2} 4 r H = 4 \cdot 9^{\omega(r)} \kappa^{2} H, \\
q_{i} \sum_{\rho \, \in \, \mathcal{R}(q_{i})} |E(\rho)|^{2} &\le 4 q_{i}^{2} H,
\end{aligned}
\end{equation*}
and therefore
\begin{equation*}
|M_{1}| \le 8 \kappa H^{3/2} \sum_{r, q_{3}, q_{4} \, \mid \, Q} \frac{3^{\omega(r)}}{[r, q_{3}, q_{4}]} \cdot \frac{q_{3}}{\phi(q_{3})} \cdot \frac{q_{4}}{\phi(q_{4})} = 8 \kappa H^{3/2} \prod_{p \, \mid \, Q} \left(1 + \frac{4 (1 + u_{p})^{2} - 1}{p}\right),
\end{equation*}
with $u_{p} = p/(p - 1) \le 2$, the sum being multiplicative in the moduli as in the proof of Lemma~\ref{lem-sum-over-moduli}. Each factor is at most $1 + 36/p \le (1 - 1/p)^{-36}$, so $|M_{1}| \le 8 \kappa^{37} H^{3/2}$.

The three partitions into two blocks of two elements have weight $1$ and contribute the same amount. For $\{\{1, 2\}, \{3, 4\}\}$, group the terms by $\beta_{1} = \rho_{1} + \rho_{2}$ and $\beta_{2} = \rho_{3} + \rho_{4}$; as $\beta_{2} = -\beta_{1}$, $\Theta_{Q}$ is even and $E(-\beta) = \overline{E(\beta)}$, its term is
\begin{equation*}
\begin{aligned}
\sum_{\beta \, \in \, \mathcal{C}(Q)} \Theta_{Q}(\beta)^{2} |E(\beta)|^{2} &= N^{2} + M_{2}, \\
0 \le M_{2} &\le \sum_{\substack{r \, > \, 1 \\ r \, \mid \, Q}} \left(\frac{3^{\omega(r)} \kappa}{r}\right)^{2} 4 r H \le 4 \kappa^{11} H,
\end{aligned}
\end{equation*}
where $N^{2}$ is the term $\beta = 0$, and we used Lemma~\ref{lem-pair-block-weight}, Lemma~\ref{lem-interval-exponential-sum-mean-square}, and
\begin{equation*}
\sum_{r \, \mid \, Q} \frac{9^{\omega(r)}}{r} = \prod_{p \, \mid \, Q} \left(1 + \frac{9}{p}\right) \le \kappa^{9}.
\end{equation*}

\proofstep{Conclusion} Collecting the four kinds of partitions,
\begin{equation*}
\begin{aligned}
24 R_{4}^{(y)}(H) &= V_{4} - 6 (N V_{2} + M_{1}) + 3 (N^{2} + M_{2}) + O\left(H^{3/2} (\log H)^{15}\right) \\
&= 3 (V_{2} - N)^{2} + \left(V_{4} - 3 V_{2}^{2}\right) + O\left(\kappa^{37} H^{3/2} + H^{3/2} (\log H)^{15}\right).
\end{aligned}
\end{equation*}
By the identity for two shifts, $3 (V_{2} - N)^{2} = 12 R_{2}^{(y)}(H)^{2}$. By Theorem~\ref{thm-reduced-residue-fourth-moment},
\begin{equation*}
V_{4} - 3 V_{2}^{2} \ll_{\epsilon} H^{2 - 1/18 + \epsilon/2} \kappa^{15},
\end{equation*}
and $\kappa \le 75 \log H$, so
\begin{equation*}
R_{4}^{(y)}(H) = \frac{1}{2} R_{2}^{(y)}(H)^{2} + O_{\epsilon}\left(H^{2 - 1/18 + \epsilon}\right).
\end{equation*}
Finally, $R_{2}(H) \ll H \log H$, by Theorem~\ref{thm-pair-sums}(a), and the truncation estimate above allow us to replace $R_{4}^{(y)}$ and $R_{2}^{(y)}$ by $R_{4}$ and $R_{2}$ at the cost of $O((\log H)^{4})$.
\end{proof}

\subsection{Sums of the majorant}
\label{subsec-sums-of-the-majorant}

Recall that $F(x) = \min\{H, 1/\|x\|\}$, that $|E(x)| \le F(x)$, and that
\begin{equation}
\label{eq-majorant-mean-square}
\sum_{\xi \, \in \, \mathcal{N}(m)} F(\xi)^{2} \le 4 m \min\{m, H\}
\end{equation}
for every $m \ge 1$, by Lemma~\ref{lem-interval-exponential-sum-mean-square} (the sum is empty for $m = 1$). The function $F$ is even, and nonincreasing in $\|x\|$; moreover $F(x/2) \le 2 F(x)$ for real $x$.

\begin{lemma}
\label{lem-sums-of-the-majorant}
Let $H \ge 1$ and $m \ge 1$ be integers and $x, y \in \mathbb{T}$.

(a) For all $u, v \in \mathbb{T}$,
\begin{equation*}
F(u) F(v) \le 2 F(u - v) (F(u) + F(v)).
\end{equation*}

(b) We have
\begin{equation*}
\begin{aligned}
\sum_{\xi \, \in \, \mathcal{N}(m)} F(\xi) &\le 2 m (2 + \log H), \\
\sum_{\xi \, \in \, \mathcal{N}(m)} F(\xi)^{4} &\le 3 m \min\{m, H\}^{3}.
\end{aligned}
\end{equation*}

(c) Let $\nu$ be an element of least norm in the coset $x + \mathcal{C}(m)$ (a point of $\mathbb{T}$, not one of the counts $\nu_{p}(\mathcal{H})$), so that $\|\nu\| = \|m x\|/m$. Then
\begin{equation*}
\sum_{\xi \, \in \, \mathcal{C}(m)} F(\xi + x)^{2} \le F(\nu)^{2} + 16 m \min\{m, H\}.
\end{equation*}

(d) We have
\begin{equation*}
\sum_{\xi \, \in \, \mathcal{C}(m)} F(\xi + x) F(\xi + y) \le 16 F(x - y) (H + m) (2 + \log H).
\end{equation*}
\end{lemma}

\begin{proof}
(a) If $u = v$, the inequality holds because $F(u) \le H = F(0)$. Let $u \ne v$. By the triangle inequality, $\|u\| + \|v\| \ge \|u - v\|$, so the larger of $\|u\|$ and $\|v\|$ is at least $\|u - v\|/2$, so the smaller of $F(u)$ and $F(v)$ is at most $\min\{H, 2/\|u - v\|\} \le 2 F(u - v)$; and the larger is at most $F(u) + F(v)$.

(b) As $\|a/m\| = a/m$ for $1 \le a \le m/2$ and $F$ is even, the first sum is at most
\begin{equation*}
2 \sum_{1 \, \le \, a \, \le \, m/2} \min\{H, m/a\}.
\end{equation*}
If $m \le H$, this is at most $2 m (1 + \log m) \le 2 m (1 + \log H)$. If $m > H$, the terms with $a \le m/H$ add up to at most $m$, and those with $m/H < a \le m/2$ to at most $m (1 + \log(H/2))$. For the second sum, let $M = \min\{m, H\}$; then $\min\{H, m/n\} = \min\{M, m/n\}$ for $n \ge 1$, and, as in the proof of Lemma~\ref{lem-interval-exponential-sum-mean-square},
\begin{equation*}
\sum_{\xi \, \in \, \mathcal{N}(m)} F(\xi)^{4} \le 2 \int_{0}^{\infty} \min\{M, m/t\}^{4} \, dt = 2 \left(M^{4} \cdot \frac{m}{M} + \frac{m^{4}}{3} \left(\frac{M}{m}\right)^{3}\right) = \frac{8}{3} m M^{3}.
\end{equation*}

(c) The coset $x + \mathcal{C}(m)$ consists of the points $\nu + j/m$, $-m/2 < j \le m/2$. For $j \ne 0$,
\begin{equation*}
\|\nu + j/m\| \ge \frac{|j|}{m} - \frac{1}{2m} \ge \frac{|j|}{2m},
\end{equation*}
so $F(\nu + j/m) \le F(j/(2m)) \le 2 F(j/m)$, and the points $j/m$ with $j \ne 0$ run over $\mathcal{N}(m)$. Hence the sum is at most
\begin{equation*}
F(\nu)^{2} + 4 \sum_{\xi \, \in \, \mathcal{N}(m)} F(\xi)^{2},
\end{equation*}
and~\eqref{eq-majorant-mean-square} gives the bound.

(d) By (a) with $u = \xi + x$ and $v = \xi + y$, the sum is at most
\begin{equation*}
2 F(x - y) \sum_{\xi} \left(F(\xi + x) + F(\xi + y)\right).
\end{equation*}
As in (c), and by (b),
\begin{equation*}
\sum_{\xi \, \in \, \mathcal{C}(m)} F(\xi + x) \le H + 2 \sum_{\xi \, \in \, \mathcal{N}(m)} F(\xi) \le H + 4 m (2 + \log H),
\end{equation*}
and the same holds with $y$ in place of $x$.
\end{proof}

Parts (c) and (d) are explicit forms of the second bound of~\cite[Lemma~4]{MV1986} and of~\cite[Lemma~6]{MV1986}, and (b) contains~\cite[Lemma~5]{MV1986}; Montgomery and Vaughan derive them from a comparison of sums with integrals~\cite[Lemma~3]{MV1986}, where (a) serves us.

\subsection{Moduli far from the diagonal}
\label{subsec-moduli-far-from-the-diagonal}

In this appendix and the next, a bold letter denotes a tuple. For a tuple $\mathbf{r} = (r_{1}, r_{2}, r_{3}, r_{4})$ of squarefree integers greater than $1$, let $[\mathbf{r}] = [r_{1}, r_{2}, r_{3}, r_{4}]$ and
\begin{equation*}
\Phi(\mathbf{r}) := \sum_{\substack{\rho_{i} \, \in \, \mathcal{R}(r_{i}) \ (1 \, \le \, i \, \le \, 4) \\ \rho_{1} + \rho_{2} + \rho_{3} + \rho_{4} \, = \, 0}} F(\rho_{1}) F(\rho_{2}) F(\rho_{3}) F(\rho_{4}).
\end{equation*}
If a prime divides exactly one of the $r_{i}$, then $\Phi(\mathbf{r}) = 0$, as in the proof of~\eqref{eq-one-partition-bound}. We bound $\Phi(\mathbf{r})$ by elaborating the inductive step in the proof of Lemma~\ref{lem-montgomery-vaughan-fundamental}. That proof shows the following, before Cauchy's inequality is applied to the function $G^{*}$ defined there.

\begin{lemma}
\label{lem-montgomery-vaughan-reduction}
Let $q_{1}, \ldots, q_{r}$ $(r \ge 3)$, $q$, and $G_{1}, \ldots, G_{r} \ge 0$ be as in Lemma~\ref{lem-montgomery-vaughan-fundamental}, and let $d$, $s$, $t$, $q_{1}'$, $q_{2}'$, $q^{*}$, and $G^{*}$ be as in its proof. Then
\begin{equation*}
\sum_{\substack{\rho_{i} \, \in \, \mathcal{C}(q_{i}) \ (1 \, \le \, i \, \le \, r) \\ \rho_{1} + \cdots + \rho_{r} \, = \, 0}} G_{1}(\rho_{1}) \cdots G_{r}(\rho_{r}) \le \frac{t}{q} \left(q^{*} \sum_{\rho^{*} \, \in \, \mathcal{C}(q^{*})} G^{*}(\rho^{*})^{2}\right)^{1/2} \prod_{i \, = \, 3}^{r} \left(q_{i} \sum_{\rho \, \in \, \mathcal{C}(q_{i})} G_{i}(\rho)^{2}\right)^{1/2}.
\end{equation*}
\end{lemma}

\begin{lemma}
\label{lem-far-from-diagonal}
Let $H \ge 3$, let $\mathbf{r} = (r_{1}, \ldots, r_{4})$ be squarefree integers greater than $1$ such that every prime factor of $[\mathbf{r}]$ divides at least two of the $r_{i}$, and put
\begin{equation*}
\Pi(\mathbf{r}) = \frac{r_{1} r_{2} r_{3} r_{4}}{[\mathbf{r}]}.
\end{equation*}

(a) We have $\Phi(\mathbf{r}) \le 16 \, \Pi(\mathbf{r}) H^{2}$, and if $r_{i} \le H^{8/9}$ for some $i$, then $\Phi(\mathbf{r}) \le 16 \, \Pi(\mathbf{r}) H^{2 - 1/18}$.

(b) Suppose that $r_{1}, r_{2} > H^{8/9}$. Let $d = (r_{1}, r_{2})$, $s = (d, r_{3} r_{4})$, $t = d/s$, and $r_{i}' = r_{i}/d$ $(i = 1, 2)$. Then there is an absolute constant $C$ such that
\begin{equation*}
\Phi(\mathbf{r}) \le C \, \Pi(\mathbf{r}) H^{2} \left(H^{-1/18} \log H + \Delta(\mathbf{r})\right),
\end{equation*}
where $\Delta(\mathbf{r})$, which has nothing to do with the product $\Delta(\mathcal{H})$ of Section~\ref{sec-basic-properties-of-the-singular-series}, is defined as follows. If $d > H^{5/9}$, then $\Delta(\mathbf{r}) = s^{-1/2}$ when $r_{1} = r_{2}$, and $\Delta(\mathbf{r}) = 0$ when $r_{1} \ne r_{2}$. If $d \le H^{5/9}$, then $\Delta(\mathbf{r}) = d^{-1/4} + \Delta_{4}(\mathbf{r})$, where $\Delta_{4}(\mathbf{r}) = 0$ unless $t > d^{1/2}$ and $r_{1}, r_{2} \le H^{2}$, in which case $\Delta_{4}(\mathbf{r}) \ge 0$ is given by
\begin{equation*}
\Delta_{4}(\mathbf{r})^{2} := \frac{1}{r_{1} r_{2} s H^{2}} \sum_{\beta \, \in \, \mathcal{R}(t)} F\left(\frac{\|r_{1}' s \beta\|}{r_{1}' s}\right)^{2} F\left(\frac{\|r_{2}' s \beta\|}{r_{2}' s}\right)^{2}.
\end{equation*}
\end{lemma}

This is~\cite[Lemma~7]{MV1986} for $k = 4$, where $\Delta_{4}$ is called $T_{4}$, in the form that its proof gives: with $H^{-1/18} \log H$ in place of the $H^{-1/20}$ stated there, and with the term $d^{-1/4}$, there called $T_{2}$, only for $d \le H^{5/9}$. The term $\Delta_{4}(\mathbf{r})$ can be large for an individual $\mathbf{r}$, but not on average; see Proposition~\ref{prop-far-from-diagonal-sum}.

\begin{proof}
In this proof, $G_{i}$ is $F$ on $\mathcal{R}(r_{i})$ and $0$ on the rest of $\mathcal{C}(r_{i})$.

(a) By Lemma~\ref{lem-montgomery-vaughan-fundamental} and~\eqref{eq-majorant-mean-square}, as $\mathcal{R}(r_{i}) \subseteq \mathcal{N}(r_{i})$,
\begin{equation*}
\Phi(\mathbf{r}) \le \frac{1}{[\mathbf{r}]} \prod_{i \, = \, 1}^{4} \left(4 r_{i}^{2} \min\{r_{i}, H\}\right)^{1/2} = 16 \, \Pi(\mathbf{r}) \prod_{i \, = \, 1}^{4} \min\{r_{i}, H\}^{1/2},
\end{equation*}
and $\min\{r_{i}, H\}^{1/2} \le H^{1/2 - 1/18}$ if $r_{i} \le H^{8/9}$.

(b) Apply Lemma~\ref{lem-montgomery-vaughan-reduction}, with $r^{*} := r_{1}' r_{2}' s$ in the role of $q^{*}$. By~\eqref{eq-majorant-mean-square}, the factors with $i = 3, 4$ are at most $2 r_{i} H^{1/2}$. Since $r^{*} r_{1} r_{2} s = (r_{1} r_{2} s/d)^{2} = (r_{1} r_{2}/t)^{2}$, it suffices to prove that
\begin{equation}
\label{eq-far-from-diagonal-key}
\sum_{\rho^{*} \, \in \, \mathcal{C}(r^{*})} G^{*}(\rho^{*})^{2} \le C r_{1} r_{2} s H^{2} \left(H^{-1/9} (\log H)^{2} + \Delta(\mathbf{r})^{2}\right),
\end{equation}
for then
\begin{equation*}
\Phi(\mathbf{r}) \le \frac{t}{[\mathbf{r}]} \cdot \frac{r_{1} r_{2}}{t} H \cdot 4 r_{3} r_{4} H \cdot C^{1/2} \left(H^{-1/18} \log H + \Delta(\mathbf{r})\right).
\end{equation*}

Recall that, with $\rho_{i}' \in \mathcal{C}(r_{i}')$ and $\sigma \in \mathcal{C}(s)$, the function $G^{*}$ at the point $\rho^{*} = \rho_{1}' + \rho_{2}' + \sigma$ is
\begin{equation*}
G^{*}(\rho^{*}) = \sum_{\delta \, \in \, \mathcal{C}(d)} G_{1}(\rho_{1}' + \delta) \, G_{2}(\rho_{2}' + \sigma - \delta).
\end{equation*}
By the Chinese remainder theorem, $\rho_{1}' + \delta \in \mathcal{R}(r_{1})$ if and only if $\rho_{1}' \in \mathcal{R}(r_{1}')$ and $\delta \in \mathcal{R}(d)$, and similarly for the second factor. So $G^{*}(\rho^{*}) = 0$ unless $\rho_{i}' \in \mathcal{R}(r_{i}')$ for $i = 1, 2$, and then only $\delta \in \mathcal{R}(d)$ contribute.

\proofstep{Large $d$} Suppose that $d > H^{5/9}$. Since $F$ is even, $G_{2}(\rho_{2}' + \sigma - \delta) \le F(\delta - \rho_{2}' - \sigma)$, and Lemma~\ref{lem-sums-of-the-majorant}(d), with $m = d$, $x = \rho_{1}'$, and $y = -\rho_{2}' - \sigma$, gives
\begin{equation*}
G^{*}(\rho^{*}) \le 16 F(\rho^{*}) (H + d) (2 + \log H).
\end{equation*}
If $r_{1} \ne r_{2}$, then $r_{1}' r_{2}' > 1$, and every $\rho^{*}$ with $G^{*}(\rho^{*}) \ne 0$ is nonzero, its component in $\mathcal{C}(r_{i}')$ lying in $\mathcal{R}(r_{i}')$ for an $i$ with $r_{i}' > 1$. By~\eqref{eq-majorant-mean-square} and $r^{*} = r_{1} r_{2} s/d^{2}$,
\begin{equation*}
\sum_{\rho^{*} \, \in \, \mathcal{N}(r^{*})} G^{*}(\rho^{*})^{2} \le 2^{10} (H + d)^{2} (2 + \log H)^{2} r^{*} H = 2^{10} r_{1} r_{2} s H^{2} \cdot \frac{(H + d)^{2} (2 + \log H)^{2}}{d^{2} H},
\end{equation*}
and $(H + d)/d < 2 H^{4/9}$, so the last fraction is at most $4 \cdot 9 H^{-1/9} (\log H)^{2}$. This proves~\eqref{eq-far-from-diagonal-key} when $r_{1} \ne r_{2}$. If $r_{1} = r_{2}$, then $r_{1}' = r_{2}' = 1$, $d = r_{1}$, $r^{*} = s$, and the same bound holds for the terms $\rho^{*} \ne 0$; for $\rho^{*} = 0$,
\begin{equation*}
\begin{aligned}
G^{*}(0) &= \sum_{\delta \, \in \, \mathcal{R}(d)} F(\delta) F(-\delta) \le 4 d H, \\
G^{*}(0)^{2} &\le 16 d^{2} H^{2} = 16 r_{1} r_{2} s H^{2} \cdot s^{-1},
\end{aligned}
\end{equation*}
by~\eqref{eq-majorant-mean-square}. This proves~\eqref{eq-far-from-diagonal-key} when $d > H^{5/9}$.

\proofstep{Small $d$} Suppose that $d \le H^{5/9}$. Then $r_{i}' = r_{i}/d > H^{1/3} > 1$. By the Chinese remainder theorem,
\begin{equation*}
\mathcal{R}(d) = \mathcal{R}(s) + \mathcal{R}(t) \subseteq \mathcal{D} := \mathcal{C}(s) + \mathcal{R}(t),
\end{equation*}
so $G^{*} \le G_{2}^{*}$, where $G_{2}^{*}(\rho^{*})$ is $0$ unless $\rho_{i}' \in \mathcal{R}(r_{i}')$ for $i = 1, 2$, in which case
\begin{equation*}
G_{2}^{*}(\rho^{*}) := \sum_{\delta \, \in \, \mathcal{D}} F(\rho_{1}' + \delta) F(\rho_{2}' + \sigma - \delta) = \sum_{\delta \, \in \, \mathcal{D}} F(\rho_{1}' + \sigma_{1} + \delta) F(\rho_{2}' + \sigma_{2} - \delta)
\end{equation*}
for every $\sigma_{1}, \sigma_{2} \in \mathcal{C}(s)$ with $\sigma_{1} + \sigma_{2} = \sigma$, since $\delta \mapsto \delta + \sigma_{1}$ permutes $\mathcal{D}$. Each $\sigma$ has $s$ such representations, so, averaging over them and expanding the square,
\begin{equation*}
\sum_{\rho^{*}} G_{2}^{*}(\rho^{*})^{2} = \frac{1}{s} \sum_{\delta_{1}, \delta_{2} \, \in \, \mathcal{D}} X_{1}(\delta_{1}, \delta_{2}) X_{2}(\delta_{1}, \delta_{2}),
\end{equation*}
where
\begin{equation*}
\begin{aligned}
X_{1}(\delta_{1}, \delta_{2}) &= \sum_{\substack{\rho_{1}' \, \in \, \mathcal{R}(r_{1}') \\ \sigma_{1} \, \in \, \mathcal{C}(s)}} F(\rho_{1}' + \sigma_{1} + \delta_{1}) F(\rho_{1}' + \sigma_{1} + \delta_{2}), \\
X_{2}(\delta_{1}, \delta_{2}) &= \sum_{\substack{\rho_{2}' \, \in \, \mathcal{R}(r_{2}') \\ \sigma_{2} \, \in \, \mathcal{C}(s)}} F(\rho_{2}' + \sigma_{2} - \delta_{1}) F(\rho_{2}' + \sigma_{2} - \delta_{2}).
\end{aligned}
\end{equation*}
The points $\rho_{1}' + \sigma_{1}$ are distinct elements of $\mathcal{C}(r_{1}' s)$, so by Lemma~\ref{lem-sums-of-the-majorant}(d),
\begin{equation*}
X_{1}(\delta_{1}, \delta_{2}) \le 16 F(\delta_{1} - \delta_{2}) (H + r_{1}' s) (2 + \log H),
\end{equation*}
and similarly for $X_{2}$, with $r_{2}'$ in place of $r_{1}'$.

\emph{The terms with $\delta_{1} \ne \delta_{2}$.} Here $\delta_{1} - \delta_{2} \in \mathcal{N}(d)$, and each value of $\delta_{1} - \delta_{2}$ arises from at most $\#\mathcal{D} \le d$ pairs. By~\eqref{eq-majorant-mean-square}, these terms contribute at most
\begin{equation*}
\frac{2^{8}}{s} (H + r_{1}' s)(H + r_{2}' s)(2 + \log H)^{2} \, d \cdot 4 d^{2} \le 2^{10} \cdot 9 \, r_{1} r_{2} s H^{2} (\log H)^{2} \left(\frac{d^{3}}{r_{1} r_{2}} + \frac{t d}{r_{1} H} + \frac{t d}{r_{2} H} + \frac{d}{H^{2}}\right),
\end{equation*}
where we used $\min\{d, H\} = d$, expanded the product, and used $r_{i}' = r_{i}/d$ and $d = st$. As $t \le d \le H^{5/9}$ and $r_{i} > H^{8/9}$, each term in the parentheses is at most $H^{-1/9}$.

\emph{The terms with $\delta_{1} = \delta_{2}$.} Write $\delta = \sigma' + \beta$ with $\sigma' \in \mathcal{C}(s)$ and $\beta \in \mathcal{R}(t)$. The sums $X_{1}(\delta, \delta)$ and $X_{2}(\delta, \delta)$ do not change when $\sigma'$ is absorbed into $\sigma_{1}$ and $\sigma_{2}$, so these terms contribute
\begin{equation*}
\sum_{\beta \, \in \, \mathcal{R}(t)} Y_{1}(\beta) Y_{2}(\beta),
\end{equation*}
where
\begin{equation*}
\begin{aligned}
Y_{1}(\beta) &= \sum_{\substack{\rho_{1}' \, \in \, \mathcal{R}(r_{1}') \\ \sigma_{1} \, \in \, \mathcal{C}(s)}} F(\rho_{1}' + \sigma_{1} + \beta)^{2}, \\
Y_{2}(\beta) &= \sum_{\substack{\rho_{2}' \, \in \, \mathcal{R}(r_{2}') \\ \sigma_{2} \, \in \, \mathcal{C}(s)}} F(\rho_{2}' + \sigma_{2} - \beta)^{2}.
\end{aligned}
\end{equation*}
If $t = 1$, then $\beta = 0$, $s = d$, and the points $\rho_{1}' + \sigma_{1}$ lie in $\mathcal{N}(r_{1}' s) = \mathcal{N}(r_{1})$, since $r_{1}' > 1$; so $Y_{1}(0) \le 4 r_{1} H$ and $Y_{2}(0) \le 4 r_{2} H$, and the contribution is at most $16 r_{1} r_{2} H^{2} = 16 r_{1} r_{2} s H^{2} \cdot d^{-1}$.

Let $t > 1$. For $\beta \in \mathcal{R}(t)$ let $\nu_{1}(\beta)$ be an element of least norm in $\beta + \mathcal{C}(r_{1}' s)$, and $\nu_{2}(\beta)$ one in $-\beta + \mathcal{C}(r_{2}' s)$ (points of $\mathbb{T}$, like $\nu$ in Lemma~\ref{lem-sums-of-the-majorant}(c), not counts $\nu_{p}(\mathcal{H})$), so that $\|\nu_{i}(\beta)\| = \|r_{i}' s \beta\|/(r_{i}' s)$. By Lemma~\ref{lem-sums-of-the-majorant}(c),
\begin{equation*}
Y_{i}(\beta) \le F(\nu_{i}(\beta))^{2} + 16 r_{i}' s H.
\end{equation*}
The points $\nu_{1}(\beta)$, $\beta \in \mathcal{R}(t)$, lie in $\mathcal{C}(r_{1}' s t) = \mathcal{C}(r_{1})$; they are nonzero, since their component in $\mathcal{C}(t)$ is $\beta$, and distinct, since they lie in distinct cosets of $\mathcal{C}(r_{1}' s)$. So
\begin{equation}
\label{eq-nearest-points-mean-square}
\begin{aligned}
\sum_{\beta \, \in \, \mathcal{R}(t)} F(\nu_{i}(\beta))^{2} &\le \sum_{\xi \, \in \, \mathcal{N}(r_{i})} F(\xi)^{2} \le 4 r_{i} H, \\
\sum_{\beta \, \in \, \mathcal{R}(t)} F(\nu_{i}(\beta))^{4} &\le 3 r_{i} \min\{r_{i}, H\}^{3},
\end{aligned}
\end{equation}
by~\eqref{eq-majorant-mean-square} and Lemma~\ref{lem-sums-of-the-majorant}(b). Multiplying out $Y_{1}(\beta) Y_{2}(\beta)$ and using~\eqref{eq-nearest-points-mean-square} for the two middle terms, we find that the contribution is at most
\begin{equation*}
2^{8} t \, r_{1}' r_{2}' s^{2} H^{2} + 2^{6} r_{2}' s H \cdot r_{1} H + 2^{6} r_{1}' s H \cdot r_{2} H + Z \le 3 \cdot 2^{8} \, r_{1} r_{2} s H^{2} \cdot d^{-1} + Z,
\end{equation*}
where
\begin{equation*}
Z := \sum_{\beta \, \in \, \mathcal{R}(t)} F(\nu_{1}(\beta))^{2} F(\nu_{2}(\beta))^{2}.
\end{equation*}

By Cauchy's inequality and~\eqref{eq-nearest-points-mean-square},
\begin{equation*}
Z \le 3 \left(r_{1} \min\{r_{1}, H\}^{3} \, r_{2} \min\{r_{2}, H\}^{3}\right)^{1/2}.
\end{equation*}
If $t \le d^{1/2}$, then, using $\min\{r_{i}, H\}^{3} \le r_{i} H^{2}$, we get
\begin{equation*}
Z \le 3 r_{1} r_{2} H^{2} = 3 r_{1} r_{2} s H^{2} \cdot \frac{t}{d} \le 3 r_{1} r_{2} s H^{2} d^{-1/2}.
\end{equation*}
If $r_{1} > H^{2}$, then, using $\min\{r_{1}, H\}^{3} \le H^{3}$ and $\min\{r_{2}, H\}^{3} \le r_{2} H^{2}$, we get
\begin{equation*}
Z \le 3 r_{1}^{1/2} r_{2} H^{5/2} \le 3 r_{1} r_{2} s H^{2} \cdot H^{-1/2},
\end{equation*}
and similarly if $r_{2} > H^{2}$. In the remaining case, $t > d^{1/2}$ and $r_{1}, r_{2} \le H^{2}$, the definition of $\Delta_{4}$ gives
\begin{equation*}
Z = r_{1} r_{2} s H^{2} \Delta_{4}(\mathbf{r})^{2}.
\end{equation*}
In every case~\eqref{eq-far-from-diagonal-key} follows, since $d^{-1} \le d^{-1/2}$ and $(d^{-1/2} + \Delta_{4}^{2})^{1/2} \le d^{-1/4} + \Delta_{4}$.
\end{proof}

\subsection{The sum over moduli far from the diagonal}
\label{subsec-the-sum-over-moduli-far-from-the-diagonal}

We say that a tuple $(r_{1}, \ldots, r_{4})$ is \emph{paired} if its indices split into two pairs, $\{i, j\}$ and $\{i', j'\}$, with $r_{i} = r_{j} \ne r_{i'} = r_{j'}$; the splitting is then unique.

\begin{proposition}
\label{prop-far-from-diagonal-sum}
Let $q$ be a squarefree positive integer, $H \ge 3$ an integer, and $\epsilon > 0$. Then
\begin{equation*}
\sum_{\substack{r_{1}, \ldots, r_{4} \, > \, 1, \ r_{i} \, \mid \, q \\ \mathbf{r} \text{ not paired}}} \frac{\Phi(\mathbf{r})}{\phi(r_{1}) \cdots \phi(r_{4})} \ll_{\epsilon} H^{2 - 1/18 + \epsilon} \kappa(q)^{15}.
\end{equation*}
\end{proposition}

\begin{proof}
We may restrict the sum to tuples in which every prime factor of $[\mathbf{r}]$ divides at least two of the $r_{i}$, since $\Phi(\mathbf{r}) = 0$ for the others. As $\Phi(\mathbf{r})$ is symmetric in the $r_{i}$, we may also number them as we please before applying Lemma~\ref{lem-far-from-diagonal}. We claim that, for each such $\mathbf{r}$ which is not paired,
\begin{equation}
\label{eq-far-from-diagonal-cases}
\Phi(\mathbf{r}) \le C \, \Pi(\mathbf{r}) H^{2} \left(H^{-1/18} \log H + \Delta_{4}^{\mathrm{max}}(\mathbf{r})\right),
\end{equation}
with $C$ absolute, where $\Delta_{4}^{\mathrm{max}}(\mathbf{r})$ is the largest of the twelve numbers $\Delta_{4}$ of Lemma~\ref{lem-far-from-diagonal}(b) obtained by numbering the $r_{i}$ in the twelve ways that differ in the choice of $(r_{1}, r_{2})$, each taken to be $0$ unless every $r_{i} > H^{8/9}$ and $H^{8/27} \le (r_{1}, r_{2}) \le H^{5/9}$.

If some $r_{i} \le H^{8/9}$, this is Lemma~\ref{lem-far-from-diagonal}(a). Let every $r_{i} > H^{8/9}$, and let $d_{ij} = (r_{i}, r_{j})$. Every prime factor of $r_{i}$ divides some $r_{j}$ with $j \ne i$, and $r_{i}$ is squarefree, so $r_{i}$ divides $\prod_{j \ne i} d_{ij}$, and $d_{ij} \ge r_{i}^{1/3} > H^{8/27}$ for some $j \ne i$.

Suppose first that $d_{ij} \ge H^{8/27}$ for some $i, j$ with $r_{i} \ne r_{j}$. Number the moduli so that these are $r_{1}$ and $r_{2}$, and apply Lemma~\ref{lem-far-from-diagonal}(b) with $d = d_{12} \ge H^{8/27}$. If $d > H^{5/9}$, then $\Delta(\mathbf{r}) = 0$, as $r_{1} \ne r_{2}$; if $d \le H^{5/9}$, then $\Delta(\mathbf{r}) \le H^{-2/27} + \Delta_{4}(\mathbf{r})$, and $H^{-2/27} \le H^{-1/18}$.

Otherwise, $d_{ij} \ge H^{8/27}$ implies $r_{i} = r_{j}$, so every $r_{i}$ is equal to some other $r_{j}$. The classes of equal moduli then have at least two elements each, so either all four moduli are equal or the tuple is paired; it is not paired, so $r_{1} = r_{2} = r_{3} = r_{4}$. Then $d = s = r_{1} > H^{8/9} > H^{5/9}$, and $\Delta(\mathbf{r}) = s^{-1/2} < H^{-4/9}$. This proves~\eqref{eq-far-from-diagonal-cases}.

As
\begin{equation*}
\frac{\Pi(\mathbf{r})}{\phi(r_{1}) \cdots \phi(r_{4})} = \frac{1}{[\mathbf{r}]} \prod_{i} \frac{r_{i}}{\phi(r_{i})},
\end{equation*}
the first term of~\eqref{eq-far-from-diagonal-cases} contributes at most
\begin{equation*}
C H^{2 - 1/18} \log H \sum_{r_{1}, \ldots, r_{4} \, \mid \, q} \frac{1}{[\mathbf{r}]} \prod_{i \, = \, 1}^{4} \frac{r_{i}}{\phi(r_{i})} \le C H^{2 - 1/18} \log H \, \kappa(q)^{15},
\end{equation*}
by Lemma~\ref{lem-sum-over-moduli}.

For the second term we bound $\Delta_{4}^{\mathrm{max}}$ by the sum of the twelve $\Delta_{4}$; by symmetry it suffices to treat $\Delta_{4}(\mathbf{r})$ for the given numbering, with $d = (r_{1}, r_{2})$ satisfying $H^{8/27} \le d \le H^{5/9}$. Using $r_{i}/\phi(r_{i}) \le \kappa(q)$ and Cauchy's inequality,
\begin{equation*}
\sum_{\mathbf{r}} \frac{\Delta_{4}(\mathbf{r})}{[\mathbf{r}]} \prod_{i \, = \, 1}^{4} \frac{r_{i}}{\phi(r_{i})} \le \kappa(q)^{4} \left(\sum_{r_{1}, \ldots, r_{4} \, \mid \, q} \frac{1}{[\mathbf{r}]}\right)^{1/2} \left(\sum_{\mathbf{r}} \frac{\Delta_{4}(\mathbf{r})^{2}}{[\mathbf{r}]}\right)^{1/2},
\end{equation*}
and the first sum is
\begin{equation*}
\prod_{p \, \mid \, q} \left(1 + \frac{15}{p}\right) \le \kappa(q)^{15}.
\end{equation*}
It remains to show that
\begin{equation}
\label{eq-nuisance-mean-square}
\sum_{\mathbf{r}} \frac{\Delta_{4}(\mathbf{r})^{2}}{[\mathbf{r}]} \ll_{\epsilon} H^{-1/9 + \epsilon} \kappa(q)^{4},
\end{equation}
for then the second term contributes $\ll_{\epsilon} H^{2 - 1/18 + \epsilon} \kappa(q)^{4 + 15/2 + 2}$, which is acceptable.

\proofstep{Parametrizing the moduli} Let $\mathbf{r}$ be such that $\Delta_{4}(\mathbf{r}) \ne 0$, and let $d$, $s$, $t$, $r_{1}'$, $r_{2}'$ be as in Lemma~\ref{lem-far-from-diagonal}(b). Then $r_{i} = r_{i}' s t$, the numbers $r_{1}'$, $r_{2}'$, $s$, $t$ are pairwise coprime, $t > s$ (as $t > d^{1/2}$), and $t$ is coprime to $r_{3} r_{4}$. Let $w$ be the product of the primes that divide $r_{3} r_{4}$ but not $r_{1} r_{2}$. Then
\begin{equation*}
\begin{aligned}
&[\mathbf{r}] = [r_{1}, r_{2}] \, w = r_{1}' r_{2}' s t w, \\
&r_{3}, r_{4} \mid r_{1}' r_{2}' s w,
\end{aligned}
\end{equation*}
and $w$ is coprime to $r_{1}' r_{2}' s$. Since $\Delta_{4}(\mathbf{r})$ depends only on $(r_{1}', r_{2}', s, t)$, the number of choices of $(r_{3}, r_{4})$ for given $(r_{1}', r_{2}', s, t, w)$ is at most $\tau(r_{1}' r_{2}' s)^{2} \tau(w)^{2}$, where $\tau$ is the divisor function, and
\begin{equation*}
\sum_{w \, \mid \, q} \frac{\tau(w)^{2}}{w} = \prod_{p \, \mid \, q} \left(1 + \frac{4}{p}\right) \le \kappa(q)^{4}.
\end{equation*}
As $r_{1}' r_{2}' s \le r_{1} r_{2} \le H^{4}$, we have $\tau(r_{1}' r_{2}' s)^{2} \ll_{\epsilon} H^{\epsilon}$. Inserting the definition of $\Delta_{4}$, and using $r_{1} r_{2} = r_{1}' r_{2}' s^{2} t^{2}$, we find that the left-hand side of~\eqref{eq-nuisance-mean-square} is
\begin{equation*}
\ll_{\epsilon} \frac{H^{\epsilon} \kappa(q)^{4}}{H^{2}} \sum_{s, t} \frac{1}{s^{4} t^{3}} \sum_{\beta \, \in \, \mathcal{R}(t)} \left(\sum_{a} \frac{1}{a^{2}} F\left(\frac{\|a s \beta\|}{a s}\right)^{2}\right)^{2},
\end{equation*}
where we have dropped the conditions that the moduli divide $q$. Here $s$ and $t$ run over the coprime pairs with $t > s$ and $H^{8/27} \le st \le H^{5/9}$, and $a$ runs over the integers coprime to $t$ with $H^{8/9} < a s t \le H^{2}$; the sum over $a$ bounds the sums over $r_{1}'$ and over $r_{2}'$ alike.

\proofstep{The sum over $a$} Let $s$, $t$ be coprime with $t > 1$, let $\beta \in \mathcal{R}(t)$ and $U \ge 1$. For $a$ coprime to $t$, $a s \beta \in \mathcal{R}(t)$, so $\|a s \beta\| = c_{a}/t$ with an integer $1 \le c_{a} \le t/2$ that depends only on $a \bmod t$, and each value of $c_{a}$ arises from at most two residue classes. For $U \le a < 2U$ we have $\|a s \beta\|/(as) > c_{a}/(2 U s t)$, so
\begin{equation*}
F\left(\frac{\|a s \beta\|}{a s}\right) \le F\left(\frac{c_{a}}{2 U s t}\right).
\end{equation*}
Each residue class contains at most $U/t + 1$ integers $a \in [U, 2U)$, so, with $M = 2 U s t$,
\begin{equation*}
\begin{split}
\sum_{\substack{U \, \le \, a \, < \, 2U \\ (a, t) \, = \, 1}} F\left(\frac{\|a s \beta\|}{a s}\right)^{2} &\le 2 \left(\frac{U}{t} + 1\right) \sum_{c \, \ge \, 1} \min\left\{H, \frac{M}{c}\right\}^{2} \\
&\le 2 \left(\frac{U}{t} + 1\right) 2 M H = 8 \left(\frac{U}{t} + 1\right) U s t H,
\end{split}
\end{equation*}
the sum over $c$ being at most
\begin{equation*}
\int_{0}^{\infty} \min\{H, M/x\}^{2} \, dx = 2 M H.
\end{equation*}
Summing over $U = 2^{j} A$, $j \ge 0$, we obtain, for $1 \le A < B$,
\begin{equation*}
\sum_{\substack{A \, < \, a \, \le \, B \\ (a, t) \, = \, 1}} \frac{1}{a^{2}} F\left(\frac{\|a s \beta\|}{a s}\right)^{2} \le 8 \sum_{\substack{j \, \ge \, 0 \\ 2^{j} A \, \le \, B}} \left(s H + \frac{s t H}{2^{j} A}\right) \le 8 s H \left(\frac{\log(B/A)}{\log 2} + 1\right) + \frac{16 s t H}{A}.
\end{equation*}
With $A = H^{8/9}/(st)$ and $B = H^{2}/(st)$ (so that $A \ge H^{1/3} > 1$, as $st \le H^{5/9}$), the sum over $a$ above is
\begin{equation*}
\ll s H \log H + s^{2} t^{2} H^{1/9}.
\end{equation*}

\proofstep{Conclusion} Squaring, summing over the $\phi(t) \le t$ values of $\beta$, and inserting the result,
\begin{equation*}
\sum_{\mathbf{r}} \frac{\Delta_{4}(\mathbf{r})^{2}}{[\mathbf{r}]} \ll_{\epsilon} H^{\epsilon} \kappa(q)^{4} \left((\log H)^{2} \sum_{\substack{t \, \ge \, H^{4/27} \\ s \, \ge \, 1}} \frac{1}{s^{2} t^{2}} + H^{-16/9} \sum_{st \, \le \, H^{5/9}} t^{2}\right),
\end{equation*}
where we used that $t^{2} > st \ge H^{8/27}$. The first sum is $\ll H^{-4/27}$, and the second is at most $\sum_{s} (H^{5/9}/s)^{3} \ll H^{5/3}$. Since $4/27 > 1/9$, this proves~\eqref{eq-nuisance-mean-square}.
\end{proof}

This is the part of the proof of~\cite[Lemma~8]{MV1986}, for $k = 4$, that deals with the tuples that are not paired, with the power saving that the proof gives in place of the $H^{-1/28}$ stated in that lemma. The lemma bounds the whole moment, so its proof treats the paired tuples too, at the cost of a bound without a power saving; in Theorem~\ref{thm-reduced-residue-fourth-moment} they give the main term instead.

\subsection{Proof of Theorem~\ref{thm-reduced-residue-fourth-moment}}
\label{subsec-proof-of-thm-reduced-residue-fourth-moment}

For a squarefree integer $m > 1$ and $\beta \in \mathcal{C}(m)$ let
\begin{equation*}
J_{m}(\beta) := \sum_{\substack{\rho \, \in \, \mathcal{R}(m) \\ \beta - \rho \, \in \, \mathcal{R}(m)}} E(\rho) E(\beta - \rho).
\end{equation*}
Then, as $E(-\rho) = \overline{E(\rho)}$,
\begin{equation*}
J_{m}(0) = \sum_{\rho \, \in \, \mathcal{R}(m)} |E(\rho)|^{2},
\end{equation*}
so that
\begin{equation*}
V_{2}(q; H) = \sum_{\substack{m \, > \, 1 \\ m \, \mid \, q}} \frac{\mu(m)^{2}}{\phi(m)^{2}} J_{m}(0),
\end{equation*}
since $\rho_{1} + \rho_{2} = 0$ with $\rho_{i} \in \mathcal{R}(q_{i})$ forces $q_{1} = q_{2}$. For $\beta \ne 0$, Lemma~\ref{lem-sums-of-the-majorant}(a), with $u = \rho$ and $v = \rho - \beta$, and Lemma~\ref{lem-sums-of-the-majorant}(b) give
\begin{equation}
\label{eq-pair-convolution-bound}
|J_{m}(\beta)| \le 2 F(\beta) \sum_{\substack{\rho \, \in \, \mathcal{N}(m) \\ \rho \, \ne \, \beta}} \left(F(\rho) + F(\rho - \beta)\right) \le 4 F(\beta) \sum_{\rho \, \in \, \mathcal{N}(m)} F(\rho) \le 8 m F(\beta) (2 + \log H).
\end{equation}
This replaces the estimates of~\cite[(31)--(34)]{MS2004}.

\begin{proof}[Proof of Theorem~\ref{thm-reduced-residue-fourth-moment}]
In the definition of $V_{4}(q; H)$, split the tuples $(q_{1}, \ldots, q_{4})$ into the paired ones and the others. By $|E| \le F$, the others contribute at most the sum of Proposition~\ref{prop-far-from-diagonal-sum} in absolute value.

There are three ways to split $\{1, 2, 3, 4\}$ into two pairs, and they contribute equally by symmetry. For the splitting $\{1, 3\}, \{2, 4\}$, consider all tuples with $q_{1} = q_{3} = m$ and $q_{2} = q_{4} = m'$, including those with $m = m'$. Grouping the terms by $\beta = \rho_{1} + \rho_{3}$, which lies in $\mathcal{C}(m)$, so that $\rho_{2} + \rho_{4} = -\beta$ lies in $\mathcal{C}(m')$, we find that they contribute
\begin{equation*}
D := \sum_{\substack{m, m' \, > \, 1 \\ m, m' \, \mid \, q}} \frac{\mu(m)^{2} \mu(m')^{2}}{\phi(m)^{2} \phi(m')^{2}} \sum_{\beta \, \in \, \mathcal{C}((m, m'))} J_{m}(\beta) J_{m'}(-\beta) = V_{2}(q; H)^{2} + W,
\end{equation*}
where $V_{2}(q; H)^{2}$ comes from $\beta = 0$ and $W$ from $\beta \ne 0$. The paired tuples contribute $3 D - 3 D_{0}$, where $D_{0}$ is the contribution to $D$ of the tuples with $m = m'$, that is, of the tuples with $q_{1} = \cdots = q_{4}$; these are not paired, so $|D_{0}|$ is at most the sum of Proposition~\ref{prop-far-from-diagonal-sum}. Hence
\begin{equation*}
\left|V_{4}(q; H) - 3 V_{2}(q; H)^{2}\right| \le 3 |W| + 4 \sum_{\substack{r_{1}, \ldots, r_{4} \, > \, 1, \ r_{i} \, \mid \, q \\ \mathbf{r} \text{ not paired}}} \frac{\Phi(\mathbf{r})}{\phi(r_{1}) \cdots \phi(r_{4})}.
\end{equation*}

By~\eqref{eq-pair-convolution-bound}, with $g = (m, m')$, and~\eqref{eq-majorant-mean-square},
\begin{equation*}
\begin{aligned}
|W| &\le 2^{6} (2 + \log H)^{2} \sum_{m, m' \, \mid \, q} \frac{\mu(m)^{2} \mu(m')^{2} \, m m'}{\phi(m)^{2} \phi(m')^{2}} \sum_{\beta \, \in \, \mathcal{N}(g)} F(\beta)^{2} \\
&\le 2^{8} (2 + \log H)^{2} H \prod_{p \, \mid \, q} \left(1 + \frac{2p}{(p - 1)^{2}} + \frac{p^{3}}{(p - 1)^{4}}\right).
\end{aligned}
\end{equation*}
With $u = p/(p - 1) \le 2$, the local factor is
\begin{equation*}
1 + (u - 1)(2u + u^{3}) \le 1 + 12(u - 1) \le u^{12},
\end{equation*}
so $W \ll H (\log H)^{2} \kappa(q)^{12}$. Theorem~\ref{thm-reduced-residue-fourth-moment} follows from this and Proposition~\ref{prop-far-from-diagonal-sum}.
\end{proof}

Montgomery and Soundararajan proceed in the same way~\cite[pp.~597--600]{MS2004}: they quote~\cite[Lemmas~7 and~8]{MV1986} for the tuples that are not paired, and they bound the analogue of $W$ for general $k$ by a variant of Lemma~\ref{lem-montgomery-vaughan-fundamental}~\cite[Lemma~2]{MS2004} and estimates for $J_{m}(\beta)$~\cite[(31)--(34)]{MS2004}. For four shifts the bound~\eqref{eq-pair-convolution-bound} and Cauchy's inequality suffice.

\clearpage

\section{The third centered sum}
\label{app-the-third-centered-sum}

In Section~\ref{sec-beyond-montgomery-and-soundararajan} we quoted Kuperberg's bound $R_{3}(H) \ll H (\log H)^{5}$~\cite[Theorem~1.2]{KUP2025}. Here we prove it.

\begin{theorem}
\label{thm-third-centred-sum}
For every integer $H \ge 3$,
\begin{equation*}
R_{3}(H) \ll H (\log H)^{5}.
\end{equation*}
\end{theorem}

As in Appendix~\ref{app-the-fourth-centered-sum}, the main input is a bound for the reduced-residue sum $V_{3}(q; H)$ of Subsection~\ref{subsec-the-reduced-residue-sums}, with $\kappa(q) = q/\phi(q)$.

\begin{theorem}
\label{thm-third-reduced-residue-sum}
For every squarefree positive integer $q$ and every integer $H \ge 3$,
\begin{equation*}
|V_{3}(q; H)| \ll H \log H \, \kappa(q)^{4} + H \log H \, (1 + \log_{2} H)^{2} \kappa(q)^{3}.
\end{equation*}
\end{theorem}

Kuperberg proves $V_{3}(q; H) \ll H (\log H)^{5}$ for $q = P(H^{4})$ and $H \ge 4$~\cite[Theorem~2.1]{KUP2025}. We follow her reduction to $V_{3}$ and her division of the moduli by size. For the large moduli we use Lemma~\ref{lem-sums-of-the-majorant}(d) in place of her Definition~2.6, Claim~2.7, and Lemmas~2.8--2.15. For the small moduli we use a counting argument of Bloom and Kuperberg~\cite[Section~2.2]{BK2025} in place of her Lemmas~2.16 and~2.17. This argument is where the factor $(1 + \log_{2} H)^{2}$ comes from.

\subsection{Proof of Theorem~\ref{thm-third-centred-sum}}
\label{subsec-proof-of-thm-third-centred-sum}

We first deduce Theorem~\ref{thm-third-centred-sum} from Theorem~\ref{thm-third-reduced-residue-sum}, by truncating the centered series and expanding over partitions as in~\eqref{eq-centred-sum-partition-expansion}. Theorem~\ref{thm-third-reduced-residue-sum} itself is proved in Subsection~\ref{subsec-proof-of-thm-third-reduced-residue-sum}.

\begin{proof}[Proof of Theorem~\ref{thm-third-centred-sum}]
Let $H \ge 3$, $y = H^{5}$, $Q = P(y)$, and $\kappa = \kappa(Q)$, so that $\kappa \le 75 \log H$ by Lemma~\ref{lem-mertens-product-elementary}. Let $R_{3}^{(y)}(H)$ be the truncated centered sum~\eqref{eq-def-truncated-centred-sum}. By Lemma~\ref{lem-centred-series-truncation}, summed over the $\binom{H}{3} \le H^{3}$ sets,
\begin{equation*}
\left|R_{3}(H) - R_{3}^{(y)}(H)\right| \ll \frac{(\log H)^{2}}{H^{2}}.
\end{equation*}

We evaluate $6 R_{3}^{(y)}(H)$ by~\eqref{eq-centred-sum-partition-expansion}. The partition into singletons has weight $1$ and its term is $V_{3} = V_{3}(Q; H)$. The three partitions with one block of two elements have weight $-1$, and they all have the same term, which we call $U$. The partition with a single block has weight $2$; call its term $U'$. Thus
\begin{equation*}
6 R_{3}^{(y)}(H) = V_{3} - 3 U + 2 U'.
\end{equation*}

In $U'$ the exponential sum is $E(\rho_{1} + \rho_{2} + \rho_{3}) = E(0) = H$, so $|U'|$ is at most $H$ times the number of triples $(\rho_{1}, \rho_{2}, \rho_{3}) \in \mathcal{R}(q_{1}) \times \mathcal{R}(q_{2}) \times \mathcal{R}(q_{3})$ with $\rho_{1} + \rho_{2} + \rho_{3} = 0$, weighted by $1/(\phi(q_{1}) \phi(q_{2}) \phi(q_{3}))$ and summed over $q_{1}, q_{2}, q_{3} \mid Q$. By the Chinese remainder theorem this sum is a product over $p \mid Q$. At $p$, the indices $i$ with $p \mid q_{i}$ form a set of $0$, $2$, or $3$ elements (one element gives no triples), and the local factor is
\begin{equation*}
1 + \frac{3 (p - 1)}{(p - 1)^{2}} + \frac{(p - 1)(p - 2)}{(p - 1)^{3}} \le 1 + \frac{4}{p - 1} \le \left(1 - \frac{1}{p}\right)^{-4}.
\end{equation*}
Hence $|U'| \le H \kappa^{4}$.

For $U$ take the partition $\{\{1, 2\}, \{3\}\}$. Its exponential sum is $E(\rho_{1} + \rho_{2}) E(\rho_{3}) = |E(\rho_{3})|^{2}$, since $\rho_{1} + \rho_{2} = -\rho_{3}$ and $E(-\rho) = \overline{E(\rho)}$. Grouping the terms by $\rho_{3}$, the sum over $q_{1}, q_{2}$ and $\rho_{1}, \rho_{2}$ gives $\Theta_{Q}(-\rho_{3})$, and $-\rho_{3}$ has order $q_{3}$. By Lemma~\ref{lem-pair-block-weight}, $|E| \le F$ and~\eqref{eq-majorant-mean-square},
\begin{equation*}
|U| \le \sum_{\substack{q_{3} \, > \, 1 \\ q_{3} \, \mid \, Q}} \frac{1}{\phi(q_{3})} \cdot \frac{3^{\omega(q_{3})} \kappa}{q_{3}} \cdot 4 q_{3} H = 4 H \kappa \prod_{p \, \mid \, Q} \left(1 + \frac{3}{p - 1}\right) - 4 H \kappa \le 4 H \kappa^{4}.
\end{equation*}
Therefore
\begin{equation*}
6 |R_{3}^{(y)}(H)| \le |V_{3}| + 14 H \kappa^{4}.
\end{equation*}
Since $\kappa \le 75 \log H$ and $(1 + \log_{2} H)^{2} \ll \log H$, Theorem~\ref{thm-third-reduced-residue-sum} gives
\begin{equation*}
V_{3} \ll H (\log H)^{5},
\end{equation*}
and the theorem follows.
\end{proof}

For her modulus $P(H^{4})$ in place of $Q$, and $H \ge 4$, Kuperberg evaluates $U'$ exactly~\cite[Lemma~2.4]{KUP2025}, and $U$ up to an error $O_{\epsilon}(H^{1/2 + \epsilon})$~\cite[Lemma~2.5]{KUP2025}; both are of order $H (\log H)^{2}$, and the bounds above are enough here.

\subsection{The shape of the moduli}
\label{subsec-the-shape-of-the-moduli}

Let $q_{1}, q_{2}, q_{3} > 1$ be squarefree, and suppose that every prime factor of $[q_{1}, q_{2}, q_{3}]$ divides at least two of them; otherwise there are no $\rho_{i} \in \mathcal{R}(q_{i})$ with $\rho_{1} + \rho_{2} + \rho_{3} = 0$, as in the proof of~\eqref{eq-one-partition-bound}. Let $g = (q_{1}, q_{2}, q_{3})$, and for each $i$ let $m_{i}$ be the greatest common divisor of the two moduli other than $q_{i}$, divided by $g$. A prime factor of $q_{1}$ divides $q_{2}$ or $q_{3}$, so it divides $g$, $m_{3}$, or $m_{2}$, and exactly one of them; similarly for $q_{2}$ and $q_{3}$. Hence
\begin{equation*}
\begin{aligned}
q_{1} &= g m_{2} m_{3}, \\
q_{2} &= g m_{1} m_{3}, \\
q_{3} &= g m_{1} m_{2},
\end{aligned}
\end{equation*}
with $g, m_{1}, m_{2}, m_{3}$ squarefree and pairwise coprime. Conversely, every such quadruple with $g m_{2} m_{3}$, $g m_{1} m_{3}$, and $g m_{1} m_{2}$ greater than $1$ arises from exactly one triple $(q_{1}, q_{2}, q_{3})$. This is the parametrization by relative greatest common divisors used by Kuperberg~\cite[Section~2.1]{KUP2025} and by Bloom and Kuperberg~\cite[Section~2]{BK2025}.

As $|E| \le F$ and
\begin{equation*}
\phi(q_{1}) \phi(q_{2}) \phi(q_{3}) = \phi(g)^{3} \phi(m_{1})^{2} \phi(m_{2})^{2} \phi(m_{3})^{2},
\end{equation*}
we have
\begin{equation*}
|V_{3}(q; H)| \le \sum_{g, m_{1}, m_{2}, m_{3}} W(g, \mathbf{m}) \, \Phi(g, \mathbf{m}),
\end{equation*}
where $\mathbf{m} = (m_{1}, m_{2}, m_{3})$ (as in Appendix~\ref{app-the-fourth-centered-sum}, a bold letter denotes a tuple), the sum is over the quadruples just described whose members divide $q$, and
\begin{equation*}
\begin{aligned}
W(g, \mathbf{m}) &:= \frac{1}{\phi(g)^{3} \phi(m_{1})^{2} \phi(m_{2})^{2} \phi(m_{3})^{2}}, \\
\Phi(g, \mathbf{m}) &:=\sum_{\substack{\rho_{i} \, \in \, \mathcal{R}(q_{i}) \ (1 \, \le \, i \, \le \, 3) \\ \rho_{1} + \rho_{2} + \rho_{3} \, = \, 0}} F(\rho_{1}) F(\rho_{2}) F(\rho_{3}).
\end{aligned}
\end{equation*}
Here $W$ is not the function $W(y)$ of Section~\ref{sec-sums-over-pairs}, and $\Phi(g, \mathbf{m})$ is the analogue for three moduli of $\Phi(\mathbf{r})$ in Appendix~\ref{app-the-fourth-centered-sum}. A permutation of the indices of $(q_{1}, q_{2}, q_{3})$ permutes $(m_{1}, m_{2}, m_{3})$ in the same way and leaves $W$ and $\Phi$ unchanged.

\begin{lemma}
\label{lem-kappa-sums}
(a) For $a \in \{2, 3\}$ there is an absolute constant $C$ such that, for every squarefree $q$,
\begin{equation*}
\sum_{n \, \mid \, q} \frac{\kappa(n)^{a}}{n} \le C \kappa(q).
\end{equation*}

(b) For every integer $H \ge 3$ and every positive integer $n < H$, $\kappa(n) \ll 1 + \log_{2} H$.
\end{lemma}

\begin{proof}
(a) With $u = p/(p - 1)$, the sum is
\begin{equation*}
\prod_{p \, \mid \, q} \left(1 + \frac{u^{a}}{p}\right).
\end{equation*}
As $u^{a} - 1 \le a u^{a - 1} (u - 1) \le a 2^{a}/p$,
\begin{equation*}
\left(1 + \frac{u^{a}}{p}\right)\left(1 - \frac{1}{p}\right) = 1 + \frac{u^{a} - 1}{p} - \frac{u^{a}}{p^{2}} \le 1 + \frac{a 2^{a}}{p^{2}},
\end{equation*}
and the product
\begin{equation*}
\prod_{p} \left(1 + \frac{a 2^{a}}{p^{2}}\right)
\end{equation*}
converges.

(b) For $H < 21$ the number $\kappa(n)$ is at most $\kappa(2 \cdot 3 \cdots 19)$. For $H \ge 21$, Lemma~\ref{lem-totient-ratio-bounds}(b), applied with $u = \log H \ge 3$, gives $\kappa(n) \le 15 e^{2} \log_{2} H$, as $n < H$.
\end{proof}

\subsection{A counting lemma}
\label{subsec-a-counting-lemma}

The next lemma is the argument of Bloom and Kuperberg~\cite[Section~2.2]{BK2025}, in our notation.

\begin{lemma}
\label{lem-adding-fractions-count}
Let $g, m_{2}, m_{3}$ be squarefree and pairwise coprime, let $\rho_{1} \in \mathcal{R}(g m_{2} m_{3})$, and let $X \ge 1$ and $\delta > 0$. Consider the pairs $(m_{1}, \rho_{2})$ in which $m_{1} \in [X, 2X)$ is squarefree, coprime to $g m_{2} m_{3}$, and at least $m_{3}$, with $g m_{1} m_{3} > 1$, and $\rho_{2} \in \mathcal{R}(g m_{1} m_{3})$ satisfies $\|\rho_{2}\| \le \delta$ and $\rho_{1} + \rho_{2} \in \mathcal{C}(g m_{1} m_{2})$. There are at most $12 g X^{2} \delta$ of them.
\end{lemma}

\begin{proof}
Write $\rho_{1} = a_{1}/(g m_{2} m_{3})$ and $\rho_{2} = a_{2}/(g m_{1} m_{3})$, with $a_{1}$ coprime to $g m_{2} m_{3}$ and $a_{2}$ coprime to $g m_{1} m_{3}$. Since
\begin{equation*}
g m_{1} m_{2} \left(\frac{a_{1}}{g m_{2} m_{3}} + \frac{a_{2}}{g m_{1} m_{3}}\right) = \frac{m_{1} a_{1} + m_{2} a_{2}}{m_{3}},
\end{equation*}
the last condition says that $m_{3}$ divides $m_{1} a_{1} + m_{2} a_{2}$. As $(m_{2}, m_{3}) = 1$, there is an integer $r$ with $m_{2} r \equiv -a_{1} \bmod m_{3}$; fix one, so that it depends only on $\rho_{1}$, $m_{2}$, and $m_{3}$. It follows that $m_{2} a_{2} \equiv m_{2} r m_{1} \bmod m_{3}$, so $a_{2} = r m_{1} + b m_{3}$ for some integer $b$, and
\begin{equation*}
\rho_{2} = \frac{r}{g m_{3}} + \frac{b}{g m_{1}} \qquad \text{in } \mathbb{T}.
\end{equation*}
Put $\beta = b/(g m_{1}) = \rho_{2} - r/(g m_{3})$. Since $a_{2} \equiv b m_{3} \bmod m_{1}$ and $(a_{2}, m_{1}) = 1$, we have $(b, m_{1}) = 1$.

The point $\beta$ determines the pair. If $b/(g m_{1}) = b'/(g m_{1}')$ in $\mathbb{T}$, with $(b, m_{1}) = (b', m_{1}') = 1$, then $m_{1}$ divides $b m_{1}' - b' m_{1}$, hence $m_{1}'$; by symmetry $m_{1} = m_{1}'$, and then $\rho_{2} = \beta + r/(g m_{3})$. Two distinct such points satisfy
\begin{equation*}
\left\| \frac{b}{g m_{1}} - \frac{b'}{g m_{1}'} \right\| \ge \frac{1}{g m_{1} m_{1}'} > \frac{1}{4 g X^{2}},
\end{equation*}
since their difference is a nonzero element of $\mathcal{C}(g m_{1} m_{1}')$. All of them lie in the arc
\begin{equation*}
\left\{t : \left\|t + \frac{r}{g m_{3}}\right\| \le \delta\right\}
\end{equation*}
of length at most $2\delta$, so there are at most $8 g X^{2} \delta + 1$ of them. If there is one, then $\rho_{2} \ne 0$, so
\begin{equation*}
\delta \ge \|\rho_{2}\| \ge \frac{1}{g m_{1} m_{3}} \ge \frac{1}{g m_{1}^{2}} > \frac{1}{4 g X^{2}},
\end{equation*}
and $8 g X^{2} \delta + 1 < 12 g X^{2} \delta$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm-third-reduced-residue-sum}}
\label{subsec-proof-of-thm-third-reduced-residue-sum}

We now prove Theorem~\ref{thm-third-reduced-residue-sum}. With the moduli parametrized as in Subsection~\ref{subsec-the-shape-of-the-moduli}, we divide them into large and small ones; the majorant bounds of Appendix~\ref{app-the-fourth-centered-sum} handle the large moduli, and the counting lemma of Subsection~\ref{subsec-a-counting-lemma} the small ones.

\begin{proof}[Proof of Theorem~\ref{thm-third-reduced-residue-sum}]
Divide the quadruples $(g, \mathbf{m})$ into those with $\max\{g m_{1}, g m_{2}, g m_{3}\} \ge H$, the large moduli, and the others, the small moduli. Note that $g m_{i}$ is the greatest common divisor of the two moduli other than $q_{i}$.

\proofstep{Large moduli} By symmetry, the large moduli contribute at most three times the sum over the quadruples with $g m_{1} \ge H$. Fix such a quadruple and $\rho_{1} \in \mathcal{R}(q_{1})$, and let $\eta$ be the component of $\rho_{1}$ in $\mathcal{C}(m_{2})$. If $\rho_{1} + \rho_{2} + \rho_{3} = 0$, then $\rho_{2} \in \mathcal{C}(g m_{1} m_{3})$ forces the component of $\rho_{3}$ in $\mathcal{C}(m_{2})$ to be $-\eta$, so $\rho_{3} = -\eta + \xi$ with $\xi \in \mathcal{C}(g m_{1})$, and distinct $\rho_{3}$ give distinct $\xi$. Then $F(\rho_{2}) = F(\xi - \eta + \rho_{1})$, and Lemma~\ref{lem-sums-of-the-majorant}(d), with $m = g m_{1}$, gives
\begin{equation*}
\sum_{\rho_{2}, \rho_{3}} F(\rho_{2}) F(\rho_{3}) \le \sum_{\xi \, \in \, \mathcal{C}(g m_{1})} F(\xi - \eta) F(\xi - \eta + \rho_{1}) \le 16 F(\rho_{1}) (H + g m_{1})(2 + \log H).
\end{equation*}
By~\eqref{eq-majorant-mean-square} and $H + g m_{1} \le 2 g m_{1}$, it follows that
\begin{equation*}
\Phi(g, \mathbf{m}) \le 2^{7} (2 + \log H) H \, g^{2} m_{1} m_{2} m_{3}.
\end{equation*}
Now
\begin{equation*}
W(g, \mathbf{m}) \, g^{2} m_{1} m_{2} m_{3} = \frac{\kappa(g)^{3}}{g} \cdot \frac{\kappa(m_{1})^{2}}{m_{1}} \cdot \frac{\kappa(m_{2})^{2}}{m_{2}} \cdot \frac{\kappa(m_{3})^{2}}{m_{3}},
\end{equation*}
and summing over $g, m_{1}, m_{2}, m_{3} \mid q$ without further conditions, Lemma~\ref{lem-kappa-sums}(a) shows that the large moduli contribute $\ll H \log H \, \kappa(q)^{4}$.

\proofstep{Small moduli} Here $g m_{i} < H$ for each $i$. By symmetry, the small moduli contribute at most three times the sum over those with $m_{1} \ge m_{2}$ and $m_{1} \ge m_{3}$, and we consider only these. Put
\begin{equation*}
\begin{aligned}
K &= \kappa(g)^{3} \kappa(m_{2})^{2} \kappa(m_{3})^{2}, \\
\kappa_{H} &= \max_{n \, < \, H} \kappa(n).
\end{aligned}
\end{equation*}
If $m_{1} \in [X, 2X)$, then $m_{1} < H$ and
\begin{equation*}
W(g, \mathbf{m}) \le \frac{K \kappa_{H}^{2}}{g^{3} X^{2} m_{2}^{2} m_{3}^{2}}.
\end{equation*}
For each triple $(\rho_{1}, \rho_{2}, \rho_{3})$ in $\Phi$ the norms $\|\rho_{i}\|$ lie in $(0, 1/2]$, and we choose $\delta_{i} \in \{2^{-1}, 2^{-2}, \ldots\}$ with $\delta_{i}/2 < \|\rho_{i}\| \le \delta_{i}$, so that $F(\rho_{i}) \le \min\{H, 2/\delta_{i}\}$.

Fix $g$, $m_{2}$, $m_{3}$, a power of two $X$, and $\delta_{1}, \delta_{2}, \delta_{3}$. There are at most $2 g m_{2} m_{3} \delta_{1}$ points $\rho_{1} \in \mathcal{R}(q_{1})$ with $\|\rho_{1}\| \le \delta_{1}$, as $\rho_{1} \ne 0$. For each of them Lemma~\ref{lem-adding-fractions-count} bounds the number of pairs $(m_{1}, \rho_{2})$ with $m_{1} \in [X, 2X)$ and $\|\rho_{2}\| \le \delta_{2}$ by $12 g X^{2} \delta_{2}$, since $m_{1} \ge m_{3}$; then $\rho_{3} = -\rho_{1} - \rho_{2}$ is determined. The same lemma with the indices $2$ and $3$ exchanged bounds the number of pairs $(m_{1}, \rho_{3})$ with $m_{1} \in [X, 2X)$ and $\|\rho_{3}\| \le \delta_{3}$ by $12 g X^{2} \delta_{3}$, since $m_{1} \ge m_{2}$; then $\rho_{2} = -\rho_{1} - \rho_{3}$ is determined. So, for $i = 2$ and for $i = 3$, the triples with $m_{1} \in [X, 2X)$, $\|\rho_{1}\| \le \delta_{1}$, and $\|\rho_{i}\| \le \delta_{i}$ have total weight at most
\begin{equation}
\label{eq-small-moduli-box-weight}
\frac{K \kappa_{H}^{2}}{g^{3} X^{2} m_{2}^{2} m_{3}^{2}} \cdot 24 g^{2} X^{2} m_{2} m_{3} \delta_{1} \delta_{i} = \frac{24 K \kappa_{H}^{2}}{g m_{2} m_{3}} \, \delta_{1} \delta_{i}.
\end{equation}
Let
\begin{equation*}
\begin{aligned}
\chi_{1}(\delta) &= \delta \min\{H, 2/\delta\} = \min\{H \delta, 2\}, \\
\chi_{2}(\delta) &= \delta \min\{H, 2/\delta\}^{2} = \min\{H^{2} \delta, 4/\delta\}.
\end{aligned}
\end{equation*}
We sort the triples by which of the $\|\rho_{i}\|$ is smallest.

If $\|\rho_{1}\|$ is smallest, then $\delta_{1} \le \delta_{2}$, and $\|\rho_{2}\| \le \|\rho_{1}\| + \|\rho_{3}\| \le 2 \|\rho_{3}\|$, so $F(\rho_{3}) \le 2 F(\rho_{2})$ and
\begin{equation*}
F(\rho_{1}) F(\rho_{2}) F(\rho_{3}) \le 2 \min\{H, 2/\delta_{1}\} \min\{H, 2/\delta_{2}\}^{2}.
\end{equation*}
By~\eqref{eq-small-moduli-box-weight} with $i = 2$, these triples contribute at most
\begin{equation*}
\frac{48 K \kappa_{H}^{2}}{g m_{2} m_{3}} \sum_{\delta_{1} \, \le \, \delta_{2}} \chi_{1}(\delta_{1}) \chi_{2}(\delta_{2}).
\end{equation*}
For given $\delta_{2}$, the sum of $\chi_{1}(\delta_{1})$ over $\delta_{1} \le \delta_{2}$ is at most $2 H \delta_{2}$ if $\delta_{2} \le 1/H$; otherwise it is at most $4 + (2 \log(H \delta_{2}))/\log 2$. Hence
\begin{equation}
\label{eq-small-moduli-case-one}
\sum_{\delta_{1} \, \le \, \delta_{2}} \chi_{1}(\delta_{1}) \chi_{2}(\delta_{2}) \le \sum_{\delta_{2} \, \le \, 1/H} 2 H^{3} \delta_{2}^{2} + \sum_{j \, \ge \, 0} \frac{4 H}{2^{j}} \left(6 + 2 j\right) \le 3 H + 64 H.
\end{equation}
If $\|\rho_{2}\|$ is smallest, the same argument with the indices $1$ and $2$ exchanged gives the same bound, the right-hand side of~\eqref{eq-small-moduli-box-weight} being symmetric in $\delta_{1}$ and $\delta_{2}$.

If $\|\rho_{3}\|$ is smallest, then $\delta_{3} \le \delta_{1}$, and $\|\rho_{1}\| \le \|\rho_{2}\| + \|\rho_{3}\| \le 2 \|\rho_{2}\|$, so $F(\rho_{2}) \le 2 F(\rho_{1})$ and
\begin{equation*}
F(\rho_{1}) F(\rho_{2}) F(\rho_{3}) \le 2 \min\{H, 2/\delta_{3}\} \min\{H, 2/\delta_{1}\}^{2}.
\end{equation*}
By~\eqref{eq-small-moduli-box-weight} with $i = 3$, these triples contribute at most
\begin{equation*}
\frac{48 K \kappa_{H}^{2}}{g m_{2} m_{3}} \sum_{\delta_{3} \, \le \, \delta_{1}} \chi_{1}(\delta_{3}) \chi_{2}(\delta_{1}),
\end{equation*}
and the sum is that of~\eqref{eq-small-moduli-case-one}, with $\delta_{3}$ and $\delta_{1}$ in place of $\delta_{1}$ and $\delta_{2}$.

So for given $g$, $m_{2}$, $m_{3}$, and $X$ the contribution is
\begin{equation*}
\ll \frac{K \kappa_{H}^{2} H}{g m_{2} m_{3}}.
\end{equation*}
As $X \le m_{1} < H$, there are at most $3 \log H$ values of $X$. Summing over $g, m_{2}, m_{3} \mid q$ by Lemma~\ref{lem-kappa-sums}(a), and bounding $\kappa_{H}$ by Lemma~\ref{lem-kappa-sums}(b), we find that the small moduli contribute
\begin{equation*}
\ll H \log H \, (1 + \log_{2} H)^{2} \kappa(q)^{3}. \qedhere
\end{equation*}
\end{proof}

Kuperberg's sum $T_{1}$~\cite[(10)]{KUP2025} is our sum over the large moduli with $g m_{1} \ge H$, at $q = P(H^{4})$, and our bound $H \log H \, \kappa(q)^{4}$ is her $H (\log H)^{5}$~\cite[Lemma~2.15]{KUP2025}. Her bound for the small moduli, the sums $T_{2}$ and~$T_{3}$, is $H (\log H)^{4} (\log_{2} H)^{2}$~\cite[Lemmas~2.16 and~2.17]{KUP2025}, and ours is the same up to a constant, with $1 + \log_{2} H$ for $\log_{2} H$.

Bloom and Kuperberg prove the analogue of Lemma~\ref{lem-adding-fractions-count} for any odd number of fractions, at least three~\cite[Theorem~4]{BK2025}, and from it the bound~\eqref{eq-bloom-kuperberg-odd-bound} for odd $r$~\cite[Theorem~2]{BK2025}.

\clearpage

\section{The size of the error term for pairs}
\label{app-the-size-of-the-error-term-for-pairs}

Let $T(x)$ and $E(x)$ be as in Subsection~\ref{subsec-the-size-of-the-error-term}, so that
\begin{equation*}
T(x) = \sum_{m \, \le \, x} (x - m) \mathfrak{S}(m)
\end{equation*}
for real $x \ge 1$, and $E(x)$ is $T(x)$ less the three main terms of Proposition~\ref{prop-weighted-pair-sum}; this $E(x)$ is not the exponential sum $E(x)$ of Subsection~\ref{subsec-exponential-sums-over-an-interval}. Here we prove the theorem of Goldston and Suriajaya~\cite[Theorems~1 and~2]{GS2021} quoted there. Let $\rho_{1} = 1/2 + i \gamma_{1}$, $\gamma_{1} = 14.1347\ldots$, be the zero of $\zeta$ in the upper half-plane with the least ordinate, let $m_{1}$ be its multiplicity, and put $s_{1} = \rho_{1}/2 - 1 = -3/4 + i \gamma_{1}/2$. These $\rho_{1}$ and $m_{1}$ are not the $\rho_{i} \in \mathcal{R}(q_{i})$ and the $m_{i}$ of Appendix~\ref{app-the-third-centered-sum}, and $\gamma_{1}$ has nothing to do with Euler's constant $\gamma$.

\begin{theorem}
\label{thm-pair-error-omega}
We have $E(x) = \Omega_{\pm}(x^{1/4})$. More precisely, if $m_{1} = 1$, then
\begin{equation*}
\begin{aligned}
\limsup_{x \, \to \, \infty} \frac{E(x)}{x^{1/4}} &\ge |c_{1}|, \\
\liminf_{x \, \to \, \infty} \frac{E(x)}{x^{1/4}} &\le -|c_{1}|,
\end{aligned}
\end{equation*}
where
\begin{equation*}
c_{1} := \frac{\zeta(s_{1}) \zeta(s_{1} + 1) J(s_{1})}{2 \zeta'(\rho_{1}) s_{1} (s_{1} + 1)} \ne 0,
\end{equation*}
with $J$ as in~\eqref{eq-pair-factor-reciprocal-zeta}; if $m_{1} \ge 2$, the limit superior is $+\infty$ and the limit inferior is $-\infty$.
\end{theorem}

The zero $\rho_{1}$ is known to be simple~\cite[Section~4]{GS2021}, and Goldston and Suriajaya compute $|c_{1}| = 0.085\ldots$~\cite[(4.3) and the line after it]{GS2021} (their $c_{1}$ is ours, written with their factorization of the Dirichlet series). We follow their proof~\cite[Sections~2--4]{GS2021}, with two changes: we start from the factorization of Section~\ref{sec-sums-over-pairs}, and we check that the pole at $s_{1}$ is really there, that is, that no other factor vanishes at $s_{1}$.

Goldston and Suriajaya give a second proof of $E(x) = \Omega_{\pm}(x^{1/4})$, by a theorem of Ingham in place of Landau's~\cite[Section~6]{GS2021b}. By~\cite[Theorem~5]{GS2021b}, the limit superior is $+\infty$ and the limit inferior $-\infty$ if $\zeta$ has a zero off the critical line or a multiple zero, and also if the Riemann hypothesis holds, the zeros of $\zeta$ are simple, and their positive ordinates are linearly independent over the integers.

\subsection{The Dirichlet series}
\label{subsec-the-dirichlet-series}

Let
\begin{equation*}
F(s) = \sum_{m} \mathfrak{S}(m) m^{-s},
\end{equation*}
for $\operatorname{Re} s > 1$, as in the proof of Proposition~\ref{prop-weighted-pair-sum-contour} (this $F$ is not the majorant $F(x)$ of Subsection~\ref{subsec-exponential-sums-over-an-interval}), where $F$ is continued meromorphically to $\operatorname{Re} s > -1/2$ by $F(s) = \zeta(s) \zeta(s + 1) K(s)$, and $K$ is as in Lemma~\ref{lem-pair-convolution-coefficient-sums}(c).

\begin{lemma}
\label{lem-pair-factor-continuation}
The product
\begin{equation*}
J(s) = \prod_{p} \frac{K_{p}(p^{-s})}{1 - p^{-2 - 2s}}
\end{equation*}
converges absolutely in $\operatorname{Re} s > -1$, and uniformly in $\operatorname{Re} s \ge -1 + \eta$ for every $\eta > 0$. It defines a holomorphic function in $\operatorname{Re} s > -1$, bounded in $\operatorname{Re} s \ge -1 + \eta$ for every $\eta > 0$, and we have $K(s) = J(s)/\zeta(2s + 2)$ for $\operatorname{Re} s > -1/2$. Moreover $J(s) \ne 0$ for real $s > -1$ and for $\operatorname{Re} s = -3/4$.
\end{lemma}

\begin{proof}
Let $x = p^{-s}$. Since $K_{p}(x) = 1 - (1 - x)^{2}/(p - 1)^{2}$, a short calculation gives
\begin{equation*}
\begin{aligned}
\frac{K_{p}(x)}{1 - x^{2}/p^{2}} &= 1 + d_{p}(x), \\
d_{p}(x) &= \frac{(2p - 1) x - p}{(p - 1)^{2} (p + x)},
\end{aligned}
\end{equation*}
because
\begin{equation*}
x^{2}(p - 1)^{2} - p^{2}(1 - x)^{2} = ((2p - 1)x - p)(p - x).
\end{equation*}
Let $0 < \eta < 1$ and $\operatorname{Re} s \ge -1 + \eta$. Then $|x| \le p^{1 - \eta}$, so
\begin{equation*}
\begin{aligned}
|p + x| &\ge p(1 - 2^{-\eta}), \\
|(2p - 1)x - p| &\le 3 p^{2 - \eta}, \\
(p - 1)^{2} &\ge p^{2}/4;
\end{aligned}
\end{equation*}
hence $|d_{p}(x)| \le 12 p^{-1 - \eta}/(1 - 2^{-\eta})$ throughout this half-plane, which gives the convergence, the holomorphy, and the boundedness; for $\eta \ge 1$ they follow from the case $\eta = 1/2$. For $\operatorname{Re} s > -1/2$ we have
\begin{equation*}
\prod_{p} \left(1 - p^{-2 - 2s}\right) = \frac{1}{\zeta(2s + 2)},
\end{equation*}
and multiplying the two absolutely convergent products gives
\begin{equation*}
\frac{J(s)}{\zeta(2s + 2)} = \prod_{p} K_{p}(p^{-s}) = K(s).
\end{equation*}

An absolutely convergent product vanishes only where a factor does, and $1 + d_{p}(x) = 0$ exactly when
\begin{equation*}
(p - 1)^{2}(p + x) + (2p - 1)x - p = p^{2}(x + p - 2)
\end{equation*}
vanishes, that is, $x = 2 - p$. For $p = 2$ this is impossible. For $p \ge 3$ it needs $|x| = p - 2$. For real $s$ the number $x = p^{-s}$ is positive, while $2 - p < 0$. For $\operatorname{Re} s = -3/4$ we have $|x| = p^{3/4}$, and the function $u \mapsto u - u^{3/4}$ is increasing for $u \ge 1$, with value less than $2$ at $u = 5$ and greater than $2$ at $u = 7$, so $p - p^{3/4} \ne 2$ for every prime $p$.
\end{proof}

\begin{lemma}
\label{lem-pair-error-mellin}
For $\operatorname{Re} s > 1$,
\begin{equation*}
\mathcal{E}(s) := \int_{1}^{\infty} \frac{E(x)}{x^{s + 2}} \, dx = \frac{F(s)}{s (s + 1)} - \frac{1}{2 (s - 1)} + \frac{1}{2 s^{2}} - \frac{1 - \gamma - \log(2\pi)}{2 s}.
\end{equation*}
The right-hand side continues $\mathcal{E}$ to a meromorphic function on $\operatorname{Re} s > -1$. It is holomorphic in a neighborhood of every real point $s > -1$, and at $s_{1}$ it has a pole of order $m_{1}$, with
\begin{equation*}
\lim_{s \, \to \, s_{1}} (s - s_{1})^{m_{1}} \mathcal{E}(s) = a_{1} := \frac{\zeta(s_{1}) \zeta(s_{1} + 1) J(s_{1})}{s_{1} (s_{1} + 1)} \cdot \frac{m_{1}!}{2^{m_{1}} \zeta^{(m_{1})}(\rho_{1})} \ne 0.
\end{equation*}
\end{lemma}

\begin{proof}
We have
\begin{equation*}
0 \le T(x) \le x \sum_{m \, \le \, x} \tau(m) \ll x^{2} \log x \qquad (x \ge 2),
\end{equation*}
since $\mathfrak{S}(m) \le \tau(m)$. For $\operatorname{Re} s > 1$, by Fubini's theorem, since for real $s$ all terms are nonnegative and the result is finite,
\begin{equation*}
\int_{1}^{\infty} \frac{T(x)}{x^{s + 2}} \, dx = \sum_{m} \mathfrak{S}(m) \int_{m}^{\infty} \frac{x - m}{x^{s + 2}} \, dx = \sum_{m} \mathfrak{S}(m) m^{-s} \left(\frac{1}{s} - \frac{1}{s + 1}\right) = \frac{F(s)}{s (s + 1)}.
\end{equation*}
With
\begin{equation*}
\begin{aligned}
\int_{1}^{\infty} x^{-s} \, dx &= \frac{1}{s - 1}, \\
\int_{1}^{\infty} x^{-s - 1} \log x \, dx &= \frac{1}{s^{2}}, \\
\int_{1}^{\infty} x^{-s - 1} \, dx &= \frac{1}{s},
\end{aligned}
\end{equation*}
this gives the formula.

By Lemma~\ref{lem-pair-factor-continuation},
\begin{equation*}
\frac{F(s)}{s (s + 1)} = \frac{\zeta(s) \zeta(s + 1) J(s)}{\zeta(2s + 2) \, s (s + 1)}
\end{equation*}
for $\operatorname{Re} s > -1/2$, and the right-hand side is meromorphic in $\operatorname{Re} s > -1$. On the real axis, $s > -1$, its only possible singularities are at $s = 1$, at $s = 0$, and at the real zeros of $\zeta(2s + 2)$. There are none of the last kind: for $\sigma > 1$, $\zeta(\sigma) > 0$, and for $0 < \sigma < 1$,
\begin{equation*}
\zeta(\sigma) = \frac{1}{\sigma - 1} + 1 - \sigma \int_{1}^{\infty} \{u\} u^{-\sigma - 1} \, du,
\end{equation*}
by partial summation for $\sigma > 1$ and then by continuation~\cite[Section~2.1]{TIT1986}, and this is at most $1/(\sigma - 1) + 1 < 0$. At $s = -1/2$, where $2s + 2 = 1$, the factor $1/\zeta(2s + 2)$ has a zero, not a pole. At $s = 1$ the residue of $F(s)/(s(s + 1))$ is $\zeta(2) K(1)/2 = 1/2$, and at $s = 0$ the computation in the proof of Proposition~\ref{prop-weighted-pair-sum-contour}, with the factor $H^{s}$ omitted, gives the principal part
\begin{equation*}
-\frac{1}{2s^{2}} + \frac{1 - \gamma - \log(2\pi)}{2s}.
\end{equation*}
The other three terms of $\mathcal{E}(s)$ cancel these principal parts, so $\mathcal{E}$ is holomorphic near every real point $s > -1$.

At $s_{1}$ the factor $1/\zeta(2s + 2)$ has a pole of order $m_{1}$, as $2s + 2 - \rho_{1} = 2(s - s_{1})$, and
\begin{equation*}
\frac{(s - s_{1})^{m_{1}}}{\zeta(2s + 2)} \to \frac{m_{1}!}{2^{m_{1}} \zeta^{(m_{1})}(\rho_{1})} \qquad (s \to s_{1}).
\end{equation*}
The other factors are holomorphic and nonzero at $s_{1}$. Indeed $J(s_{1}) \ne 0$ by Lemma~\ref{lem-pair-factor-continuation}. Next, $s_{1} + 1 = \rho_{1}/2 = 1/4 + i\gamma_{1}/2$ lies in the critical strip with ordinate between $0$ and $\gamma_{1}$, so $\zeta(s_{1} + 1) \ne 0$~\cite[Sections~15.1 and~15.2]{TIT1986}. Finally $\zeta(s_{1}) = \chi(s_{1}) \zeta(1 - s_{1})$ by Lemma~\ref{lem-zeta-facts}(b); here $\zeta(1 - s_{1}) \ne 0$ because $\operatorname{Re}(1 - s_{1}) = 7/4 > 1$, and $\chi(s_{1}) \ne 0$ because $\Gamma$ has no zeros and $\sin(\pi s/2)$ vanishes only at real $s$. The terms of $\mathcal{E}$ other than $F(s)/(s(s + 1))$ are holomorphic at $s_{1}$.
\end{proof}

\subsection{Landau's theorem, and the proof of Theorem~\ref{thm-pair-error-omega}}
\label{subsec-landau-theorem-and-the-proof-of-thm-pair-error-omega}

We use Landau's theorem on integrals with nonnegative integrand, in the form of~\cite[Lemma~4.1]{GS2021}; we include its short proof.

\begin{lemma}
\label{lem-landau}
Let $A$ be a real function on $[1, \infty)$, bounded and Riemann integrable on every bounded interval, and nonnegative on $[X_{0}, \infty)$ for some $X_{0} \ge 1$. Let $\sigma_{0}$ be the infimum of the real $\sigma$ for which
\begin{equation*}
\int_{1}^{\infty} A(x) x^{-\sigma} \, dx
\end{equation*}
converges, and suppose that $\sigma_{0} < \infty$. Then
\begin{equation*}
I(s) = \int_{1}^{\infty} A(x) x^{-s} \, dx
\end{equation*}
converges absolutely and is holomorphic for $\operatorname{Re} s > \sigma_{0}$, and if $\sigma_{0} > -\infty$, there is no holomorphic function on a neighborhood of $\sigma_{0}$ that agrees with $I$ on the part of that neighborhood where $\operatorname{Re} s > \sigma_{0}$.
\end{lemma}

\begin{proof}
The part of the integral over $[1, X_{0}]$ is an entire function of $s$. On $[X_{0}, \infty)$ the function $A$ is nonnegative, so for $\operatorname{Re} s = \sigma > \sigma_{0}$ we have
\begin{equation*}
\int_{X_{0}}^{\infty} |A(x) x^{-s}| \, dx = \int_{X_{0}}^{\infty} A(x) x^{-\sigma} \, dx < \infty,
\end{equation*}
and the usual argument with differentiation under the integral shows that $I$ is holomorphic there, with
\begin{equation*}
I^{(k)}(s) = \int_{1}^{\infty} A(x) (-\log x)^{k} x^{-s} \, dx.
\end{equation*}

Suppose that $g$ is holomorphic on the disc $|s - \sigma_{0}| < 2\epsilon$ and agrees with $I$ where both are defined. Then $I$ and $g$ together give a holomorphic function on the union of that disc and the half-plane $\operatorname{Re} s > \sigma_{0}$, which contains the disc $|s - (\sigma_{0} + \epsilon)| < \epsilon \sqrt{2}$. So the Taylor series of $I$ at $\sigma_{0} + \epsilon$ converges at $s = \sigma_{0} - \epsilon/4$, since $5\epsilon/4 < \epsilon \sqrt{2}$, and so does that of $I_{0}$, the part of $I$ over $[X_{0}, \infty)$, since $I - I_{0}$ is entire; its value there is
\begin{equation*}
\sum_{k \, \ge \, 0} \frac{(5\epsilon/4)^{k}}{k!} \int_{X_{0}}^{\infty} A(x) (\log x)^{k} x^{-\sigma_{0} - \epsilon} \, dx = \int_{X_{0}}^{\infty} A(x) x^{-\sigma_{0} + \epsilon/4} \, dx,
\end{equation*}
the interchange of sum and integral being allowed because every term is nonnegative. So the integral converges at $\sigma = \sigma_{0} - \epsilon/4$, contrary to the definition of $\sigma_{0}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-pair-error-omega}]
Write $t_{1} = \gamma_{1}/2$, so that $s_{1} = -3/4 + i t_{1}$. Let $c > 0$, and suppose that there is $X_{0} \ge 1$ such that $E(x) \le c x^{1/4}$ for all $x \ge X_{0}$. Apply Lemma~\ref{lem-landau} to
\begin{equation*}
A(x) = \frac{c x^{1/4} - E(x)}{x^{2}},
\end{equation*}
which is continuous, since $T$ is. As $|E(x)| \ll x^{2} \log(2x)$, the integral converges for $\sigma > 1$, and there, by Lemma~\ref{lem-pair-error-mellin},
\begin{equation*}
I(s) = \int_{1}^{\infty} \frac{c x^{1/4} - E(x)}{x^{s + 2}} \, dx = \frac{c}{s + 3/4} - \mathcal{E}(s).
\end{equation*}
By Lemma~\ref{lem-landau}, $I$ is holomorphic for $\operatorname{Re} s > \sigma_{0}$, and by Lemma~\ref{lem-pair-error-mellin} the right-hand side is meromorphic for $\operatorname{Re} s > -1$; so by uniqueness of continuation the identity holds in the half-plane $\operatorname{Re} s > \max\{\sigma_{0}, -1\}$. Moreover the right-hand side is holomorphic near every real point $s > -3/4$. Hence $\sigma_{0} \le -3/4$ by Lemma~\ref{lem-landau}, and the identity holds for $\operatorname{Re} s > -3/4$.

For $-3/4 < \sigma < 1/4$, as the integrand is nonnegative on $[X_{0}, \infty)$,
\begin{equation*}
|I(\sigma + i t_{1})| \le \int_{1}^{\infty} \frac{|c x^{1/4} - E(x)|}{x^{\sigma + 2}} \, dx \le I(\sigma) + 2 \int_{1}^{X_{0}} \frac{|c x^{1/4} - E(x)|}{x^{\sigma + 2}} \, dx = I(\sigma) + O_{c, X_{0}}(1).
\end{equation*}
Multiply by $(\sigma + 3/4)^{m_{1}}$ and let $\sigma \to -3/4$ from above. On the left, $c/(\sigma + 3/4 + i t_{1})$ stays bounded, so by Lemma~\ref{lem-pair-error-mellin} the left-hand side tends to $|a_{1}|$. On the right, $I(\sigma) = c/(\sigma + 3/4) - \mathcal{E}(\sigma)$, and $\mathcal{E}$ is bounded near $-3/4$ on the real axis, so the right-hand side tends to $c$ if $m_{1} = 1$ and to $0$ if $m_{1} \ge 2$. Hence $|a_{1}| \le c$ if $m_{1} = 1$, and $|a_{1}| \le 0$ if $m_{1} \ge 2$.

As $a_{1} \ne 0$, if $m_{1} \ge 2$ we have a contradiction for every $c > 0$, so $\limsup E(x)/x^{1/4} = +\infty$. If $m_{1} = 1$, then $a_{1} = c_{1}$, and we have a contradiction for every $c < |c_{1}|$, so $\limsup E(x)/x^{1/4} \ge |c_{1}|$. For the limit inferior, suppose that there is $X_{0} \ge 1$ such that $E(x) \ge -c x^{1/4}$ for all $x \ge X_{0}$, and apply the same argument to
\begin{equation*}
A(x) = \frac{c x^{1/4} + E(x)}{x^{2}},
\end{equation*}
for which $I(s) = c/(s + 3/4) + \mathcal{E}(s)$.
\end{proof}

\clearpage

\section{The asymptotic formula for the third centered sum}
\label{app-the-asymptotic-formula-for-the-third-centered-sum}

Here we prove, following de la Bret\`eche~\cite{DEL2026}, the asymptotic formula
\begin{equation*}
R_{3}(H) = \frac{3}{8} H (\log H)^{2} + O\left(H \log H (\log_{2} H)^{10}\right) \qquad (H \ge 3),
\end{equation*}
which is~\eqref{eq-de-la-breteche-triple-asymptotic}. It is~\cite[Th\'eor\`eme~1.1]{DEL2026} divided by $6$, as de la Bret\`eche sums over ordered triples, except that the error term there has $(\log_{2} H)^{12}$ in place of $(\log_{2} H)^{10}$.

The reduction to a sum over reduced residues (Subsection~\ref{subsec-reduction-to-the-reduced-residue-sum}) is proved here, from the partition expansion of Section~\ref{sec-the-theorem-of-montgomery-and-soundararajan} and two identities of Kuperberg, which we also prove. The evaluation of that sum follows~\cite[Sections~2--4]{DEL2026}, which we reorganize and write out in full. One input is cited: the prime number theorem for the M\"obius function with the error term of Vinogradov and Korobov, from Walfisz's book~\cite{WAL1963}; see~\eqref{eq-mobius-prime-number-theorem}. A mean-square bound of Le Boudec for squarefree numbers in arithmetic progressions (Lemma~\ref{lem-le-boudec}) is proved in full, from the elementary lemmas of~\cite{LEB2014}.

Throughout, $H \ge 3$, $Q = P(H^{3})$, $\kappa = \kappa(Q)$, and
\begin{equation*}
\begin{aligned}
T &:= \exp\left(150 (\log_{2} H)^{2}\right), \\
\mathcal{L}(u) &:= \exp\sqrt{\log u}.
\end{aligned}
\end{equation*}
Thus
\begin{equation}
\label{eq-size-of-log-t-and-l-of-t}
\begin{aligned}
(\log T)^{5} &\ll (\log_{2} H)^{10}, \\
\mathcal{L}(T) &= (\log H)^{\sqrt{150}},
\end{aligned}
\end{equation}
with $\sqrt{150} > 12.2$, and $T$ exceeds every fixed power of $\log H$; in particular $T \ge (\log H)^{14}$ for $H$ large. Where a lemma allows $T$ in a range, $T$ is a parameter in that range; otherwise it has the value above. This $T$ is neither $T(q_{1}, \ldots, q_{k})$ of Section~\ref{sec-the-series-of-hardy-and-littlewood} nor $T(H)$ of Section~\ref{sec-sums-over-pairs}. This $Q$ is not that of Appendices~\ref{app-the-fourth-centered-sum} and~\ref{app-the-third-centered-sum}, where $Q = P(H^{5})$: here $\kappa = \kappa(P(H^{3}))$, which is at most $45 \log H$ by Lemma~\ref{lem-mertens-product-elementary}, and $V_{2}$, $V_{3}$ are formed with this $Q$. Table~\ref{tab-appendix-d-notation} lists the notation used throughout this appendix and where each item is defined.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Symbol & Meaning & Defined in \\
\midrule
$Q$, $\kappa$ & $P(H^{3})$ and $\kappa(Q)$ & opening of this appendix \\
$T$ & $\exp(150 (\log_{2} H)^{2})$, or a parameter in a stated range & opening of this appendix \\
$\mathcal{L}(u)$ & $\exp \sqrt{\log u}$ & opening of this appendix \\
$V(g, x, y, z)$ & the inner sum of $V_{3}(Q; H)$ in~\eqref{eq-third-reduced-residue-by-gcds} & Subsection~\ref{subsec-the-moduli-and-the-main-idea} \\
$\iota$, $D(\iota)$ & an ordering of $(x, y, z)$ and its set of triples & Subsection~\ref{subsec-the-seven-ranges} \\
configuration & a tuple $(g, x, y, z, \rho_{1}, \rho_{2}, \rho_{3})$ that contributes to $V_{3}(Q; H)$ & Subsection~\ref{subsec-the-seven-ranges} \\
$W(g, x, y, z)$ & the signed weight of a configuration & Subsection~\ref{subsec-the-seven-ranges} \\
$S(\mathcal{S})$, $\Sigma^{+}(\mathcal{S})$ & the sum of the values of a set $\mathcal{S}$ of configurations, and its majorant & Subsection~\ref{subsec-the-seven-ranges} \\
natural range & $1/(HT) < \|\rho\| \le T/(4H)$ & Subsection~\ref{subsec-the-seven-ranges} \\
$\phi_{\alpha}(m)$ & $\prod_{p \mid m} (1 - \alpha/p)$ & Subsection~\ref{subsec-the-seven-ranges} \\
$\mathfrak{C}(H, T; \iota)$, $\mathfrak{C}(H, T)$ & the sum of the main terms of range~(a), divided by $H$, and its weighted sum over the orderings & Proposition~\ref{prop-seven-ranges}(a) \\
$S_{1}$, $S_{3}$ & $S(\mathcal{S}_{1})$ and $S(\mathcal{S}_{3})$ & after Proposition~\ref{prop-seven-ranges} \\
$\psi_{\alpha}(m)$, $\varpi(m)$ & two Euler products & Subsection~\ref{subsec-tools} \\
$u^{+}$, $\log^{+} u$ & $\max\{u, 0\}$ and $(\log u)^{+}$ & Subsection~\ref{subsec-tools} \\
$M(x)$, $M^{*}(x)$ & $\sum_{n \le x} \mu(n)$ and $\sum_{n \le x} \mu(n)/n$ & \eqref{eq-mobius-prime-number-theorem} \\
$w$, $w^{*}$ & the weights of~\cite{DEL2026} & \eqref{eq-def-w-weights}, \eqref{eq-def-w-star} \\
$S(X; q, a, m)$, $\mathcal{E}$, $\mathcal{M}$ & a weighted count of squarefree numbers in a progression, its error term, and the mean square of that error & Subsection~\ref{subsec-squarefree-numbers-in-arithmetic-progressions} \\
$\mathcal{Z}$, $\mathcal{Z}^{*}$ & weighted counts of $(x, y)$ in a congruence & before Lemma~\ref{lem-w-sums} \\
$\kappa_{*}$ & $\max_{m < H^{3}} \kappa(m)$ & Subsection~\ref{subsec-the-upper-bounds} \\
$\chi_{1}$, $\chi_{2}$ & the weights of dyadic boxes & \eqref{eq-def-bad-terms-box-weights} \\
$E^{+}(\beta)$ & $(1/H + \|\beta\|)^{-1}$ & Subsection~\ref{subsec-proof-of-prop-seven-ranges-d} \\
$\sigma_{R}$, $\sigma_{M, R}$ & a sum over $(x, y)$ in a rectangle, and its integral approximation & before Lemma~\ref{lem-sigma-approximation} \\
\bottomrule
\end{tabularx}
\caption{The main notation of Appendix~\ref{app-the-asymptotic-formula-for-the-third-centered-sum}. The majorant $F$ and the exponential sum $E$ are as in Appendix~\ref{app-the-fourth-centered-sum}.}
\label{tab-appendix-d-notation}
\end{table}

\subsection{Reduction to the reduced-residue sum}
\label{subsec-reduction-to-the-reduced-residue-sum}

The first step expresses $R_{3}(H)$ through the reduced-residue sum $V_{3}(Q; H)$, with the other terms of the partition expansion evaluated explicitly.

\begin{lemma}
\label{lem-third-sum-reduction}
With $V_{3} = V_{3}(Q; H)$ as in Subsection~\ref{subsec-the-reduced-residue-sums},
\begin{multline*}
6 R_{3}(H) = V_{3} - H \kappa^{2} + 3 H (\log H - 1 + \gamma + \log(2\pi)) \kappa \\
- 6 H \log H + (10 - 6 \gamma - 6 \log(2\pi)) H + O\left(\kappa H^{1/2} \log H\right).
\end{multline*}
\end{lemma}

\begin{proof}
We take $y = H^{3}$ in the notation of Section~\ref{sec-the-theorem-of-montgomery-and-soundararajan}, so that $P(y) = Q$; this meaning of $y$ holds in this proof only. For $r \in \{2, 3\}$ let $R_{r}^{(y)}(H)$ be the truncated centered sum~\eqref{eq-def-truncated-centred-sum}. By Lemma~\ref{lem-centred-series-truncation} with $r = 3$ and with $r = 2$, summed over the $\binom{H}{r} \le H^{r}$ sets,
\begin{equation*}
\begin{aligned}
R_{3}(H) - R_{3}^{(y)}(H) &\ll (\log H)^{2}, \\
R_{2}(H) - R_{2}^{(y)}(H) &\ll \frac{\log H}{H}.
\end{aligned}
\end{equation*}
By Lemma~\ref{lem-centred-sum-partition-expansion}(a) with $r = 3$, as in the proof of Theorem~\ref{thm-third-centred-sum} (where $y$ was $H^{5}$),
\begin{equation*}
6 R_{3}^{(y)}(H) = V_{3} - 3U + 2U',
\end{equation*}
where $U$ is the term of a partition of $\{1, 2, 3\}$ with one block of two elements and $U'$ that of the partition with one block. Kuperberg's evaluations of $U'$ and $U$ are cited in Appendix~\ref{app-the-third-centered-sum}. Here both can be given exactly, $U$ in terms of $V_{2}$:
\begin{equation*}
\begin{aligned}
U &= (\kappa - 2) V_{2}, \\
U' &= H (\kappa - 1)(\kappa - 2),
\end{aligned}
\end{equation*}
with $V_{2} = V_{2}(Q; H)$. We give the short proof, which uses only that $Q$ is squarefree.

\proofstep{The term $U'$} Here $E(\rho_{1} + \rho_{2} + \rho_{3}) = E(0) = H$, so $U' = H T_{3}$, where, for $r \ge 1$, the sum $T_{r}$ (unrelated to the parameter $T$) is
\begin{equation*}
T_{r} := \sum_{\substack{q_{1}, \ldots, q_{r} \, > \, 1 \\ q_{1}, \ldots, q_{r} \, \mid \, Q}} \frac{\mu(q_{1}) \cdots \mu(q_{r})}{\phi(q_{1}) \cdots \phi(q_{r})} \, \#\left\{(\rho_{1}, \ldots, \rho_{r}) \in \mathcal{R}(q_{1}) \times \cdots \times \mathcal{R}(q_{r}) : \rho_{1} + \cdots + \rho_{r} = 0\right\}.
\end{equation*}
Let $G_{r}$ be the same sum without the conditions $q_{i} > 1$, and put $T_{0} = 1$. Since $\mathcal{R}(1) = \{0\}$, splitting $G_{r}$ according to the set of $i$ with $q_{i} > 1$ gives
\begin{equation*}
G_{r} = \sum_{j = 0}^{r} \binom{r}{j} T_{j},
\end{equation*}
and $T_{1} = 0$, as the elements of $\mathcal{R}(q)$ with $q > 1$ are nonzero. By the Chinese remainder theorem, as in the proof of Theorem~\ref{thm-third-centred-sum}, $G_{r}$ is a product over $p \mid Q$ of local factors, sums over the set of $i$ with $p \mid q_{i}$. For $r = 2$ the local factor is
\begin{equation*}
1 + \frac{p - 1}{(p - 1)^{2}} = \frac{p}{p - 1},
\end{equation*}
and for $r = 3$ it is
\begin{equation*}
1 + \frac{3 (p - 1)}{(p - 1)^{2}} - \frac{(p - 1)(p - 2)}{(p - 1)^{3}} = \frac{p^{2}}{(p - 1)^{2}}.
\end{equation*}
So $G_{2} = \kappa$ and $G_{3} = \kappa^{2}$. Hence
\begin{equation*}
\begin{aligned}
T_{2} &= G_{2} - 1 = \kappa - 1, \\
T_{3} &= G_{3} - 3 T_{2} - 1 = (\kappa - 1)(\kappa - 2),
\end{aligned}
\end{equation*}
and $T_{2}$ is $\Theta_{Q}(0)$.

\proofstep{The term $U$} As in the proof of Theorem~\ref{thm-third-centred-sum}, grouping the terms by $\rho_{3}$ gives
\begin{equation*}
U = \sum_{\substack{q_{3} \, > \, 1 \\ q_{3} \, \mid \, Q}} \frac{\mu(q_{3})}{\phi(q_{3})} \sum_{\rho_{3} \, \in \, \mathcal{R}(q_{3})} |E(\rho_{3})|^{2} \, \Theta_{Q}(-\rho_{3}).
\end{equation*}
Let $\beta \in \mathcal{C}(Q)$ have order $r > 1$. We show that
\begin{equation*}
\Theta_{Q}(\beta) = \frac{\mu(r)(\kappa - 2)}{\phi(r)}.
\end{equation*}
Without the conditions $q_{1}, q_{2} > 1$, the sum defining $\Theta_{Q}(\beta)$ is a product over $p \mid Q$ of local factors. For $p \nmid r$ the component of $\beta$ at $p$ vanishes, and the factor is $p/(p - 1)$, as for $G_{2}$. For $p \mid r$ it does not vanish: if $p$ divides exactly one of $q_{1}, q_{2}$, the component of that $\rho_{i}$ is the component of $\beta$, and if $p$ divides both, $p - 2$ pairs of nonzero components have the right sum, so the factor is
\begin{equation*}
-\frac{2}{p - 1} + \frac{p - 2}{(p - 1)^{2}} = -\frac{p}{(p - 1)^{2}}.
\end{equation*}
The product is $\mu(r) \kappa/\phi(r)$. The terms with $q_{1} = 1$ have $\rho_{1} = 0$ and $\rho_{2} = \beta$, so $q_{2} = r$, and they give $\mu(r)/\phi(r)$; so do those with $q_{2} = 1$; and $q_{1} = q_{2} = 1$ would need $\beta = 0$. This proves the claim. As $-\rho_{3}$ has order $q_{3}$,
\begin{equation*}
U = (\kappa - 2) \sum_{\substack{q \, > \, 1 \\ q \, \mid \, Q}} \frac{\mu(q)^{2}}{\phi(q)^{2}} \sum_{\rho \, \in \, \mathcal{R}(q)} |E(\rho)|^{2} = (\kappa - 2) V_{2},
\end{equation*}
since in $V_{2}$ the condition $\rho_{1} + \rho_{2} = 0$ forces $q_{1} = q_{2}$ and $\rho_{2} = -\rho_{1}$, and $E(-\rho) = \overline{E(\rho)}$.

\proofstep{Conclusion} By Lemma~\ref{lem-centred-sum-partition-expansion}(a) with $r = 2$, as in the proof of Theorem~\ref{thm-fourth-centred-sum} (where $y$ was $H^{5}$), $2 R_{2}^{(y)}(H) = V_{2} - N$, with
\begin{equation*}
N = H \Theta_{Q}(0) = H \sum_{1 \, < \, d \, \mid \, Q} \frac{1}{\phi(d)} = H(\kappa - 1),
\end{equation*}
so, by Theorem~\ref{thm-pair-sums}(a) and the truncation estimate for $R_{2}$,
\begin{equation*}
V_{2} = H \kappa - L(H) - H + O(H^{1/2} \log H) = H\kappa - H \log H + (1 - \gamma - \log(2\pi)) H + O(H^{1/2} \log H).
\end{equation*}
Hence
\begin{equation*}
-3U + 2U' = -3 (\kappa - 2)(H \kappa - H \log H + (1 - \gamma - \log(2\pi)) H) + 2H (\kappa - 1)(\kappa - 2) + O(\kappa H^{1/2} \log H),
\end{equation*}
and multiplying out gives the lemma.
\end{proof}

This is~\cite[(1.8)]{DEL2026}, there with the error $O_{\epsilon}(H^{1/2 + \epsilon})$. As $\kappa \ll \log H$, everything rests on an asymptotic formula for $V_{3}$ with error $o(H (\log H)^{2})$, and the terms $H \kappa^{2}$ and $3 H \kappa \log H$ must cancel against terms of $V_{3}$.

\begin{theorem}[de la Bret\`eche]
\label{thm-third-reduced-residue-asymptotic}
We have
\begin{equation*}
V_{3}(Q; H) = H \kappa^{2} - 3 H \kappa \log H + \frac{9}{4} H (\log H)^{2} + O\left(H \log H (\log_{2} H)^{10}\right) \qquad (H \ge 3).
\end{equation*}
\end{theorem}

Since $3 (1 - \gamma - \log(2\pi)) H \kappa + 6 H \log H \ll H \log H$, Lemma~\ref{lem-third-sum-reduction} and Theorem~\ref{thm-third-reduced-residue-asymptotic} give
\begin{equation*}
6 R_{3}(H) = \frac{9}{4} H (\log H)^{2} + O\left(H \log H (\log_{2} H)^{10}\right),
\end{equation*}
which is~\eqref{eq-de-la-breteche-triple-asymptotic}. Theorem~\ref{thm-third-reduced-residue-asymptotic} is~\cite[Sections~2--4]{DEL2026}, assembled in~\cite[Section~4.7]{DEL2026}; the rest of this appendix proves it.

\subsection{The moduli and the main idea}
\label{subsec-the-moduli-and-the-main-idea}

As in Appendix~\ref{app-the-third-centered-sum}, write the moduli as
\begin{equation*}
\begin{aligned}
q_{1} &= g y z, \\
q_{2} &= g x z, \\
q_{3} &= g x y,
\end{aligned}
\end{equation*}
with $g, x, y, z$ squarefree and pairwise coprime; in the notation of Subsection~\ref{subsec-the-shape-of-the-moduli}, we have $x = m_{1}$, $y = m_{2}$, and $z = m_{3}$. Then
\begin{equation*}
\begin{aligned}
\mu(q_{1}) \mu(q_{2}) \mu(q_{3}) &= \mu(g), \\
\phi(q_{1}) \phi(q_{2}) \phi(q_{3}) &= \phi(g) \phi(gxyz)^{2},
\end{aligned}
\end{equation*}
and, as in~\cite[(1.9)--(1.12)]{DEL2026}, the condition $\rho_{1} + \rho_{2} + \rho_{3} = 0$ with $\rho_{j} = a_{j}/q_{j}$ reads
\begin{equation*}
a_{1} x + a_{2} y + a_{3} z \equiv 0 \bmod{gxyz}.
\end{equation*}
So
\begin{equation}
\label{eq-third-reduced-residue-by-gcds}
V_{3}(Q; H) = \sum_{\substack{g x y z \, \mid \, Q \\ gyz, \, gxz, \, gxy \, \ge \, 2}} \frac{\mu(g) \mu(gxyz)^{2}}{\phi(g) \phi(gxyz)^{2}} \, V(g, x, y, z),
\end{equation}
where
\begin{equation*}
V(g, x, y, z) := \sum_{\substack{\rho_{j} \, \in \, \mathcal{R}(q_{j}) \\ \rho_{1} + \rho_{2} + \rho_{3} \, = \, 0}} E(\rho_{1}) E(\rho_{2}) E(\rho_{3}).
\end{equation*}

Appendix~\ref{app-the-third-centered-sum} bounds this with $|\mu(g)| = 1$. Heuristically, a bound of that kind cannot be better than $H (\log H)^{4}$ or so, since each of the four variables $g$, $x$, $y$, $z$ then contributes a factor of order $\log H$. De la Bret\`eche keeps the sign of $\mu(g)$: wherever $g$ ranges over a long interval with the other variables fixed, the sum over $g$ is small by the prime number theorem, in the form
\begin{equation*}
\sum_{\substack{g \, \le \, G \\ (g, m) \, = \, 1}} \mu(g) f(g) \ll_{f} c_{f}(m) G \mathcal{L}(G)^{-2}
\end{equation*}
for suitable multiplicative $f$, with $c_{f}(m)$ a product over the primes dividing $m$~\cite[(4.16)]{DEL2026}. This is what restricts the main terms to $g \le T$.

By symmetry in $(x, y, z)$ one may assume $x \ge y \ge z$, at the cost of four sums with weights $1, 2, 2, 1$ according to which of the inequalities are strict~\cite[Lemme~3.1]{DEL2026}. The heuristic is that the main contribution to $V(g, x, y, z)$ comes from $|a_{j}| \approx q_{j}/H$, where $E(a_{j}/q_{j})$ can be of size $H$. When $q_{1} = gyz$ and $gx = q_{2}/z$ both exceed $HT$, the congruence $a_{2} \equiv -a_{1} x \bar{y} \bmod{z}$ leaves a sum over $(a_{1}, a_{2})$ in a long box, and two-dimensional partial summation~\cite[Lemme~2.1]{DEL2026} replaces it by an integral, which the circle-method identity
\begin{equation}
\label{eq-circle-method-identity}
\int_{-1/2}^{1/2} \int_{-1/2}^{1/2} E(\alpha_{1}) E(\alpha_{2}) E(-\alpha_{1} - \alpha_{2}) \, d\alpha_{1} \, d\alpha_{2} = H
\end{equation}
evaluates. When instead $gx \le HT$, the sum over $(a_{1}, a_{2})$ is short, and one sums over $(x, y)$ in the congruence $a_{1} x + a_{2} y \equiv 0 \bmod{z}$, weighted by
\begin{equation*}
\frac{\mu(x)^{2} x^{2}}{\phi(x)^{2}} \cdot \frac{\mu(y)^{2} y^{2}}{\phi(y)^{2}}.
\end{equation*}
Hooley's asymptotic formula for squarefree numbers in a progression~\cite[(1.15)]{DEL2026} is not uniform enough in the modulus for this; de la Bret\`eche uses instead a mean-square bound of Le Boudec over the residue classes, made explicit~\cite[Lemmes~2.7, 2.8, 2.10, and~2.11]{DEL2026}.

\subsection{The seven ranges}
\label{subsec-the-seven-ranges}

Fix $\iota \in \{(1,1), (1,0), (0,1), (0,0)\}$, the \emph{ordering} of $(x, y, z)$, and let $D(\iota)$, which is not the sum $D_{k}(H)$ of Section~\ref{sec-basic-properties-of-the-singular-series}, be the set of $(x, y, z)$ with $x \ge y \ge z$, $x \ge y > z$, $x > y \ge z$, or $x > y > z$, according as $\iota$ is $(1, 1)$, $(1, 0)$, $(0, 1)$, or $(0, 0)$~\cite[(2.24)]{DEL2026}. A \emph{configuration} is a tuple $(g, x, y, z, \rho_{1}, \rho_{2}, \rho_{3})$ that contributes to the corresponding part of~\eqref{eq-third-reduced-residue-by-gcds}, that is, with $(x, y, z) \in D(\iota)$, $gxyz \mid Q$, $q_{1}, q_{2}, q_{3} \ge 2$, $\rho_{j} \in \mathcal{R}(q_{j})$, and $\rho_{1} + \rho_{2} + \rho_{3} = 0$; its value is $W(g, x, y, z) E(\rho_{1}) E(\rho_{2}) E(\rho_{3})$, where
\begin{equation*}
W(g, x, y, z) := \frac{\mu(g) \mu(gxyz)^{2}}{\phi(g) \phi(gxyz)^{2}}.
\end{equation*}
For squarefree $gxyz$, $W(g, x, y, z)$ is $\mu(g)$ times the positive weight $W(g, \mathbf{m})$ of Appendix~\ref{app-the-third-centered-sum}, with $\mathbf{m} = (x, y, z)$; neither is the function $W(y)$ of Section~\ref{sec-sums-over-pairs}. For a set of configurations $\mathcal{S}$, we write $S(\mathcal{S})$ for the sum of the values of its configurations, and $\Sigma^{+}(\mathcal{S})$ for the sum of $|W| F(\rho_{1}) F(\rho_{2}) F(\rho_{3})$ over it, where $F(\alpha) = \min\{H, 1/\|\alpha\|\}$ as in Appendix~\ref{app-the-fourth-centered-sum}. We say that $\rho \in \mathbb{T}$ is in its \emph{natural range} if
\begin{equation*}
\frac{1}{HT} < \|\rho\| \le \frac{T}{4H}.
\end{equation*}
Finally, for real $\alpha$ and nonzero integers $m$ we put
\begin{equation*}
\phi_{\alpha}(m) := \prod_{p \, \mid \, m} \left(1 - \frac{\alpha}{p}\right),
\end{equation*}
so that $\phi_{1}(m) = \phi(|m|)/|m|$; the function $\phi_{1}$ is not Euler's function $\phi$.

\begin{proposition}[de la Bret\`eche]
\label{prop-seven-ranges}
Let $H$ be large and $T = \exp(150 (\log_{2} H)^{2})$.

(a) Let $\mathcal{S}_{1}$ be the set of configurations with $gyz > HT$ and $gx > HT$. Then
\begin{equation*}
S(\mathcal{S}_{1}) = H \, \mathfrak{C}(H, T; \iota) + O\left(\frac{H (\log H)^{14}}{T}\right),
\end{equation*}
where
\begin{equation*}
\mathfrak{C}(H, T; \iota) := \sum_{\substack{gxyz \, \mid \, Q, \ (x, y, z) \, \in \, D(\iota) \\ gyz \, > \, HT, \ gx \, > \, HT}} \frac{\mu(g) \phi_{2}(g) \mu(gxyz)^{2}}{\phi(g) \phi_{1}(g) \phi(xyz)}.
\end{equation*}
The weighted sum $\mathfrak{C}(H, T)$ of the four $\mathfrak{C}(H, T; \iota)$, with weights $1, 2, 2, 1$, satisfies
\begin{equation*}
\mathfrak{C}(H, T) = \kappa^{2} - 3 \kappa \log H + \frac{3}{2} (\log H)^{2} + O\left((\log T)^{2} \log H + (\log H)^{3} \mathcal{L}(T)^{-1}\right).
\end{equation*}

(b) For the set $\mathcal{S}_{2}$ of configurations with $gyz \le H/T$ and $gx > HT$, $\Sigma^{+}(\mathcal{S}_{2}) \ll H (\log H)^{5}/T$.

(c) Let $\mathcal{B}$ be the set of configurations outside $\mathcal{S}_{1}$ in which $\rho_{1}$ or $\rho_{2}$ is not in its natural range. Then $\Sigma^{+}(\mathcal{B}) \ll H (\log H)^{6}/T$.

(d) Let $\mathcal{S}_{3}$ be the set of configurations with $gyz > HT$, $gx \le HT$, and $x > z T^{4}$. Then
\begin{equation*}
S(\mathcal{S}_{3}) = \frac{1}{8} H (\log H)^{2} + O\left(H (\log T)^{3} \log H + \frac{H (\log H)^{10}}{\mathcal{L}(T)} + \frac{H (\log H)^{12}}{T}\right).
\end{equation*}

(e) For the set $\mathcal{S}_{4}$ of configurations with $g \le T$, $gx \le HT$, $x \le z T^{4}$, and $\rho_{1}, \rho_{2}$ in their natural ranges, $\Sigma^{+}(\mathcal{S}_{4}) \ll H \log H (\log T)^{5}$.

(f) Let $\mathcal{G}$ be the set of configurations with $g > T$, with $\rho_{1}, \rho_{2}$ in their natural ranges, and with either $gx \le HT$, or $gx > HT$ and $H/T < gyz \le HT$. Then $S(\mathcal{G}') \ll H (\log H)^{-29}$, both for $\mathcal{G}' = \mathcal{G}$ and for every subset $\mathcal{G}'$ of $\mathcal{G}$ cut out by any combination of the conditions $gx \le HT$ or $gx > HT$; $gyz > HT$ or $H/T < gyz \le HT$; $x \le zT^{4}$ or $x > zT^{4}$.

(g) Let $\mathcal{S}_{5}$ and $\mathcal{S}_{6}$ be the sets of configurations with $H/T < gyz \le HT$ and $\rho_{1}, \rho_{2}$ in their natural ranges, with $gx \le HT$ and with $gx > HT$ respectively. Then
\begin{equation*}
\begin{aligned}
S(\mathcal{S}_{5}) &\ll \frac{H (\log H)^{10}}{\mathcal{L}(T)} + H \log H (\log T)^{5} + \frac{H (\log H)^{12}}{T} + \frac{H (\log H)^{4} (\log T)^{2}}{T^{1/2}}, \\
S(\mathcal{S}_{6}) &\ll \frac{H (\log H)^{4}}{\mathcal{L}(T)} + H \log H (\log T)^{3} + \frac{H (\log H)^{8}}{T}.
\end{aligned}
\end{equation*}
\end{proposition}

These are~\cite[Lemmes~3.2, 2.15, 3.3, 4.1--4.6]{DEL2026}, with the exponents slightly improved in (a)--(c), without the factor $(\log_{2} H)^{2}$ of~\cite[Lemmes~4.3, 4.5]{DEL2026} in~(e) and in the bound for $S(\mathcal{S}_{5})$ in~(g), and with the bound in~(f) much stronger; in~(d) and~(g) some of the other terms are larger than in~\cite[Lemmes~4.2, 4.5, 4.6]{DEL2026}, as we note where these parts are proved. The parts other than (f) and~(g) hold for wider ranges of $T$, as in~\cite{DEL2026}, but only $T = \exp(150 (\log_{2} H)^{2})$ is needed.

Part~(a) is proved in Subsection~\ref{subsec-proof-of-prop-seven-ranges-a} (Lemma~\ref{lem-de-la-breteche-singular-sum} gives $\mathfrak{C}(H, T)$); parts (b), (c), (e), and~(f) are Lemmas~\ref{lem-small-q1-range}, \ref{lem-short-and-long-a}, \ref{lem-x-close-to-z}, and~\ref{lem-large-g}; part~(d) is proved in Subsection~\ref{subsec-proof-of-prop-seven-ranges-d}; and part~(g) is Lemmas~\ref{lem-middle-range-small-gx} and~\ref{lem-middle-range-large-gx}. We write $S_{1} := S(\mathcal{S}_{1})$ and $S_{3} := S(\mathcal{S}_{3})$; these are not the sums $S_{k}(H)$ of Section~\ref{sec-introduction}.

In outline: in range~(a), partial summation in $(a_{1}, a_{2})$, with the count of $a_{2}$ in a progression (Lemma~\ref{lem-progression-count-a2}), and the circle-method identity~\eqref{eq-circle-method-identity} give
\begin{equation*}
V(g, x, y, z) \approx H g \phi(g) \phi_{2}(g) \phi(xyz),
\end{equation*}
and the evaluation of $\mathfrak{C}(H, T)$ is elementary. The full sum gives $\kappa^{2}$, the conditions on $gyz$ give $-3 \kappa \log H$, and the rest gives $\frac{3}{2} (\log H)^{2}$. In range~(d), the sum over $(x, y)$ in the congruence
\begin{equation*}
a_{1} x + a_{2} y \equiv 0 \bmod z
\end{equation*}
is evaluated on average by Le Boudec's bound, and partial summation in $(a_{1}, a_{2})$ and the circle-method identity reduce $S(\mathcal{S}_{3})$ to the measure of a region in $(\log x, \log y, \log z)$, weighted by a sum over $g$ that the M\"obius function makes constant. Parts~(b), (c), and~(e) are upper bounds with $|\mu(g)| = 1$, by the counting of Appendix~\ref{app-the-third-centered-sum} and the integrals of the majorant $F$. In~(f), partial summation in $g$ against a bound for $\sum \mu(g) f(g)$ over $g$ coprime to $m$ that depends on $m$ only through $\log m$ (Lemma~\ref{lem-twisted-mobius-uniform}) gives a saving of a large power of $\log H$. In~(g), the evaluation of the main term followed by a sum over $g$ of $\mu(g)$ times a multiplicative function gives the factor $\mathcal{L}(T)^{-1}$.

\subsection{Assembling the ranges}
\label{subsec-assembling-the-ranges}

Fix an ordering $\iota$. Every configuration falls into exactly one of the following classes, each class being the configurations that satisfy its condition and none of the conditions of the earlier classes:
\begin{equation*}
\begin{array}{lll}
\text{(1)} & gyz > HT, \ gx > HT & \text{part (a)}, \\
\text{(2)} & gyz \le H/T, \ gx > HT & \text{part (b)}, \\
\text{(3)} & \rho_{1} \text{ or } \rho_{2} \text{ not in its natural range} & \text{part (c)}, \\
\text{(4)} & g > T & \text{part (f)}, \\
\text{(5)} & H/T < gyz \le HT, \ gx > HT & \text{part (g)}, \ \mathcal{S}_{6}, \\
\text{(6)} & H/T < gyz \le HT, \ gx \le HT & \text{part (g)}, \ \mathcal{S}_{5}, \\
\text{(7)} & gx \le HT, \ x \le zT^{4} & \text{part (e)}, \\
\text{(8)} & gx \le HT, \ x > zT^{4} & \text{part (d)}.
\end{array}
\end{equation*}
The classes exhaust the configurations. If $gx > HT$, then $gyz > HT$, or $gyz \le H/T$, or $H/T < gyz \le HT$, which are classes (1), (2), and~(5), the last after removing (3) and~(4). If $gx \le HT$ and $gyz \le H/T$, then $\|\rho_{1}\| \ge 1/q_{1} \ge T/H > T/(4H)$, so the configuration lies in~(3). If $gx \le HT$ and $H/T < gyz \le HT$, it lies in (3), (4), or~(6). If $gx \le HT$ and $gyz > HT$, it lies in (3), (4), (7), or~(8), according to $x$.

Each class is contained in the set of the corresponding part of Proposition~\ref{prop-seven-ranges}, and differs from it only by configurations of earlier classes. For classes (2), (3), and~(7) the part bounds $\Sigma^{+}$, which only decreases on a subset. For classes (4), (5), (6), and~(8) the part is a statement about a signed sum $S$, and the configurations of the set of the part that lie in earlier classes lie in (2), (3), or~(4). Those in (2) and~(3) are bounded in absolute value by parts (b) and~(c). Those in~(4), which occur only for (5), (6), and~(8), form a subset of $\mathcal{G}$ of the kind covered by part~(f).

Summing with the weights $1, 2, 2, 1$,
\begin{equation*}
\begin{aligned}
V_{3}(Q; H) = H \, \mathfrak{C}(H, T) + \frac{3}{4} H (\log H)^{2} + O\Bigl(&H \log H (\log T)^{5} \\
&+ \frac{H (\log H)^{10}}{\mathcal{L}(T)} + \frac{H (\log H)^{14}}{T} + \frac{H (\log H)^{4} (\log T)^{2}}{T^{1/2}}\Bigr).
\end{aligned}
\end{equation*}
For $H$ large, the sizes~\eqref{eq-size-of-log-t-and-l-of-t} and $T \ge (\log H)^{14}$ show that the error is $O(H \log H (\log_{2} H)^{10})$, while
\begin{equation*}
\mathfrak{C}(H, T) = \kappa^{2} - 3 \kappa \log H + \frac{3}{2} (\log H)^{2} + O\left(\log H (\log_{2} H)^{4}\right).
\end{equation*}
This gives Theorem~\ref{thm-third-reduced-residue-asymptotic} for $H$ large, since $\frac{3}{2} + \frac{3}{4} = \frac{9}{4}$. It holds for the remaining $H \ge 3$ as well, with a larger implied constant: they are finite in number, $V_{3}(Q; H)$ and the three main terms are finite for each of them, and $H \log H (\log_{2} H)^{10} \ge 3 \log 3 \, (\log_{2} 3)^{10} > 0$.

The two sources of $(\log H)^{2}$ are thus the range where all three fractions $a_{j}/q_{j}$ vary over long intervals (part~(a)), which gives $\frac{3}{2}$ after the cancellation of $\kappa^{2}$ and $3 \kappa \log H$, and the range where $x$ is much larger than $z$ but $gx \le HT$ (part~(d)), which gives $\frac{3}{4}$. The proofs occupy the rest of this appendix: tools (Subsections~\ref{subsec-tools} and~\ref{subsec-squarefree-numbers-in-arithmetic-progressions}), the upper bounds (Subsection~\ref{subsec-the-upper-bounds}), the two main terms (Subsections~\ref{subsec-proof-of-prop-seven-ranges-a} and~\ref{subsec-proof-of-prop-seven-ranges-d}), and the middle ranges (Subsection~\ref{subsec-the-middle-ranges}).

\subsection{Tools}
\label{subsec-tools}

This subsection collects, with proofs, the lemmas of~\cite[Section~2]{DEL2026} other than the mean-square bounds of Le Boudec and their consequences~\cite[Lemmes~2.7--2.11]{DEL2026}, and other than~\cite[Lemme~2.15]{DEL2026}, the evaluation of $\mathfrak{C}(H, T)$, which is proved with part~(a) of Proposition~\ref{prop-seven-ranges}. With $\phi_{\alpha}$ as in Subsection~\ref{subsec-the-seven-ranges}, for real $\alpha$ and nonzero integers $m$ let
\begin{equation*}
\psi_{\alpha}(m) := \prod_{p \, \mid \, m} \left(1 + \frac{1}{p^{\alpha}}\right)
\end{equation*}
and
\begin{equation*}
\varpi(m) := \prod_{p \, \nmid \, m} \left(1 + \frac{2p - 1}{(p - 1)^{2} (p + 1)}\right),
\end{equation*}
so that $\psi_{\alpha}(m)$ does not increase as $\alpha$ increases. De la Bret\`eche writes $\kappa(m)$ for $\varpi(m)$~\cite[(2.5)]{DEL2026}; here $\kappa$ is $\kappa(Q)$. Since $(1 - 1/p)^{-1} \le 1 + p^{-1/2}$ for $p \ge 3$, we have
\begin{equation*}
\frac{1}{\phi_{1}(m)} \le 2 \psi_{1/2}(m).
\end{equation*}
We write $d \mid m^{\infty}$ when every prime factor of $d$ divides $m$. For real $u$ we put $u^{+} := \max\{u, 0\}$, and for $u > 0$ we put $\log^{+} u := (\log u)^{+}$. Implied constants are absolute unless a subscript shows what they depend on.

The only input from the theory of the zeta function is the prime number theorem for the M\"obius function with the error term of Vinogradov and Korobov~\cite[Chapter~V, \S 5, Satz~3]{WAL1963}: there is an absolute constant $c > 0$ such that
\begin{equation*}
M(x) \ll x \exp\left(-c (\log x)^{3/5} (\log_{2} x)^{-1/5}\right) \qquad (x \ge 3).
\end{equation*}
We use it in the following weak form: for every $A > 0$,
\begin{equation}
\label{eq-mobius-prime-number-theorem}
\begin{aligned}
M(x) &:= \sum_{n \, \le \, x} \mu(n) \ll_{A} \frac{x}{\mathcal{L}(x)^{A}}, \\
M^{*}(x) &:= \sum_{n \, \le \, x} \frac{\mu(n)}{n} \ll_{A} \frac{1}{\mathcal{L}(x)^{A}}
\end{aligned}
\qquad (x \ge 1).
\end{equation}
The second bound follows from the first. For $s > 1$, partial summation gives
\begin{equation*}
\sum_{n} \mu(n) n^{-s} = s \int_{1}^{\infty} M(t) t^{-s-1} \, dt;
\end{equation*}
the left side is $1/\zeta(s)$, which tends to $0$ as $s \to 1^{+}$, and since $|M(t)| t^{-2}$ is integrable, the right side tends to $\int_{1}^{\infty} M(t) t^{-2} \, dt$, which is therefore $0$. Hence
\begin{equation*}
M^{*}(x) = \frac{M(x)}{x} + \int_{1}^{x} \frac{M(t)}{t^{2}} \, dt = \frac{M(x)}{x} - \int_{x}^{\infty} \frac{M(t)}{t^{2}} \, dt,
\end{equation*}
and
\begin{equation*}
\int_{x}^{\infty} \mathcal{L}(t)^{-A-2} \, \frac{dt}{t} = \int_{\log x}^{\infty} e^{-(A+2)\sqrt{u}} \, du \ll_{A} \mathcal{L}(x)^{-A}.
\end{equation*}

\begin{lemma}
\label{lem-two-dim-partial-summation}
Let $X_{1}, X_{2} > 0$, and let $f$ be a complex function on $[0, X_{1}] \times [0, X_{2}]$ such that $\partial_{1} f$, $\partial_{2} f$, and $\partial_{1} \partial_{2} f$ exist and are continuous. Let either $a$ be a complex function on $\mathbb{N}^{2}$, and
\begin{equation*}
\begin{aligned}
N(t_{1}, t_{2}) &:= \sum_{\substack{1 \, \le \, n_{1} \, \le \, t_{1} \\ 1 \, \le \, n_{2} \, \le \, t_{2}}} a(n_{1}, n_{2}), \\
I &:= \sum_{\substack{1 \, \le \, n_{1} \, \le \, X_{1} \\ 1 \, \le \, n_{2} \, \le \, X_{2}}} a(n_{1}, n_{2}) f(n_{1}, n_{2}),
\end{aligned}
\end{equation*}
or $a$ be a continuous complex function on $[0, X_{1}] \times [0, X_{2}]$, and
\begin{equation*}
\begin{aligned}
N(t_{1}, t_{2}) &:= \int_{0}^{t_{1}} \int_{0}^{t_{2}} a(u_{1}, u_{2}) \, du_{2} \, du_{1}, \\
I &:= \int_{0}^{X_{1}} \int_{0}^{X_{2}} a(u_{1}, u_{2}) f(u_{1}, u_{2}) \, du_{2} \, du_{1}.
\end{aligned}
\end{equation*}
Then
\begin{equation*}
\begin{split}
I &= f(X_{1}, X_{2}) N(X_{1}, X_{2}) + \int_{0}^{X_{1}} \int_{0}^{X_{2}} N(t_{1}, t_{2}) \, \partial_{1} \partial_{2} f(t_{1}, t_{2}) \, dt_{2} \, dt_{1} \\
&\quad - \int_{0}^{X_{1}} N(t_{1}, X_{2}) \, \partial_{1} f(t_{1}, X_{2}) \, dt_{1} - \int_{0}^{X_{2}} N(X_{1}, t_{2}) \, \partial_{2} f(X_{1}, t_{2}) \, dt_{2}.
\end{split}
\end{equation*}
In the discrete case the same holds with $n_{j} < t_{j}$ and $n_{j} < X_{j}$ in place of $n_{j} \le t_{j}$ and $n_{j} \le X_{j}$.
\end{lemma}

\begin{proof}
For $(u_{1}, u_{2})$ in the rectangle,
\begin{equation*}
\begin{split}
f(u_{1}, u_{2}) &= f(X_{1}, X_{2}) + \int_{u_{1}}^{X_{1}} \int_{u_{2}}^{X_{2}} \partial_{1} \partial_{2} f(t_{1}, t_{2}) \, dt_{2} \, dt_{1} \\
&\quad - \int_{u_{1}}^{X_{1}} \partial_{1} f(t_{1}, X_{2}) \, dt_{1} - \int_{u_{2}}^{X_{2}} \partial_{2} f(X_{1}, t_{2}) \, dt_{2},
\end{split}
\end{equation*}
because the double integral is $f(X_{1}, X_{2}) - f(u_{1}, X_{2}) - f(X_{1}, u_{2}) + f(u_{1}, u_{2})$, and the other two are $f(X_{1}, X_{2}) - f(u_{1}, X_{2})$ and $f(X_{1}, X_{2}) - f(X_{1}, u_{2})$. Multiply by $a(u_{1}, u_{2})$, and sum over the integer points $u = n$ of the rectangle with $n_{1}, n_{2} \ge 1$, or integrate over the rectangle. The sums are finite, and in the continuous case the integrands are continuous on compact sets, so the order of summation or integration may be changed. The sum or integral of $a(u_{1}, u_{2})$ over $u_{1} \le t_{1}$, $u_{2} \le X_{2}$ is $N(t_{1}, X_{2})$, and similarly for the other two terms, which gives the formula. With strict inequalities the sum of $a(n_{1}, n_{2})$ over $n_{1} \le t_{1}$, $n_{2} < X_{2}$ differs from $N(t_{1}, X_{2})$ only when $t_{1}$ is an integer, which does not affect the integrals.
\end{proof}

This is~\cite[Lemme~2.1 and Remarque~2.2]{DEL2026}; the continuous case, with $N$ the integral of a continuous function, is~\cite[(2.2)]{DEL2026}.

Recall that $E(t) = \sum_{h \le H} e(ht)$ and $F(t) = \min\{H, 1/\|t\|\}$, as in Subsection~\ref{subsec-sums-of-the-majorant}. Since
\begin{equation*}
\frac{1}{1/H + \|t\|} \le F(t) \le \frac{2}{1/H + \|t\|},
\end{equation*}
the next lemma contains~\cite[Lemme~2.3 and (3.2)]{DEL2026}, which are stated for $(1/H + \|t\|)^{-1}$.

\begin{lemma}
\label{lem-majorant-integrals}
Let $H \ge 2$.

(a) For real $t$ and $j \in \{0, 1, 2\}$,
\begin{equation*}
|E^{(j)}(t)| \le 2 (2 \pi H)^{j} F(t).
\end{equation*}

(b) For real $s$,
\begin{equation*}
\begin{aligned}
\int_{-1/2}^{1/2} F(t) \, dt &\le 2 (1 + \log H), \\
\int_{-1/2}^{1/2} F(t) F(t + s) \, dt &\le 8 (1 + \log H) F(s).
\end{aligned}
\end{equation*}

(c) With all integrals over $[-1/2, 1/2]^{2}$,
\begin{equation*}
\begin{aligned}
\iint F(t_{1}) F(t_{2}) F(t_{1} + t_{2}) &\le 60 H, \\
\iint |t_{1}| F(t_{1}) F(t_{2}) F(t_{1} + t_{2}) &\le 4 (1 + \log H)^{2}, \\
\iint |t_{1} t_{2}| F(t_{1}) F(t_{2}) F(t_{1} + t_{2}) &\le 2 (1 + \log H).
\end{aligned}
\end{equation*}
\end{lemma}

\begin{proof}
(a) For integers $0 \le u \le H$ let $E_{u}(t) = \sum_{h \le u} e(ht)$, so that $E_{H}(t) = E(t)$. Then $|E_{u}(t)| \le u$, and
\begin{equation*}
|E_{u}(t)| = \left|\frac{\sin(\pi u t)}{\sin(\pi t)}\right| \le \frac{1}{2 \|t\|}
\end{equation*}
when $t \notin \mathbb{Z}$, as $|\sin \pi t| \ge 2 \|t\|$; so $|E_{u}(t)| \le F(t)$. By partial summation,
\begin{equation*}
\sum_{h \, = \, 1}^{H} h^{j} e(ht) = H^{j} E_{H}(t) - \sum_{u \, = \, 1}^{H - 1} E_{u}(t) \left((u + 1)^{j} - u^{j}\right),
\end{equation*}
which has absolute value at most $(2 H^{j} - 1) F(t)$, and
\begin{equation*}
E^{(j)}(t) = (2 \pi i)^{j} \sum_{h \, \le \, H} h^{j} e(ht).
\end{equation*}

(b) The first integral is $2 + 2 \log(H/2)$. For the second, Lemma~\ref{lem-sums-of-the-majorant}(a) with $u = t + s$ and $v = t$ gives
\begin{equation*}
F(t + s) F(t) \le 2 F(s) \left(F(t + s) + F(t)\right);
\end{equation*}
integrate over a period and use the first bound.

(c) Put $t_{3} = -t_{1} - t_{2}$, so that $F(t_{3}) = F(t_{1} + t_{2})$. Among $\|t_{1}\|, \|t_{2}\|, \|t_{3}\|$ let $\|t_{i}\|$ be a middle one and $\|t_{j}\|$ a smallest, with $i \ne j$. As $F$ is a nonincreasing function of the norm,
\begin{equation*}
F(t_{1}) F(t_{2}) F(t_{3}) \le F(t_{i})^{2} F(t_{j}).
\end{equation*}
Hence $F(t_{1}) F(t_{2}) F(t_{3})$ is at most the sum, over the six ordered pairs $(i, j)$ of distinct indices, of $F(t_{i})^{2} F(t_{j})$ times the indicator of $\|t_{j}\| \le \|t_{i}\|$. Each map $(t_{1}, t_{2}) \mapsto (t_{i}, t_{j})$ is given by an integral matrix of determinant $\pm 1$, so it preserves Lebesgue measure on $(\mathbb{R}/\mathbb{Z})^{2}$, and $F$ has period $1$. So the first integral is at most $6 J$, where
\begin{equation*}
J := \int_{-1/2}^{1/2} F(t_{1})^{2} \int_{|t_{2}| \, \le \, |t_{1}|} F(t_{2}) \, dt_{2} \, dt_{1}.
\end{equation*}
The inner integral is $2 H |t_{1}|$ if $|t_{1}| \le 1/H$, and $2 (1 + \log(H |t_{1}|))$ otherwise. So
\begin{equation*}
J \le 2 \int_{0}^{1/H} 2 H^{3} t \, dt + 4 \int_{1/H}^{1/2} \frac{1 + \log(Ht)}{t^{2}} \, dt \le 2H + 4H \int_{1}^{\infty} \frac{1 + \log v}{v^{2}} \, dv = 10 H.
\end{equation*}
For the other two integrals, $|t| F(t) \le 1$ for $|t| \le 1/2$, so they are at most $\left(\int F\right)^{2}$ and $\int F$, by periodicity.
\end{proof}

The next lemma is~\cite[Lemme~2.4]{DEL2026}, there with $\theta = 1/2$, in a form that also serves functions supported on squarefree numbers. For such functions, as in~(d) below, $\xi(p^{2})$ is in general of size $1$, so the series $\sum_{n} |\xi(n)| n^{-1/2}$ diverges, and one takes $\theta = 2/3$.

\begin{lemma}
\label{lem-convolution-mean-values}
Let $0 \le \theta < 1$, and let $\xi$ be an arithmetic function with
\begin{equation*}
\begin{aligned}
M_{\xi} &:= \sum_{n \, \ge \, 1} \frac{|\xi(n)|}{n^{\theta}} < \infty, \\
s_{0} &:= \sum_{n \, \ge \, 1} \frac{\xi(n)}{n}, \\
s_{1} &:= \sum_{n \, \ge \, 1} \frac{\xi(n) \log n}{n}.
\end{aligned}
\end{equation*}

(a) For $X \ge 1$,
\begin{equation*}
\begin{aligned}
\sum_{n \, \le \, X} \frac{(1 * \xi)(n)}{n} &= s_{0} (\log X + \gamma) - s_{1} + O\left(\frac{M_{\xi} X^{\theta - 1}}{1 - \theta}\right), \\
|\gamma s_{0} - s_{1}| &\le \frac{M_{\xi}}{1 - \theta}.
\end{aligned}
\end{equation*}

(b) For $1 \le X \le X'$,
\begin{equation*}
\sum_{X \, < \, n \, \le \, X'} \frac{(1 * \xi)(n)}{n} = s_{0} \log \frac{X'}{X} + O\left(\frac{M_{\xi} X^{\theta - 1}}{1 - \theta}\right).
\end{equation*}

(c) For $X \ge 1$, $\sum_{n \le X} (1 * \xi)(n) = s_{0} X + O(M_{\xi} X^{\theta})$.

(d) Let $K \ge 1$, let $a$ be a multiplicative function with $|a(p) - 1| \le K p^{-1/2}$ for every prime $p$, and for $m \ge 1$ let $a_{m}(n) = \mu(n)^{2} a(n)$ if $(n, m) = 1$ and $a_{m}(n) = 0$ otherwise. Put
\begin{equation*}
c_{a}(m) := \prod_{p \, \mid \, m} \left(1 - \frac{1}{p}\right) \prod_{p \, \nmid \, m} \left(1 + \frac{a(p) - 1}{p} - \frac{a(p)}{p^{2}}\right).
\end{equation*}
This $c_{a}(m)$ is not a Ramanujan sum $c_{q}(n)$ (Section~\ref{sec-the-series-of-hardy-and-littlewood}). Then $|c_{a}(m)| \ll_{K} \psi_{2/3}(m)$, and there is a number $s_{a}(m)$ with $|s_{a}(m)| \ll_{K} \psi_{2/3}(m)$ such that, for $X \ge 1$ and $U, V \ge 1$,
\begin{equation*}
\sum_{n \, \le \, X} \frac{a_{m}(n)}{n} = c_{a}(m) (\log X + \gamma) - s_{a}(m) + O_{K}\left(\frac{\psi_{2/3}(m)}{X^{1/3}}\right)
\end{equation*}
and
\begin{equation*}
\sum_{U \, < \, n \, \le \, UV} \frac{a_{m}(n)}{n} = c_{a}(m) \log V + O_{K}\left(\frac{\psi_{2/3}(m)}{U^{1/3}}\right).
\end{equation*}
In particular
\begin{equation*}
\sum_{n \, \le \, X} \frac{a_{m}(n)}{n} = c_{a}(m) \log X + O_{K}(\psi_{2/3}(m)),
\end{equation*}
and $\sum_{U < n \le UV} |a_{m}(n)|/n \ll_{K} \psi_{2/3}(m) (1 + \log V)$ for all $U > 0$ and $V \ge 1$.
\end{lemma}

\begin{proof}
(a) Let $h(u) = \sum_{j \le u} 1/j$. For $u \ge 1$, Euler's summation formula and $\gamma = 1 - \int_{1}^{\infty} \{t\} t^{-2} \, dt$ give
\begin{equation*}
\begin{aligned}
h(u) &= \log u + 1 - \frac{\{u\}}{u} - \int_{1}^{u} \frac{\{t\}}{t^{2}} \, dt = \log u + \gamma + r(u), \\
r(u) &:= \int_{u}^{\infty} \frac{\{t\}}{t^{2}} \, dt - \frac{\{u\}}{u},
\end{aligned}
\end{equation*}
and $|r(u)| \le 1/u$. Now
\begin{equation*}
\sum_{n \, \le \, X} \frac{(1 * \xi)(n)}{n} = \sum_{d \, \le \, X} \frac{\xi(d)}{d} \, h\left(\frac{X}{d}\right) = \sum_{d \, \le \, X} \frac{\xi(d)}{d} \left(\log \frac{X}{d} + \gamma\right) + O\left(\sum_{d \, \le \, X} \frac{|\xi(d)|}{X}\right).
\end{equation*}
For $d \le X$ we have $1/X \le d^{-\theta} X^{\theta - 1}$, so the $O$-term is at most $M_{\xi} X^{\theta - 1}$. The terms $d > X$ of the complete series
\begin{equation*}
\sum_{d} \frac{\xi(d)}{d} \left(\log \frac{X}{d} + \gamma\right) = s_{0} (\log X + \gamma) - s_{1}
\end{equation*}
have absolute values at most $|\xi(d)| (1 + \log(d/X))/d$, and
\begin{equation*}
\sum_{d \, > \, X} \frac{|\xi(d)|}{d} \left(1 + \log \frac{d}{X}\right) = X^{\theta - 1} \sum_{d \, > \, X} \frac{|\xi(d)|}{d^{\theta}} \left(1 + \log \frac{d}{X}\right) \left(\frac{d}{X}\right)^{\theta - 1} \le \frac{M_{\xi} X^{\theta - 1}}{1 - \theta},
\end{equation*}
since $(1 + \log v) v^{-b} \le e^{b - 1}/b \le 1/b$ for $v \ge 1$ and $0 < b \le 1$. Finally $|s_{0}| \le M_{\xi}$, and
\begin{equation*}
|s_{1}| \le M_{\xi} \sup_{d \, \ge \, 1} d^{\theta - 1} \log d \le \frac{M_{\xi}}{e (1 - \theta)};
\end{equation*}
as $\gamma + 1/e < 1$, $|\gamma s_{0} - s_{1}| \le M_{\xi}/(1 - \theta)$.

(b) Subtract the case $X$ of (a) from the case $X'$.

(c) The sum is
\begin{equation*}
\sum_{d \, \le \, X} \xi(d) \left\lfloor \frac{X}{d} \right\rfloor = X \sum_{d \, \le \, X} \frac{\xi(d)}{d} + O\Bigl(\sum_{d \, \le \, X} |\xi(d)|\Bigr);
\end{equation*}
here
\begin{equation*}
\begin{aligned}
\sum_{d \, \le \, X} |\xi(d)| &\le X^{\theta} M_{\xi}, \\
X \sum_{d \, > \, X} \frac{|\xi(d)|}{d} &\le X^{\theta} M_{\xi}.
\end{aligned}
\end{equation*}

(d) We have $a_{m} = 1 * \xi$ with $\xi$ multiplicative, $\xi(p) = -1$ and $\xi(p^{k}) = 0$ for $k \ge 2$ if $p \mid m$, and, if $p \nmid m$, $\xi(p) = a(p) - 1$, $\xi(p^{2}) = -a(p)$, and $\xi(p^{k}) = 0$ for $k \ge 3$. Thus $s_{0} = c_{a}(m)$, and, with $\theta = 2/3$ and $|a(p)| \le 1 + K$,
\begin{equation*}
M_{\xi} \le \prod_{p \, \mid \, m} \left(1 + \frac{1}{p^{2/3}}\right) \prod_{p} \left(1 + \frac{K}{p^{7/6}} + \frac{1 + K}{p^{4/3}}\right) \ll_{K} \psi_{2/3}(m).
\end{equation*}
Now (a) and (b) give the two estimates, with $s_{a}(m) = s_{1}$, and $|c_{a}(m)| \le M_{\xi}$. The last assertion follows on applying these to $|a|$, for which $||a(p)| - 1| \le |a(p) - 1|$; when $U < 1$, the range $U < n \le UV$ lies in $1 \le n \le V$.
\end{proof}

The oscillation of $\mu(g)$ enters through the next lemma, which contains~\cite[(2.30) and (4.16)]{DEL2026} and the identity used in~\cite[p.~34]{DEL2026}.

\begin{lemma}
\label{lem-twisted-mobius-sums}
Let $K \ge 1$ and $A > 0$, and let $f$ be a multiplicative function with $|f(p) - 1| \le K/p$ for every prime $p$. Uniformly for integers $m \ge 1$ and real $G \ge 1$:

(a) We have
\begin{equation*}
\sum_{\substack{g \, \le \, G \\ (g, m) \, = \, 1}} \mu(g) f(g) \ll_{K, A} \psi_{1/2}(m) \frac{G}{\mathcal{L}(G)^{A}}.
\end{equation*}

(b) We have
\begin{equation*}
\sum_{\substack{g \, \le \, G \\ (g, m) \, = \, 1}} \frac{\mu(g) f(g)}{g} \ll_{K, A} \frac{\psi_{1/2}(m)}{\mathcal{L}(G)^{A}};
\end{equation*}
in particular the series $\sum_{(g, m) = 1} \mu(g) f(g)/g$ converges to $0$, and its terms with $g > G$ add up to $O_{K, A}(\psi_{1/2}(m) \mathcal{L}(G)^{-A})$.

(c) With
\begin{equation*}
b_{f}(m) := \prod_{p \, \mid \, m} \left(1 - \frac{1}{p}\right)^{-1} \prod_{p \, \nmid \, m} \left(1 - \frac{f(p)}{p}\right) \left(1 - \frac{1}{p}\right)^{-1},
\end{equation*}
\begin{equation*}
\sum_{g \, \le \, G, \ (g, m) \, = \, 1} \frac{\mu(g) f(g)}{g} \log \frac{G}{g} = b_{f}(m) + O_{K, A}\left(\frac{\psi_{1/2}(m)}{\mathcal{L}(G)^{A}}\right);
\end{equation*}
in particular
\begin{equation*}
\sum_{(g, m) \, = \, 1} \frac{\mu(g) f(g) \log g}{g} = -b_{f}(m),
\end{equation*}
the series converging.
\end{lemma}

For example,
\begin{equation*}
\begin{aligned}
\frac{\mu(g) \phi_{2}(g)}{\phi(g) \phi_{1}(g)} &= \frac{\mu(g) f(g)}{g} && \text{with} \quad f(p) = 1 - \frac{1}{(p - 1)^{2}}, \\
\frac{\mu(g) \phi_{2}(g) g^{3}}{\phi(g)^{3}} &= \mu(g) f(g) && \text{with} \quad f(p) = \left(1 - \frac{2}{p}\right) \left(1 - \frac{1}{p}\right)^{-3};
\end{aligned}
\end{equation*}
both satisfy $|f(p) - 1| \le 2/p$. For $f = \phi_{2}/(\phi_{1} \phi_{-2})$ we have $|f(p) - 1| \le 3/p$, and
\begin{equation}
\label{eq-twisted-mobius-constant-at-one}
b_{f}(1) = \prod_{p} \left(1 - \frac{1}{p}\right)^{-2} \left(1 + \frac{2}{p}\right)^{-1},
\end{equation}
so that
\begin{equation*}
\sum_{g \, \ge \, 1} \frac{\mu(g) \phi_{2}(g) \log g}{g \phi_{1}(g) \phi_{-2}(g)} = -\prod_{p} \left(1 - \frac{1}{p}\right)^{-2} \left(1 + \frac{2}{p}\right)^{-1}.
\end{equation*}

\begin{proof}
Let $\beta$ be the multiplicative function with $\beta(p^{k}) = 1 - f(p)$ if $p \nmid m$ and $\beta(p^{k}) = 1$ if $p \mid m$, for $k \ge 1$. Comparing values at prime powers, $(\beta * \mu)(g)$ is $\mu(g) f(g)$ if $(g, m) = 1$ and $0$ otherwise. For $\sigma > 0$ let $B_{\sigma} = \sum_{d} |\beta(d)| d^{-\sigma}$. Then
\begin{equation*}
B_{3/4} = \prod_{p \, \mid \, m} \left(1 - \frac{1}{p^{3/4}}\right)^{-1} \prod_{p \, \nmid \, m} \left(1 + \frac{|1 - f(p)|}{p^{3/4} - 1}\right) \ll_{K} \psi_{1/2}(m),
\end{equation*}
because the second product is at most $\prod_{p} (1 + 3K p^{-7/4})$, and $(1 - p^{-3/4})^{-1} \le 1 + p^{-1/2}$ for $p \ge 5$ (as $p^{-1/4} + p^{-3/4} \le 1$). Also $B_{1} \le B_{3/4}$.

(b) The sum is
\begin{equation*}
\sum_{d \, \le \, G} \frac{\beta(d)}{d} M^{*}\left(\frac{G}{d}\right).
\end{equation*}
For $d \le \sqrt{G}$ we have $\mathcal{L}(G/d)^{\sqrt{2}} \ge \mathcal{L}(G)$, so~\eqref{eq-mobius-prime-number-theorem} with $\sqrt{2} A$ in place of $A$ gives
\begin{equation*}
M^{*}(G/d) \ll_{A} \mathcal{L}(G)^{-A};
\end{equation*}
these terms contribute $O_{A}(B_{1} \mathcal{L}(G)^{-A})$. For $d > \sqrt{G}$, $M^{*}(G/d) \ll 1$, and
\begin{equation*}
\sum_{d \, > \, \sqrt{G}} \frac{|\beta(d)|}{d} \le G^{-1/8} B_{3/4} \ll_{A} B_{3/4} \mathcal{L}(G)^{-A}.
\end{equation*}
The partial sums tend to $0$, which is the second assertion.

(a) The sum is $\sum_{d \le G} \beta(d) M(G/d)$; argue as in~(b), with $M(G/d) \ll_{A} (G/d) \mathcal{L}(G)^{-A}$ for $d \le \sqrt{G}$, and $|M(G/d)| \le G/d$ for $d > \sqrt{G}$.

(c) Let
\begin{equation*}
\ell(u) = \sum_{n \, \le \, u} \frac{\mu(n)}{n} \log \frac{u}{n}.
\end{equation*}
We first show that
\begin{equation*}
\ell(u) = 1 + O_{A}\left(\mathcal{L}(u)^{-A}\right) \qquad (u \ge 1).
\end{equation*}
As $\ell(u) \ll (1 + \log u)^{2}$, we may suppose that $\log u \ge 4 (A + 1)^{2}$. With $h(u) = \log u + \gamma + r(u)$ as in the proof of Lemma~\ref{lem-convolution-mean-values},
\begin{equation*}
\sum_{n \, \le \, u} \frac{\mu(n)}{n} \, h\left(\frac{u}{n}\right) = \sum_{k \, \le \, u} \frac{1}{k} \sum_{n \, \mid \, k} \mu(n) = 1,
\end{equation*}
so that
\begin{equation*}
\ell(u) = 1 - \gamma M^{*}(u) - \sum_{n \, \le \, u} \frac{\mu(n)}{n} \, r\left(\frac{u}{n}\right).
\end{equation*}
Let $V = \mathcal{L}(u)^{A + 1}$, so that $\log(u/V) \ge \frac{1}{2} \log u$. The terms $n \le u/V$ of the last sum add up to at most $\sum_{n \le u/V} (1/n)(n/u) \le 1/V$. For the others, partial summation gives
\begin{equation*}
\Bigl|\sum_{u/V \, < \, n \, \le \, u} \frac{\mu(n)}{n} \, r\left(\frac{u}{n}\right)\Bigr| \le 2 \sup_{t \, \ge \, u/V} |M^{*}(t)| \left(1 + \operatorname{Var}_{[1, V]} r\right),
\end{equation*}
and the total variation of $r = h - \log - \gamma$ on $[1, V]$ is at most $2 \log V$, since $h$ and $\log$ are nondecreasing and each grows by at most $\log V$ there. As $\mathcal{L}(u/V) \ge \mathcal{L}(u)^{1/\sqrt{2}}$, \eqref{eq-mobius-prime-number-theorem} with $\sqrt{2}(A + 1)$ in place of $A$ shows that the supremum is $O_{A}(\mathcal{L}(u)^{-A - 1})$; and
\begin{equation*}
1 + 2 \log V \ll_{A} \sqrt{\log u} \le \mathcal{L}(u).
\end{equation*}
This proves the claim.

Now the sum in (c) is
\begin{equation*}
\sum_{d \, \le \, G} \frac{\beta(d)}{d} \, \ell\left(\frac{G}{d}\right) = \sum_{d \, \le \, G} \frac{\beta(d)}{d} + \sum_{d \, \le \, G} \frac{\beta(d)}{d} \left(\ell\left(\frac{G}{d}\right) - 1\right).
\end{equation*}
As in (b), splitting at $d = \sqrt{G}$ and using $\ell(u) - 1 \ll 1$, we find that the second sum is $O_{K, A}(\psi_{1/2}(m) \mathcal{L}(G)^{-A})$; also $\sum_{d > G} |\beta(d)|/d \le G^{-1/4} B_{3/4}$. Finally $\sum_{d} \beta(d)/d = b_{f}(m)$, since for $p \nmid m$
\begin{equation*}
\sum_{k \, \ge \, 0} \frac{\beta(p^{k})}{p^{k}} = 1 + \frac{1 - f(p)}{p - 1} = \left(1 - \frac{f(p)}{p}\right) \left(1 - \frac{1}{p}\right)^{-1},
\end{equation*}
and the factor is $(1 - 1/p)^{-1}$ for $p \mid m$. For the last assertion, write $\log g = \log G - \log(G/g)$ and use (b).
\end{proof}

\begin{lemma}
\label{lem-squarefree-coprime-count}
For integers $m \ge 1$ and real $X \ge 1$ let
\begin{equation*}
\begin{aligned}
S_{\mu^{2}}(X; m) &:= \sum_{\substack{n \, \le \, X \\ (n, m) \, = \, 1}} \mu(n)^{2}, \\
S(X; m) &:= \sum_{\substack{n \, \le \, X \\ (n, m) \, = \, 1}} \mu(n)^{2} \frac{n^{2}}{\phi(n)^{2}}.
\end{aligned}
\end{equation*}
For every $B > 0$, uniformly in $m$ and $X$,
\begin{equation*}
S_{\mu^{2}}(X; m) = \frac{6X}{\pi^{2} \phi_{-1}(m)} + O_{B}\left(\frac{\psi_{1/3}(m)^{2} X^{1/2}}{\mathcal{L}(X)^{B}}\right)
\end{equation*}
and
\begin{equation*}
S(X; m) = \frac{6 X \varpi(m)}{\pi^{2} \phi_{-1}(m)} + O_{B}\left(\frac{\psi_{1/3}(m)^{2} X^{1/2}}{\mathcal{L}(X)^{B}}\right).
\end{equation*}
\end{lemma}

With $B = 1$ this is~\cite[Lemme~2.5]{DEL2026}.

\begin{proof}
\proofstep{The case $m = 1$} Let $1 \le D \le \sqrt{X}$. As $\mu(n)^{2} = \sum_{d^{2} \mid n} \mu(d)$, $S_{\mu^{2}}(X; 1)$ counts the pairs $(d, k)$ with $d^{2} k \le X$, with weight $\mu(d)$. Every such pair has $d \le D$ or $k \le X/D^{2}$, and for $k \le X/D^{2}$ we have $\sqrt{X/k} \ge D$. Hence
\begin{equation*}
S_{\mu^{2}}(X; 1) = \sum_{d \, \le \, D} \mu(d) \left\lfloor \frac{X}{d^{2}} \right\rfloor + \sum_{k \, \le \, X/D^{2}} M\left(\sqrt{X/k}\right) - \left\lfloor \frac{X}{D^{2}} \right\rfloor M(D).
\end{equation*}
By~\eqref{eq-mobius-prime-number-theorem} and partial summation,
\begin{equation*}
\sum_{d \, > \, D} \frac{\mu(d)}{d^{2}} \ll_{A} D^{-1} \mathcal{L}(D)^{-A},
\end{equation*}
so the first sum is
\begin{equation*}
\frac{6X}{\pi^{2}} + O_{A}\left(X D^{-1} \mathcal{L}(D)^{-A} + D\right).
\end{equation*}
In the second,
\begin{equation*}
\begin{aligned}
\left|M\left(\sqrt{X/k}\right)\right| &\ll_{A} \sqrt{X/k} \, \mathcal{L}(D)^{-A}, \\
\sum_{k \, \le \, X/D^{2}} k^{-1/2} &\le \frac{2 \sqrt{X}}{D};
\end{aligned}
\end{equation*}
the third term is $O_{A}(X D^{-1} \mathcal{L}(D)^{-A})$ as well. If $\log X \ge 16 B^{2}$, take $D = \sqrt{X} \mathcal{L}(X)^{-B}$; then $\log D \ge \frac{1}{4} \log X$, so $\mathcal{L}(D) \ge \mathcal{L}(X)^{1/2}$, and with $A = 4B$ the error is $O_{B}(X^{1/2} \mathcal{L}(X)^{-B})$. If $\log X < 16 B^{2}$ the estimate is trivial. So
\begin{equation*}
S_{\mu^{2}}(X; 1) = \frac{6X}{\pi^{2}} + O_{B}\left(\frac{X^{1/2}}{\mathcal{L}(X)^{B}}\right) \qquad (X \ge 1).
\end{equation*}

\proofstep{Coprimality} Let $\lambda$ be Liouville's function. Comparing values at prime powers,
\begin{equation}
\label{eq-coprime-squarefree-convolution}
\mu(n)^{2} \mathbf{1}_{(n, m) = 1} = \sum_{\substack{d \, \mid \, n \\ d \, \mid \, m^{\infty}}} \lambda(d) \mu(n/d)^{2},
\end{equation}
so
\begin{equation*}
S_{\mu^{2}}(X; m) = \sum_{\substack{d \, \le \, X \\ d \, \mid \, m^{\infty}}} \lambda(d) S_{\mu^{2}}(X/d; 1).
\end{equation*}
Note that, for $\sigma > 0$,
\begin{equation*}
\sum_{d \, \mid \, m^{\infty}} d^{-\sigma} = \prod_{p \, \mid \, m} (1 - p^{-\sigma})^{-1},
\end{equation*}
and that $(1 - t)^{-1} = (1 + t)(1 + t^{2})(1 - t^{4})^{-1}$ gives
\begin{equation*}
\sum_{d \, \mid \, m^{\infty}} \frac{1}{d^{1/2}} \le \sum_{d \, \mid \, m^{\infty}} \frac{1}{d^{1/3}} \le \zeta(4/3) \psi_{1/3}(m) \psi_{2/3}(m) \le \zeta(4/3) \psi_{1/3}(m)^{2}.
\end{equation*}
For $d \le X^{4/5}$ apply the case $m = 1$ with $3B$ in place of $B$: as $\mathcal{L}(X/d) \ge \mathcal{L}(X)^{1/\sqrt{5}}$ and $3/\sqrt{5} > 1$, the error is $O_{B}(\sqrt{X/d} \, \mathcal{L}(X)^{-B})$, and by the last bound these add up to $O_{B}(\psi_{1/3}(m)^{2} \sqrt{X} \, \mathcal{L}(X)^{-B})$. For $X^{4/5} < d \le X$, both $S_{\mu^{2}}(X/d; 1)$ and $6X/(\pi^{2} d)$ lie in $[0, X/d]$, and
\begin{equation*}
\sum_{\substack{d \, > \, X^{4/5} \\ d \, \mid \, m^{\infty}}} \frac{X}{d} \le X^{1 - 8/15} \sum_{d \, \mid \, m^{\infty}} \frac{1}{d^{1/3}}.
\end{equation*}
Finally
\begin{equation*}
\frac{6X}{\pi^{2}} \sum_{\substack{d \, \le \, X \\ d \, \mid \, m^{\infty}}} \frac{\lambda(d)}{d} = \frac{6X}{\pi^{2} \phi_{-1}(m)} + O\left(X^{1/3} \sum_{d \, \mid \, m^{\infty}} \frac{1}{d^{1/3}}\right),
\end{equation*}
since
\begin{equation}
\label{eq-liouville-euler-product}
\sum_{d \, \mid \, m^{\infty}} \frac{\lambda(d)}{d} = \prod_{p \, \mid \, m} \left(1 + \frac{1}{p}\right)^{-1} = \phi_{-1}(m)^{-1}
\end{equation}
and $1/d \le X^{-2/3} d^{-1/3}$ for $d > X$ (Rankin's trick). As $X^{7/15}$ and $X^{1/3}$ are $O_{B}(X^{1/2} \mathcal{L}(X)^{-B})$, this proves the first estimate.

\proofstep{The weight $n^{2}/\phi(n)^{2}$} Let $f_{m}$ be the multiplicative function with, for $k \ge 1$,
\begin{equation*}
f_{m}(p^{k}) = \begin{cases} (-1)^{k - 1} \dfrac{2p - 1}{(p - 1)^{2}} & \text{if $p \nmid m$,} \\[2ex] 0 & \text{if $p \mid m$.} \end{cases}
\end{equation*}
Since $1 + (2p - 1)/(p - 1)^{2} = p^{2}/(p - 1)^{2}$, comparing values at prime powers gives
\begin{equation}
\label{eq-coprime-weight-convolution}
\mu(n)^{2} \frac{n^{2}}{\phi(n)^{2}} \mathbf{1}_{(n, m) = 1} = \sum_{d \, \mid \, n} f_{m}(d) \mu(n/d)^{2} \mathbf{1}_{(n/d, m) = 1}
\end{equation}
and
\begin{equation}
\label{eq-coprime-weight-constant}
\sum_{d \, \ge \, 1} \frac{f_{m}(d)}{d} = \prod_{p \, \nmid \, m} \left(1 + \frac{2p - 1}{(p - 1)^{2} (p + 1)}\right) = \varpi(m).
\end{equation}
So
\begin{equation*}
S(X; m) = \sum_{d \, \le \, X} f_{m}(d) S_{\mu^{2}}(X/d; m).
\end{equation*}
As $|f_{m}(p^{k})| \le 6/p$, the sums $\sum_{d} |f_{m}(d)| d^{-\sigma}$ for $\sigma = 1/3$ and $\sigma = 1/2$ are bounded independently of $m$. Now argue as before: for $d \le X^{4/5}$ use the first estimate with $3B$ in place of $B$; for $X^{4/5} < d \le X$ use
\begin{equation*}
\left|S_{\mu^{2}}(X/d; m) - \frac{6X}{\pi^{2} d \phi_{-1}(m)}\right| \le \frac{X}{d};
\end{equation*}
and complete the series $\sum_{d} f_{m}(d)/d$ with an error $O(X^{-2/3})$.
\end{proof}

For integers $g, q \ge 1$ and nonzero integers $a_{1}, a_{2}$ let, as in~\cite[(2.21), (2.22)]{DEL2026},
\begin{equation}
\label{eq-def-w-weights}
w(q, a_{1}, a_{2}) := \prod_{p \, \mid \, q (a_{1}, a_{2})} \frac{(1 - 1/p)^{2}}{1 + 1/p^{2}} \prod_{\substack{p \, \mid \, a_{1} a_{2} \\ p \, \nmid \, (a_{1}, a_{2})}} \frac{1 - 1/p + 1/p^{2}}{1 + 1/p^{2}}
\end{equation}
and
\begin{equation}
\label{eq-def-w-star}
w^{*}(g, q, a_{1}, a_{2}) := w(gq, a_{1}, a_{2}) \frac{\phi_{2}(g)}{\phi_{1}(g)}.
\end{equation}
These depend on $a_{1}$ and $a_{2}$ only through the primes that divide them. Write $\alpha_{p}$ and $\beta_{p}$ for the two factors (they are not Gallagher's $\alpha_{p}$ of Section~\ref{sec-gallagher-proof}), so that $\beta_{p} = 1 - b_{p}$ and $\alpha_{p} = 1 - 2 b_{p}$ with $b_{p} := p/(p^{2} + 1)$. When $(a_{1} a_{2}, gq) = 1$,
\begin{equation*}
w^{*}(g, q, a_{1}, a_{2}) = \frac{\phi_{2}(g)}{\phi_{1}(g)} \prod_{p \, \mid \, gq} \frac{(1 - 1/p)^{2}}{1 + 1/p^{2}} \cdot w(1, a_{1}, a_{2}),
\end{equation*}
and the factor in front of $w(1, a_{1}, a_{2})$ has absolute value at most $1$. The next two lemmas correspond to~\cite[Lemmes~2.12 and~2.13]{DEL2026}.

\begin{lemma}
\label{lem-w-star-sum-one}
Let $g, q, a_{1} \ge 1$ be integers with $(a_{1}, gq) = 1$. For $A_{2} \ge 1$,
\begin{equation*}
\sum_{\substack{a_{2} \, \le \, A_{2} \\ (a_{2}, gq) \, = \, 1}} w^{*}(g, q, a_{1}, a_{2}) = \frac{\zeta(4)}{\zeta(2)} \cdot \frac{\phi_{1}(gq)^{3} \phi_{1}(a_{1}) \phi_{2}(g)}{\phi_{1}(g)} \, A_{2} + O\left(\psi_{1/2}(gq) A_{2}^{1/2}\right).
\end{equation*}
\end{lemma}

\begin{proof}
For fixed $a_{1}$,
\begin{equation*}
w(1, a_{1}, a_{2}) = \prod_{p \, \mid \, a_{1}} \beta_{p} \cdot u(a_{2}),
\end{equation*}
where $u$ is multiplicative with $u(p^{k}) = \alpha_{p}/\beta_{p}$ if $p \mid a_{1}$ and $u(p^{k}) = \beta_{p}$ if $p \nmid a_{1}$ ($k \ge 1$). Let $\xi = \mu * (u \mathbf{1}_{(\cdot, gq) = 1})$. Then $\xi(p^{k}) = 0$ for $k \ge 2$, and $\xi(p)$ is $-1$ if $p \mid gq$, $\alpha_{p}/\beta_{p} - 1$ if $p \mid a_{1}$, and $\beta_{p} - 1$ otherwise; the last two have absolute value at most $2/p$. Lemma~\ref{lem-convolution-mean-values}(c) with $\theta = 1/2$ and $M_{\xi} \le \psi_{1/2}(gq) \prod_{p} (1 + 2 p^{-3/2})$ gives
\begin{equation*}
\sum_{\substack{a_{2} \, \le \, A_{2} \\ (a_{2}, gq) \, = \, 1}} u(a_{2}) = s_{0} A_{2} + O\left(\psi_{1/2}(gq) A_{2}^{1/2}\right),
\end{equation*}
where
\begin{equation*}
s_{0} = \prod_{p \, \mid \, gq} \left(1 - \frac{1}{p}\right) \prod_{p \, \mid \, a_{1}} \left(1 + \frac{\alpha_{p}/\beta_{p} - 1}{p}\right) \prod_{p \, \nmid \, a_{1} gq} \left(1 + \frac{\beta_{p} - 1}{p}\right).
\end{equation*}
One checks that
\begin{equation*}
\begin{aligned}
\left(1 - \frac{1}{p}\right) \beta_{p} + \frac{\alpha_{p}}{p} &= \frac{1 - 1/p}{1 + p^{-2}}, \\
1 - \frac{1}{p} + \frac{\beta_{p}}{p} &= \frac{1}{1 + p^{-2}},
\end{aligned}
\end{equation*}
so
\begin{equation*}
\prod_{p \, \mid \, a_{1}} \beta_{p} \cdot s_{0} = \phi_{1}(gq) \phi_{1}(a_{1}) \prod_{p \, \nmid \, gq} \left(1 + \frac{1}{p^{2}}\right)^{-1}.
\end{equation*}
Multiplying by $\prod_{p \mid a_{1}} \beta_{p} \le 1$ and by the factor in front of $w(1, a_{1}, a_{2})$, and using
\begin{equation*}
\prod_{p} \left(1 + \frac{1}{p^{2}}\right)^{-1} = \frac{\zeta(4)}{\zeta(2)},
\end{equation*}
gives the lemma.
\end{proof}

\begin{lemma}
\label{lem-w-star-sum-two}
Let $g, q \ge 1$ be integers. For $A_{1}, A_{2} \ge 1$,
\begin{equation*}
\begin{split}
\sum_{\substack{a_{1} \, \le \, A_{1}, \ a_{2} \, \le \, A_{2} \\ (a_{1} a_{2}, gq) \, = \, 1}} w^{*}(g, q, a_{1}, a_{2}) &= \frac{\zeta(4)}{\zeta(2)^{2}} \cdot \frac{\phi_{1}(gq)^{3} \phi_{2}(g)}{\phi_{-1}(gq) \phi_{1}(g)} \, A_{1} A_{2} \\
&\quad + O\left(2^{\omega(gq)} (A_{1} + A_{2}) \log(2 A_{1} A_{2})\right).
\end{split}
\end{equation*}
\end{lemma}

\begin{proof}
Let $b(d) = \mu(d)^{2} \prod_{p \mid d} b_{p}$, so that $b(d) \le 1/d$. Let
\begin{equation*}
w'(d_{1}, d_{2}) = \begin{cases} \mu(d_{1}) \mu(d_{2}) b(d_{1}) b(d_{2}) & \text{if $(d_{1}, d_{2}) = 1$ and $(d_{1} d_{2}, gq) = 1$,} \\[1ex] 0 & \text{otherwise.} \end{cases}
\end{equation*}
Then
\begin{equation*}
\mathbf{1}_{(a_{1} a_{2}, gq) = 1} \, w(1, a_{1}, a_{2}) = \sum_{d_{1} \, \mid \, a_{1}, \ d_{2} \, \mid \, a_{2}} w'(d_{1}, d_{2}) \mathbf{1}_{(a_{1} a_{2}/(d_{1} d_{2}), gq) = 1}.
\end{equation*}
Both sides are multiplicative functions of $(a_{1}, a_{2})$, so it suffices to compare them at $(p^{i}, p^{j})$. For $p \mid gq$ both sides are $1$ if $i = j = 0$ and $0$ otherwise. For $p \nmid gq$ the right side is
\begin{equation*}
1 - b_{p} [i \ge 1] - b_{p} [j \ge 1],
\end{equation*}
which is $1$, $\beta_{p}$, or $\alpha_{p}$ according as none, one, or both of $i, j$ are positive, as is the left side. Let
\begin{equation*}
\Phi(t) = \#\{n \le t : (n, gq) = 1\},
\end{equation*}
so that $0 \le \Phi(t) \le t$ and $\Phi(t) = \phi_{1}(gq) t + r(t)$ with $|r(t)| \le 2^{\omega(gq)}$. Then
\begin{equation*}
\sum_{a_{1} \, \le \, A_{1}, \ a_{2} \, \le \, A_{2}} \mathbf{1}_{(a_{1} a_{2}, gq) = 1} \, w(1, a_{1}, a_{2}) = \sum_{d_{1} \, \le \, A_{1}, \ d_{2} \, \le \, A_{2}} w'(d_{1}, d_{2}) \Phi\left(\frac{A_{1}}{d_{1}}\right) \Phi\left(\frac{A_{2}}{d_{2}}\right),
\end{equation*}
and
\begin{equation*}
\begin{split}
\left|\Phi\left(\frac{A_{1}}{d_{1}}\right) \Phi\left(\frac{A_{2}}{d_{2}}\right) - \phi_{1}(gq)^{2} \frac{A_{1} A_{2}}{d_{1} d_{2}}\right| &= \left|\Phi\left(\frac{A_{1}}{d_{1}}\right) r\left(\frac{A_{2}}{d_{2}}\right) + r\left(\frac{A_{1}}{d_{1}}\right) \phi_{1}(gq) \frac{A_{2}}{d_{2}}\right| \\
&\le 2^{\omega(gq)} \left(\frac{A_{1}}{d_{1}} + \frac{A_{2}}{d_{2}}\right).
\end{split}
\end{equation*}
As $\sum_{d} b(d)/d \le 2$ and $\sum_{d \le A} b(d) \le 1 + \log A$, these errors add up to
\begin{equation*}
O(2^{\omega(gq)} (A_{1} + A_{2}) \log(2 A_{1} A_{2})).
\end{equation*}
Completing the main term costs at most
\begin{equation*}
A_{1} A_{2} \sum_{d_{1} \, > \, A_{1} \text{ or } d_{2} \, > \, A_{2}} \frac{|w'(d_{1}, d_{2})|}{d_{1} d_{2}} \le 4 (A_{1} + A_{2}),
\end{equation*}
and
\begin{equation*}
\sum_{d_{1}, \, d_{2}} \frac{w'(d_{1}, d_{2})}{d_{1} d_{2}} = \prod_{p \, \nmid \, gq} \left(1 - \frac{2 b_{p}}{p}\right) = \prod_{p \, \nmid \, gq} \frac{1 - p^{-2}}{1 + p^{-2}} = \frac{\zeta(4)}{\zeta(2)^{2}} \prod_{p \, \mid \, gq} \frac{1 + p^{-2}}{1 - p^{-2}}.
\end{equation*}
Multiplying by the factor in front of $w(1, a_{1}, a_{2})$ gives the main term, since
\begin{equation*}
\phi_{1}(gq)^{4} \prod_{p \, \mid \, gq} \left(1 - \frac{1}{p^{2}}\right)^{-1} = \frac{\phi_{1}(gq)^{3}}{\phi_{-1}(gq)}.
\end{equation*}
\end{proof}

The last tool counts the pairs $(a_{1}, a_{2})$ that occur in $V(g, x, y, z)$; it is~\cite[Lemme~2.14]{DEL2026}, with the error term slightly sharpened, for both signs of the second variable.

\begin{lemma}
\label{lem-progression-count-a2}
Let $g, x, y, z$ be positive integers with $gxyz$ squarefree, put $q_{1} = gyz$, and let $\eta \in \{1, -1\}$. For real $A_{1}, A_{2} \ge 0$ let $N_{\eta}(A_{1}, A_{2})$ be the number of pairs of integers $(n_{1}, n_{2})$ with $1 \le n_{1} \le A_{1}$, $1 \le n_{2} \le A_{2}$, $(n_{1}, q_{1}) = (n_{2}, gx) = 1$, $n_{1} x + \eta n_{2} y \equiv 0 \bmod z$, and $(n_{1} x + \eta n_{2} y, g) = 1$. Then
\begin{equation*}
\left|N_{\eta}(A_{1}, A_{2}) - \frac{\phi_{1}(q_{1}) \phi_{2}(g) \phi_{1}(x)}{z} \, A_{1} A_{2}\right| \le 2^{\omega(q_{1})} \frac{A_{2}}{z} + 2^{\omega(x)} 3^{\omega(g)} A_{1}.
\end{equation*}
\end{lemma}

\begin{proof}
Fix $n_{1} \le A_{1}$ with $(n_{1}, q_{1}) = 1$. By M\"obius inversion, the number of admissible $n_{2}$ is
\begin{equation*}
\sum_{k_{1} \, \mid \, g} \ \sum_{k_{2} \, \mid \, gx} \mu(k_{1}) \mu(k_{2}) \, \#\left\{n_{2} \le A_{2} : k_{2} \mid n_{2}, \ k_{1} z \mid n_{1} x + \eta n_{2} y\right\},
\end{equation*}
since $z$ and $k_{1}$ are coprime. If a prime $p$ divides both $k_{1}$ and $k_{2}$, then $p \mid g$, and $p \mid n_{2}$ and $p \mid n_{1} x + \eta n_{2} y$ force $p \mid n_{1}$, which is impossible as $(n_{1}, q_{1}) = 1$; so only coprime $k_{1}, k_{2}$ contribute. For these, $k_{2} y$ is invertible modulo $k_{1} z$, so $n_{2} = k_{2} n$ with $n \le A_{2}/k_{2}$ in one residue class modulo $k_{1} z$, and the number of such $n$ differs from $A_{2}/(k_{1} k_{2} z)$ by at most $1$. There are $3^{\omega(g)} 2^{\omega(x)}$ coprime pairs $(k_{1}, k_{2})$, and
\begin{equation*}
\sum_{\substack{k_{1} \, \mid \, g, \ k_{2} \, \mid \, gx \\ (k_{1}, k_{2}) \, = \, 1}} \frac{\mu(k_{1}) \mu(k_{2})}{k_{1} k_{2}} = \prod_{p \, \mid \, g} \left(1 - \frac{2}{p}\right) \prod_{p \, \mid \, x} \left(1 - \frac{1}{p}\right) = \phi_{2}(g) \phi_{1}(x).
\end{equation*}
So the number of admissible $n_{2}$ is $\phi_{2}(g) \phi_{1}(x) A_{2}/z$ plus at most $3^{\omega(g)} 2^{\omega(x)}$ in absolute value. The number of $n_{1} \le A_{1}$ with $(n_{1}, q_{1}) = 1$ is at most $A_{1}$, and differs from $\phi_{1}(q_{1}) A_{1}$ by at most $2^{\omega(q_{1})}$; as $0 \le \phi_{2}(g) \phi_{1}(x) \le 1$, the lemma follows.
\end{proof}

\subsection{Squarefree numbers in arithmetic progressions}
\label{subsec-squarefree-numbers-in-arithmetic-progressions}

We use the notation $\phi_{\alpha}$, $\psi_{\alpha}$, $\varpi$, and $\mathcal{L}$ of Subsection~\ref{subsec-tools}. For $X > 0$, integers $q, m \ge 1$ and $a$, let
\begin{equation*}
\begin{aligned}
S(X; q, a, m) &:= \sum_{\substack{n \, \le \, X, \ (n, m) \, = \, 1 \\ n \, \equiv \, a \bmod q}} \frac{\mu(n)^{2} n^{2}}{\phi(n)^{2}}, \\
S_{\mu^{2}}(X; q, a, m) &:= \sum_{\substack{n \, \le \, X, \ (n, m) \, = \, 1 \\ n \, \equiv \, a \bmod q}} \mu(n)^{2},
\end{aligned}
\end{equation*}
and write $S(X; m)$ and $S_{\mu^{2}}(X; m)$ for the sums without the congruence. Let $q$ be squarefree, $(q, m) = 1$, and $(a, q) = 1$. A squarefree $n$ coprime to $m$ lies in a reduced class modulo $q$ exactly when it is coprime to $q$, and the squarefree integers coprime to $mq$ have density $\zeta(2)^{-1} \phi_{-1}(mq)^{-1}$; so we put
\begin{equation*}
\begin{aligned}
\mathcal{E}_{\mu^{2}}(X; q, a, m) &:= S_{\mu^{2}}(X; q, a, m) - \frac{X}{\zeta(2) \phi(q) \phi_{-1}(mq)}, \\
\mathcal{E}(X; q, a, m) &:= S(X; q, a, m) - \frac{X \varpi(mq)}{\zeta(2) \phi(q) \phi_{-1}(mq)},
\end{aligned}
\end{equation*}
and
\begin{equation*}
\begin{aligned}
\mathcal{M}_{\mu^{2}}(X; q, m) &:= \sum_{\substack{a \bmod q \\ (a, q) \, = \, 1}} \mathcal{E}_{\mu^{2}}(X; q, a, m)^{2}, \\
\mathcal{M}(X; q, m) &:= \sum_{\substack{a \bmod q \\ (a, q) \, = \, 1}} \mathcal{E}(X; q, a, m)^{2}.
\end{aligned}
\end{equation*}

The trivial bound is $\mathcal{M}_{\mu^{2}}(X; q, m) \ll X^{2}/q + X$. For squarefree $q$, Le Boudec's theorem~\cite[Theorem~1]{LEB2018} gives
\begin{equation*}
\mathcal{M}_{\mu^{2}}(X; q, 1) \ll_{\epsilon} X^{\epsilon} \left(X^{1/2} q^{1/2} + X q^{-1/2}\right) \qquad (q \le X).
\end{equation*}
We need this with powers of $\log(2X)$ in place of $X^{\epsilon}$, as in de la Bret\`eche~\cite[Lemme~2.7]{DEL2026}. The form we use gains a factor $\log(2X)$ on the trivial bound as soon as $2^{\omega(q)} q \le X (\log(2X))^{-6}$. The proof follows Le Boudec's~\cite[Section~3.1]{LEB2018}, with explicit forms of the counting lemmas of~\cite[Section~2]{LEB2014}, which we prove first.

Until stated otherwise, $q$ is squarefree. For integers $a_{1}, a_{2}$ let
\begin{equation*}
\Xi(q; a_{1}, a_{2}) := \sum_{0 \, < \, |s_{1}|, |s_{2}| \, \le \, q/2} \frac{(q, a_{2} s_{1} + a_{1} s_{2})}{|s_{1}| |s_{2}|},
\end{equation*}
the sum running over the integers $s_{1}, s_{2}$ with $0 < |s_{i}| \le q/2$; it is empty if $q = 1$.

Two elementary facts are used repeatedly. First, if $(b, q) = 1$, the congruence $r^{2} \equiv b \bmod q$ has at most $2^{\omega(q)}$ solutions $r$ modulo $q$, since it has at most two modulo each prime factor of $q$. Second, for every $d \mid q$,
\begin{equation}
\label{eq-gcd-reciprocal-sum}
\sum_{0 \, < \, |s_{1}|, |s_{2}| \, \le \, q/2} \frac{(s_{1}, s_{2}, d)}{|s_{1}| |s_{2}|} \le 4 \psi_{1}(d) (\log(2q))^{2}.
\end{equation}
Indeed, $(s_{1}, s_{2}, d) = \sum_{k \mid (s_{1}, s_{2}, d)} \phi(k)$. For $k \mid d$, summing $1/|s|$ over those multiples $s$ of $k$ for which $0 < |s| \le q/2$ gives at most $2 k^{-1} (1 + \log(q/2)) \le 2 k^{-1} \log(2q)$, and
\begin{equation*}
\sum_{k \, \mid \, d} \frac{\phi(k)}{k^{2}} \le \sum_{k \, \mid \, d} \frac{1}{k} = \psi_{1}(d).
\end{equation*}

The first lemma is~\cite[Lemma~1]{LEB2014}, with a bound for Ramanujan's sum $c_{q}(n)$, defined as in Section~\ref{sec-the-series-of-hardy-and-littlewood}.

\begin{lemma}
\label{lem-ramanujan-sum-congruence}
Let $a_{1}, a_{2}$ be integers coprime to $q$, and let $s_{1}, s_{2}$ be integers. Then
\begin{equation*}
\sum_{\substack{\alpha, \beta \bmod q, \ (\alpha \beta, q) \, = \, 1 \\ a_{1} \alpha \, \equiv \, a_{2} \beta \bmod q}} e\left(\frac{s_{1} \alpha + s_{2} \beta}{q}\right) = c_{q}(a_{2} s_{1} + a_{1} s_{2}).
\end{equation*}
Moreover $|c_{q}(n)| \le (q, n)$ for every integer $n$.
\end{lemma}

\begin{proof}
Let $\bar{a}_{2}$ be an inverse of $a_{2}$ modulo $q$. The congruence fixes $\beta \equiv a_{1} \bar{a}_{2} \alpha$, which is reduced whenever $\alpha$ is, so the sum is
\begin{equation*}
\sum_{\alpha} e\left(\frac{(s_{1} + a_{1} \bar{a}_{2} s_{2}) \alpha}{q}\right) = c_{q}(s_{1} + a_{1} \bar{a}_{2} s_{2}).
\end{equation*}
Now $c_{q}(n)$ depends only on $n \bmod q$, and $c_{q}(u n) = c_{q}(n)$ for $u$ coprime to $q$, since $\alpha \mapsto u \alpha$ permutes the reduced classes; with $u = a_{2}$ this gives the identity. If $q = q_{1} q_{2}$ with $(q_{1}, q_{2}) = 1$, then $\alpha = \alpha_{1} q_{2} + \alpha_{2} q_{1}$ runs over the reduced classes modulo $q$ as $\alpha_{i}$ runs over those modulo $q_{i}$, and $e(\alpha n/q) = e(\alpha_{1} n/q_{1}) e(\alpha_{2} n/q_{2})$; so $c_{q}(n) = c_{q_{1}}(n) c_{q_{2}}(n)$. As $q$ is squarefree, therefore,
\begin{equation*}
c_{q}(n) = \prod_{p \, \mid \, q} c_{p}(n),
\end{equation*}
where $|c_{p}(n)|$ is $p - 1$ if $p \mid n$ and $1$ otherwise; so
\begin{equation*}
|c_{q}(n)| \le \prod_{p \, \mid \, (q, n)} p = (q, n).
\end{equation*}
\end{proof}

The next lemma is a version of~\cite[Lemma~2]{LEB2014}, with explicit factors. It compares the number of solutions of a linear congruence in a box with its average over the coefficients.

\begin{lemma}
\label{lem-congruence-count}
Let $a_{1}$ and $a_{2}$ be integers coprime to $q$, and let $A_{1}, A_{2} \ge 0$. Let $N(A_{1}, A_{2}; a_{1}, a_{2})$ be the number of pairs of integers $(u, v)$ with $1 \le u \le A_{1}$, $1 \le v \le A_{2}$, $(uv, q) = 1$, and $a_{1} u \equiv a_{2} v \bmod q$, and let $N^{*}(A_{1}, A_{2})$ be $1/\phi(q)$ times the number of such pairs without the congruence. Then
\begin{equation*}
\left|N(A_{1}, A_{2}; a_{1}, a_{2}) - N^{*}(A_{1}, A_{2})\right| \le \frac{1}{4} \Xi(q; a_{1}, a_{2}) + 2^{\omega(q)} \left(\frac{q}{\phi(q)}\right)^{2} (\log(2q))^{2}.
\end{equation*}
\end{lemma}

\begin{proof}
\proofstep{Expansion in exponential sums} For an integer $s$ let
\begin{equation*}
G_{i}(s) := \sum_{1 \, \le \, u \, \le \, A_{i}} e\left(-\frac{su}{q}\right).
\end{equation*}
The number of $u \in [1, A_{1}]$ with $u \equiv \alpha \bmod q$ is
\begin{equation*}
\frac{1}{q} \sum_{s \bmod q} e\left(\frac{s\alpha}{q}\right) G_{1}(s),
\end{equation*}
and similarly for $v$, so Lemma~\ref{lem-ramanujan-sum-congruence} gives
\begin{equation*}
N(A_{1}, A_{2}; a_{1}, a_{2}) = \frac{1}{q^{2}} \sum_{s_{1}, s_{2} \bmod q} c_{q}(a_{2} s_{1} + a_{1} s_{2}) G_{1}(s_{1}) G_{2}(s_{2}).
\end{equation*}
Let $N_{0}$ be the sum of the terms with $s_{1} \equiv 0$ or $s_{2} \equiv 0 \bmod q$. In these terms $c_{q}(a_{2} s_{1} + a_{1} s_{2})$ is $c_{q}(s_{2})$ or $c_{q}(s_{1})$, as $c_{q}(un) = c_{q}(n)$ for $u$ coprime to $q$; so $N_{0}$ depends only on $q$, $A_{1}$, and $A_{2}$.

\proofstep{The other terms} For $s \not\equiv 0 \bmod q$, summing the geometric series and using $|\sin \pi t| \ge 2 \|t\|$ gives $|G_{i}(s)| \le 1/(2 \|s/q\|)$. Represent each nonzero class by an $s$ with $0 < |s| \le q/2$, so that $\|s/q\| = |s|/q$ (for even $q$ the class of $q/2$ then appears twice, which only enlarges the bound, as all the terms are nonnegative). As $|c_{q}(n)| \le (q, n)$ by Lemma~\ref{lem-ramanujan-sum-congruence}, and the terms of $\Xi$ are nonnegative,
\begin{equation*}
\left|N(A_{1}, A_{2}; a_{1}, a_{2}) - N_{0}\right| \le \frac{1}{q^{2}} \sum_{0 \, < \, |s_{1}|, |s_{2}| \, \le \, q/2} (q, a_{2} s_{1} + a_{1} s_{2}) \frac{q^{2}}{4 |s_{1}| |s_{2}|} = \frac{1}{4} \Xi(q; a_{1}, a_{2}).
\end{equation*}

\proofstep{Averaging over $a_{2}$} A pair $(u, v)$ with $(uv, q) = 1$ satisfies $a_{1} u \equiv a v \bmod q$ for exactly one reduced class $a$, so $N^{*}(A_{1}, A_{2})$ is the average of $N(A_{1}, A_{2}; a_{1}, a)$ over the $\phi(q)$ reduced classes $a$, and by the previous step
\begin{equation*}
\left|N^{*}(A_{1}, A_{2}) - N_{0}\right| \le \frac{1}{4 \phi(q)} \sum_{\substack{a \bmod q \\ (a, q) \, = \, 1}} \Xi(q; a_{1}, a).
\end{equation*}
Write $(q, n) = \sum_{d \mid (q, n)} \phi(d)$. For $d \mid q$, the congruence $a s_{1} \equiv -a_{1} s_{2} \bmod d$ is soluble only if $(s_{1}, d)$ divides $a_{1} s_{2}$, that is, $(s_{1}, d) \mid s_{2}$, and then it has $(s_{1}, d) = (s_{1}, s_{2}, d)$ solutions modulo $d$; so at most $(q/d) (s_{1}, s_{2}, d)$ classes $a$ modulo $q$ satisfy it. As $\phi(d) \le d$, \eqref{eq-gcd-reciprocal-sum} gives
\begin{equation*}
\begin{split}
\frac{1}{\phi(q)} \sum_{a} \Xi(q; a_{1}, a) &\le \frac{q}{\phi(q)} \sum_{d \, \mid \, q} \ \sum_{0 \, < \, |s_{1}|, |s_{2}| \, \le \, q/2} \frac{(s_{1}, s_{2}, d)}{|s_{1}| |s_{2}|} \\
&\le \frac{4 q}{\phi(q)} (\log(2q))^{2} \sum_{d \, \mid \, q} \psi_{1}(d) \le 4 \cdot 2^{\omega(q)} \frac{q \psi_{1}(q)}{\phi(q)} (\log(2q))^{2}.
\end{split}
\end{equation*}
Since $\psi_{1}(q) \le q/\phi(q)$, we get
\begin{equation*}
\left|N^{*}(A_{1}, A_{2}) - N_{0}\right| \le 2^{\omega(q)} \left(\frac{q}{\phi(q)}\right)^{2} (\log(2q))^{2},
\end{equation*}
and the lemma follows by the triangle inequality.
\end{proof}

Heath-Brown~\cite[Lemma~3]{HEA1984} bounds the number of primitive solutions of a linear equation in three variables in a box, and Le Boudec uses it~\cite[Lemma~8]{LEB2014}. We need only a special case, which has a short direct proof.

\begin{lemma}
\label{lem-coprime-pairs-in-a-progression}
Let $d \ge 1$, let $r$ be an integer, and let $C_{1}, C_{2} > 0$. The number of pairs of coprime integers $(\ell_{1}, \ell_{2})$ with $1 \le \ell_{i} \le C_{i}$ and $\ell_{1} \equiv r \ell_{2} \bmod d$ is at most $2 C_{1} C_{2}/d + 1$.
\end{lemma}

\begin{proof}
Let $(\ell_{1}, \ell_{2})$ and $(\ell_{1}', \ell_{2}')$ be two such pairs. Then
\begin{equation*}
\ell_{1} \ell_{2}' - \ell_{1}' \ell_{2} \equiv r \ell_{2} \ell_{2}' - r \ell_{2}' \ell_{2} = 0 \bmod d.
\end{equation*}
If $\ell_{1} \ell_{2}' = \ell_{1}' \ell_{2}$, then the fractions $\ell_{1}/\ell_{2}$ and $\ell_{1}'/\ell_{2}'$, both in lowest terms, are equal, and so are the pairs. So two distinct pairs satisfy $|\ell_{1} \ell_{2}' - \ell_{1}' \ell_{2}| \ge d$, and in particular have different ratios $\ell_{1}/\ell_{2}$. The lemma holds if there is at most one pair. Otherwise, let $P_{1}, \ldots, P_{M}$ be the pairs, as points of the plane, in increasing order of $\ell_{1}/\ell_{2}$. For $1 \le j < M$, the triangle with vertices $0$, $P_{j}$, and $P_{j + 1}$ has area $|\ell_{1} \ell_{2}' - \ell_{1}' \ell_{2}|/2 \ge d/2$, where $P_{j} = (\ell_{1}, \ell_{2})$ and $P_{j + 1} = (\ell_{1}', \ell_{2}')$. These $M - 1$ triangles lie in the rectangle $[0, C_{1}] \times [0, C_{2}]$, which is convex, and their interiors are disjoint, since the $j$th lies in the angle between the rays from $0$ through $P_{j}$ and $P_{j + 1}$. So $(M - 1) d/2 \le C_{1} C_{2}$.
\end{proof}

The next lemma is the main part of~\cite[Lemma~9]{LEB2014}, with explicit factors: on average over coefficients $a_{i} = \ell_{i}^{2}$, the weight $\Xi$ of Lemma~\ref{lem-congruence-count} is small.

\begin{lemma}
\label{lem-congruence-error-average}
Let $C_{1}, C_{2} > 0$. Then
\begin{equation*}
\sum_{(\ell_{1}, \ell_{2})} \Xi(q; \ell_{1}^{2}, \ell_{2}^{2}) \le 8 \psi_{1}(q) (\log(2q))^{2} \left(3^{\omega(q)} C_{1} C_{2} + 2^{\omega(q)} q\right),
\end{equation*}
where the sum is over the pairs of coprime integers $(\ell_{1}, \ell_{2})$ with $1 \le \ell_{i} \le C_{i}$ and $(\ell_{1} \ell_{2}, q) = 1$.
\end{lemma}

\begin{proof}
Writing $(q, n) = \sum_{d \mid (q, n)} \phi(d)$ and exchanging the sums, the left-hand side is
\begin{equation*}
\sum_{0 \, < \, |s_{1}|, |s_{2}| \, \le \, q/2} \frac{1}{|s_{1}| |s_{2}|} \sum_{d \, \mid \, q} \phi(d) K_{d}(s_{1}, s_{2}),
\end{equation*}
where $K_{d}(s_{1}, s_{2})$ is the number of pairs $(\ell_{1}, \ell_{2})$ as in the lemma with $\ell_{2}^{2} s_{1} + \ell_{1}^{2} s_{2} \equiv 0 \bmod d$.

\proofstep{The count $K_{d}$} We show that
\begin{equation*}
K_{d}(s_{1}, s_{2}) \le (s_{1}, s_{2}, d) \, 2^{\omega(d)} \left(\frac{2 C_{1} C_{2}}{d} + 1\right).
\end{equation*}
Let $d_{0} = (s_{1}, s_{2}, d)$, and write $d = d_{0} d'$ and $s_{i} = d_{0} s_{i}'$. As $d$ is squarefree, $(d_{0}, d') = 1$, so the condition is
\begin{equation*}
\ell_{2}^{2} s_{1}' + \ell_{1}^{2} s_{2}' \equiv 0 \bmod d',
\end{equation*}
and no prime factor of $d'$ divides both $s_{1}'$ and $s_{2}'$. If a prime $p \mid d'$ divides $s_{1}'$, it does not divide $\ell_{1}^{2} s_{2}'$, so $K_{d}(s_{1}, s_{2}) = 0$; likewise if $p$ divides $s_{2}'$. Otherwise $s_{1}'$ and $s_{2}'$ are invertible modulo $d'$, and the condition says that $r \equiv \ell_{1} \bar{\ell}_{2} \bmod d'$, with $\bar{\ell}_{2}$ and $\bar{s}_{2}'$ inverses of $\ell_{2}$ and $s_{2}'$ modulo $d'$, satisfies $r^{2} \equiv -s_{1}' \bar{s}_{2}' \bmod d'$. This has at most $2^{\omega(d')}$ solutions $r$ modulo $d'$, and for each of them Lemma~\ref{lem-coprime-pairs-in-a-progression} gives at most $2 C_{1} C_{2}/d' + 1 = 2 d_{0} C_{1} C_{2}/d + 1$ pairs with $\ell_{1} \equiv r \ell_{2} \bmod d'$. As $d_{0} \ge 1$ and $\omega(d') \le \omega(d)$, the count follows.

\proofstep{Summation} By the bound for $K_{d}$ and~\eqref{eq-gcd-reciprocal-sum}, the left-hand side is at most
\begin{equation*}
4 (\log(2q))^{2} \sum_{d \, \mid \, q} 2^{\omega(d)} \psi_{1}(d) \phi(d) \left(\frac{2 C_{1} C_{2}}{d} + 1\right).
\end{equation*}
Here
\begin{equation*}
\begin{aligned}
\sum_{d \, \mid \, q} 2^{\omega(d)} \psi_{1}(d) \frac{\phi(d)}{d} &\le \psi_{1}(q) \sum_{d \, \mid \, q} 2^{\omega(d)} = 3^{\omega(q)} \psi_{1}(q), \\
\sum_{d \, \mid \, q} 2^{\omega(d)} \psi_{1}(d) \phi(d) &= \prod_{p \, \mid \, q} \left(1 + \frac{2 (p + 1)(p - 1)}{p}\right) \le \prod_{p \, \mid \, q} (2p + 2) = 2^{\omega(q)} q \psi_{1}(q).
\end{aligned}
\end{equation*}
So the left-hand side is at most
\begin{equation*}
4 (\log(2q))^{2} \psi_{1}(q) \left(2 \cdot 3^{\omega(q)} C_{1} C_{2} + 2^{\omega(q)} q\right),
\end{equation*}
which is at most the stated bound.
\end{proof}

With these lemmas, Le Boudec's argument gives the following explicit bound. With $X^{\epsilon}$ in place of the factor $(q/\phi(q))^{2} (\log(2X))^{4}$ and of $2^{\omega(q)}$ and $3^{\omega(q)}$, it is the case of squarefree $q$ of~\cite[Theorem~1]{LEB2018}; de la Bret\`eche~\cite[Lemme~2.7]{DEL2026} states it with $(\log X)^{5}$ and $4^{\omega(q)}$.

\begin{lemma}
\label{lem-le-boudec-explicit}
For every squarefree $q$ and every $X \ge q$,
\begin{equation*}
\mathcal{M}_{\mu^{2}}(X; q, 1) \ll \left(\frac{q}{\phi(q)}\right)^{2} (\log(2X))^{4} \left(2^{\omega(q)} X^{1/2} q^{1/2} + 3^{\omega(q)} X q^{-1/2}\right).
\end{equation*}
\end{lemma}

\begin{proof}
Let $\mathcal{W}$ be the right-hand side without its implied constant. Note that $X \ge 1$ and $q \le (Xq)^{1/2}$.

\proofstep{Reduction to pairs} Let $S := S_{\mu^{2}}(X; q)$, as in Lemma~\ref{lem-squarefree-coprime-count} (in this proof only; it is not a sum $S(\mathcal{S})$ over configurations), and let $\mathcal{P}$ be the number of pairs $(n_{1}, n_{2})$ of squarefree integers in $[1, X]$, coprime to $q$, with $n_{1} \equiv n_{2} \bmod q$. Each $n$ counted by $S$ lies in exactly one reduced class modulo $q$, so
\begin{equation*}
\begin{aligned}
\sum_{a} S_{\mu^{2}}(X; q, a, 1) &= S, \\
\sum_{a} S_{\mu^{2}}(X; q, a, 1)^{2} &= \mathcal{P},
\end{aligned}
\end{equation*}
the sums being over the reduced classes. Let
\begin{equation*}
M_{0} := \frac{X}{\zeta(2) \phi(q) \phi_{-1}(q)}
\end{equation*}
be the main term. Expanding the squares,
\begin{equation*}
\mathcal{M}_{\mu^{2}}(X; q, 1) = \mathcal{P} - 2 M_{0} S + \phi(q) M_{0}^{2} = \mathcal{P} - \frac{S^{2}}{\phi(q)} + \frac{(S - \phi(q) M_{0})^{2}}{\phi(q)}.
\end{equation*}
Here $\phi(q) M_{0} = 6X/(\pi^{2} \phi_{-1}(q))$. So Lemma~\ref{lem-squarefree-coprime-count}, with $B = 1$, shows that the last term is $O(\psi_{1/3}(q)^{4} X/\phi(q))$, which is $O(X q^{-1/2})$. Indeed,
\begin{equation*}
\frac{\psi_{1/3}(q)^{4} q^{1/2}}{\phi(q)} = \prod_{p \, \mid \, q} \frac{(1 + p^{-1/3})^{4} p^{1/2}}{p - 1},
\end{equation*}
and the factor is less than $1$ for $p \ge 17$, since there
\begin{equation*}
\begin{aligned}
(1 + p^{-1/3})^{4} &\le (1 + 17^{-1/3})^{4} < 3.73, \\
3.73 \, p^{1/2} &< p - 1;
\end{aligned}
\end{equation*}
so the product is at most the product of its factors for $p \le 13$, an absolute constant. So it suffices to show that $\mathcal{P} - S^{2}/\phi(q) \ll \mathcal{W}$.

\proofstep{Expanding the squarefree condition} Write $\mu(n)^{2} = \sum_{d^{2} \mid n} \mu(d)$ and $n_{i} = k_{i} d_{i}^{2}$. Then $\mathcal{P}$ is the sum of $\mu(d_{1}) \mu(d_{2})$ over the quadruples $(k_{1}, d_{1}, k_{2}, d_{2})$ of positive integers coprime to $q$ with $k_{i} d_{i}^{2} \le X$ and $k_{1} d_{1}^{2} \equiv k_{2} d_{2}^{2} \bmod q$. Let $b = (d_{1}, d_{2})$ and $d_{i} = b \ell_{i}$, so that $(\ell_{1}, \ell_{2}) = 1$. As $b$ is invertible modulo $q$, the congruence becomes $\ell_{1}^{2} k_{1} \equiv \ell_{2}^{2} k_{2} \bmod q$. So for given $(b, \ell_{1}, \ell_{2})$ the pairs $(k_{1}, k_{2})$ are those counted by $N(A_{1}, A_{2}; \ell_{1}^{2}, \ell_{2}^{2})$ in Lemma~\ref{lem-congruence-count}, with $A_{i} := X/(b^{2} \ell_{i}^{2})$. The square $S^{2}$ is the same sum without the congruence, in which the pairs $(k_{1}, k_{2})$ number $\phi(q) N^{*}(A_{1}, A_{2})$. Hence
\begin{equation*}
\mathcal{P} - \frac{S^{2}}{\phi(q)} = \sum_{b, \ell_{1}, \ell_{2}} \mu(b \ell_{1}) \mu(b \ell_{2}) \left(N(A_{1}, A_{2}; \ell_{1}^{2}, \ell_{2}^{2}) - N^{*}(A_{1}, A_{2})\right),
\end{equation*}
the sum running over the triples of positive integers coprime to $q$ with $(\ell_{1}, \ell_{2}) = 1$ and $b^{2} \ell_{i}^{2} \le X$ (for triples with $b^{2} \ell_{i}^{2} > X$ for some $i$, both counts vanish).

Let $U := X q^{-1/2}$, so that $U \ge X^{1/2} \ge 1$. We split the triples into three sets: (i) those with $b > (X/q)^{1/2}$; (ii) those with $b \le (X/q)^{1/2}$ and $b \ell_{1} \ell_{2} > U$; (iii) those with $b \le (X/q)^{1/2}$ and $b \ell_{1} \ell_{2} \le U$. In (i) and (ii) we bound $N$ and $N^{*}$ separately, and in (iii) we use Lemma~\ref{lem-congruence-count}. The choice of $U$ balances the error $X^{2}/(qU)$ that the count in (ii) leaves against the error $U$ from Lemma~\ref{lem-congruence-count} in (iii).

\proofstep{The triples in (i)} Let $(b, \ell_{1}, \ell_{2})$ be in (i), and $(k_{1}, k_{2})$ counted by $N$. Then $k_{1} \ell_{1}^{2} = k_{2} \ell_{2}^{2}$: otherwise $q \le |k_{1} \ell_{1}^{2} - k_{2} \ell_{2}^{2}|$, and $b^{2} |k_{1} \ell_{1}^{2} - k_{2} \ell_{2}^{2}| = |n_{1} - n_{2}| < X$ would give $b^{2} < X/q$. As $(\ell_{1}, \ell_{2}) = 1$, it follows that $k_{1} = j \ell_{2}^{2}$ and $k_{2} = j \ell_{1}^{2}$ with an integer $j \ge 1$ such that $j b^{2} \ell_{1}^{2} \ell_{2}^{2} = n_{1} \le X$. Since $\sum_{b > B} b^{-2} \le 2/B$ for $B \ge 1$, the triples in (i) contribute to the sum of the $N$ at most
\begin{equation*}
\sum_{b \, > \, (X/q)^{1/2}} \ \sum_{\ell_{1}, \ell_{2} \, \ge \, 1} \frac{X}{b^{2} \ell_{1}^{2} \ell_{2}^{2}} \le 2 \zeta(2)^{2} (Xq)^{1/2}.
\end{equation*}
As
\begin{equation*}
N^{*}(A_{1}, A_{2}) \le \frac{A_{1} A_{2}}{\phi(q)} = \frac{X^{2}}{\phi(q) b^{4} \ell_{1}^{2} \ell_{2}^{2}},
\end{equation*}
they contribute to the sum of the $N^{*}$
\begin{equation*}
\ll \frac{X^{2}}{\phi(q)} \sum_{b \, > \, (X/q)^{1/2}} \frac{1}{b^{4}} \ll \frac{X^{1/2} q^{3/2}}{\phi(q)} = \frac{q}{\phi(q)} (Xq)^{1/2}.
\end{equation*}

\proofstep{The triples in (ii)} For every tuple $(b, \ell_{1}, \ell_{2}, k_{1}, k_{2})$ counted by $N$ with $(b, \ell_{1}, \ell_{2})$ in (ii),
\begin{equation*}
b^{2} k_{1} k_{2} \le \frac{X^{2}}{b^{2} \ell_{1}^{2} \ell_{2}^{2}} < \frac{X^{2}}{U^{2}} = q.
\end{equation*}
Fix $b$, $k_{1}$, and $k_{2}$, coprime to $q$, with $b^{2} k_{1} k_{2} < q$. For each $(\ell_{1}, \ell_{2})$ that occurs, $r \equiv \ell_{1} \bar{\ell}_{2} \bmod q$, with $\bar{\ell}_{2}$ an inverse of $\ell_{2}$ modulo $q$, satisfies $r^{2} k_{1} \equiv k_{2} \bmod q$, which has at most $2^{\omega(q)}$ solutions $r$ modulo $q$; and for each $r$, Lemma~\ref{lem-coprime-pairs-in-a-progression} gives at most $2 C_{1}^{*} C_{2}^{*}/q + 1$ coprime pairs $(\ell_{1}, \ell_{2})$ with $\ell_{1} \equiv r \ell_{2} \bmod q$ and $\ell_{i} \le C_{i}^{*}$, where
\begin{equation*}
C_{i}^{*} := \left(\frac{X}{b^{2} k_{i}}\right)^{1/2}.
\end{equation*}
Here $C_{1}^{*} C_{2}^{*} = X/(b^{2} (k_{1} k_{2})^{1/2})$. For $t \ge 1$ (the sums being empty for $t < 1$) we have
\begin{equation*}
\begin{aligned}
\sum_{k_{1} k_{2} \, \le \, t} 1 &\le t (1 + \log t), \\
\sum_{k_{1} k_{2} \, \le \, t} (k_{1} k_{2})^{-1/2} &\le 2 t^{1/2} (1 + \log t),
\end{aligned}
\end{equation*}
so the triples in (ii) contribute to the sum of the $N$ at most
\begin{equation*}
2^{\omega(q)} \sum_{b^{2} k_{1} k_{2} \, < \, q} \left(\frac{2X}{q b^{2} (k_{1} k_{2})^{1/2}} + 1\right) \le 2^{\omega(q)} (1 + \log q) \left(4 \zeta(3) X q^{-1/2} + \zeta(2) q\right).
\end{equation*}
For the sum of the $N^{*}$ we use
\begin{equation*}
\sum_{\ell_{1} \ell_{2} \, > \, t} \frac{1}{(\ell_{1} \ell_{2})^{2}} \le \frac{2}{t} (3 + \log^{+} t) \qquad (t > 0),
\end{equation*}
which follows on summing first over $\ell_{2} > t/\ell_{1}$, with $\sum_{c > u} c^{-2} \le 2/u$ for $\ell_{1} \le t$ and $\le \zeta(2)$ for $\ell_{1} > t$. With $t = U/b$, the triples in (ii) contribute
\begin{equation*}
\le \frac{X^{2}}{\phi(q)} \sum_{b \, \ge \, 1} \frac{1}{b^{4}} \sum_{\ell_{1} \ell_{2} \, > \, U/b} \frac{1}{\ell_{1}^{2} \ell_{2}^{2}} \le \frac{2 \zeta(3) X^{2}}{\phi(q) U} (3 + \log U) \ll \frac{q}{\phi(q)} (\log(2X)) X q^{-1/2}.
\end{equation*}

\proofstep{The triples in (iii)} By Lemma~\ref{lem-congruence-count},
\begin{equation*}
|N - N^{*}| \le \frac{1}{4} \Xi(q; \ell_{1}^{2}, \ell_{2}^{2}) + 2^{\omega(q)} \left(\frac{q}{\phi(q)}\right)^{2} (\log(2q))^{2}.
\end{equation*}
The triples with $b \ell_{1} \ell_{2} \le U$ number at most $U (1 + \log U)^{2}$, so the second term contributes
\begin{equation*}
O\left(2^{\omega(q)} \left(\frac{q}{\phi(q)}\right)^{2} (\log(2X))^{4} \, \frac{X}{q^{1/2}}\right),
\end{equation*}
which is $O(\mathcal{W})$. For the first, put each $\ell_{i}$ in a range $C_{i} < \ell_{i} \le 2 C_{i}$ with $C_{i} \ge 1/2$ a power of $2$. As $\ell_{i} \le X^{1/2}$, each $C_{i}$ takes $O(\log(2X))$ values, and $b C_{1} C_{2} < U$. By Lemma~\ref{lem-congruence-error-average}, with $2C_{1}, 2C_{2}$ in place of $C_{1}, C_{2}$, the triples with given $b$, $C_{1}$, and $C_{2}$ contribute at most
\begin{equation*}
2 \psi_{1}(q) (\log(2q))^{2} \left(4 \cdot 3^{\omega(q)} C_{1} C_{2} + 2^{\omega(q)} q\right).
\end{equation*}
For fixed $b$ and $C_{1}$, the sum of the powers of $2$ less than $U/(b C_{1})$ is less than $2U/(b C_{1})$, so the sum of $C_{1} C_{2}$ over the triples $(b, C_{1}, C_{2})$ is $O(U (\log(2X))^{2})$, as $\sum_{b \le X^{1/2}} 1/b \ll \log(2X)$; and there are $O((X/q)^{1/2} (\log(2X))^{2})$ triples $(b, C_{1}, C_{2})$. So the first term contributes
\begin{equation*}
\ll \psi_{1}(q) (\log(2X))^{4} \left(3^{\omega(q)} X q^{-1/2} + 2^{\omega(q)} (Xq)^{1/2}\right),
\end{equation*}
which is $O(\mathcal{W})$, as $\psi_{1}(q) \le q/\phi(q)$.

\proofstep{Conclusion} Since $q \le (Xq)^{1/2}$, $\log(2q) \le \log(2X)$, $1 \le q/\phi(q)$, and $2^{\omega(q)} \le 3^{\omega(q)}$, each of the contributions of (i) and (ii) is $O(\mathcal{W})$ as well, and so $\mathcal{P} - S^{2}/\phi(q) \ll \mathcal{W}$.
\end{proof}

\begin{lemma}[Le Boudec]
\label{lem-le-boudec}
For every squarefree $q \ge 1$ and every $X \ge 1$,
\begin{equation*}
\mathcal{M}_{\mu^{2}}(X; q, 1) \ll X (\log(2X))^{5} \, 2^{\omega(q)}.
\end{equation*}
\end{lemma}

\begin{proof}
For $q \le X$ we use Lemma~\ref{lem-le-boudec-explicit}. Recall that $\kappa(n) = n/\phi(n)$. By Lemma~\ref{lem-kappa-sums}(b), with $\lfloor X \rfloor + 3$ in place of $H$, we have $q/\phi(q) \ll 1 + \log_{2}(X + 3)$, so that $(q/\phi(q))^{2} \ll \log(2X)$. Moreover $X^{1/2} q^{1/2} \le X$, and
\begin{equation*}
3^{\omega(q)} q^{-1/2} = 2^{\omega(q)} \prod_{p \, \mid \, q} \frac{3}{2 \sqrt{p}} \le \frac{3}{2 \sqrt{2}} \, 2^{\omega(q)},
\end{equation*}
since $3/(2 \sqrt{p}) < 1$ for $p \ge 3$. This proves the bound for $q \le X$.

For $q > X$, each class contains at most one $n \le X$, so $\sum_{a} S_{\mu^{2}}(X; q, a, 1)^{2} \le X$, while the main terms contribute
\begin{equation*}
\phi(q) \left(\frac{X}{\zeta(2) \phi(q) \phi_{-1}(q)}\right)^{2} \le \frac{X^{2}}{\phi(q) \phi_{-1}(q)^{2}} \le \frac{X^{2}}{q} < X,
\end{equation*}
because
\begin{equation*}
\phi(q) \phi_{-1}(q)^{2} = q \prod_{p \, \mid \, q} (1 - p^{-2})(1 + p^{-1}) \ge q.
\end{equation*}
As $\mathcal{E}^{2} \le 2 S^{2} + 2 (\text{main})^{2}$, the bound follows.
\end{proof}

From here on, $q$ is again any positive integer unless stated otherwise.

\begin{lemma}
\label{lem-le-boudec-coprime}
Let $q$ be squarefree, $m \ge 1$, $(q, m) = 1$, and $X \ge 1$. Then
\begin{equation*}
\mathcal{M}_{\mu^{2}}(X; q, m) + \mathcal{M}(X; q, m) \ll \psi_{1/2}(m)^{4} X (\log(2X))^{5} \, 2^{\omega(q)}.
\end{equation*}
\end{lemma}

\begin{proof}
\proofstep{The sum $\mathcal{M}_{\mu^{2}}$} We use the identity~\eqref{eq-coprime-squarefree-convolution}, with Liouville's function $\lambda$, from the proof of Lemma~\ref{lem-squarefree-coprime-count}. The $d$ in it divide $m^{\infty}$, so they are coprime to $q$; let $\bar{d}$ be an inverse of $d$ modulo $q$. Then
\begin{equation*}
S_{\mu^{2}}(X; q, a, m) = \sum_{d \, \mid \, m^{\infty}} \lambda(d) S_{\mu^{2}}(X/d; q, a\bar{d}, 1),
\end{equation*}
and since $\sum_{d \mid m^{\infty}} \lambda(d)/d = \phi_{-1}(m)^{-1}$ by~\eqref{eq-liouville-euler-product}, the main terms match, so that
\begin{equation*}
\mathcal{E}_{\mu^{2}}(X; q, a, m) = \sum_{\substack{d \, \mid \, m^{\infty} \\ d \, \le \, X}} \lambda(d) \, \mathcal{E}_{\mu^{2}}(X/d; q, a\bar{d}, 1) - \frac{X}{\zeta(2) \phi(q) \phi_{-1}(q)} \sum_{\substack{d \, \mid \, m^{\infty} \\ d \, > \, X}} \frac{\lambda(d)}{d}.
\end{equation*}
Let
\begin{equation*}
J_{1} := \sum_{d \, \mid \, m^{\infty}} d^{-1/2} = \prod_{p \, \mid \, m} (1 - p^{-1/2})^{-1}.
\end{equation*}
As $(1 - t)^{-1} \le (1 + t)^{2}$ for $0 \le t \le 0.6$, and $3^{-1/2} < 0.6$, we have $J_{1} \le 4 \psi_{1/2}(m)^{2}$. By Cauchy's inequality, the square of the first sum is at most
\begin{equation*}
J_{1} \sum_{\substack{d \, \mid \, m^{\infty} \\ d \, \le \, X}} d^{1/2} \mathcal{E}_{\mu^{2}}(X/d; q, a\bar{d}, 1)^{2};
\end{equation*}
as $a \mapsto a\bar{d}$ permutes the reduced classes, summing over $a$ and applying Lemma~\ref{lem-le-boudec} shows that the first sum contributes to $\mathcal{M}_{\mu^{2}}$
\begin{equation*}
\ll J_{1} \sum_{\substack{d \, \mid \, m^{\infty} \\ d \, \le \, X}} d^{1/2} \, \frac{X}{d} (\log(2X))^{5} 2^{\omega(q)} \le J_{1}^{2} X (\log(2X))^{5} 2^{\omega(q)}.
\end{equation*}
The second sum is at most $X^{-1/2} J_{1}$ in absolute value, so the second term contributes at most
\begin{equation*}
\frac{\phi(q) X^{2} J_{1}^{2}}{\phi(q)^{2} \phi_{-1}(q)^{2} X} \le \frac{J_{1}^{2} X}{q}
\end{equation*}
to $\mathcal{M}_{\mu^{2}}$. Since $(u + v)^{2} \le 2u^{2} + 2v^{2}$, this proves the bound for $\mathcal{M}_{\mu^{2}}$.

\proofstep{The sum $\mathcal{M}$} Let $f_{mq}$ be the multiplicative function of the proof of Lemma~\ref{lem-squarefree-coprime-count}, with $mq$ in place of $m$; it vanishes at $d$ unless $(d, mq) = 1$, and, as noted there,
\begin{equation*}
J_{2} := \sum_{d} |f_{mq}(d)| d^{-1/2}
\end{equation*}
is bounded independently of $m$ and $q$. An $n$ in a reduced class modulo $q$ is coprime to $q$, so~\eqref{eq-coprime-weight-convolution}, with $mq$ in place of $m$, gives, with $\bar{d}$ an inverse of $d$ modulo $q$,
\begin{equation*}
S(X; q, a, m) = \sum_{\substack{d \, \le \, X \\ (d, mq) \, = \, 1}} f_{mq}(d) \, S_{\mu^{2}}(X/d; q, a\bar{d}, m).
\end{equation*}
Since $\sum_{d} f_{mq}(d)/d = \varpi(mq)$ by~\eqref{eq-coprime-weight-constant}, the main terms again match, and
\begin{equation*}
\mathcal{E}(X; q, a, m) = \sum_{\substack{d \, \le \, X \\ (d, mq) \, = \, 1}} f_{mq}(d) \mathcal{E}_{\mu^{2}}(X/d; q, a\bar{d}, m) - \frac{X}{\zeta(2) \phi(q) \phi_{-1}(mq)} \sum_{d \, > \, X} \frac{f_{mq}(d)}{d}.
\end{equation*}
Cauchy's inequality with the weights $|f_{mq}(d)| d^{\mp 1/2}$ and the bound just proved give
\begin{equation*}
\sum_{a} |\sum_{d \le X} \cdots|^{2} \le J_{2} \sum_{d \le X} |f_{mq}(d)| d^{1/2} \mathcal{M}_{\mu^{2}}(X/d; q, m) \ll J_{2}^{2} \psi_{1/2}(m)^{4} X (\log(2X))^{5} 2^{\omega(q)};
\end{equation*}
the tail is at most $J_{2} X^{-1/2}$, and contributes $\ll X/q$ as before.
\end{proof}

\begin{lemma}
\label{lem-squarefree-progression-pairs}
Let $X, Y \ge 1$, let $q$ be squarefree, and let $u, m_{1}, m_{2} \ge 1$ with $(u m_{1} m_{2}, q) = 1$. Then
\begin{equation*}
\sum_{\substack{a \bmod q \\ (a, q) \, = \, 1}} S(X; q, a, m_{1}) S(Y; q, au, m_{2}) = \frac{XY \varpi(m_{1} q) \varpi(m_{2} q)}{\zeta(2)^{2} \phi(q) \phi_{-1}(m_{1} q) \phi_{-1}(m_{2} q)} + O(\Delta),
\end{equation*}
where
\begin{equation*}
\begin{aligned}
\Delta := {}&\psi_{1/3}(m_{1})^{2} \psi_{1/3}(m_{2})^{2} (XY)^{1/2} (\log(2X))^{5/2} (\log(2Y))^{5/2} \, 2^{\omega(q)} \\
&\times \left(1 + \frac{X^{1/2} \mathcal{L}(Y)^{-1} + Y^{1/2} \mathcal{L}(X)^{-1}}{q}\right).
\end{aligned}
\end{equation*}
\end{lemma}

\begin{proof}
Write
\begin{equation*}
\begin{aligned}
S(X; q, a, m_{1}) &= M_{1} + \mathcal{E}(X; q, a, m_{1}), \\
S(Y; q, au, m_{2}) &= M_{2} + \mathcal{E}(Y; q, au, m_{2}),
\end{aligned}
\end{equation*}
with $M_{1}, M_{2}$ the main terms, which do not depend on $a$. The product $M_{1} M_{2}$, summed over the $\phi(q)$ classes, is the main term. Summing over all reduced classes,
\begin{equation*}
\sum_{a} \mathcal{E}(Y; q, au, m_{2}) = S(Y; m_{2} q) - \frac{Y \varpi(m_{2} q)}{\zeta(2) \phi_{-1}(m_{2} q)} \ll \psi_{1/3}(m_{2} q)^{2} Y^{1/2} \mathcal{L}(Y)^{-1}
\end{equation*}
by Lemma~\ref{lem-squarefree-coprime-count}, as $a \mapsto au$ permutes the reduced classes. Since $M_{1} \le \varpi(1) X/\phi(q)$, the cross term $M_{1} \sum_{a} \mathcal{E}(Y; \ldots)$ is
\begin{equation*}
\ll \psi_{1/3}(m_{2})^{2} X Y^{1/2} \mathcal{L}(Y)^{-1} \frac{\psi_{1/3}(q)^{2}}{\phi(q)}.
\end{equation*}
Now $\psi_{1/3}(q)^{2} q/\phi(q) \ll 2^{\omega(q)}$, because the factor $(1 + p^{-1/3})^{2} (1 - 1/p)^{-1}/2$ is at most $1$ for $p \ge 19$; so this cross term is within $\Delta$, and so, symmetrically, is the other. Finally, by Cauchy's inequality and Lemma~\ref{lem-le-boudec-coprime},
\begin{equation*}
\left|\sum_{a} \mathcal{E}(X; q, a, m_{1}) \mathcal{E}(Y; q, au, m_{2})\right| \le \mathcal{M}(X; q, m_{1})^{1/2} \mathcal{M}(Y; q, m_{2})^{1/2},
\end{equation*}
which is within $\Delta$ since $\psi_{1/2} \le \psi_{1/3}$.
\end{proof}

For integers $g, q \ge 1$ and nonzero integers $a_{1}, a_{2}$ with $(a_{1} a_{2}, gq) = (g, q) = 1$, and for $X, Y \ge 1$, let
\begin{equation*}
\mathcal{Z}(X, Y; g, q, a_{1}, a_{2}) := \sum_{\substack{x \, \le \, X, \ y \, \le \, Y \\ a_{1} x + a_{2} y \, \equiv \, 0 \bmod q \\ (x, a_{2} g q) \, = \, (y, a_{1} g q x) \, = \, 1}} \frac{\mu(x)^{2} x^{2}}{\phi(x)^{2}} \frac{\mu(y)^{2} y^{2}}{\phi(y)^{2}},
\end{equation*}
and let $\mathcal{Z}^{*}(X, Y; g, q, a_{1}, a_{2})$ be the same sum with the further condition $(a_{1} x + a_{2} y, g) = 1$. The weights $w$ and $w^{*}$ are those of~\eqref{eq-def-w-weights} and~\eqref{eq-def-w-star}.

\begin{lemma}
\label{lem-w-sums}
Let $X, Y \ge 1$, let $g, q \ge 1$, and let $a_{1}, a_{2}$ be nonzero integers, with $\mu(q)^{2} = 1$ and $(a_{1} a_{2}, gq) = (g, q) = 1$. Let
\begin{equation*}
\Delta_{\mathcal{Z}} := \psi_{1/3}(a_{1} g)^{2} \psi_{1/3}(a_{2} g)^{2} (XY)^{1/2} (\log(2XY))^{6} \, 2^{\omega(q)} \left(1 + \frac{X^{1/2} \mathcal{L}(Y)^{-1} + Y^{1/2} \mathcal{L}(X)^{-1}}{q}\right).
\end{equation*}
Then
\begin{equation*}
\mathcal{Z}(X, Y; g, q, a_{1}, a_{2}) = \frac{\zeta(2)}{\zeta(4)} \frac{XY w(gq, a_{1}, a_{2})}{\phi(q)} + O(\Delta_{\mathcal{Z}}),
\end{equation*}
and if moreover $\mu(g)^{2} = 1$, then
\begin{equation*}
\mathcal{Z}^{*}(X, Y; g, q, a_{1}, a_{2}) = \frac{\zeta(2)}{\zeta(4)} \frac{XY w^{*}(g, q, a_{1}, a_{2})}{\phi(q)} + O\big(3^{\omega(g)} \Delta_{\mathcal{Z}}\big).
\end{equation*}
\end{lemma}

\begin{proof}
\proofstep{Removing the condition $(x, y) = 1$} By symmetry we may suppose $X \ge Y$. The weights, the coprimality conditions, and $w$ depend on $a_{1}, a_{2}$ only through their prime factors and their classes modulo $q$, which is all that is used below; we write $\psi_{1/3}(a_{i})$ for $\psi_{1/3}(|a_{i}|)$, and in the moduli $m_{1}, m_{2}$ and the arguments of $\Pi$ below $a_{i}$ stands for $|a_{i}|$ (the congruences keep the signs). Detect $(x, y) = 1$ by $\sum_{k \mid (x, y)} \mu(k)$ and write $x = k x'$, $y = k y'$. As $x$ and $y$ are squarefree, $(x', k) = (y', k) = 1$, and the weight becomes $\mu(k)^{2} k^{4} \phi(k)^{-4}$ times the weights of $x'$ and $y'$. Since $x$ and $y$ are prime to $gq$ and $(x, a_{2}) = (y, a_{1}) = 1$, only $k$ with $(k, q a_{1} a_{2} g) = 1$ occur, and then $a_{1} x + a_{2} y \equiv 0 \bmod q$ if and only if $a_{1} x' + a_{2} y' \equiv 0 \bmod q$. Since $(x', q) = 1$, this congruence says that $x' \equiv b a_{2} \bmod q$ and $y' \equiv -b a_{1} \bmod q$ for a unique reduced class $b$ modulo $q$. Hence
\begin{equation*}
\mathcal{Z}(X, Y; g, q, a_{1}, a_{2}) = \sum_{\substack{k \, \le \, Y \\ (k, q a_{1} a_{2} g) \, = \, 1}} \frac{\mu(k) k^{4}}{\phi(k)^{4}} \sum_{\substack{b \bmod q \\ (b, q) \, = \, 1}} S\Big(\frac{X}{k}; q, b a_{2}, a_{2} g k\Big) \, S\Big(\frac{Y}{k}; q, -b a_{1}, a_{1} g k\Big),
\end{equation*}
the terms with $k > Y$ being empty. Let $u$ satisfy $u a_{2} \equiv -a_{1} \bmod q$; then $(u, q) = 1$. Put $a := b a_{2}$. The inner sum is the sum of Lemma~\ref{lem-squarefree-progression-pairs} with $X/k$ and $Y/k$ in place of $X$ and $Y$, $m_{1} = a_{2} g k$, and $m_{2} = a_{1} g k$, and its hypotheses hold.

\proofstep{The error terms} By Lemma~\ref{lem-squarefree-progression-pairs}, using $\psi_{1/3}(a_{i} g k) \le \psi_{1/3}(a_{i} g) \psi_{1/3}(k)$, the error for a given $k$ is at most an absolute constant times
\begin{equation*}
\begin{split}
&\psi_{1/3}(a_{1} g)^{2} \psi_{1/3}(a_{2} g)^{2} (\log(2X))^{5/2} (\log(2Y))^{5/2} 2^{\omega(q)} \\
&\quad \times \psi_{1/3}(k)^{4} \, \frac{(XY)^{1/2}}{k} \left(1 + \frac{X^{1/2} \mathcal{L}(Y/k)^{-1} + Y^{1/2} \mathcal{L}(X/k)^{-1}}{k^{1/2} q}\right).
\end{split}
\end{equation*}
Let $h(k) := \mu(k)^{2} (k/\phi(k))^{4} \psi_{1/3}(k)^{4}$, so that $h(p) = 1 + O(p^{-1/3})$. Then
\begin{equation*}
\sum_{k \, \le \, Y} \frac{h(k)}{k} \le \prod_{p \, \le \, Y} \left(1 + \frac{h(p)}{p}\right) \ll \log(2Y),
\end{equation*}
while $\sum_{k} h(k) k^{-3/2}$ converges. We claim that
\begin{equation*}
k^{-1/2} \mathcal{L}(Y/k)^{-1} \ll \mathcal{L}(Y)^{-1} \qquad (1 \le k \le Y).
\end{equation*}
This is clear if $\log Y < 4$. Otherwise, if $k > \mathcal{L}(Y)^{2}$ then $k^{-1/2} < \mathcal{L}(Y)^{-1}$, and if $k \le \mathcal{L}(Y)^{2}$ then, with $v := \log Y$,
\begin{equation*}
\log \mathcal{L}(Y/k) \ge \sqrt{v - 2\sqrt{v}} \ge \sqrt{v} - 2,
\end{equation*}
because $(\sqrt{v} - 2)^{2} = v - 4\sqrt{v} + 4 \le v - 2\sqrt{v}$ for $v \ge 4$. In the same way $k^{-1/2} \mathcal{L}(X/k)^{-1} \ll \mathcal{L}(X)^{-1}$ for $1 \le k \le X$. Summing over $k$ with the weight $\mu(k)^{2} k^{4}/\phi(k)^{4}$ therefore gives an error $\ll \Delta_{\mathcal{Z}}$, as $(\log(2X))^{5/2} (\log(2Y))^{7/2} \le (\log(2XY))^{6}$.

\proofstep{The main term} Lemma~\ref{lem-squarefree-progression-pairs} gives the main term
\begin{equation*}
\frac{XY}{\zeta(2)^{2} \phi(q)} \sum_{\substack{k \, \le \, Y \\ (k, q a_{1} a_{2} g) \, = \, 1}} \frac{\mu(k) k^{2}}{\phi(k)^{4}} \Pi(g q a_{1} k) \Pi(g q a_{2} k),
\end{equation*}
where
\begin{equation*}
\Pi(m) := \frac{\varpi(m)}{\phi_{-1}(m)}.
\end{equation*}
As $\Pi \le \varpi(1)$, extending the sum to all $k$ adds
\begin{equation*}
\ll \frac{XY}{\phi(q)} \sum_{k \, > \, Y} \frac{\mu(k)^{2} k^{2}}{\phi(k)^{4}} \ll \frac{X}{\phi(q)},
\end{equation*}
by partial summation, since $\sum_{k \le u} \mu(k)^{2} (k/\phi(k))^{4} \ll u$ by Lemma~\ref{lem-convolution-mean-values}(c) with $\theta = 2/3$ (here $\mu(k)^{2} (k/\phi(k))^{4} = (1 * \xi)(k)$ with $\xi(p) = (p/(p - 1))^{4} - 1$, $\xi(p^{2}) = -(p/(p - 1))^{4}$, and $\xi(p^{j}) = 0$ for $j \ge 3$); and this is $\ll \Delta_{\mathcal{Z}}$ since $q/\phi(q) \ll 2^{\omega(q)}$ and $Y^{1/2} \gg \mathcal{L}(Y)$.

To evaluate the complete series, put
\begin{equation*}
\begin{aligned}
v_{p} &:= 1 + \frac{2p - 1}{(p - 1)^{2} (p + 1)} = \frac{p (p^{2} - p + 1)}{(p - 1)^{2} (p + 1)}, \\
r_{p} &:= \frac{p}{p + 1} \, v_{p}^{-1} = \frac{(p - 1)^{2}}{p^{2} - p + 1},
\end{aligned}
\end{equation*}
the first equality because $(p - 1)^{2} (p + 1) + 2p - 1 = p^{3} - p^{2} + p$. Then $\Pi(m) = V \prod_{p \mid m} r_{p}$ with $V := \prod_{p} v_{p}$. The primes dividing $gq$ divide neither $a_{1}$ nor $a_{2}$ nor $k$, so the complete series is $V^{2}$ times
\begin{equation*}
\prod_{p \, \mid \, gq (a_{1}, a_{2})} r_{p}^{2} \prod_{\substack{p \, \mid \, a_{1} a_{2} \\ p \, \nmid \, (a_{1}, a_{2})}} r_{p} \prod_{p \, \nmid \, g q a_{1} a_{2}} \left(1 - \frac{p^{2} r_{p}^{2}}{(p - 1)^{4}}\right).
\end{equation*}
Now
\begin{equation*}
1 - \frac{p^{2} r_{p}^{2}}{(p - 1)^{4}} = 1 - \frac{p^{2}}{(p^{2} - p + 1)^{2}} = \frac{(p - 1)^{2} (p^{2} + 1)}{(p^{2} - p + 1)^{2}} =: e_{p},
\end{equation*}
and
\begin{equation*}
\begin{aligned}
\frac{r_{p}^{2}}{e_{p}} &= \frac{(1 - 1/p)^{2}}{1 + 1/p^{2}}, \\
\frac{r_{p}}{e_{p}} &= \frac{1 - 1/p + 1/p^{2}}{1 + 1/p^{2}}, \\
v_{p}^{2} e_{p} &= \frac{p^{2} (p^{2} + 1)}{(p^{2} - 1)^{2}} = \frac{1 + p^{-2}}{(1 - p^{-2})^{2}}.
\end{aligned}
\end{equation*}
So the complete series equals
\begin{equation*}
w(gq, a_{1}, a_{2}) \prod_{p} v_{p}^{2} e_{p} = w(gq, a_{1}, a_{2}) \frac{\zeta(2)^{3}}{\zeta(4)},
\end{equation*}
and the main term is $\zeta(2) \zeta(4)^{-1} XY w(gq, a_{1}, a_{2})/\phi(q)$.

\proofstep{The sum $\mathcal{Z}^{*}$} Let $g$ be squarefree. Detecting $(a_{1} x + a_{2} y, g) = 1$ by $\sum_{k \mid (a_{1} x + a_{2} y, g)} \mu(k)$, and noting that $k \mid a_{1} x + a_{2} y$ and $q \mid a_{1} x + a_{2} y$ together mean $kq \mid a_{1} x + a_{2} y$, as $(k, q) = 1$, we get
\begin{equation*}
\mathcal{Z}^{*}(X, Y; g, q, a_{1}, a_{2}) = \sum_{k \, \mid \, g} \mu(k) \, \mathcal{Z}(X, Y; g/k, kq, a_{1}, a_{2}),
\end{equation*}
the coprimality conditions being unchanged because $(g/k) \cdot kq = gq$. Each term satisfies the hypotheses of the first part, with $\mu(kq)^{2} = 1$. The main terms add up to
\begin{equation*}
\zeta(2) \zeta(4)^{-1} XY w(gq, a_{1}, a_{2}) \phi(q)^{-1} \sum_{k \mid g} \mu(k)/\phi(k),
\end{equation*}
and
\begin{equation*}
\sum_{k \, \mid \, g} \frac{\mu(k)}{\phi(k)} = \prod_{p \, \mid \, g} \frac{p - 2}{p - 1} = \frac{\phi_{2}(g)}{\phi_{1}(g)}.
\end{equation*}
The errors add up to $O(\Delta_{\mathcal{Z}} \sum_{k \mid g} 2^{\omega(k)}) = O(3^{\omega(g)} \Delta_{\mathcal{Z}})$, since $kq \ge q$, $\psi_{1/3}(a_{i} g/k) \le \psi_{1/3}(a_{i} g)$, and $2^{\omega(kq)} = 2^{\omega(k)} 2^{\omega(q)}$.
\end{proof}

\subsection{The upper bounds}
\label{subsec-the-upper-bounds}

In this subsection we fix one of the four orderings $\iota$, so that $x \ge y \ge z$, and use the configurations, $W$, $S$, $\Sigma^{+}$, and the natural range of Subsection~\ref{subsec-the-seven-ranges}. We have
\begin{equation}
\label{eq-de-la-breteche-weight-bound}
|W(g, x, y, z)| \le \frac{\kappa(g)^{3} \kappa(x)^{2} \kappa(y)^{2} \kappa(z)^{2}}{g^{3} x^{2} y^{2} z^{2}},
\end{equation}
with $\kappa(n) = n/\phi(n)$. Writing $\rho_{j} = a_{j}/q_{j}$ with $|a_{j}| < q_{j}/2$ (or $a_{j} = q_{j}/2$), we have $\|\rho_{j}\| = |a_{j}|/q_{j}$. If $q_{j} \in [Q_{j}, 4Q_{j})$, de la Bret\`eche's conditions~\cite[Section~4.1]{DEL2026}
\begin{equation*}
\frac{Q_{j}}{HT} < |a_{j}| \le \frac{T Q_{j}}{H}
\end{equation*}
imply $1/(4HT) < \|\rho_{j}\| \le T/H$, so they define the same ranges up to replacing $T$ by $4T$ or $T/4$, which changes none of the estimates below.

Two facts are used repeatedly. First, by Lemma~\ref{lem-kappa-sums}(a), for $a \in \{2, 3\}$,
\begin{equation}
\label{eq-kappa-sums-reminder}
\sum_{n \, \mid \, Q} \frac{\kappa(n)^{a}}{n} \ll \kappa(Q) \ll \log H,
\end{equation}
and Lemma~\ref{lem-kappa-sums}(b), applied with $H^{3}$ in place of $H$, gives
\begin{equation*}
\kappa(n) \le \kappa_{*} := \max_{m \, < \, H^{3}} \kappa(m) \ll 1 + \log_{2} H
\end{equation*}
for every $n < H^{3}$. We use $\kappa_{*}$ only for moduli $x$ with $gx \le HT \le H^{2}$, which are less than $H^{3}$. Second, for $m \ge 1$ and $c \in \mathbb{T}$, since a coset $c + \mathcal{C}(m)$ consists of a point $\nu$ with $\|\nu\| \le 1/(2m)$ and the points $\nu + j/m$ with $F(\nu + j/m) \le 2 F(j/m)$ for $0 < |j| \le m/2$ (proof of Lemma~\ref{lem-sums-of-the-majorant}(c)), Lemma~\ref{lem-sums-of-the-majorant}(b) gives the following bound, in which, as in the next paragraph, $\mu$ is a point of $\mathbb{T}$, not the M\"obius function:
\begin{equation}
\label{eq-coset-majorant-sum}
\sum_{\mu \, \in \, \mathcal{C}(m)} F(\mu + c) \le H + 4m(2 + \log H).
\end{equation}

\proofstep{Fixing $\rho_{1}$} Most bounds below fix $(g, y, z)$, hence $q_{1}$, and $\rho_{1} \in \mathcal{R}(q_{1})$, and sum over $x$ and $(\rho_{2}, \rho_{3})$. As in the proof of Theorem~\ref{thm-third-reduced-residue-sum}, if $\eta$ is the component of $\rho_{1}$ in $\mathcal{C}(y)$, then $\rho_{3} = -\eta + \mu$ with $\mu \in \mathcal{C}(gx)$, distinct $\rho_{3}$ giving distinct $\mu$, and $\rho_{2} = -\rho_{1} - \rho_{3}$. So for fixed $x$ the pairs $(\rho_{2}, \rho_{3})$ correspond to elements of a coset of $\mathcal{C}(gx)$, both $\rho_{2}$ and $\rho_{3}$ lying in cosets of $\mathcal{C}(gx)$, and by Lemma~\ref{lem-sums-of-the-majorant}(d)
\begin{equation}
\label{eq-fixed-rho-one-pair-sum}
\sum_{(\rho_{2}, \rho_{3})} F(\rho_{2}) F(\rho_{3}) \le 16 F(\rho_{1}) (H + gx)(2 + \log H).
\end{equation}

\begin{lemma}
\label{lem-small-q1-range}
The configurations with $gyz \le H/T$ and $gx > HT$ satisfy
\begin{equation*}
\Sigma^{+} \ll \frac{H (\log H)^{5}}{T}.
\end{equation*}
\end{lemma}

\begin{proof}
Fix $(g, y, z)$ with $q_{1} = gyz \le H/T$ and $\rho_{1} \in \mathcal{R}(q_{1})$. For each $x$ with $gx > HT$ we have $H + gx \le 2gx$, so by~\eqref{eq-fixed-rho-one-pair-sum} and $1/\phi(x)^{2} = \kappa(x)^{2}/x^{2}$,
\begin{equation*}
\sum_{x} \frac{1}{\phi(x)^{2}} \sum_{(\rho_{2}, \rho_{3})} F(\rho_{2}) F(\rho_{3}) \le 32 g (2 + \log H) F(\rho_{1}) \sum_{x \, \mid \, Q} \frac{\kappa(x)^{2}}{x} \ll g (\log H)^{2} F(\rho_{1}).
\end{equation*}
Since $q_{1} < H$, \eqref{eq-majorant-mean-square} gives
\begin{equation*}
\sum_{\rho_{1}} F(\rho_{1})^{2} \le 4 q_{1}^{2} \le \frac{4 q_{1} H}{T}.
\end{equation*}
Hence
\begin{equation*}
\begin{aligned}
\Sigma^{+} &\ll \frac{H (\log H)^{2}}{T} \sum_{g, y, z \, \mid \, Q} \frac{g \cdot gyz}{\phi(g)^{3} \phi(y)^{2} \phi(z)^{2}} \\
&= \frac{H (\log H)^{2}}{T} \sum_{g \, \mid \, Q} \frac{\kappa(g)^{3}}{g} \sum_{y \, \mid \, Q} \frac{\kappa(y)^{2}}{y} \sum_{z \, \mid \, Q} \frac{\kappa(z)^{2}}{z} \ll \frac{H (\log H)^{5}}{T}.
\end{aligned}
\end{equation*}
\end{proof}

This is~\cite[Lemme~3.3]{DEL2026}, there with $(\log H)^{6}$.

\begin{lemma}
\label{lem-short-and-long-a}
Let $\mathcal{B}$ be the set of configurations such that either
\begin{equation*}
\begin{aligned}
&gx \le HT \text{ and } \rho_{1} \text{ or } \rho_{2} \text{ is not in its natural range}, \qquad \text{or} \\
&gx > HT, \ gyz \le HT, \text{ and } \rho_{1} \text{ or } \rho_{2} \text{ is not in its natural range}.
\end{aligned}
\end{equation*}
Then, for $2 \le T \le H$,
\begin{equation*}
\Sigma^{+}(\mathcal{B}) \ll \frac{H (\log H)^{6}}{T}.
\end{equation*}
\end{lemma}

\begin{proof}
\proofstep{The configurations with $gx > HT$ and $gyz \le HT$} Fix $(g, y, z)$, $\rho_{1}$, and $x$, and argue as in~\eqref{eq-fixed-rho-one-pair-sum}, with $H + gx \le 2gx$. If $\|\rho_{1}\| > T/(4H)$, then \eqref{eq-fixed-rho-one-pair-sum} and
\begin{equation*}
\sum_{\substack{\rho_{1} \, \in \, \mathcal{R}(q_{1}) \\ \|\rho_{1}\| \, > \, T/(4H)}} F(\rho_{1})^{2} \le 2 \sum_{j \, > \, T q_{1}/(4H)} \frac{q_{1}^{2}}{j^{2}} \le \frac{16 q_{1} H}{T}
\end{equation*}
(if $T q_{1}/(4H) < 1$ the sum is at most $4 q_{1}^{2} < 16 q_{1} H/T$) give, as in the proof of Lemma~\ref{lem-small-q1-range}, a total $\ll H (\log H)^{5}/T$. The condition $\|\rho_{1}\| \le 1/(HT)$ cannot hold, except with equality when $q_{1} = HT$, since $\|\rho_{1}\| \ge 1/q_{1} \ge 1/(HT)$; those at most two values of $\rho_{1}$ have $F(\rho_{1})^{2} \le H^{2} \le 16 q_{1} H/T$, and the same bound applies.

If $\|\rho_{2}\| > T/(4H)$, then $F(\rho_{2}) \le 4H/T$, and by~\eqref{eq-coset-majorant-sum}, as the $\rho_{3}$ are distinct points of a coset of $\mathcal{C}(gx)$ and $gx > H$,
\begin{equation*}
\sum_{(\rho_{2}, \rho_{3})} F(\rho_{2}) F(\rho_{3}) \le \frac{4H}{T} \left(H + 4gx(2 + \log H)\right) \le \frac{20 g x H (2 + \log H)}{T}.
\end{equation*}
If $\|\rho_{2}\| \le 1/(HT)$, then, as the $\rho_{2}$ are distinct points of a coset of $\mathcal{C}(gx)$, whose points are $1/(gx)$ apart, there are at most $2gx/(HT) + 1 \le 3gx/(HT)$ such $\rho_{2}$, each with $F(\rho_{2}) F(\rho_{3}) \le H^{2}$, so their sum is at most $3gxH/T$. In both cases we multiply by $F(\rho_{1})$ and use the bound $\sum_{\rho_{1}} F(\rho_{1}) \le 2 q_{1} (2 + \log H)$ (Lemma~\ref{lem-sums-of-the-majorant}(b)), then sum over $x$ with weight $\kappa(x)^{2}/x^{2}$ and over $(g, y, z)$ with weight $\kappa(g)^{3} \kappa(y)^{2} \kappa(z)^{2}/(g^{3} y^{2} z^{2})$, as in the proof of Lemma~\ref{lem-small-q1-range}. The total is $\ll H (\log H)^{6}/T$.

\proofstep{The configurations with $gx \le HT$} Here we use the counting argument of Appendix~\ref{app-the-third-centered-sum}. Fix $(g, y, z)$ and a power of two $X$, and consider the configurations with $x \in [X, 2X)$; as $gx \le HT \le H^{2}$, there are at most $3 \log H$ values of $X$, and $\kappa(x) \le \kappa_{*}$. Put, as in Appendix~\ref{app-the-third-centered-sum},
\begin{equation*}
K = \kappa(g)^{3} \kappa(y)^{2} \kappa(z)^{2}.
\end{equation*}
For $\delta_{1}, \delta_{2}, \delta_{3} \in \{2^{-1}, 2^{-2}, \ldots\}$ let $\delta_{j}$ be the dyadic size of $\rho_{j}$, so that $\delta_{j}/2 < \|\rho_{j}\| \le \delta_{j}$ and $F(\rho_{j}) \le \min\{H, 2/\delta_{j}\}$. There are at most $2 q_{1} \delta_{1}$ elements $\rho_{1} \in \mathcal{R}(q_{1})$ with $\|\rho_{1}\| \le \delta_{1}$. Given $\rho_{1}$, Lemma~\ref{lem-adding-fractions-count} bounds the number of pairs $(x, \rho_{2})$ with $x \in [X, 2X)$ and $\|\rho_{2}\| \le \delta_{2}$ by $12 g X^{2} \delta_{2}$, since $x \ge z$; the same lemma with the indices $2$ and $3$ exchanged bounds the number of pairs $(x, \rho_{3})$ with $\|\rho_{3}\| \le \delta_{3}$ by $12 g X^{2} \delta_{3}$, since $x \ge y$. As in~\eqref{eq-small-moduli-box-weight}, the configurations with $\|\rho_{1}\| \le \delta_{1}$ and $\|\rho_{i}\| \le \delta_{i}$, for $i = 2$ or $i = 3$, have total weight at most $24 K \kappa_{*}^{2} \delta_{1} \delta_{i}/(gyz)$. With
\begin{equation}
\label{eq-def-bad-terms-box-weights}
\begin{aligned}
\chi_{1}(\delta) &:= \delta \min\{H, 2/\delta\} = \min\{H\delta, 2\}, \\
\chi_{2}(\delta) &:= \delta \min\{H, 2/\delta\}^{2} = \min\{H^{2}\delta, 4/\delta\},
\end{aligned}
\end{equation}
which are the functions $\chi_{1}$ and $\chi_{2}$ of Appendix~\ref{app-the-third-centered-sum}, we sort the configurations by the smallest of the $\|\rho_{j}\|$.

If $\|\rho_{1}\|$ is smallest, then $F(\rho_{3}) \le 2 F(\rho_{2})$, the product of the $F(\rho_{j})$ is at most
\begin{equation*}
2 \min\{H, 2/\delta_{1}\} \min\{H, 2/\delta_{2}\}^{2},
\end{equation*}
and $\delta_{1} \le \delta_{2}$. A configuration of $\mathcal{B}$ has $\|\rho_{2}\| > T/(4H)$, so $\delta_{2} > T/(4H)$, or $\|\rho_{1}\| \le 1/(HT)$, so $\delta_{1} < 2/(HT)$ (if $\|\rho_{2}\| \le 1/(HT)$ then also $\|\rho_{1}\| \le 1/(HT)$). The sums over powers of two $\delta$ and $\delta'$ satisfy
\begin{equation}
\label{eq-bad-terms-box-weight-sums}
\begin{aligned}
\sum_{\delta' \, \le \, \delta} \chi_{1}(\delta') &\le 4 + \frac{2 \log^{+}(H\delta)}{\log 2}, \\
\sum_{\delta} \chi_{2}(\delta) &\le 11H,
\end{aligned}
\end{equation}
with $\log^{+}$ as in Subsection~\ref{subsec-tools}: in the first, the terms with $H\delta' < 2$ add up to less than $4$, and the others number at most $(\log^{+}(H\delta))/\log 2$; in the second, the terms with $\delta \le 2/H$ add up to at most $4H$, and so do the others. So we get
\begin{equation*}
\begin{aligned}
&\sum_{\delta_{2} \, > \, T/(4H)} \chi_{2}(\delta_{2}) \sum_{\delta_{1} \, \le \, \delta_{2}} \chi_{1}(\delta_{1}) \le \sum_{\delta_{2} \, > \, T/(4H)} \frac{4}{\delta_{2}} \left(4 + \frac{2 \log^{+}(H\delta_{2})}{\log 2}\right) \ll \frac{H \log T}{T}, \\
&\sum_{\delta_{1} \, < \, 2/(HT)} \chi_{1}(\delta_{1}) \sum_{\delta_{2}} \chi_{2}(\delta_{2}) \le \frac{4}{T} \cdot 11 H.
\end{aligned}
\end{equation*}
If $\|\rho_{2}\|$ is smallest, the same holds with the indices $1$ and $2$ exchanged, the bound on the weight of a box being symmetric in $\delta_{1}, \delta_{2}$.

If $\|\rho_{3}\|$ is smallest, then $\|\rho_{1}\|/2 \le \|\rho_{2}\| \le 2 \|\rho_{1}\|$, so $F(\rho_{2}) \le 2 F(\rho_{1})$ and the product is at most
\begin{equation*}
2 \min\{H, 2/\delta_{1}\}^{2} \min\{H, 2/\delta_{3}\},
\end{equation*}
with $\delta_{3} \le \delta_{1}$; we use the boxes in $(\delta_{1}, \delta_{3})$. A configuration of $\mathcal{B}$ now has $\delta_{1} > T/(8H)$ or $\delta_{1} < 4/(HT)$, and
\begin{equation*}
\begin{aligned}
&\sum_{\delta_{1} \, > \, T/(8H)} \chi_{2}(\delta_{1}) \sum_{\delta_{3} \, \le \, \delta_{1}} \chi_{1}(\delta_{3}) \ll \frac{H \log T}{T}, \\
&\sum_{\delta_{1} \, < \, 4/(HT)} \chi_{2}(\delta_{1}) \sum_{\delta_{3} \, \le \, \delta_{1}} \chi_{1}(\delta_{3}) \le \sum_{\delta_{1} \, < \, 4/(HT)} 2 H^{3} \delta_{1}^{2} \ll \frac{H}{T^{2}}.
\end{aligned}
\end{equation*}

So for given $(g, y, z, X)$ the configurations of $\mathcal{B}$ contribute $\ll K \kappa_{*}^{2} H (\log T)/(T gyz)$. Summing over at most $3 \log H$ values of $X$ and over $(g, y, z)$ by Lemma~\ref{lem-kappa-sums}(a), they contribute
\begin{equation*}
\ll H (\log H)^{4} (\log_{2} H)^{2} (\log T)/T \ll H (\log H)^{6}/T,
\end{equation*}
since $T \le H$.
\end{proof}

The same proof gives $\Sigma^{+}(\mathcal{B}') \ll H (\log H)^{6}/T$ for the set $\mathcal{B}'$ of configurations with $gx \le HT$ or $gyz \le HT$ in which $\rho_{1}$ or $\rho_{2}$ lies outside the narrower range
\begin{equation*}
\frac{16}{HT} < \|\rho\| \le \frac{T}{64H};
\end{equation*}
only the constants change. The one new case is $gx > HT$, $gyz \le HT$, and $\|\rho_{1}\| \le 16/(HT)$: as $\|\rho_{1}\| \ge 1/q_{1}$, such $\rho_{1}$ exist only if $q_{1} \ge HT/16$, they number at most $32 q_{1}/(HT) \le 32$, as $\rho_{1} \ne 0$, and each has $F(\rho_{1})^{2} \le H^{2} \le 16 q_{1} H/T$. In particular, if each of $\rho_{1}$ and $\rho_{2}$ is restricted to a range that contains $16/(HT) < \|\rho\| \le T/(64H)$, then, among the configurations with $gx \le HT$ or $gyz \le HT$, the sum changes by $O(H (\log H)^{6}/T)$, since every configuration in which the restricted and the natural ranges disagree lies in $\mathcal{B}'$. This replaces~\cite[Lemme~4.1]{DEL2026}, whose bound is $H (\log H)^{8}/T$.

\begin{lemma}
\label{lem-x-close-to-z}
The configurations with $g \le T$, $gx \le HT$, $x \le z T^{4}$, and $\rho_{1}, \rho_{2}$ in their natural ranges satisfy
\begin{equation*}
\Sigma^{+} \ll H \log H (\log T)^{5}
\end{equation*}
for $2 \le T \le H$.
\end{lemma}

\begin{proof}
Write $\rho_{j} = a_{j}/q_{j}$ as above. A configuration is determined by $(g, z, x, y, a_{1}, a_{2})$. Fix $g$, $z$, powers of two $X \ge Y \ge Z$ with $z \in [Z, 2Z)$, $X \le 2zT^{4}$, and powers of two $A_{1}, A_{2}$, and consider the configurations with $x \in [X, 2X)$, $y \in [Y, 2Y)$, and $|a_{j}| \in [A_{j}, 2A_{j})$. Put $Q_{1} = gYZ$ and $Q_{2} = gXZ$, so that $q_{j} \in [Q_{j}, 4Q_{j})$, and
\begin{equation*}
F(\rho_{j}) \le \min\{H, q_{j}/|a_{j}|\} \le \min\{H, 4Q_{j}/A_{j}\} \qquad (j = 1, 2),
\end{equation*}
while $F(\rho_{3}) \le H$. Hence, summing over the at most $4 A_{1} A_{2}$ pairs $(a_{1}, a_{2})$,
\begin{equation*}
\sum_{a_{1}, a_{2}} F(\rho_{1}) F(\rho_{2}) F(\rho_{3}) \le 64 H Q_{1} Q_{2}.
\end{equation*}
Given $(a_{1}, a_{2})$, the condition $\rho_{1} + \rho_{2} + \rho_{3} = 0$ implies $a_{1} x + a_{2} y \equiv 0 \bmod{z}$, and $a_{1}$ and $a_{2}$ are coprime to $z$, as $z$ divides $q_{1}$ and $q_{2}$. So for given $y$ the integer $x$ lies in one residue class modulo $z$, and there are at most $X/z + 1 \le 2X/Z$ values of $x$; likewise, for given $x$ there are at most $Y/z + 1 \le 2Y/Z$ values of $y$, as $Y \ge Z$. We bound $\kappa(x)^{2} \kappa(y)^{2} \le (\kappa(x)^{4} + \kappa(y)^{4})/2$, count $y$ for given $x$ in the part with $\kappa(x)^{4}$ and $x$ for given $y$ in the part with $\kappa(y)^{4}$, and use $\sum_{n < 2N} \kappa(n)^{4} \ll N$ (as $\kappa(n)^{4} = \sum_{d \mid n} h(d)$ with $h$ multiplicative, supported on squarefree $d$, and $0 \le h(p) = (1 + 1/(p - 1))^{4} - 1 \le 15/(p - 1) \le 30/p$). This gives
\begin{equation*}
\sum_{x, y} \frac{\kappa(x)^{2} \kappa(y)^{2}}{x^{2} y^{2}} \le \frac{1}{2 X^{2} Y^{2}} \left(\frac{2Y}{Z} \sum_{x \, < \, 2X} \kappa(x)^{4} + \frac{2X}{Z} \sum_{y \, < \, 2Y} \kappa(y)^{4}\right) \ll \frac{1}{XYZ}.
\end{equation*}
As $\rho_{j}$ is in its natural range,
\begin{equation*}
|a_{j}| = q_{j} \|\rho_{j}\| \in \left(\frac{Q_{j}}{HT}, \frac{4 Q_{j} T}{H}\right],
\end{equation*}
so there are $O(\log T)$ values of each $A_{j}$. Since $Q_{1} Q_{2}/(XYZ) = g^{2} Z \le g^{2} z$, the configurations with given $(g, z, X, Y)$ contribute
\begin{equation*}
\ll \frac{\kappa(g)^{3} \kappa(z)^{2}}{g^{3} z^{2}} \cdot H (\log T)^{2} g^{2} z = \frac{\kappa(g)^{3} \kappa(z)^{2}}{gz} H (\log T)^{2}.
\end{equation*}
There are $O((\log T)^{2})$ pairs $(X, Y)$ with $Z \le Y \le X \le 2zT^{4}$. Finally
\begin{equation*}
\begin{aligned}
\sum_{g \, \le \, T} \frac{\mu(g)^{2} \kappa(g)^{3}}{g} &\le \prod_{p \, \le \, T} \left(1 + \frac{\kappa(p)^{3}}{p}\right) \ll \log T, \\
\sum_{z \, \le \, HT} \frac{\kappa(z)^{2}}{z} &\ll \log H,
\end{aligned}
\end{equation*}
as $z \le x \le HT$.
\end{proof}

This is~\cite[Lemme~4.3]{DEL2026}, there with the bound $H \log H (\log_{2} H)^{2} (\log T)^{5}$, which comes from the bound $\kappa(n) \ll \log_{2} H$ for $n = x$ and $n = y$; here the mean value of $\kappa^{4}$ is used instead, and for this reason the error term of Theorem~\ref{thm-third-reduced-residue-asymptotic} has $(\log_{2} H)^{10}$ where that of~\cite[Section~4.7]{DEL2026} has $(\log_{2} H)^{12}$.

The proof used the condition $x \le zT^{4}$ only to show that, for given $(g, z)$, there are $O((\log T)^{2})$ admissible pairs $(X, Y)$. So it gives the same bound for any set of configurations with $g \le T$, $gx \le HT$, $z \le y \le x$, $z \le HT$, $\rho_{1}, \rho_{2}$ in their natural ranges, and $O((\log T)^{2})$ pairs $(X, Y)$ for each $(g, z)$.

The oscillation of $\mu(g)$ for $g > T$ is used through the next lemma. Unlike Lemma~\ref{lem-twisted-mobius-sums}, it depends on $m$ only through $\log m$; this is what allows us to bound the sum over $g$ for each choice of the other variables, with no average over them.

\begin{lemma}
\label{lem-twisted-mobius-uniform}
Let $K \ge 1$ and $A > 0$, and let $f$ be a multiplicative function with $|f(p) - 1| \le K/p$ for every prime $p$. For an integer $m \ge 1$ put $P = \max\{\log m, e^{3}\}$ (a number, not the primorial $P(y)$). Then, uniformly for $m \ge 1$ and real $t \ge 4$,
\begin{equation*}
\sum_{\substack{g \, < \, t \\ (g, m) \, = \, 1}} \mu(g) f(g) \ll_{K, A} t \, (\log P)^{e} \left(\frac{1}{\mathcal{L}(t)^{A}} + \exp\left(-\frac{\log t}{2 \log P}\right)\right).
\end{equation*}
\end{lemma}

\begin{proof}
Let $\beta$ be the multiplicative function with $\beta(p^{k}) = 1$ if $p \mid m$ and $\beta(p^{k}) = 1 - f(p)$ if $p \nmid m$, for $k \ge 1$. Comparing values at prime powers, $(\beta * \mu)(g) = \mu(g) f(g)$ if $(g, m) = 1$ and $(\beta * \mu)(g) = 0$ otherwise. Hence, with $\widetilde{M}(u) = \sum_{n < u} \mu(n)$, the sum is
\begin{equation*}
\sum_{d \, < \, t} \beta(d) \widetilde{M}(t/d).
\end{equation*}

Put $\sigma = 1/\log P$, so that $0 < \sigma \le 1/3$, and
\begin{equation*}
B = \sum_{d} |\beta(d)| d^{\sigma - 1}.
\end{equation*}
For $d \le \sqrt{t}$ we have $t/d \ge \sqrt{t} \ge 2$ and $\mathcal{L}(t/d) \ge \mathcal{L}(t)^{1/\sqrt{2}}$, so~\eqref{eq-mobius-prime-number-theorem}, with $\sqrt{2} A$ in place of $A$ (and $\widetilde{M}(u) = M(u) + O(1)$), gives $\widetilde{M}(t/d) \ll_{A} (t/d) \mathcal{L}(t)^{-A}$; these $d$ contribute
\begin{equation*}
\ll_{A} t \mathcal{L}(t)^{-A} \sum_{d} \frac{|\beta(d)|}{d} \le t \mathcal{L}(t)^{-A} B.
\end{equation*}
For $d > \sqrt{t}$ we use $|\widetilde{M}(t/d)| \le t/d$ and
\begin{equation*}
\sum_{d \, > \, \sqrt{t}} \frac{|\beta(d)|}{d} \le (\sqrt{t})^{-\sigma} \sum_{d} \frac{|\beta(d)|}{d^{1 - \sigma}} = \exp\left(-\frac{\log t}{2 \log P}\right) B.
\end{equation*}
It remains to show that $B \ll_{K} (\log P)^{e}$. By multiplicativity, with $u_{p} = p^{\sigma - 1} \le 2^{-2/3} < 2/3$,
\begin{equation*}
B = \prod_{p \, \mid \, m} \frac{1}{1 - u_{p}} \prod_{p \, \nmid \, m} \left(1 + |1 - f(p)| \frac{u_{p}}{1 - u_{p}}\right) \le \prod_{p \, \mid \, m} \frac{1}{1 - u_{p}} \prod_{p} \left(1 + \frac{3K}{p^{5/3}}\right).
\end{equation*}
The second product is $O_{K}(1)$. For $0 \le u \le 2/3$ we have $-\log(1 - u) \le u + 2u^{2}$, and
\begin{equation*}
\sum_{p} u_{p}^{2} \le \sum_{p} p^{-4/3} \ll 1.
\end{equation*}
If $p \le P$, then $u_{p} = p^{\sigma}/p \le P^{\sigma}/p = e/p$. If $p > P$, then $u_{p} \le P^{\sigma - 1} = e/P$, and $m$ has at most $(\log m)/\log P \le P/\log P$ prime factors $p > P$. By Lemma~\ref{lem-mertens-product-elementary}, as $1/p \le -\log(1 - 1/p)$,
\begin{equation}
\label{eq-reciprocal-primes-upper-bound}
\sum_{p \, \le \, y} \frac{1}{p} \le \log_{2} y + \log 15 \qquad (y \ge 3).
\end{equation}
Hence
\begin{equation*}
\sum_{p \, \mid \, m} -\log(1 - u_{p}) \le e \sum_{p \, \le \, P} \frac{1}{p} + \frac{P}{\log P} \cdot \frac{e}{P} + O(1) \le e \log_{2} P + O(1),
\end{equation*}
and $B \ll_{K} (\log P)^{e}$.
\end{proof}

The next lemma is Lemma~\ref{lem-adding-fractions-count} with the integer $g$ replaced by a real scale; such a scale is what remains of $g$ after a partial summation over $g$.

\begin{lemma}
\label{lem-adding-fractions-real}
Let $u, v \ge 1$ be coprime integers, let $a$ be an integer, and let $X \ge 1$ and $\Delta > 0$. Consider the pairs of integers $(x, b)$ with $x \in [X, 2X)$, $x \ge v$, $(x, v) = 1$, $b \ne 0$, $(b, x) = 1$, $v \mid a x + b u$, and $|b| \le \Delta x v$. There are at most $12 X^{2} \Delta$ of them.
\end{lemma}

\begin{proof}
Fix an integer $r$ with $u r \equiv -a \bmod{v}$. Then $u b \equiv u r x \bmod{v}$, so $b = r x + k v$ for an integer $k$, and $b/(xv) = r/v + k/x$. Since $b \equiv k v \bmod{x}$ and $(b, x) = (v, x) = 1$, we have $(k, x) = 1$. Distinct pairs $(x, b)$ give distinct pairs $(x, k)$, hence distinct rationals $k/x$ in lowest terms with $x \in [X, 2X)$, any two of which differ by at least $1/(x x') > 1/(4X^{2})$. They lie in the interval $|k/x + r/v| \le \Delta$, of length $2\Delta$, so there are at most $8 X^{2} \Delta + 1$ of them. If there is one, then
\begin{equation*}
\Delta \ge \frac{|b|}{xv} \ge \frac{1}{xv} \ge \frac{1}{x^{2}} > \frac{1}{4X^{2}},
\end{equation*}
as $x \ge v$; so $8 X^{2} \Delta + 1 < 12 X^{2} \Delta$.
\end{proof}

\begin{lemma}
\label{lem-large-g}
Let $T = \exp(150 (\log_{2} H)^{2})$, and let $\mathcal{G}$ be the set of configurations with $g > T$, with $\rho_{1}, \rho_{2}$ in their natural ranges, and with either $gx \le HT$, or $gx > HT$ and $H/T < gyz \le HT$. Let $\mathcal{G}'$ be $\mathcal{G}$ or any subset of $\mathcal{G}$ cut out by any combination of the conditions $gx \le HT$ or $gx > HT$; $gyz > HT$ or $H/T < gyz \le HT$; $x \le z T^{4}$ or $x > z T^{4}$. Then
\begin{equation}
\label{eq-large-g}
\sum_{\mathcal{G}'} W(g, x, y, z) E(\rho_{1}) E(\rho_{2}) E(\rho_{3}) \ll \frac{H}{(\log H)^{29}}.
\end{equation}
\end{lemma}

This is~\cite[Lemme~4.4]{DEL2026}, there with the bound $H (\log H)^{4}/\mathcal{L}(T) + H (\log H)^{8}/T$ and a wider range of $T$; the bound~\eqref{eq-large-g} is stronger because Lemma~\ref{lem-twisted-mobius-uniform} exploits the size of $T$.

\begin{proof}
We may suppose that $H$ is large. Then $T \le H^{1/10}$ and $\log(T/2) \ge 144 (\log_{2} H)^{2}$.

\proofstep{The configurations with $x$ very large} Let $X_{0} = \exp(120 \log H \log_{2} H)$. The configurations of $\mathcal{G}$ with $x > X_{0}$ have $gx > HT$, hence $gyz \le HT$; we bound them in absolute value, as in the large-moduli step of the proof of Theorem~\ref{thm-third-reduced-residue-sum}, with $x$ in place of $m_{1}$: by~\eqref{eq-fixed-rho-one-pair-sum} with $H + gx \le 2gx$, \eqref{eq-majorant-mean-square}, \eqref{eq-de-la-breteche-weight-bound}, and Lemma~\ref{lem-kappa-sums}(a), these configurations contribute at most
\begin{equation*}
2^{7} H (2 + \log H) \sum_{g \, \mid \, Q} \frac{\kappa(g)^{3}}{g} \sum_{y \, \mid \, Q} \frac{\kappa(y)^{2}}{y} \sum_{z \, \mid \, Q} \frac{\kappa(z)^{2}}{z} \sum_{\substack{x \, \mid \, Q \\ x \, > \, X_{0}}} \frac{\kappa(x)^{2}}{x} \ll H (\log H)^{4} R,
\end{equation*}
where $R$ is the last sum. With $\sigma = 1/(3 \log H)$, so that $p^{\sigma} \le e$ for $p \le H^{3}$, Rankin's method gives
\begin{equation*}
R \le X_{0}^{-\sigma} \prod_{p \, \le \, H^{3}} \left(1 + \frac{\kappa(p)^{2}}{p^{1 - \sigma}}\right) \le (\log H)^{-40} \exp\Bigl(e \sum_{p \, \le \, H^{3}} \frac{\kappa(p)^{2}}{p}\Bigr) \ll (\log H)^{e - 40}.
\end{equation*}
The last step is by~\eqref{eq-reciprocal-primes-upper-bound}, as $\kappa(p)^{2} \le 1 + 3/(p - 1)$ and $\sum_{p} 1/(p (p - 1)) \le 1$. So the configurations with $x > X_{0}$ contribute $O(H (\log H)^{-33})$, and this holds for every subset of them. From now on $x \le X_{0}$.

\proofstep{Fixing everything but $g$} Write $\rho_{j} = a_{j}/q_{j}$ with $|a_{j}| < q_{j}/2$, as at the start of this subsection. A configuration is determined by $(g, x, y, z, a_{1}, a_{2})$, and $a_{3} := -(a_{1} x + a_{2} y)/z$ is a nonzero integer such that $\rho_{3} = a_{3}/q_{3}$; as $\|\rho_{1}\|, \|\rho_{2}\| \le T/(4H)$, the real numbers $a_{1}/q_{1}$, $a_{2}/q_{2}$, $a_{3}/q_{3}$ add up to $0$ and have absolute values $\|\rho_{1}\|, \|\rho_{2}\|, \|\rho_{3}\|$. The conditions on $(g, x, y, z, a_{1}, a_{2})$ are of two kinds. Those not involving $g$: $x, y, z$ squarefree and pairwise coprime, $xyz \mid Q$, $(x, y, z) \in D(\iota)$ (so that $x \ge y \ge z$), $(a_{1}, yz) = (a_{2}, xz) = (a_{3}, xy) = 1$, and $z \mid a_{1} x + a_{2} y$, together with $x \le z T^{4}$ or $x > z T^{4}$ if $\mathcal{G}'$ requires it. Those involving $g$: $g$ squarefree and coprime to
\begin{equation*}
m := |a_{1} a_{2} x y z (a_{1} x + a_{2} y)|,
\end{equation*}
which expresses $(g, xyz) = 1$ and $(a_{j}, g) = 1$ for $j = 1, 2, 3$; and $g$ in the intersection of the intervals given by $g > T$, by the natural ranges
\begin{equation*}
\frac{4H|a_{j}|}{Tyz} \le g < \frac{HT|a_{j}|}{yz}
\end{equation*}
for $j = 1$ (and the same with $xz$ for $j = 2$), and by those of the conditions $gx \le HT$, $gx > HT$, $gyz > HT$, $H/T < gyz \le HT$ that define $\mathcal{G}'$ (the set $\mathcal{G}$ itself is the union of two such sets, according as $gx \le HT$ or $gx > HT$). The condition $g \mid Q$ holds automatically, since $g \le HT < H^{3}$. In every configuration $g \le HT$: if $gx > HT$ then $gyz \le HT$.

Fix a power of two $G \in (T/2, HT]$ and restrict $g$ to $[G, 2G)$; there are $O(\log H)$ values of $G$. Then, for fixed $(x, y, z, a_{1}, a_{2})$, the admissible $g$ are the squarefree $g$ coprime to $m$ in an interval $[G', G'')$ with $T \le G' \le G'' \le 2G$, and the sum of the values of the configurations over them is
\begin{equation*}
\frac{1}{(\phi(x) \phi(y) \phi(z))^{2}} \sum_{G' \, \le \, g \, < \, G''} \mu(g) c(g) \Psi(g),
\end{equation*}
where
\begin{equation*}
\begin{aligned}
c(g) &:= \mu(g)^{2} \frac{g^{3}}{\phi(g)^{3}} \mathbf{1}_{(g, m) = 1}, \\
\Psi(t) &:= t^{-3} E(\alpha_{1}(t)) E(\alpha_{2}(t)) E(\alpha_{3}(t)),
\end{aligned}
\end{equation*}
with
\begin{equation*}
\begin{aligned}
\alpha_{1}(t) &= \frac{a_{1}}{tyz}, \\
\alpha_{2}(t) &= \frac{a_{2}}{txz}, \\
\alpha_{3}(t) &= \frac{a_{3}}{txy} = -\alpha_{1}(t) - \alpha_{2}(t).
\end{aligned}
\end{equation*}
Put $\alpha_{j} = \alpha_{j}(G)$ and $F_{j} = F(\alpha_{j})$. If $[G', G'')$ is not empty, then $\rho_{1}$ is in its natural range for some $g \in [G, 2G)$, and $|\alpha_{1}(g)| \in (|\alpha_{1}|/2, |\alpha_{1}|]$, so $1/(HT) < |\alpha_{1}| \le T/(2H)$; likewise for $\alpha_{2}$, and $|\alpha_{3}| \le T/H \le 1/2$. For $t \in [G, 2G]$ we have $|\alpha_{j}(t)| \in [|\alpha_{j}|/2, |\alpha_{j}|]$, so $F_{j} \le F(\alpha_{j}(t)) \le 2F_{j}$.

\proofstep{Partial summation in $g$} Let
\begin{equation*}
M_{m}(t) = \sum_{g \, < \, t} \mu(g) c(g).
\end{equation*}
We have $\mu(g) c(g) = \mu(g) f(g) \mathbf{1}_{(g, m) = 1}$ with $f(p) = (1 - 1/p)^{-3}$, and $|f(p) - 1| \le 14/p$. All the factors of $m$ are at most $(HT)^{3} X_{0}$ in absolute value (for instance $|a_{1} x + a_{2} y| = |a_{3}| z \le q_{3} z$), so $\log m \le 1300 \log H \log_{2} H$, and $P := \max\{\log m, e^{3}\}$ satisfies $\log P \le 2 \log_{2} H$. For $t \in [G', G'']$ we have $T/2 \le t \le 2HT$, so $\mathcal{L}(t) \ge \mathcal{L}(T/2) \ge (\log H)^{12}$ and $(\log t)/(2 \log P) \ge 36 \log_{2} H$. Lemma~\ref{lem-twisted-mobius-uniform}, with $K = 14$ and $A = 4$, gives
\begin{equation*}
|M_{m}(t)| \le \theta \, t \qquad (G' \le t \le G''),
\end{equation*}
where $\theta := C_{0} (\log_{2} H)^{3} (\log H)^{-36}$ with an absolute constant $C_{0}$, uniformly in $(x, y, z, a_{1}, a_{2})$. By partial summation,
\begin{equation*}
\sum_{G' \, \le \, g \, < \, G''} \mu(g) c(g) \Psi(g) = M_{m}(G'') \Psi(G'') - M_{m}(G') \Psi(G') - \int_{G'}^{G''} M_{m}(t) \Psi'(t) \, dt.
\end{equation*}
For real $\alpha$,
\begin{equation*}
E'(\alpha) = 2\pi i \sum_{h \, \le \, H} h e(h\alpha),
\end{equation*}
and partial summation with $|\sum_{h \le k} e(h\alpha)| \le F(\alpha)$ gives $|E'(\alpha)| \le 4\pi H F(\alpha)$; also $|E(\alpha)| \le F(\alpha)$. Since $\alpha_{j}'(t) = -\alpha_{j}(t)/t$ and $|\alpha_{j}(t)| F(\alpha_{j}(t)) \le 1$,
\begin{equation*}
\begin{aligned}
|\Psi'(t)| & \le \frac{3 F(\alpha_{1}(t)) F(\alpha_{2}(t)) F(\alpha_{3}(t))}{t^{4}} + \frac{4\pi H}{t^{4}} \sum_{j \, = \, 1}^{3} \prod_{i \, \ne \, j} F(\alpha_{i}(t)) \\
& \le \frac{24 F_{1} F_{2} F_{3} + 16\pi H (F_{2} F_{3} + F_{1} F_{3} + F_{1} F_{2})}{G^{4}}
\end{aligned}
\end{equation*}
for $t \in [G, 2G]$, and $|\Psi(t)| \le 8 F_{1} F_{2} F_{3}/G^{3}$ there. With $|M_{m}(t)| \le 2\theta G$ and $G'' - G' \le G$, and $F_{1} F_{2} F_{3} \le H F_{1} F_{2}$, the sum over $g$ is at most
\begin{equation}
\label{eq-large-g-after-partial-summation}
\frac{200 \, \theta H}{G^{2}} \cdot \frac{\kappa(x)^{2} \kappa(y)^{2} \kappa(z)^{2}}{x^{2} y^{2} z^{2}} \left(F_{2} F_{3} + F_{1} F_{3} + F_{1} F_{2}\right).
\end{equation}
This bound does not depend on the interval $[G', G'')$, so it holds for every $\mathcal{G}'$.

\proofstep{Counting the tuples} Fix $G$, $y$, $z$, and a power of two $X$, and sum~\eqref{eq-large-g-after-partial-summation} over the tuples $(x, a_{1}, a_{2})$ with $x \in [X, 2X)$ for which $[G', G'')$ is not empty; we drop all conditions on these tuples except those used below. We have $\kappa(x) \le \kappa(Q) \ll \log H$ by~\eqref{eq-kappa-sums-reminder}. For powers of two $\delta_{1}, \delta_{2}, \delta_{3} \le 1$, sizes as in the proof of Lemma~\ref{lem-short-and-long-a}, we say that $\alpha_{j}$ has size $\delta_{j}$ if $\delta_{j}/2 < |\alpha_{j}| \le \delta_{j}$; then $F_{j} \le \min\{H, 2/\delta_{j}\}$. There are at most $2 \delta_{1} G yz$ integers $a_{1} \ne 0$ with $|\alpha_{1}| \le \delta_{1}$. Given $a_{1}$, Lemma~\ref{lem-adding-fractions-real} with $(u, v, a, b) = (y, z, a_{1}, a_{2})$ and $\Delta = \delta_{2} G$ shows that at most $12 X^{2} \delta_{2} G$ pairs $(x, a_{2})$ have $|\alpha_{2}| = |a_{2}|/(Gxz) \le \delta_{2}$, since $x \ge z$; and with $(u, v, a, b) = (z, y, a_{1}, a_{3})$ and $\Delta = \delta_{3} G$, at most $12 X^{2} \delta_{3} G$ pairs $(x, a_{3})$ have $|\alpha_{3}| \le \delta_{3}$, since $x \ge y$, the pair $(x, a_{3})$ determining $a_{2}$. So for $i \in \{2, 3\}$ the tuples with $|\alpha_{1}| \le \delta_{1}$ and $|\alpha_{i}| \le \delta_{i}$ number at most $24 G^{2} yz X^{2} \delta_{1} \delta_{i}$, and the factor before the bracket in~\eqref{eq-large-g-after-partial-summation} is
\begin{equation*}
\ll \frac{\theta H (\log H)^{2} \kappa(y)^{2} \kappa(z)^{2}}{G^{2} X^{2} y^{2} z^{2}}
\end{equation*}
for each. So the contribution of any set of tuples in which $\alpha_{1}$ has size $\delta_{1}$ and $\alpha_{i}$ has size $\delta_{i}$ is
\begin{equation}
\label{eq-large-g-box}
\ll \theta H (\log H)^{2} \frac{\kappa(y)^{2} \kappa(z)^{2}}{yz} \, \delta_{1} \delta_{i} \max\left(F_{2} F_{3} + F_{1} F_{3} + F_{1} F_{2}\right),
\end{equation}
the maximum over the tuples of the set (an empty set contributes nothing). With $\chi_{1}$ and $\chi_{2}$ as in~\eqref{eq-def-bad-terms-box-weights}, we sort the tuples by the smallest of $|\alpha_{1}|, |\alpha_{2}|, |\alpha_{3}|$, and apply this to the tuples of each of the three kinds separately; recall that $\alpha_{1} + \alpha_{2} + \alpha_{3} = 0$, so the two largest are within a factor $2$ of each other.

If $|\alpha_{1}|$ is smallest, then $F_{3} \le 2F_{2}$, the bracket is at most $2F_{2}^{2} + 3F_{1} F_{2}$, and the sizes satisfy $\delta_{1} \le \delta_{2}$; we use $i = 2$. If $|\alpha_{2}|$ is smallest, then $F_{3} \le 2F_{1}$, the bracket is at most $2F_{1}^{2} + 3F_{1} F_{2}$, $\delta_{2} \le \delta_{1}$, and we use $i = 2$. If $|\alpha_{3}|$ is smallest, then $F_{2} \le 2F_{1}$, the bracket is at most $2F_{1}^{2} + 3F_{1} F_{3}$, $\delta_{3} \le \delta_{1}$, and we use $i = 3$. In each case $\delta_{1} \delta_{i}$ times the bracket is at most
\begin{equation*}
2 \delta' \chi_{2}(\delta) + 3 \chi_{1}(\delta) \chi_{1}(\delta'),
\end{equation*}
where $\delta \in \{\delta_{1}, \delta_{2}\}$ is the size of the larger of the two, which lies in $(1/(HT), T/H]$, and $\delta' \le \delta$ is the other. Now $\sum_{\delta' \le \delta} \delta' \le 2\delta$, and, as $H\delta \le T$, \eqref{eq-bad-terms-box-weight-sums} gives
\begin{equation*}
\sum_{\delta' \, \le \, \delta} \chi_{1}(\delta') \le 4 + \frac{2 \log T}{\log 2};
\end{equation*}
in particular $\sum_{\delta \le T/H} \chi_{1}(\delta)$ obeys the same bound, while, as the terms with $H\delta < 2$ add up to less than $6$ and the others number at most $(\log T)/\log 2$,
\begin{equation*}
\sum_{\delta \, \le \, T/H} \delta \chi_{2}(\delta) = \sum_{\delta \, \le \, T/H} \min\{H^{2} \delta^{2}, 4\} \le 6 + \frac{4 \log T}{\log 2}.
\end{equation*}
So the sum of~\eqref{eq-large-g-box} over all boxes and the three cases is
\begin{equation*}
\ll \theta H (\log H)^{2} (\log T)^{2} \frac{\kappa(y)^{2} \kappa(z)^{2}}{yz}.
\end{equation*}

\proofstep{Summing up} By Lemma~\ref{lem-kappa-sums}(a), $\sum_{y \mid Q} \kappa(y)^{2}/y \ll \log H$, and likewise for $z$. There are $O(\log H)$ values of $G$, and $O(\log X_{0}) = O(\log H \log_{2} H)$ values of $X$, as $x \le X_{0}$. With $\log T \ll (\log_{2} H)^{2}$, the configurations of $\mathcal{G}'$ with $x \le X_{0}$ contribute
\begin{equation*}
\ll \theta H (\log H)^{6} (\log_{2} H) (\log T)^{2} \ll H (\log H)^{-30} (\log_{2} H)^{8} \ll \frac{H}{(\log H)^{29}}.
\end{equation*}
Adding the $O(H (\log H)^{-33})$ from the configurations with $x > X_{0}$ gives~\eqref{eq-large-g}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop-seven-ranges}(a)}
\label{subsec-proof-of-prop-seven-ranges-a}

We first evaluate $V(g, x, y, z)$, the sum of Subsection~\ref{subsec-the-moduli-and-the-main-idea}, when $q_{1}$ and $gx$ are large; this is~\cite[(3.4)]{DEL2026}, with a smaller error term.

\begin{lemma}
\label{lem-inner-sum-range-a}
Let $H \ge 3$, let $g, x, y, z$ be positive integers with $gxyz$ squarefree, and suppose that $q_{1} = gyz \ge 3$ and $gx \ge 3$. Then
\begin{equation*}
V(g, x, y, z) = H g \phi(g) \phi_{2}(g) \phi(xyz) + O\left(H^{2} (\log H)^{2} \left(2^{\omega(q_{1})} gx + 2^{\omega(x)} 3^{\omega(g)} q_{1}\right)\right).
\end{equation*}
\end{lemma}

\begin{proof}
\proofstep{The congruence} Let $q_{2} = gxz$ and $q_{3} = gxy$, and let $(a_{1}, q_{1}) = (a_{2}, q_{2}) = 1$. Then $a_{1}/q_{1} + a_{2}/q_{2} = u/(gxyz)$ with $u = a_{1} x + a_{2} y$, and
\begin{equation*}
\begin{aligned}
(u, x) &= (a_{2} y, x) = 1, \\
(u, y) &= (a_{1} x, y) = 1.
\end{aligned}
\end{equation*}
So $-(a_{1}/q_{1} + a_{2}/q_{2})$ has exact denominator $q_{3}$ if and only if $z \mid u$ and $(u, g) = 1$. When $z \mid u$, $(a_{2} y, z) = (a_{1} x, z) = 1$, so $(a_{2}, z) = 1$ is automatic. Hence
\begin{equation*}
V(g, x, y, z) = \sum_{a_{1}, \, a_{2}} E\left(\frac{a_{1}}{q_{1}}\right) E\left(\frac{a_{2}}{q_{2}}\right) E\left(-\frac{a_{1}}{q_{1}} - \frac{a_{2}}{q_{2}}\right),
\end{equation*}
where $a_{j}$ runs over residues modulo $q_{j}$ with
\begin{equation}
\label{eq-inner-sum-range-a-conditions}
\begin{gathered}
(a_{1}, q_{1}) = (a_{2}, gx) = 1, \\
z \mid a_{1} x + a_{2} y, \\
(a_{1} x + a_{2} y, g) = 1.
\end{gathered}
\end{equation}
Take $|a_{j}| \le q_{j}/2$. Then $a_{j} \ne 0$, and the value $a_{1} = q_{1}/2$ does not occur, as $q_{1} \ge 3$; nor does $a_{2} = q_{2}/2$, for then $(a_{2}, gx) > 1$, as $gx \ge 3$. Write $a_{j} = \eta_{j} n_{j}$ with $\eta_{j} \in \{1, -1\}$ and $1 \le n_{j} \le X_{j} := q_{j}/2$. As $a_{1} x + a_{2} y = \eta_{1} (n_{1} x + \eta_{1} \eta_{2} n_{2} y)$, the pairs $(n_{1}, n_{2})$ for a given pair of signs $\eta = (\eta_{1}, \eta_{2})$ are those counted by $N_{\eta_{1} \eta_{2}}$ of Lemma~\ref{lem-progression-count-a2}. Let $a_{\eta}(n_{1}, n_{2})$ be the indicator function of these pairs and
\begin{equation*}
\mathcal{E}_{\eta}(t_{1}, t_{2}) := E\left(\frac{\eta_{1} t_{1}}{q_{1}}\right) E\left(\frac{\eta_{2} t_{2}}{q_{2}}\right) E\left(-\frac{\eta_{1} t_{1}}{q_{1}} - \frac{\eta_{2} t_{2}}{q_{2}}\right).
\end{equation*}
Then
\begin{equation*}
V(g, x, y, z) = \sum_{\eta} \sum_{n_{j} \, \le \, X_{j}} a_{\eta}(n_{1}, n_{2}) \mathcal{E}_{\eta}(n_{1}, n_{2}).
\end{equation*}

\proofstep{Partial summation} By Lemma~\ref{lem-progression-count-a2}, the summatory function of $a_{\eta}$ is $c_{0} t_{1} t_{2} + R_{\eta}(t_{1}, t_{2})$, with
\begin{equation*}
\begin{aligned}
c_{0} &:= \frac{\phi_{1}(q_{1}) \phi_{2}(g) \phi_{1}(x)}{z}, \\
|R_{\eta}(t_{1}, t_{2})| &\le r(t_{1}, t_{2}) := 2^{\omega(q_{1})} \frac{t_{2}}{z} + 2^{\omega(x)} 3^{\omega(g)} t_{1}.
\end{aligned}
\end{equation*}
Apply Lemma~\ref{lem-two-dim-partial-summation} to $\sum a_{\eta} \mathcal{E}_{\eta}$, and in its continuous form to $c_{0} \iint \mathcal{E}_{\eta}$, and subtract:
\begin{equation*}
\begin{split}
\sum_{n_{j} \, \le \, X_{j}} a_{\eta}(n) \mathcal{E}_{\eta}(n) &= c_{0} \int_{0}^{X_{1}} \int_{0}^{X_{2}} \mathcal{E}_{\eta} + \mathcal{E}_{\eta}(X_{1}, X_{2}) R_{\eta}(X_{1}, X_{2}) + \int_{0}^{X_{1}} \int_{0}^{X_{2}} R_{\eta} \, \partial_{1} \partial_{2} \mathcal{E}_{\eta} \\
&\quad - \int_{0}^{X_{1}} R_{\eta}(t_{1}, X_{2}) \, \partial_{1} \mathcal{E}_{\eta}(t_{1}, X_{2}) \, dt_{1} - \int_{0}^{X_{2}} R_{\eta}(X_{1}, t_{2}) \, \partial_{2} \mathcal{E}_{\eta}(X_{1}, t_{2}) \, dt_{2}.
\end{split}
\end{equation*}

\proofstep{The main term} Changing variables $\alpha_{j} = \eta_{j} t_{j}$ and then $\beta_{j} = \alpha_{j}/q_{j}$,
\begin{equation*}
\sum_{\eta} c_{0} \int_{0}^{X_{1}} \int_{0}^{X_{2}} \mathcal{E}_{\eta} = c_{0} q_{1} q_{2} \int_{-1/2}^{1/2} \int_{-1/2}^{1/2} E(\beta_{1}) E(\beta_{2}) E(-\beta_{1} - \beta_{2}) \, d\beta_{2} \, d\beta_{1} = c_{0} q_{1} q_{2} H,
\end{equation*}
since
\begin{equation*}
E(\beta_{1}) E(\beta_{2}) E(-\beta_{1} - \beta_{2}) = \sum_{h_{1}, h_{2}, h_{3} \, \le \, H} e\left((h_{1} - h_{3}) \beta_{1} + (h_{2} - h_{3}) \beta_{2}\right).
\end{equation*}
As
\begin{equation*}
\begin{aligned}
\phi_{1}(q_{1}) q_{1} &= \phi(g) \phi(y) \phi(z), \\
\phi_{1}(x) q_{2}/z &= g \phi(x),
\end{aligned}
\end{equation*}
we get
\begin{equation*}
c_{0} q_{1} q_{2} H = H g \phi(g) \phi_{2}(g) \phi(xyz).
\end{equation*}

\proofstep{The error terms} Put $u = \eta_{1} t_{1}/q_{1}$, $v = \eta_{2} t_{2}/q_{2}$, and $\Phi(t_{1}, t_{2}) = F(u) F(v) F(u + v)$. Since
\begin{equation*}
\partial_{1} \mathcal{E}_{\eta} = \frac{\eta_{1}}{q_{1}} \left(E'(u) E(v) E(-u - v) - E(u) E(v) E'(-u - v)\right),
\end{equation*}
and similarly for the other derivatives, Lemma~\ref{lem-majorant-integrals}(a) gives
\begin{equation*}
\begin{aligned}
|\mathcal{E}_{\eta}| &\le \Phi, \\
|\partial_{1} \mathcal{E}_{\eta}| &\le \frac{8 \pi H}{q_{1}} \Phi, \\
|\partial_{2} \mathcal{E}_{\eta}| &\le \frac{8 \pi H}{q_{2}} \Phi, \\
|\partial_{1} \partial_{2} \mathcal{E}_{\eta}| &\le \frac{56 \pi^{2} H^{2}}{q_{1} q_{2}} \Phi.
\end{aligned}
\end{equation*}
In the double integral put $t_{j} = q_{j} |\beta_{j}|$. As $q_{2}/z = gx$, and summing over $\eta$, Lemma~\ref{lem-majorant-integrals}(c) and the symmetry $\beta_{1} \leftrightarrow \beta_{2}$ give
\begin{equation*}
\begin{split}
&\sum_{\eta} \int_{0}^{X_{1}} \int_{0}^{X_{2}} r \, |\partial_{1} \partial_{2} \mathcal{E}_{\eta}| \\
&\quad \le 56 \pi^{2} H^{2} \iint \left(2^{\omega(q_{1})} gx |\beta_{2}| + 2^{\omega(x)} 3^{\omega(g)} q_{1} |\beta_{1}|\right) F(\beta_{1}) F(\beta_{2}) F(\beta_{1} + \beta_{2}) \\
&\quad \ll H^{2} (\log H)^{2} \left(2^{\omega(q_{1})} gx + 2^{\omega(x)} 3^{\omega(g)} q_{1}\right).
\end{split}
\end{equation*}

In the single integrals one variable is at its endpoint, say $t_{2} = X_{2}$; then $v = \pm 1/2$, $F(v) = 2$, and $F(u + v) = F(u + 1/2)$. For $|u| \le 1/2$ one of $\|u\|$ and $\|u + 1/2\|$ is at least $1/4$, so
\begin{equation*}
F(u) F(u + 1/2) \le 4 \left(F(u) + F(u + 1/2)\right),
\end{equation*}
while $|u| F(u) \le 1$. With $t_{1} = q_{1} \beta$, Lemma~\ref{lem-majorant-integrals}(b) gives
\begin{equation*}
\begin{split}
&\int_{0}^{X_{1}} r(t_{1}, X_{2}) |\partial_{1} \mathcal{E}_{\eta}(t_{1}, X_{2})| \, dt_{1} \\
&\quad \le 16 \pi H \int_{0}^{1/2} \left(2^{\omega(q_{1})} gx + 2^{\omega(x)} 3^{\omega(g)} q_{1} \beta\right) F(\beta) F\left(\beta + \frac{1}{2}\right) d\beta \\
&\quad \ll H \log H \left(2^{\omega(q_{1})} gx + 2^{\omega(x)} 3^{\omega(g)} q_{1}\right),
\end{split}
\end{equation*}
and the integral in $t_{2}$ is bounded in the same way. Finally
\begin{equation*}
\begin{aligned}
|\mathcal{E}_{\eta}(X_{1}, X_{2})| &\le F(1/2)^{2} H = 4H, \\
r(X_{1}, X_{2}) &\le 2^{\omega(q_{1})} gx + 2^{\omega(x)} 3^{\omega(g)} q_{1}.
\end{aligned}
\end{equation*}
All these are within the error term of the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop-seven-ranges}(a), the first assertion]
Let $H \ge 3$ and $T \ge 1$. By definition $S_{1}$ is the sum of
\begin{equation*}
\frac{\mu(g) \mu(gxyz)^{2}}{\phi(g) \phi(gxyz)^{2}} \, V(g, x, y, z)
\end{equation*}
over $gxyz \mid Q$ with $(x, y, z) \in D(\iota)$, $gyz > HT$, and $gx > HT$; for these $gyz$, $gxz$, and $gxy$ exceed $HT \ge 3$, so Lemma~\ref{lem-inner-sum-range-a} applies. As $\phi(gxyz) = \phi(g) \phi(xyz)$ and $g/\phi(g) = 1/\phi_{1}(g)$, its main term contributes
\begin{equation*}
\sum \frac{\mu(g) \mu(gxyz)^{2}}{\phi(g)^{3} \phi(xyz)^{2}} \, H g \phi(g) \phi_{2}(g) \phi(xyz) = H \sum \frac{\mu(g) \phi_{2}(g) \mu(gxyz)^{2}}{\phi(g) \phi_{1}(g) \phi(xyz)} = H \, \mathfrak{C}(H, T; \iota).
\end{equation*}

In the error term, $H < q_{1}/T$ and $H < gx/T$ give
\begin{equation*}
\begin{aligned}
H^{2} gx &< \frac{H g^{2} xyz}{T}, \\
H^{2} q_{1} &< \frac{H g^{2} xyz}{T},
\end{aligned}
\end{equation*}
and $2^{\omega(q_{1})}$ and $2^{\omega(x)} 3^{\omega(g)}$ are at most $6^{\omega(g)} 2^{\omega(xyz)}$. So the error is at most a constant times
\begin{equation*}
\begin{split}
&\frac{H (\log H)^{2}}{T} \sum_{gxyz \, \mid \, Q} \frac{\mu(gxyz)^{2} \, 6^{\omega(g)} 2^{\omega(xyz)} g^{2} xyz}{\phi(g)^{3} \phi(xyz)^{2}} \\
&= \frac{H (\log H)^{2}}{T} \prod_{p \, \mid \, Q} \left(1 + \frac{6}{p} \left(1 - \frac{1}{p}\right)^{-3} + \frac{6}{p} \left(1 - \frac{1}{p}\right)^{-2}\right).
\end{split}
\end{equation*}
With $s = 1/p$, the factor is at most $1 + 12 s (1 - s)^{-3} \le (1 - s)^{-12}$, because
\begin{equation*}
\begin{aligned}
(1 - s)^{-9} &\ge 1 + 9s + 45 s^{2}, \\
(1 - s)^{3} + 12 s &\le 1 + 9s + 3s^{2}.
\end{aligned}
\end{equation*}
So the product is at most $\kappa^{12}$, and $\kappa \le 45 \log H$ by Lemma~\ref{lem-mertens-product-elementary}. Hence
\begin{equation*}
S_{1} = H \, \mathfrak{C}(H, T; \iota) + O\left(\frac{H (\log H)^{14}}{T}\right).
\end{equation*}
\end{proof}

It remains to evaluate $\mathfrak{C}(H, T)$, the sum of the $\mathfrak{C}(H, T; \iota)$ with weights $1$, $2$, $2$, and $1$ for $\iota$ equal to $(1, 1)$, $(1, 0)$, $(0, 1)$, and $(0, 0)$; recall that $D(1, 1)$, $D(1, 0)$, $D(0, 1)$, and $D(0, 0)$ are the sets of triples with $x \ge y \ge z$, $x \ge y > z$, $x > y \ge z$, and $x > y > z$~\cite[(2.24)]{DEL2026}. The following lemma proves the second assertion of Proposition~\ref{prop-seven-ranges}(a), as stated there.

\begin{lemma}
\label{lem-de-la-breteche-singular-sum}
Let $H \ge 3$ and $2 \le T \le H$. Then
\begin{equation*}
\mathfrak{C}(H, T) = \kappa^{2} - 3 \kappa \log H + \frac{3}{2} (\log H)^{2} + O\left((\log T)^{2} \log H + \frac{(\log H)^{3}}{\mathcal{L}(T)}\right).
\end{equation*}
\end{lemma}

\begin{proof}
For $gxyz \mid Q$ put
\begin{equation*}
\begin{aligned}
\xi(g) &:= \frac{\mu(g) \phi_{2}(g)}{\phi(g) \phi_{1}(g)}, \\
c(g, x, y, z) &:= \xi(g) \frac{\mu(gxyz)^{2}}{\phi(xyz)},
\end{aligned}
\end{equation*}
so that $\mathfrak{C}(H, T; \iota)$ is the sum of $c(g, x, y, z)$ over $gxyz \mid Q$ with $(x, y, z) \in D(\iota)$, $gyz > HT$, and $gx > HT$. We have $\xi(p) = -(p - 2)/(p - 1)^{2}$, so $|\xi(g)| \le \mu(g)^{2}/\phi(g)$, and $\xi(g) = \mu(g) f(g)/g$ with $f(p) = 1 - (p - 1)^{-2}$. By Lemma~\ref{lem-twisted-mobius-sums}(b), for $n \ge 1$ and $G \ge 1$,
\begin{equation}
\label{eq-singular-sum-g-oscillation}
\sum_{\substack{g \, \le \, G \\ (g, n) \, = \, 1}} \xi(g) \ll \frac{\psi_{1/2}(n)}{\mathcal{L}(G)} \le \psi_{1/2}(n).
\end{equation}
By Lemma~\ref{lem-convolution-mean-values}(d), with $a(p) = \psi_{1/2}(p) p/(p - 1)$, for which $|a(p) - 1| \le 4 p^{-1/2}$,
\begin{equation}
\label{eq-singular-sum-majorant-range}
\sum_{U \, < \, n \, \le \, UV} \frac{\mu(n)^{2} \psi_{1/2}(n)}{\phi(n)} \ll 1 + \log V \qquad (U > 0, \ V \ge 1).
\end{equation}
Note that $HT \le H^{2} < H^{3}$, so a squarefree integer at most $HT$ divides $Q$.

We also use three identities, valid for squarefree $m$, in which $g, y, z$ run over the ordered factorizations $m = gyz$. First,
\begin{equation*}
\frac{\xi(g) \phi_{1}(m)}{\phi(yz)} = \frac{\mu(g) \phi_{2}(g)}{m \phi_{1}(g)},
\end{equation*}
and a prime $p \mid m$ contributes the factor $2 - (p - 2)/(p - 1) = p/(p - 1)$ to the sum of $\mu(g) \phi_{2}(g)/\phi_{1}(g)$, so
\begin{equation*}
\sum_{gyz \, = \, m} \xi(g) \frac{\phi_{1}(m)}{\phi(yz)} = \frac{1}{\phi(m)}.
\end{equation*}
Second, as $\log g = \sum_{p \mid g} \log p$, the same computation with $p$ forced into $g$ gives
\begin{equation*}
\sum_{gyz \, = \, m} \xi(g) \frac{\phi_{1}(m)}{\phi(yz)} \log g = \frac{1}{m} \sum_{p \, \mid \, m} \log p \cdot \left(-\frac{p - 2}{p - 1}\right) \frac{m/p}{\phi(m/p)} = -\frac{1}{\phi(m)} \sum_{p \, \mid \, m} \left(1 - \frac{2}{p}\right) \log p.
\end{equation*}
Third, $\xi(p) + 2/(p - 1) = p/(p - 1)^{2}$, so
\begin{equation*}
\sum_{gyz \, = \, m} \frac{\xi(g)}{\phi(yz)} = \frac{m}{\phi(m)^{2}}.
\end{equation*}

\proofstep{Symmetry} The summand $c$ is symmetric in $x, y, z$, and the conditions $gyz > HT$, $gx > HT$ are symmetric in $y, z$. Since $x, y, z$ are pairwise coprime, two of them are equal only if both are $1$. So, on the support of $c$, $D(1, 0) = D(0, 0)$, while $D(0, 1)$ adds to $D(0, 0)$ the triples $(x, 1, 1)$ with $x > 1$, and $D(1, 1)$ adds those with $x \ge 1$. With the weights $1, 2, 2, 1$, $\mathfrak{C}(H, T)$ is therefore $6$ times the sum over $x > y > z$, plus $3$ times the sum over the triples $(x, 1, 1)$ with $x > 1$, plus the term of $(1, 1, 1)$; here and below the sums are of $c(g, x, y, z)$ over $gxyz \mid Q$ with $gyz > HT$ and $gx > HT$. The sums over $x > y > z$ and over $x > z > y$ are equal, by the symmetry in $y, z$, so $6$ times the first is $3$ times the sum over $x > \max\{y, z\}$ with $y \ne z$, and the triples $(x, 1, 1)$ with $x > 1$ are those with $x > \max\{y, z\}$ and $y = z$. Hence
\begin{equation*}
\begin{aligned}
\mathfrak{C}(H, T) &= 3 \mathfrak{C}^{\sharp} + \mathfrak{C}^{\flat}, \\
\mathfrak{C}^{\flat} &:= \sum_{\substack{g \, \mid \, Q \\ g \, > \, HT}} \xi(g),
\end{aligned}
\end{equation*}
where $\mathfrak{C}^{\sharp}$ is the sum over $x > y$, $x > z$. On the support of $c$ every triple other than $(1, 1, 1)$ has a unique largest entry, so, without the conditions on $gyz$ and $gx$, the sum over all triples is $3$ times the sum over $x > y$, $x > z$, plus the term of $(1, 1, 1)$. As $1 + 3/(p - 1) + \xi(p) = p^{2}/(p - 1)^{2}$,
\begin{equation*}
\kappa^{2} = \sum_{gxyz \, \mid \, Q} c(g, x, y, z) = 3 \mathfrak{C}_{1} + \sum_{g \, \mid \, Q} \xi(g),
\end{equation*}
where $\mathfrak{C}_{1}$ is the sum of $c$ over $gxyz \mid Q$ with $x > y$ and $x > z$. Let $\mathfrak{C}_{2}$, $\mathfrak{C}_{3}$, and $\mathfrak{C}_{4}$ be the sums over the same set with, respectively, $gyz \le HT$, $gx \le HT$, and both. Then $\mathfrak{C}^{\sharp} = \mathfrak{C}_{1} - \mathfrak{C}_{2} - \mathfrak{C}_{3} + \mathfrak{C}_{4}$, and, by the oscillation bound with $n = 1$,
\begin{equation*}
\mathfrak{C}(H, T) = \kappa^{2} - \sum_{g \, \le \, HT} \xi(g) - 3 \mathfrak{C}_{2} - 3 \mathfrak{C}_{3} + 3 \mathfrak{C}_{4} = \kappa^{2} - 3 \mathfrak{C}_{2} - 3 \mathfrak{C}_{3} + 3 \mathfrak{C}_{4} + O(1).
\end{equation*}

\proofstep{The condition $gyz \le HT$} Let $\mathfrak{C}_{2}'$ be the sum of $c$ over $gyz \le HT$ and $x \le \max\{y, z\}$. As $\max\{y, z\} \le yz$, these terms have $gx \le HT$; so $\mathfrak{C}_{2} = \Sigma_{2} - \mathfrak{C}_{2}'$, where $\Sigma_{2}$ is the sum over $gyz \le HT$ and all $x$, and $\mathfrak{C}_{4} + \mathfrak{C}_{2}' = \mathfrak{C}_{24}$, the sum of $c$ over $gyz \le HT$ and $gx \le HT$. In $\Sigma_{2}$ the variable $x$ runs over the divisors of $Q$ prime to $gyz$, and
\begin{equation}
\label{eq-singular-sum-free-x}
\sum_{x} \frac{\mu(x)^{2}}{\phi(x)} = \prod_{\substack{p \, \mid \, Q \\ p \, \nmid \, gyz}} \frac{p}{p - 1} = \kappa \phi_{1}(gyz).
\end{equation}
By the first identity, and Lemma~\ref{lem-convolution-mean-values}(d) with $a(p) = p/(p - 1)$ and $m = 1$, for which $c_{a}(1) = 1$,
\begin{equation}
\label{eq-singular-sum-gyz-condition}
\begin{aligned}
\Sigma_{2} &= \kappa \sum_{gyz \, \le \, HT} \xi(g) \mu(gyz)^{2} \frac{\phi_{1}(gyz)}{\phi(yz)} = \kappa \Sigma_{0}(HT), \\
\Sigma_{0}(u) &:= \sum_{m \, \le \, u} \frac{\mu(m)^{2}}{\phi(m)} = \log u + O(1) \qquad (u \ge 1).
\end{aligned}
\end{equation}
As $\kappa \le 45 \log H$,
\begin{equation}
\label{eq-singular-sum-reduced}
\mathfrak{C}(H, T) = \kappa^{2} - 3 \kappa \log H - 3 \mathfrak{C}_{3} + 3 \mathfrak{C}_{24} + O(\log H \log T).
\end{equation}

\proofstep{Both conditions} In $\mathfrak{C}_{24}$ every variable is at most $HT$. Sum first over $x$: for fixed $g, y, z$ it runs over squarefree $x \le HT/g$ prime to $gyz$. By Lemma~\ref{lem-convolution-mean-values}(d) with $a(p) = p/(p - 1)$, for which $c_{a}(n) = \phi_{1}(n)$,
\begin{equation}
\label{eq-singular-sum-x-sum}
\sum_{\substack{x \, \le \, HT/g \\ (x, gyz) \, = \, 1}} \frac{\mu(x)^{2}}{\phi(x)} = \phi_{1}(gyz) \left(\log(HT) - \log g + \gamma\right) - s_{a}(gyz) + O\left(\psi_{1/2}(gyz) \left(\frac{g}{HT}\right)^{1/3}\right),
\end{equation}
with $|s_{a}(n)| \ll \psi_{1/2}(n)$. Insert this into
\begin{equation*}
\mathfrak{C}_{24} = \sum_{gyz \, \le \, HT} \frac{\xi(g) \mu(gyz)^{2}}{\phi(yz)} \sum_{\substack{x \, \le \, HT/g \\ (x, gyz) \, = \, 1}} \frac{\mu(x)^{2}}{\phi(x)},
\end{equation*}
and group the terms by $m = gyz$. The three identities give
\begin{equation*}
\begin{split}
\mathfrak{C}_{24} &= (\log(HT) + \gamma) \Sigma_{0}(HT) + \sum_{m \, \le \, HT} \frac{\mu(m)^{2}}{\phi(m)} \sum_{p \, \mid \, m} \left(1 - \frac{2}{p}\right) \log p \\
&\quad - \sum_{m \, \le \, HT} \mu(m)^{2} s_{a}(m) \frac{m}{\phi(m)^{2}} + O(\Delta_{24}),
\end{split}
\end{equation*}
where, as $|\xi(g)| \le \mu(g)^{2}/\phi(g)$,
\begin{equation*}
\Delta_{24} := \sum_{g \, \le \, HT} \frac{\mu(g)^{2} \psi_{1/2}(g)}{\phi(g)} \left(\frac{g}{HT}\right)^{1/3} \Bigl(\sum_{n \, \le \, HT/g} \frac{\mu(n)^{2} \psi_{1/2}(n)}{\phi(n)}\Bigr)^{2} \ll \sum_{k \, \ge \, 0} 2^{-k/3} (1 + k)^{2} \ll 1,
\end{equation*}
on splitting the range of $g$ into the intervals $(HT/2^{k + 1}, HT/2^{k}]$ and using~\eqref{eq-singular-sum-majorant-range} for the sums over $g$ and over $n$. By Lemma~\ref{lem-convolution-mean-values}(d) with
\begin{equation*}
a(p) = \frac{\psi_{1/2}(p) p^{2}}{(p - 1)^{2}},
\end{equation*}
for which $|a(p) - 1| \le 9 p^{-1/2}$, the third sum is $O(\log H)$. In the second, $m$ is squarefree, so
\begin{equation*}
\sum_{p \, \mid \, m} \left(1 - \frac{2}{p}\right) \log p = \log m - 2 \sum_{p \, \mid \, m} \frac{\log p}{p}.
\end{equation*}
By partial summation from the estimate for $\Sigma_{0}(u)$ in~\eqref{eq-singular-sum-gyz-condition}, we get
\begin{equation*}
\sum_{m \, \le \, X} \frac{\mu(m)^{2} \log m}{\phi(m)} = \Sigma_{0}(X) \log X - \int_{1}^{X} \frac{\Sigma_{0}(u)}{u} \, du = \frac{1}{2} (\log X)^{2} + O(\log X),
\end{equation*}
and, writing $m = pm'$ and using $\mu(m)^{2}/\phi(m) \le \mu(m')^{2}/((p - 1) \phi(m'))$,
\begin{equation*}
\sum_{m \, \le \, X} \frac{\mu(m)^{2}}{\phi(m)} \sum_{p \, \mid \, m} \frac{\log p}{p} \le \Sigma_{0}(X) \sum_{p} \frac{\log p}{p (p - 1)} \ll \log X \qquad (X \ge 2).
\end{equation*}
Therefore, with $X = HT$ and $\log X = \log H + O(\log T)$,
\begin{equation*}
\mathfrak{C}_{24} = (\log X)^{2} + \frac{1}{2} (\log X)^{2} + O(\log X) = \frac{3}{2} (\log H)^{2} + O(\log H \log T).
\end{equation*}

\proofstep{The condition $gx \le HT$} In $\mathfrak{C}_{3}$ every variable is at most $HT$, and
\begin{equation*}
\mathfrak{C}_{3} = \sum_{x \, \le \, HT} \ \sum_{y, \, z \, < \, x} \frac{\mu(xyz)^{2}}{\phi(xyz)} \sum_{\substack{g \, \le \, HT/x \\ (g, xyz) \, = \, 1}} \xi(g).
\end{equation*}
For $x \le H$ the inner sum is $O(\psi_{1/2}(xyz) \mathcal{L}(T)^{-1})$, by~\eqref{eq-singular-sum-g-oscillation} with $G = HT/x \ge T$. As $\psi_{1/2}(xyz)/\phi(xyz)$ is multiplicative, these terms contribute
\begin{equation*}
\ll \frac{1}{\mathcal{L}(T)} \Bigl(\sum_{n \, \le \, H} \frac{\mu(n)^{2} \psi_{1/2}(n)}{\phi(n)}\Bigr)^{3} \ll \frac{(\log H)^{3}}{\mathcal{L}(T)}.
\end{equation*}
For $x > H$ the inner sum is $O(\psi_{1/2}(xyz))$, and the terms with $x > H$ and $\max\{y, z\} > H$ contribute
\begin{equation*}
\ll \sum_{H \, < \, x \, \le \, HT} \frac{\mu(x)^{2} \psi_{1/2}(x)}{\phi(x)} \sum_{H \, < \, y \, \le \, HT} \frac{\mu(y)^{2} \psi_{1/2}(y)}{\phi(y)} \sum_{z \, \le \, HT} \frac{\mu(z)^{2} \psi_{1/2}(z)}{\phi(z)} \ll (\log T)^{2} \log H.
\end{equation*}
For $x > H \ge y, z$ the condition $y, z < x$ holds automatically, and $g \le HT/x < T$. Hence
\begin{equation*}
\mathfrak{C}_{3} = \sum_{H \, < \, x \, \le \, HT} \frac{\mu(x)^{2}}{\phi(x)} \sum_{\substack{g \, \le \, HT/x \\ (g, x) \, = \, 1}} \xi(g) \, I(gx) + O\left((\log T)^{2} \log H + \frac{(\log H)^{3}}{\mathcal{L}(T)}\right),
\end{equation*}
where
\begin{equation*}
I(n) := \sum_{\substack{y, \, z \, \le \, H \\ (yz, n) \, = \, 1}} \frac{\mu(yz)^{2}}{\phi(yz)}.
\end{equation*}

Apply Lemma~\ref{lem-convolution-mean-values}(d) to the sum over $z$, with $a(p) = p/(p - 1)$ and $m = ny$, and then to the sum over $y$ of $\mu(y)^{2} \phi_{1}(ny)/\phi(y) = \phi_{1}(n) \mu(y)^{2}/y$, with $a = 1$ and $m = n$, for which
\begin{equation*}
c_{a}(n) = \prod_{p \, \mid \, n} \left(1 - \frac{1}{p}\right) \prod_{p \, \nmid \, n} \left(1 - \frac{1}{p^{2}}\right) = \frac{1}{\zeta(2) \phi_{-1}(n)}.
\end{equation*}
This gives
\begin{equation*}
\begin{split}
I(n) &= \sum_{\substack{y \, \le \, H \\ (y, n) \, = \, 1}} \frac{\mu(y)^{2}}{\phi(y)} \left(\phi_{1}(ny) \log H + O(\psi_{1/2}(ny))\right) \\
&= \frac{\phi_{1}(n)}{\zeta(2) \phi_{-1}(n)} (\log H)^{2} + O\left(\psi_{1/2}(n) \log H\right).
\end{split}
\end{equation*}
As $g < T$, the error term contributes to $\mathfrak{C}_{3}$
\begin{equation*}
\ll \log H \sum_{g \, < \, T} \frac{\mu(g)^{2} \psi_{1/2}(g)}{\phi(g)} \sum_{H \, < \, x \, \le \, HT} \frac{\mu(x)^{2} \psi_{1/2}(x)}{\phi(x)} \ll (\log T)^{2} \log H.
\end{equation*}
In the main term,
\begin{equation*}
\frac{\xi(g) \mu(gx)^{2} \phi_{1}(gx)}{\phi(x) \phi_{-1}(gx)} = \frac{\mu(g) \phi_{2}(g) \mu(gx)^{2}}{g \phi_{1}(g) \phi_{-1}(g)} \cdot \frac{1}{x \phi_{-1}(x)},
\end{equation*}
so $\mathfrak{C}_{3} = (\log H)^{2} M_{3}/\zeta(2)$ plus the errors above, where $M_{3}$ is the sum of this quantity over $gx \le HT$ with $x > H$. The terms with $x \le H$ would add, for each squarefree $x \le H$, the factor $1/(x \phi_{-1}(x))$ times the sum of $\mu(g) f_{3}(g)/g$ over the $g \le HT/x$ coprime to $x$, with $f_{3}(p) = (1 - 2/p)(1 - 1/p^{2})^{-1}$, which satisfies $|f_{3}(p) - 1| \le 2/p$; by Lemma~\ref{lem-twisted-mobius-sums}(b), with $m = x$ and $G = HT/x \ge T$, these add up to
\begin{equation*}
O\Bigl(\mathcal{L}(T)^{-1} \sum_{x \, \le \, H} \frac{\psi_{1/2}(x)}{x}\Bigr) = O\left(\frac{\log H}{\mathcal{L}(T)}\right).
\end{equation*}
Grouping the terms by $m = gx$, which is squarefree, and noting that a prime $p \mid m$ then contributes the factor
\begin{equation*}
1 - \frac{p - 2}{p - 1} = \frac{1}{p - 1}
\end{equation*}
to $\sum_{gx = m} \mu(g) \phi_{2}(g)/\phi_{1}(g)$, we get
\begin{equation*}
\begin{split}
M_{3} &= \sum_{m \, \le \, HT} \frac{\mu(m)^{2}}{m \phi(m) \phi_{-1}(m)} + O\left(\frac{\log H}{\mathcal{L}(T)}\right) \\
&= \prod_{p} \left(1 + \frac{1}{p^{2} - 1}\right) + O\left(\frac{1}{HT} + \frac{\log H}{\mathcal{L}(T)}\right) = \zeta(2) + O\left(\frac{\log H}{\mathcal{L}(T)}\right),
\end{split}
\end{equation*}
the tail of the series being at most $\zeta(2) \sum_{m > HT} m^{-2}$. Hence
\begin{equation*}
\mathfrak{C}_{3} = (\log H)^{2} + O\left((\log T)^{2} \log H + \frac{(\log H)^{3}}{\mathcal{L}(T)}\right).
\end{equation*}

\proofstep{Conclusion} Inserting the estimates for $\mathfrak{C}_{24}$ and $\mathfrak{C}_{3}$ into~\eqref{eq-singular-sum-reduced} gives
\begin{equation*}
\mathfrak{C}(H, T) = \kappa^{2} - 3 \kappa \log H - 3 (\log H)^{2} + \frac{9}{2} (\log H)^{2}
\end{equation*}
plus the stated error, as $\log H \log T \ll (\log T)^{2} \log H$ for $T \ge 2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop-seven-ranges}(d)}
\label{subsec-proof-of-prop-seven-ranges-d}

We prove part~(d) for $\exp(6 (\log_{2} H)^{2}) \le T \le H^{1/10}$, which covers $T = \exp(150 (\log_{2} H)^{2})$, in the form
\begin{equation*}
S_{3} = \frac{1}{8} H (\log H)^{2} + O\left(H (\log T)^{3} \log H + \frac{H (\log H)^{3}}{\mathcal{L}(T)} + \frac{H (\log H)^{11}}{\mathcal{L}(T)^{\sqrt{2}}} + \frac{H (\log H)^{12}}{T}\right);
\end{equation*}
since $\mathcal{L}(T)^{\sqrt{2} - 1} \ge \log H$ for such $T$, this implies the bound stated in Proposition~\ref{prop-seven-ranges}(d). Part~(d) is~\cite[Lemme~4.2]{DEL2026}, there with $(\log T)^{2}$ in the first error term.

Note that $\log T \le \frac{1}{10} \log H$. Let $E^{+}(\beta) := (1/H + \|\beta\|)^{-1}$. Partial summation gives
\begin{equation*}
\begin{aligned}
E(\beta) &\ll E^{+}(\beta), \\
E'(\beta) &\ll H E^{+}(\beta), \\
E''(\beta) &\ll H^{2} E^{+}(\beta),
\end{aligned}
\end{equation*}
and we use Lemma~\ref{lem-majorant-integrals} in the form
\begin{equation*}
\begin{aligned}
\int_{-1/2}^{1/2} E^{+} &\ll \log H, \\
\int_{-1/2}^{1/2} E^{+}(\beta_{2}) E^{+}(\beta_{1} + \beta_{2}) \, d\beta_{2} &\ll E^{+}(\beta_{1}) \log H, \\
\iint |\beta_{1}| E^{+}(\beta_{1}) E^{+}(\beta_{2}) E^{+}(\beta_{1} + \beta_{2}) \, d\beta_{1} \, d\beta_{2} &\ll (\log H)^{2},
\end{aligned}
\end{equation*}
the last over $[-\frac{1}{2}, \frac{1}{2}]^{2}$. The oscillation of $\mu(g)$ enters through Lemma~\ref{lem-twisted-mobius-sums}(b) with $A = 1$: both $f = \phi_{2}/(\phi_{1} \phi_{-1})$ and $f = \phi_{2}/(\phi_{1} \phi_{-2})$ satisfy $|f(p) - 1| \le 3/p$, so for every $m \ge 1$ and every $t \ge 1$
\begin{equation}
\label{eq-twisted-mobius-input}
\sum_{\substack{g \, \le \, t \\ (g, m) \, = \, 1}} \frac{\mu(g) f(g)}{g} \ll \psi_{1/2}(m) \mathcal{L}(t)^{-1}.
\end{equation}

We first isolate the approximation of a sum over $(x, y)$ in a congruence by an integral. Let $g, z \ge 1$ with $\mu(gz)^{2} = 1$, let $X \ge Y \ge Z \ge 1$ be powers of $2$ with $Z \le z < 2Z$, and let $Q_{1} := gYZ$ and $Q_{2} := gXZ$. Let $a_{1}, a_{2}$ be nonzero integers with $(a_{1} a_{2}, gz) = 1$, $|a_{1}| \le Q_{1} T/H$, and $|a_{2}| \le Q_{2} T/H$, and put
\begin{equation*}
\begin{aligned}
\Phi(x, y) &:= \frac{1}{x^{2} y^{2}} \, E\Big(\!-\frac{a_{2}}{gzx} - \frac{a_{1}}{gzy}\Big) \, E\Big(\frac{a_{2}}{gzx}\Big) \, E\Big(\frac{a_{1}}{gzy}\Big), \\
\theta_{0} &:= \frac{\zeta(2)}{\zeta(4)} \frac{w^{*}(g, z, a_{1}, a_{2})}{\phi(z)}, \\
b_{1} &:= \frac{|a_{1}|}{gzY}, \\
b_{2} &:= \frac{|a_{2}|}{gzX}.
\end{aligned}
\end{equation*}
For a rectangle $R = I_{1} \times I_{2} \subseteq [X, 2X] \times [Y, 2Y]$, where $I_{1}$ and $I_{2}$ are intervals, each open, closed, or half-open, with ends $X_{1} \le X_{2}$ and $Y_{1} \le Y_{2}$, and $R$ may depend on $(a_{1}, a_{2})$, let $\sigma_{R}(a_{1}, a_{2})$, which is not related to the function $\sigma_{-1}(n)$ of Section~\ref{sec-sums-over-pairs}, be the sum of
\begin{equation*}
\Phi(x, y) \, \frac{\mu(x)^{2} x^{2}}{\phi(x)^{2}} \, \frac{\mu(y)^{2} y^{2}}{\phi(y)^{2}}
\end{equation*}
over the integer points $(x, y) \in R$ that satisfy the conditions of $\mathcal{Z}^{*}(\cdot, \cdot; g, z, a_{1}, a_{2})$, namely
\begin{equation*}
\begin{gathered}
a_{1} x + a_{2} y \equiv 0 \bmod z, \\
(x, a_{2} gz) = (y, a_{1} gzx) = (a_{1} x + a_{2} y, g) = 1,
\end{gathered}
\end{equation*}
and let
\begin{equation*}
\sigma_{M, R}(a_{1}, a_{2}) := \theta_{0} \iint_{R} \Phi(x, y) \, dx \, dy.
\end{equation*}

\begin{lemma}
\label{lem-sigma-approximation}
Let $H$ be large, $2 \le T \le H^{1/10}$, and in the notation above let $X \le HT$ and $z \le HT$. Then
\begin{equation*}
\sigma_{R}(a_{1}, a_{2}) - \sigma_{M, R}(a_{1}, a_{2}) \ll \Delta_{1}(a_{1}, a_{2}) := \psi_{1/3}(a_{1})^{2} \psi_{1/3}(a_{2})^{2} \Delta_{0} \frac{H^{2} \log H}{X^{2} Y^{2} (b_{1} b_{2})^{1/2}},
\end{equation*}
where
\begin{equation*}
\Delta_{0} := 3^{\omega(g)} \psi_{1/3}(g)^{4} \, 2^{\omega(z)} (XY)^{1/2} (\log H)^{6} \left(1 + \frac{X^{1/2}}{z \mathcal{L}(Y)}\right).
\end{equation*}
Let $\mathcal{F}$ be a set of quadruples $(g, z, X, Y)$ as above with $g \le HT$ and
\begin{equation*}
\begin{aligned}
X &> z T^{4}/2, \\
Y &\ge z/2, \\
Y^{2} &\ge \tfrac{1}{4} \min\{z T^{4}, H/T^{2}\}.
\end{aligned}
\end{equation*}
Then
\begin{equation*}
\sum_{(g, z, X, Y) \, \in \, \mathcal{F}} \frac{\mu(gz)^{2}}{\phi(g)^{3} \phi(z)^{2}} \sum_{a_{1}, a_{2}} \Delta_{1}(a_{1}, a_{2}) \ll \frac{H (\log H)^{12}}{T} + \frac{H (\log H)^{11}}{\mathcal{L}(T)^{\sqrt{2}}},
\end{equation*}
the inner sum being over all $(a_{1}, a_{2})$ as above.
\end{lemma}

\begin{proof}
\proofstep{Partial summation} Let $\nu$ be a finite signed measure on $R$ (this $\nu$ is not related to the counts $\nu_{p}$ of Section~\ref{sec-introduction}), and put
\begin{equation*}
\nu_{t_{1}, t_{2}} := \nu(\{(x, y) \in R : x \le t_{1}, \ y \le t_{2}\}).
\end{equation*}
Integrating against $\nu$ the identity
\begin{equation*}
\Phi(x, y) = \Phi(X_{2}, Y_{2}) - \int_{x}^{X_{2}} \partial_{1} \Phi(t_{1}, Y_{2}) \, dt_{1} - \int_{y}^{Y_{2}} \partial_{2} \Phi(X_{2}, t_{2}) \, dt_{2} + \int_{x}^{X_{2}} \int_{y}^{Y_{2}} \partial_{1} \partial_{2} \Phi
\end{equation*}
gives, as in Lemma~\ref{lem-two-dim-partial-summation},
\begin{equation*}
\begin{aligned}
\Big| \int \Phi \, d\nu \Big| &\le \sup_{t_{1}, t_{2}} |\nu_{t_{1}, t_{2}}| \cdot \mathcal{T}_{\Phi}, \\
\mathcal{T}_{\Phi} &:= |\Phi(X_{2}, Y_{2})| + \int |\partial_{1} \Phi(t_{1}, Y_{2})| \, dt_{1} + \int |\partial_{2} \Phi(X_{2}, t_{2})| \, dt_{2} + \iint_{R} |\partial_{1} \partial_{2} \Phi|.
\end{aligned}
\end{equation*}
Take for $\nu$ the measure with mass $\mu(x)^{2} x^{2} \phi(x)^{-2} \mu(y)^{2} y^{2} \phi(y)^{-2}$ at each point counted in $\sigma_{R}$, less $\theta_{0}$ times Lebesgue measure. Then $\int \Phi \, d\nu = \sigma_{R} - \sigma_{M, R}$, and each $\nu_{t_{1}, t_{2}}$ is an alternating sum of four values of $\mathcal{Z}^{*}(\cdot, \cdot; g, z, a_{1}, a_{2})$, or limits of such values from the left in one or both arguments (at a lower end of $I_{1}$ or $I_{2}$ that belongs to it, and at an upper end that does not), at arguments in $[X, 2X] \times [Y, 2Y]$, less their main terms; as the main terms are continuous, the limits obey the same bounds (if an argument tends to $1$ from the left, then $Y = 1$, so $z = 1$ and $\theta_{0} < 2$; there $\mathcal{Z}^{*}$ vanishes, and its main term is less than $4X \le 4 \Delta_{0}$). By Lemma~\ref{lem-w-sums}, with $\psi_{1/3}(a_{j} g) \le \psi_{1/3}(a_{j}) \psi_{1/3}(g)$, $\log(4XY) \ll \log H$, and $Y^{1/2} \mathcal{L}(X)^{-1} \le X^{1/2} \mathcal{L}(Y)^{-1}$, we get
\begin{equation*}
\sup |\nu_{t_{1}, t_{2}}| \ll \psi_{1/3}(a_{1})^{2} \psi_{1/3}(a_{2})^{2} \Delta_{0}.
\end{equation*}

\proofstep{The variation of $\Phi$} Put $\beta_{1} := a_{1}/(gzy)$ and $\beta_{2} := a_{2}/(gzx)$. On $R$, $|\beta_{j}| \in [b_{j}/4, b_{j}]$, and $b_{j} \le T/H \le \frac{1}{4}$, so that $\|\beta_{j}\| = |\beta_{j}|$ and $\|\beta_{1} + \beta_{2}\| = |\beta_{1} + \beta_{2}|$. Each of $E(\beta_{1})$, $E(\beta_{2})$, $E(-\beta_{1} - \beta_{2})$ is $\ll E^{+}$ of its argument; differentiating $E(\beta_{2})$ in $x$ gives $\ll H E^{+}(\beta_{2}) |\beta_{2}|/X \le H/X$; differentiating $E(-\beta_{1} - \beta_{2})$ in $x$, in $y$, or in both gives a factor $\ll H |\beta_{2}|/X$, $H |\beta_{1}|/Y$, or $H^{2} |\beta_{1} \beta_{2}|/(XY)$ times $E^{+}(\beta_{1} + \beta_{2})$; and $|\beta_{j}| E^{+}(\beta_{j}) \le 1$. Collecting terms~\cite[(4.4)]{DEL2026},
\begin{equation*}
\begin{aligned}
\partial_{1} \Phi &\ll \frac{H E^{+}(\beta_{1}) E^{+}(\beta_{1} + \beta_{2})}{X^{3} Y^{2}}, \\
\partial_{2} \Phi &\ll \frac{H E^{+}(\beta_{2}) E^{+}(\beta_{1} + \beta_{2})}{X^{2} Y^{3}}, \\
\partial_{1} \partial_{2} \Phi &\ll \frac{H^{2} E^{+}(\beta_{1} + \beta_{2})}{X^{3} Y^{3}},
\end{aligned}
\end{equation*}
and $\Phi \ll H E^{+}(b_{1}) E^{+}(b_{2})/(X^{2} Y^{2})$. As $t_{1}$ runs over $[X, 2X]$, $\beta_{2} = a_{2}/(gz t_{1})$ is monotone with $|d\beta_{2}/dt_{1}| \ge b_{2}/(16X)$, so
\begin{equation*}
\int E^{+}(\beta_{1} + \beta_{2}) \, dt_{1} \ll \min\{XH, X (\log H)/b_{2}\},
\end{equation*}
and likewise in $t_{2}$. Hence
\begin{equation*}
\mathcal{T}_{\Phi} \ll \frac{H^{2} \log H}{X^{2} Y^{2}} \min\Big\{H, \frac{1}{\max\{b_{1}, b_{2}\}}\Big\} \le \frac{H^{2} \log H}{X^{2} Y^{2} (b_{1} b_{2})^{1/2}},
\end{equation*}
which proves the first assertion. (Against the size of $\Phi$, this loses a factor $T$ after the summation over $(a_{1}, a_{2})$, because $\partial_{1} \partial_{2} \Phi$ decays only in $\beta_{1} + \beta_{2}$; the conditions on $\mathcal{F}$ recover it.)

\proofstep{Summation over $(a_{1}, a_{2})$} Since $gzY < 2Q_{1}$, we have $b_{1}^{-1/2} \le (2Q_{1}/|a_{1}|)^{1/2}$; and since
\begin{equation}
\label{eq-sigma-approximation-psi-sum}
\sum_{0 \, < \, |a| \, \le \, A} \psi_{1/3}(a)^{2} \ll A,
\end{equation}
(write $\psi_{1/3}(a)^{2} = \sum_{d \mid a} \xi(d)$ with $\xi \ge 0$ multiplicative, supported on the squarefree numbers, and $\xi(p) = 2 p^{-1/3} + p^{-2/3}$; the sum is then at most $2A \sum_{d} \xi(d)/d$, and this series converges), partial summation gives
\begin{equation*}
\sum_{0 \, < \, |a_{1}| \, \le \, Q_{1} T/H} \psi_{1/3}(a_{1})^{2} b_{1}^{-1/2} \ll Q_{1} \left(\frac{T}{H}\right)^{1/2};
\end{equation*}
likewise for $a_{2}$. As $Q_{1} Q_{2} \le g^{2} z^{2} XY$,
\begin{equation*}
\begin{aligned}
\sum_{a_{1}, a_{2}} \Delta_{1}(a_{1}, a_{2}) &\ll \Delta_{0} \frac{H T Q_{1} Q_{2} \log H}{X^{2} Y^{2}} \\
&\le 3^{\omega(g)} \psi_{1/3}(g)^{4} \, 2^{\omega(z)} \, H (\log H)^{7} T g^{2} z^{2} \left(\frac{1}{(XY)^{1/2}} + \frac{1}{z Y^{1/2} \mathcal{L}(Y)}\right).
\end{aligned}
\end{equation*}

\proofstep{Summation over the parameters} Fix $(g, z)$. First, $X > zT^{4}/2$ and $Y \ge z/2$ give
\begin{equation*}
\sum_{X, Y} (XY)^{-1/2} \ll (z T^{4})^{-1/2} z^{-1/2} = \frac{1}{z T^{2}}.
\end{equation*}
Second, there are $\ll \log H$ values of $X$, and with $Y_{0}^{2} := \frac{1}{4} \min\{z T^{4}, H/T^{2}\}$ we have
\begin{equation*}
\sum_{Y \, \ge \, Y_{0}} Y^{-1/2} \mathcal{L}(Y)^{-1} \ll Y_{0}^{-1/2} \mathcal{L}(Y_{0})^{-1}.
\end{equation*}
If $Y_{0}^{2} = z T^{4}/4$, then $Y_{0}^{-1/2} \le \sqrt{2} z^{-1/4} T^{-1}$ and $\mathcal{L}(Y_{0}) \ge \mathcal{L}(T^{2}/2) \ge e^{-1} \mathcal{L}(T)^{\sqrt{2}}$; if $Y_{0}^{2} = H/(4T^{2})$, then $Y_{0} \ge H^{2/5}/2$, so $Y_{0}^{-1/2} \le \sqrt{2} T^{1/2} H^{-1/4}$ and $\mathcal{L}(Y_{0}) \ge \log H$. With the weight $\phi(g)^{-3} \phi(z)^{-2}$, the total is therefore
\begin{equation*}
\begin{aligned}
&\ll \sum_{g \, \le \, HT} \frac{3^{\omega(g)} \psi_{1/3}(g)^{4} g^{2}}{\phi(g)^{3}} \sum_{z \, \le \, HT} \frac{2^{\omega(z)} z^{2}}{\phi(z)^{2}} \left(\frac{H (\log H)^{7}}{z T} + \frac{H (\log H)^{8}}{z^{5/4} \mathcal{L}(T)^{\sqrt{2}}} + \frac{H^{3/4} T^{3/2} (\log H)^{7}}{z}\right) \\
&\qquad \ll \frac{H (\log H)^{12}}{T} + \frac{H (\log H)^{11}}{\mathcal{L}(T)^{\sqrt{2}}},
\end{aligned}
\end{equation*}
because
\begin{equation*}
\begin{aligned}
\sum_{g \, \le \, HT} \frac{3^{\omega(g)} \psi_{1/3}(g)^{4} g^{2}}{\phi(g)^{3}} &\ll (\log H)^{3}, \\
\sum_{z \, \le \, HT} \frac{2^{\omega(z)} z}{\phi(z)^{2}} &\ll (\log H)^{2},
\end{aligned}
\end{equation*}
and $H^{3/4} T^{3/2} \le H/T$ as $T \le H^{1/10}$.
\end{proof}

We now prove~(d).

\proofstep{The four orderings} In the range of~(d), $x > z T^{4} > 1$, so $x \ne y$, because $x$ and $y$ are coprime; and $y = z$ would force $y = z = 1$ and then $q_{1} = g > HT \ge gx$, which is absurd. So the four sets $D(\iota)$ meet the range in the same quadruples $(g, x, y, z)$, and $S_{3}$ does not depend on $\iota$. We take $\iota = (1, 1)$: the range is $x \ge y \ge z$, $gyz > HT$, $gx \le HT$, $x > z T^{4}$. Then $g, x, y, z \le HT < H^{3}$, so the condition $gxyz \mid Q$ only asks that $gxyz$ be squarefree.

\proofstep{Setting up} Put $x$, $y$, $z$ in dyadic ranges $[X, 2X)$, $[Y, 2Y)$, $[Z, 2Z)$, with $X \ge Y \ge Z$, and let $Q_{1} := gYZ$ and $Q_{2} := gXZ$. By the first step of the proof of Lemma~\ref{lem-inner-sum-range-a} (see also~\cite[(3.4)]{DEL2026}), $V(g, x, y, z)$ is the sum of
\begin{equation*}
E\left(\frac{a_{1}}{q_{1}}\right) E\left(\frac{a_{2}}{q_{2}}\right) E\left(-\frac{a_{1}}{q_{1}} - \frac{a_{2}}{q_{2}}\right)
\end{equation*}
over the $(a_{1}, a_{2})$ with $|a_{1}| < q_{1}/2$ and $|a_{2}| < q_{2}/2$ that satisfy~\eqref{eq-inner-sum-range-a-conditions}. By the remark after Lemma~\ref{lem-short-and-long-a}, at the cost of $O(H (\log H)^{6}/T)$ we may restrict to the box $\mathcal{N}$ given by
\begin{equation*}
\begin{gathered}
\frac{Q_{1}}{HT} < |a_{1}| \le \frac{Q_{1} T}{H}, \\
\frac{Q_{2}}{HT} < |a_{2}| \le \frac{Q_{2} T}{H}.
\end{gathered}
\end{equation*}
As $T \le H/2$ and $q_{j} \ge Q_{j}$, every such $a_{j}$ is its own representative. Note that $Q_{2} \ge Q_{1} > HT/4$. For $(a_{1}, a_{2}) \in \mathcal{N}$ with $(a_{1} a_{2}, gz) = 1$, with $\Phi$ and $\theta_{0}$ as before Lemma~\ref{lem-sigma-approximation}, let $\sigma(a_{1}, a_{2})$ be the sum of
\begin{equation*}
\Phi(x, y) \, \frac{\mu(x)^{2} x^{2}}{\phi(x)^{2}} \, \frac{\mu(y)^{2} y^{2}}{\phi(y)^{2}}
\end{equation*}
over the $(x, y)$ of the box that satisfy the conditions of $\mathcal{Z}^{*}(\cdot, \cdot; g, z, a_{1}, a_{2})$ and $(x, y, z)$ in the range; we suppress $g, z$ from the notation. Since
\begin{equation*}
\frac{\mu(gxyz)^{2}}{\phi(gxyz)^{2}} = \frac{\mu(gz)^{2}}{\phi(g)^{2} \phi(z)^{2}} \cdot \frac{\mu(x)^{2}}{\phi(x)^{2}} \, \frac{\mu(y)^{2}}{\phi(y)^{2}},
\end{equation*}
we get
\begin{equation*}
S_{3} = \sum_{g, z} \frac{\mu(g) \mu(gz)^{2}}{\phi(g)^{3} \phi(z)^{2}} \sum_{X, Y} \sum_{\substack{(a_{1}, a_{2}) \, \in \, \mathcal{N} \\ (a_{1} a_{2}, gz) \, = \, 1}} \sigma(a_{1}, a_{2}) + O\Big(\frac{H (\log H)^{6}}{T}\Big).
\end{equation*}

\proofstep{The sum over $(x, y)$} In a box,
\begin{equation*}
\begin{aligned}
x &\in [X, 2X) \cap (z T^{4}, HT/g], \\
y &\in [Y, 2Y) \cap [z, \infty) \cap (HT/(gz), \infty),
\end{aligned}
\end{equation*}
with $x \ge y$; we may suppose the box nonempty, so that
\begin{equation*}
\begin{aligned}
HT/g &> z T^{4}, \\
X &> z T^{4}/2, \\
Y &> \max\{z/2, HT/(2gz)\}.
\end{aligned}
\end{equation*}
Hence $Y^{2} > HT/(4g) > z T^{4}/4$, $g \le HT$, $X \le HT$, $z \le H$, and $|a_{j}| \le Q_{j} T/H$ on $\mathcal{N}$: the quadruples $(g, z, X, Y)$ satisfy the conditions of Lemma~\ref{lem-sigma-approximation}.

If $X > Y$, the $(x, y)$ of the box are the integer points of a rectangle $R$, and $\sigma = \sigma_{R}$. If $X = Y$, let
\begin{equation*}
J := [X, 2X) \cap \left(\max\{z T^{4}, HT/(gz)\}, HT/g\right].
\end{equation*}
The $(x, y)$ of the box are those of the rectangle
\begin{equation*}
R' := \left\{x \in [X, 2X) \cap (z T^{4}, HT/g], \ y \in [X, 2X) \cap (HT/(gz), z T^{4}]\right\},
\end{equation*}
on which $y < x$ automatically, together with those of $J \times J$ with $x > y$ (pairs with $x = y$ do not occur, as $(x, y) = 1$ and $x > 1$). The map $(x, y, a_{1}, a_{2}) \mapsto (y, x, a_{2}, a_{1})$ preserves the conditions of $\mathcal{Z}^{*}$, the square $J \times J$, the weights, $\Phi$, $\theta_{0}$ and, as $Q_{1} = Q_{2}$, the box $\mathcal{N}$, and it exchanges the pairs with $x > y$ and those with $x < y$; so the sum over $(a_{1}, a_{2})$ of the part of $\sigma$ from $J \times J$ with $x > y$ is half the sum of $\sigma_{J \times J}$, and
\begin{equation*}
\frac{1}{2} \sum \sigma_{M, J \times J} = \sum \theta_{0} \iint_{J \times J} \mathbf{1}_{x > y} \Phi.
\end{equation*}
Applying Lemma~\ref{lem-sigma-approximation} to the one or two rectangles of each box, we get
\begin{equation*}
S_{3} = \sum_{g, z} \frac{\mu(g) \mu(gz)^{2}}{\phi(g)^{3} \phi(z)^{2}} \sum_{X, Y} \sum_{(a_{1}, a_{2})} \theta_{0} \iint_{\mathcal{U}} \Phi(x, y) \, dx \, dy + O\Big(\frac{H (\log H)^{12}}{T} + \frac{H (\log H)^{11}}{\mathcal{L}(T)^{\sqrt{2}}}\Big),
\end{equation*}
where $\mathcal{U}$ is the real region of the box (with $x \ge y$), and $(a_{1}, a_{2})$ runs over $\mathcal{N}$ with $(a_{1} a_{2}, gz) = 1$.

\proofstep{Summation over $(a_{1}, a_{2})$} Let
\begin{equation*}
\Psi(\beta_{1}, \beta_{2}) := E(\beta_{1}) E(\beta_{2}) E(-\beta_{1} - \beta_{2}).
\end{equation*}
Fix signs $\eta_{1}, \eta_{2}$, write $a_{j} = \eta_{j} \alpha_{j}$ with $\alpha_{j} > 0$, and let
\begin{equation*}
G(\alpha_{1}, \alpha_{2}) := \iint_{\mathcal{U}} \Phi(x, y) \, dx \, dy = \iint_{\mathcal{U}} \Psi\Big(\frac{\eta_{1} \alpha_{1}}{gzy}, \frac{\eta_{2} \alpha_{2}}{gzx}\Big) \frac{dx \, dy}{x^{2} y^{2}}.
\end{equation*}
The main term above is $\zeta(2) \zeta(4)^{-1} \phi(z)^{-1}$ times
\begin{equation*}
\sum_{\substack{(\alpha_{1}, \alpha_{2}) \, \in \, \mathcal{N}^{+} \\ (\alpha_{1} \alpha_{2}, gz) \, = \, 1}} w^{*}(g, z, \alpha_{1}, \alpha_{2}) G(\alpha_{1}, \alpha_{2}),
\end{equation*}
where
\begin{equation*}
\begin{aligned}
\mathcal{N}^{+} &:= (B_{1}, B_{1}'] \times (B_{2}, B_{2}'], \\
B_{j} &:= Q_{j}/(HT), \\
B_{j}' &:= Q_{j} T/H.
\end{aligned}
\end{equation*}
By Lemma~\ref{lem-w-star-sum-two} (and trivially if $t_{1} < 1$ or $t_{2} < 1$, as then the sum is $0$ and $0 \le c_{0} t_{1} t_{2} \le t_{1} + t_{2}$), the sum $N(t_{1}, t_{2})$ of $w^{*}(g, z, \alpha_{1}, \alpha_{2})$ over $\alpha_{j} \le t_{j}$ with $(\alpha_{1} \alpha_{2}, gz) = 1$ is
\begin{equation*}
c_{0} t_{1} t_{2} + O\left(2^{\omega(gz)} (t_{1} + t_{2}) \log H\right) \qquad (t_{j} \le B_{j}'),
\end{equation*}
where
\begin{equation*}
c_{0} := \frac{\zeta(4)}{\zeta(2)^{2}} \frac{\phi_{1}(gz)^{3} \phi_{2}(g)}{\phi_{-1}(gz) \phi_{1}(g)}.
\end{equation*}

Apply the partial summation formula on $\mathcal{N}^{+}$ to the measure
\begin{equation*}
\nu := \sum w^{*} \delta_{(\alpha_{1}, \alpha_{2})} - c_{0} \, d\alpha_{1} \, d\alpha_{2},
\end{equation*}
where $\delta_{(\alpha_{1}, \alpha_{2})}$ is the unit mass at $(\alpha_{1}, \alpha_{2})$, for which
\begin{equation*}
\nu\left((B_{1}, t_{1}] \times (B_{2}, t_{2}]\right) \ll 2^{\omega(gz)} (t_{1} + t_{2}) \log H;
\end{equation*}
here, unlike above, the weight $t_{1} + t_{2}$ is kept inside the integrals~\cite[p.~31]{DEL2026}. Change variables to $\beta_{1} = \eta_{1} \alpha_{1}/(gzy)$, $\beta_{2} = \eta_{2} \alpha_{2}/(gzx)$; then $\alpha_{1} \le 4 Q_{1} |\beta_{1}|$, $\alpha_{2} \le 4 Q_{2} |\beta_{2}|$, the mixed derivative $\partial_{\alpha_{1}} \partial_{\alpha_{2}} \, d\alpha_{1} \, d\alpha_{2}$ becomes, in absolute value, $\partial_{\beta_{1}} \partial_{\beta_{2}} \, d\beta_{1} \, d\beta_{2}$, and $\iint_{\mathcal{U}} dx \, dy/(x^{2} y^{2}) \le 1/(XY)$. Since
\begin{equation*}
\partial_{\beta_{1}} \partial_{\beta_{2}} \Psi \ll H^{2} E^{+}(\beta_{1}) E^{+}(\beta_{2}) E^{+}(\beta_{1} + \beta_{2}),
\end{equation*}
the double-integral term is
\begin{equation*}
\begin{aligned}
&\ll \frac{2^{\omega(gz)} \log H}{XY} \iint (Q_{1} |\beta_{1}| + Q_{2} |\beta_{2}|) H^{2} E^{+}(\beta_{1}) E^{+}(\beta_{2}) E^{+}(\beta_{1} + \beta_{2}) \, d\beta_{1} \, d\beta_{2} \\
&\qquad \ll \frac{2^{\omega(gz)} (Q_{1} + Q_{2}) H^{2} (\log H)^{3}}{XY}.
\end{aligned}
\end{equation*}
The edge term along $\alpha_{2} = B_{2}'$ has $|\beta_{2}| \ge T/(4H)$, hence $E^{+}(\beta_{2}) \le 4H/T$, and
\begin{equation*}
\partial_{\beta_{1}} \Psi \ll H E^{+}(\beta_{1}) E^{+}(\beta_{2}) E^{+}(\beta_{1} + \beta_{2});
\end{equation*}
so it is
\begin{equation*}
\begin{aligned}
&\ll \frac{2^{\omega(gz)} \log H}{XY} \int (Q_{1} |\beta_{1}| + B_{2}') \frac{H^{2}}{T} E^{+}(\beta_{1}) E^{+}(\beta_{1} + \beta_{2}) \, d\beta_{1} \\
&\qquad \ll \frac{2^{\omega(gz)} \log H}{XY} \Big(\frac{Q_{1} H^{2} \log H}{T} + \frac{Q_{2} T}{H} \frac{H^{2}}{T} \frac{H \log H}{T}\Big) \ll \frac{2^{\omega(gz)} (Q_{1} + Q_{2}) H^{2} (\log H)^{2}}{XY},
\end{aligned}
\end{equation*}
using $|\beta_{1}| E^{+}(\beta_{1}) \le 1$ and the second bound of Lemma~\ref{lem-majorant-integrals}; the other edge and the corner term are bounded in the same way. As $Q_{1} + Q_{2} \le 2 Q_{2} < 8 Q_{1} Q_{2}/(HT)$ and $Q_{1} Q_{2} \le g^{2} z^{2} XY$, the error for one box and one $\eta$ is
\begin{equation*}
\ll \frac{2^{\omega(gz)} g^{2} z^{2} H (\log H)^{3}}{T}.
\end{equation*}
With the factor $\zeta(2)/(\zeta(4) \phi(z))$ and the weight $\phi(g)^{-3} \phi(z)^{-2}$, and $\ll (\log H)^{2}$ boxes, the total is $\ll H (\log H)^{9}/T$, since
\begin{equation*}
\sum_{n \, \le \, H^{2}} \frac{2^{\omega(n)}}{n} \left(\frac{n}{\phi(n)}\right)^{3} \ll (\log H)^{2},
\end{equation*}
applied to the sums over $g$ and over $z$ separately.

\proofstep{The circle-method identity} The main term of the sum over $(a_{1}, a_{2})$ is
\begin{equation*}
\zeta(2) \zeta(4)^{-1} \phi(z)^{-1} c_{0} \sum_{\eta} \iint_{\mathcal{N}^{+}} G \, d\alpha.
\end{equation*}
In the inner integral over $(\alpha_{1}, \alpha_{2})$ at fixed $(x, y)$, put $\beta_{1} = \eta_{1} \alpha_{1}/(gzy)$ and $\beta_{2} = \eta_{2} \alpha_{2}/(gzx)$, so that $d\alpha_{1} \, d\alpha_{2} = g^{2} z^{2} xy \, d\beta_{1} \, d\beta_{2}$. With $r_{1} := Z Y/(zy)$, which lies in $(\frac{1}{4}, 1]$, the range of $|\beta_{1}|$ is $(r_{1}/(HT), r_{1} T/H]$, and likewise for $\beta_{2}$. The part of $[-\frac{1}{2}, \frac{1}{2}]^{2}$ outside these ranges has $|\beta_{j}| \le 1/(HT)$ or $|\beta_{j}| > T/(4H)$ for some $j$, and there, by Lemma~\ref{lem-majorant-integrals},
\begin{equation*}
\iint |\Psi| \ll \log H \int E^{+}(\beta_{j})^{2} \, d\beta_{j} \ll \frac{H \log H}{T}.
\end{equation*}
Since, by the circle-method identity,
\begin{equation*}
\sum_{\eta} \iint_{[0, 1/2]^{2}} \Psi(\eta_{1} \beta_{1}, \eta_{2} \beta_{2}) \, d\beta = \int_{-1/2}^{1/2} \int_{-1/2}^{1/2} \Psi = H,
\end{equation*}
and $\iint_{\mathcal{U}} dx \, dy/(xy) \le (\log 2)^{2}$,
\begin{equation*}
\frac{\zeta(2) c_{0}}{\zeta(4) \phi(z)} \sum_{\eta} \iint_{\mathcal{N}^{+}} G \, d\alpha = \frac{H}{\zeta(2)} \frac{\phi_{1}(gz)^{2} \phi_{2}(g) g^{2} z}{\phi_{-1}(gz)} \left(\iint_{\mathcal{U}} \frac{dx \, dy}{xy} + O\Big(\frac{\log H}{T}\Big)\right),
\end{equation*}
where we used
\begin{equation*}
\begin{aligned}
\phi(z) &= z \phi_{1}(z), \\
\phi_{1}(gz) &= \phi_{1}(g) \phi_{1}(z).
\end{aligned}
\end{equation*}
Multiplied by the weight $\mu(g) \mu(gz)^{2} \phi(g)^{-3} \phi(z)^{-2}$, this is
\begin{equation*}
\frac{H}{\zeta(2)} \cdot \frac{\mu(g) \phi_{2}(g) \mu(gz)^{2}}{g \phi_{1}(g) z \phi_{-1}(gz)}
\end{equation*}
times the bracket. The terms $O((\log H)/T)$ contribute $\ll H (\log H)^{5}/T$ in all. Summing over the boxes, whose regions $\mathcal{U}$ tile the range,
\begin{equation*}
\begin{aligned}
S_{3} &= H \mathcal{V} + O\Big(\frac{H (\log H)^{12}}{T} + \frac{H (\log H)^{11}}{\mathcal{L}(T)^{\sqrt{2}}}\Big), \\
\mathcal{V} &:= \frac{1}{\zeta(2)} \sum_{g, z} \frac{\mu(g) \phi_{2}(g)}{g \phi_{1}(g)} \frac{\mu(gz)^{2}}{z \phi_{-1}(gz)} \mathcal{V}(g, z),
\end{aligned}
\end{equation*}
where $\mathcal{V}(g, z)$ is the measure of
\begin{equation*}
\left\{(s, t) : s > \log z + 4 \log T, \ s \le \log(HT/g), \ t \ge \log z, \ t > \log(HT/(gz)), \ t \le s\right\},
\end{equation*}
that is, the integral of $dx \, dy/(xy)$ over the range of $(x, y)$.

\proofstep{The region} Let $a := \log z$, $b := \log(HT/g)$, $c := a + 4 \log T$, and $m := \max\{a, b - a\}$; then $\mathcal{V}(g, z)$ is the measure of $\{m < t \le s \le b, \ s > c\}$. If $b < c$, that is $gz > H/T^{3}$, it is $0$. If $b \ge c$ it is $\frac{1}{2} (b - m)^{2} - \frac{1}{2} ((c - m)^{+})^{2}$, and comparing $m$ with $c$ (note $c - (b - a) = \log(gz^{2} T^{3}/H)$ and $c - a = 4 \log T$) one finds, for $gz \le H/T^{3}$~\cite[p.~33]{DEL2026},
\begin{equation*}
\begin{aligned}
\mathcal{V}(g, z) &= \mathcal{V}_{1}(g, z) + \mathcal{V}_{2}(g, z), \\
\mathcal{V}_{1} &:= \frac{1}{2} \Big(\min\Big\{\log z, \log \frac{H}{gzT^{3}}\Big\}\Big)^{2}, \\
\mathcal{V}_{2} &:= \log \frac{H}{gzT^{3}} \cdot \Big(\log \min\Big\{T^{4}, \frac{gz^{2} T^{3}}{H}\Big\}\Big)^{+}.
\end{aligned}
\end{equation*}
Indeed, if $gz^{2} < H/T^{3}$ then $m = b - a > c$ and $\mathcal{V}(g, z) = \frac{1}{2} a^{2}$; otherwise $m \le c$ and
\begin{equation*}
\mathcal{V}(g, z) = \frac{1}{2} (b - c)^{2} + (b - c)(c - m),
\end{equation*}
with
\begin{equation*}
\begin{aligned}
b - c &= \log(H/(gzT^{3})) \le a, \\
c - m &= \min\{4 \log T, \log(gz^{2} T^{3}/H)\}.
\end{aligned}
\end{equation*}
In particular $0 \le \mathcal{V}(g, z) \le (\log H)^{2}$, and, as a function of $\log g$, $\mathcal{V}(g, z)$ is continuous, vanishes at $g = H/(zT^{3})$, and has derivative $\ll \log H$ except at three points.

\proofstep{Large $g$} The summand of $\mathcal{V}$ is
\begin{equation*}
\frac{\mu(z)^{2}}{\zeta(2) z \phi_{-1}(z)} \cdot \mathbf{1}_{(g, z) = 1} \frac{\mu(g) f(g)}{g} \, \mathcal{V}(g, z),
\end{equation*}
with $f := \phi_{2}/(\phi_{1} \phi_{-1})$. For fixed $z$, partial summation over $T < g \le H/(zT^{3})$ against~\eqref{eq-twisted-mobius-input} (with $m = z$) bounds the terms with $g > T$ by
\begin{equation*}
\ll \psi_{1/2}(z) \mathcal{L}(T)^{-1} (\sup \mathcal{V} + \operatorname{Var} \mathcal{V}) \ll \frac{\psi_{1/2}(z) (\log H)^{2}}{\mathcal{L}(T)}.
\end{equation*}
Here $\sup \mathcal{V}$ and $\operatorname{Var} \mathcal{V}$ are the supremum and the total variation of $\mathcal{V}(g, z)$, as a function of $\log g$, over the range of $g$. Since $\sum_{z \le H} \mu(z)^{2} \psi_{1/2}(z)/(z \phi_{-1}(z)) \ll \log H$, the terms with $g > T$ contribute $\ll (\log H)^{3}/\mathcal{L}(T)$ to $\mathcal{V}$. From now on $g \le T$.

The same argument shows the following. Let $1 \le N_{1} \le N_{2} \le H/T^{3}$, and let $\ell$ be a monotone function on $(N_{1}, N_{2}]$ with $|\ell| \le (\log H)^{2}$. In the sum of $\mathcal{V}$, restricted to $N_{1} < gz \le N_{2}$ and with $\ell(gz)$ in place of $\mathcal{V}(g, z)$, adding to the terms with $g \le T$ those with $g > T$ costs $\ll (\log H)^{3}/\mathcal{L}(T)$; after that, grouping by $n := gz$ and using~\cite[(2.31)]{DEL2026}
\begin{equation*}
\mu(n)^{2} \sum_{gz \, = \, n} \frac{\mu(g) \phi_{2}(g)}{\phi_{1}(g)} = \frac{\mu(n)^{2}}{\phi(n)}
\end{equation*}
turns
\begin{equation*}
\frac{1}{\zeta(2)} \sum_{N_{1} \, < \, gz \, \le \, N_{2}} \frac{\mu(g) \phi_{2}(g) \mu(gz)^{2} \ell(gz)}{g \phi_{1}(g) z \phi_{-1}(gz)}
\end{equation*}
into
\begin{equation*}
\frac{1}{\zeta(2)} \sum_{N_{1} \, < \, n \, \le \, N_{2}} \frac{\mu(n)^{2} \ell(n)}{n \phi(n) \phi_{-1}(n)}.
\end{equation*}

\proofstep{The sum of $\mathcal{V}_{2}$} Let $g \le T$. If $H/T^{3} \le gz^{2} \le HT$, then $\mathcal{V}_{2} \le 4 \log T \log H$ and $z$ lies in an interval with $\sum 1/z \le 2 \log T + 1$; if $gz^{2} > HT$ and $gz \le T\sqrt{H}$, then $\mathcal{V}_{2} \le 4 \log T \log H$ and also $\sqrt{HT/g} < z \le T\sqrt{H}/g$, so again $\sum 1/z \le \log T + 1$. With $\sum_{g \le T} 1/g \le \log T + 1$, these terms contribute $\ll (\log T)^{3} \log H$. If $gz > T\sqrt{H}$, then $gz^{2} > HT$ automatically, and $\mathcal{V}_{2} = 4 \log T \log(H/(gzT^{3}))$ depends only on $n = gz$; by the previous step these terms equal
\begin{equation*}
\frac{4 \log T}{\zeta(2)} \sum_{T\sqrt{H} < n \le H/T^{3}} \frac{\mu(n)^{2} \log(H/(nT^{3}))}{n \phi(n) \phi_{-1}(n)} + O\Big(\frac{(\log H)^{3}}{\mathcal{L}(T)}\Big) \ll \frac{\log T (\log H)^{2}}{T \sqrt{H}} + \frac{(\log H)^{3}}{\mathcal{L}(T)}.
\end{equation*}

\proofstep{The sum of $\mathcal{V}_{1}$} Let $g \le T$, and split the $z$ with $gz \le H/T^{3}$ into four ranges; they are in order because $g \le T \le H^{1/10}$.

(i) $z \le \sqrt{H}/T^{2}$. Here $gz^{2} \le H/T^{3}$, so $\mathcal{V}_{1} = \frac{1}{2} (\log z)^{2}$ does not depend on $g$, and summing first over $g \le T$ with~\eqref{eq-twisted-mobius-input} gives
\begin{equation*}
\ll \sum_{z} \frac{\psi_{1/2}(z) (\log H)^{2}}{z \mathcal{L}(T)} \ll \frac{(\log H)^{3}}{\mathcal{L}(T)}.
\end{equation*}

(ii) $\sqrt{H}/T^{2} < z \le \sqrt{H/(gT^{3})}$. Here $\mathcal{V}_{1} = \frac{1}{2} (\log z)^{2}$ and $|\log z - (\log H)/2| \le 2 \log T$, so
\begin{equation*}
\mathcal{V}_{1} = \frac{(\log H)^{2}}{8} + O(\log T \log H);
\end{equation*}
the error contributes $\ll (\log T)^{3} \log H$, as the $z$-range has $\sum 1/z \le \log T + 1$. For the main part we need the sum of $\mu(z)^{2}/(z \phi_{-1}(z))$ over $(z, g) = 1$ and $A < z \le B$. The Dirichlet series of $\mu(z)^{2} \mathbf{1}_{(z, g) = 1}/\phi_{-1}(z)$ is $\zeta(s) K_{g}(s)$, with the following $K_{g}$, which is not the function $K(s)$ of Section~\ref{sec-sums-over-pairs}:
\begin{equation*}
K_{g}(s) := \prod_{p \, \nmid \, g} \left(1 + \frac{p^{-s}}{1 + 1/p}\right) (1 - p^{-s}) \prod_{p \, \mid \, g} (1 - p^{-s}) = \sum_{d} \xi_{g}(d) d^{-s},
\end{equation*}
where $\xi_{g}(p) = -1/(p + 1)$, $\xi_{g}(p^{2}) = -p/(p + 1)$ for $p \nmid g$, $\xi_{g}(p) = -1$ for $p \mid g$, and $\xi_{g}$ vanishes on the other prime powers. Thus $\sum_{d} |\xi_{g}(d)| d^{-3/4} \ll \psi_{3/4}(g) \le \psi_{1/2}(g)$, and writing the sum as
\begin{equation*}
\sum_{d} \frac{\xi_{g}(d)}{d} \sum_{A/d \, < \, j \, \le \, B/d} \frac{1}{j}
\end{equation*}
gives
\begin{equation*}
\begin{aligned}
\sum_{\substack{A \, < \, z \, \le \, B \\ (z, g) \, = \, 1}} \frac{\mu(z)^{2}}{z \phi_{-1}(z)} &= K_{g}(1) \log \frac{B}{A} + O\big(\psi_{1/2}(g) A^{-1/4} \log(2A)\big), \\
\frac{K_{g}(1)}{\zeta(2)} &= C \frac{\phi_{-1}(g)}{\phi_{-2}(g)}, \\
C &:= \prod_{p} \Big(1 + \frac{2}{p}\Big) \Big(1 - \frac{1}{p}\Big)^{2},
\end{aligned}
\end{equation*}
because the factor of $K_{g}(1)$ at $p \nmid g$ is
\begin{equation*}
1 - \frac{2}{p(p + 1)} = \left(1 + \frac{2}{p}\right) \left(1 - \frac{1}{p}\right) \left(1 + \frac{1}{p}\right)^{-1},
\end{equation*}
and at $p \mid g$ it is $1 - 1/p$. Here $\log(B/A) = \frac{1}{2} \log(T/g)$ and $A \ge H^{1/4}$. Since
\begin{equation*}
\frac{f \phi_{-1}}{\phi_{-2}} = k := \frac{\phi_{2}}{\phi_{1} \phi_{-2}},
\end{equation*}
where $k$ is a function, not the number of elements of $\mathcal{H}$, range~(ii) contributes
\begin{equation*}
\frac{(\log H)^{2}}{16} \, C \sum_{g \, \le \, T} \frac{\mu(g) k(g)}{g} \log \frac{T}{g} + O((\log T)^{3} \log H + (\log H)^{3} H^{-1/20}).
\end{equation*}

Lemma~\ref{lem-twisted-mobius-sums}(c), with $m = 1$, $f = k$ (for which $|k(p) - 1| \le 3/p$), and $A = 1$, and the value~\eqref{eq-twisted-mobius-constant-at-one} of $b_{k}(1)$, which is $1/C$, give
\begin{equation*}
\sum_{g \, \le \, T} \frac{\mu(g) k(g)}{g} \log \frac{T}{g} = \frac{1}{C} + O\Big(\frac{1}{\mathcal{L}(T)}\Big);
\end{equation*}
equivalently, $-C \sum_{g} \mu(g) k(g) (\log g)/g = 1$~\cite[p.~34]{DEL2026}. So range~(ii) contributes
\begin{equation*}
\frac{(\log H)^{2}}{16} + O\left((\log T)^{3} \log H + \frac{(\log H)^{3}}{\mathcal{L}(T)}\right).
\end{equation*}

(iii) $\sqrt{H/(gT^{3})} < z \le \sqrt{H}/(Tg)$. Here $gz^{2} > H/T^{3}$, so $\mathcal{V}_{1} = \frac{1}{2} (\log(H/(gzT^{3})))^{2}$, and $H/(gzT^{3})$ lies in $[\sqrt{H}/T^{2}, \sqrt{H/(gT^{3})})$; so again
\begin{equation*}
\mathcal{V}_{1} = \frac{(\log H)^{2}}{8} + O(\log T \log H),
\end{equation*}
and again $\log(B/A) = \frac{1}{2} \log(T/g)$. Exactly as in~(ii), range~(iii) contributes
\begin{equation*}
\frac{(\log H)^{2}}{16} + O\left((\log T)^{3} \log H + \frac{(\log H)^{3}}{\mathcal{L}(T)}\right).
\end{equation*}

(iv) $\sqrt{H}/(Tg) < z \le H/(gT^{3})$. Here $gz^{2} > H/(gT^{2}) \ge H/T^{3}$, so $\mathcal{V}_{1} = \frac{1}{2} (\log(H/(nT^{3})))^{2}$ depends only on $n = gz > \sqrt{H}/T$. By the step on large $g$, these terms equal
\begin{equation*}
\begin{aligned}
&\zeta(2)^{-1} \sum_{\sqrt{H}/T < n \le H/T^{3}} \mu(n)^{2} \mathcal{V}_{1}/(n \phi(n) \phi_{-1}(n)) + O((\log H)^{3}/\mathcal{L}(T)) \\
&\qquad \ll (\log H)^{2} T H^{-1/2} \log_{2} H + (\log H)^{3}/\mathcal{L}(T).
\end{aligned}
\end{equation*}

\proofstep{Conclusion} Adding up,
\begin{equation*}
\begin{aligned}
\mathcal{V} &= \frac{1}{16} (\log H)^{2} + \frac{1}{16} (\log H)^{2} + O\left((\log T)^{3} \log H + \frac{(\log H)^{3}}{\mathcal{L}(T)}\right) \\
&= \frac{1}{8} (\log H)^{2} + O\left((\log T)^{3} \log H + \frac{(\log H)^{3}}{\mathcal{L}(T)}\right),
\end{aligned}
\end{equation*}
and so
\begin{equation*}
S_{3} = \frac{1}{8} H (\log H)^{2} + O\left(H (\log T)^{3} \log H + \frac{H (\log H)^{3}}{\mathcal{L}(T)} + \frac{H (\log H)^{11}}{\mathcal{L}(T)^{\sqrt{2}}} + \frac{H (\log H)^{12}}{T}\right),
\end{equation*}
for each of the four orderings $\iota$.

\subsection{The middle ranges}
\label{subsec-the-middle-ranges}

As in Subsection~\ref{subsec-the-upper-bounds}, we fix one of the four orderings $\iota$, so that $x \ge y \ge z$, and use the configurations, $W$, $S$, $\Sigma^{+}$, and the natural range of Subsection~\ref{subsec-the-seven-ranges}.

We first prove two auxiliary estimates. First, let $u_{-} = 1/(HT)$ and $u_{+} = T/(4H)$, with $4 \le T \le H$, and let $\alpha$ be real with $4 u_{-} < |\alpha| \le u_{+}/4$. Then
\begin{equation}
\label{eq-completion-bound}
\left(\int_{|\beta| \le u_{-}} + \int_{u_{+} \le |\beta| \le 1/2}\right) F(\alpha) F(\beta) F(\alpha + \beta) \, d\beta \le \frac{6 F(\alpha)^{2}}{T} + \frac{48 H}{T} F(\alpha).
\end{equation}
Indeed, if $|\beta| \le u_{-}$, then $|\beta| \le |\alpha|/4$, so $\|\alpha + \beta\| \ge |\alpha|/2$ and $F(\alpha + \beta) \le 2F(\alpha)$, while $F(\beta) \le H$; the integral over $|\beta| \le u_{-}$ is at most $2 u_{-} \cdot 2H F(\alpha)^{2} = 4F(\alpha)^{2}/T$. If $u_{+} \le |\beta| \le 1/2$, then $|\beta| \ge 2|\alpha|$ and $\|\alpha + \beta\| \ge |\beta|/2$, so $F(\alpha + \beta) \le 2/|\beta|$ and $F(\beta) \le 1/|\beta|$, and these $\beta$ contribute at most
\begin{equation*}
F(\alpha) \cdot 2 \int_{u_{+}}^{\infty} 2\beta^{-2} \, d\beta = \frac{4F(\alpha)}{u_{+}} = \frac{16 H F(\alpha)}{T}.
\end{equation*}
Adding up gives~\eqref{eq-completion-bound}.

Second, for an integer $a \ne 0$ and $0 < w_{1} < w_{2}$ with $|a|/w_{1} \le 1/2$,
\begin{equation}
\label{eq-parseval-in-w}
\int_{w_{1}}^{w_{2}} |E(a/w)|^{2} \, \frac{dw}{w^{2}} = \frac{1}{|a|} \int_{|a|/w_{2}}^{|a|/w_{1}} |E(s)|^{2} \, ds \le \frac{H}{|a|},
\end{equation}
by the substitution $s = |a|/w$, $|E(-s)| = |E(s)|$, and Parseval's identity $\int_{0}^{1} |E(s)|^{2} \, ds = H$.

\begin{lemma}
\label{lem-middle-range-small-gx}
Let $H$ be large and $T = \exp(150 (\log_{2} H)^{2})$. Consider the configurations with $\rho_{1}, \rho_{2}$ in their natural ranges and
\begin{equation*}
H/T < gyz \le HT, \qquad gx \le HT.
\end{equation*}
The sum of their values is
\begin{equation*}
\ll \frac{H (\log H)^{10}}{\mathcal{L}(T)} + H \log H (\log T)^{5} + \frac{H (\log H)^{12}}{T} + \frac{H (\log H)^{4} (\log T)^{2}}{T^{1/2}}.
\end{equation*}
\end{lemma}

This is~\cite[Lemme~4.5]{DEL2026}, whose bound is
\begin{equation*}
\ll \frac{H (\log H)^{4}}{\mathcal{L}(T)} + H \log H (\log_{2} H)^{2} (\log T)^{5} + \frac{H (\log H)^{8}}{T}.
\end{equation*}
Its first and third terms are smaller than ours, and its second has the factor $(\log_{2} H)^{2}$ of~\cite[Lemme~4.3]{DEL2026} (see the remark after Lemma~\ref{lem-x-close-to-z}).

\begin{proof}
\proofstep{Reductions} By Lemma~\ref{lem-large-g} we may assume $g \le T$, and then by Lemma~\ref{lem-x-close-to-z} that $x > zT^{4}$. Let $X$, $Y$, $Z$ be the powers of two with $x \in [X, 2X)$, $y \in [Y, 2Y)$, and $z \in [Z, 2Z)$. As $x \ge y$, we have $gxz \ge gyz > H/T$. The configurations with $gxz \le 2HT$ satisfy the hypotheses of the remark after Lemma~\ref{lem-x-close-to-z}: for given $(g, Z)$ the conditions
\begin{equation*}
H/(4T) < gYZ \le HT \qquad \text{and} \qquad H/(4T) < gXZ \le 2HT
\end{equation*}
leave $O(\log T)$ values each of $Y$ and $X$. So they contribute $O(H \log H (\log T)^{5})$, and we may assume $gxz > 2HT$. Since $gyz \le HT$, this gives $x > 2y$, so $X > Y$; note that $x > 2HT/(gz) \ge 2y$ makes the condition $x \ge y$ automatic. Finally, by the remark after Lemma~\ref{lem-short-and-long-a}, at a cost $O(H (\log H)^{6}/T)$, we may replace ``natural range'' by any range that contains
\begin{equation*}
16/(HT) < \|\rho\| \le T/(64H).
\end{equation*}
For $\rho_{1}$ we use this range itself; for $\rho_{2}$, writing $\rho_{2} = a_{2}/q_{2}$ and $Q_{2} = gXZ$, we use the range $Q_{2}/(HT) < |a_{2}| \le Q_{2} T/(4H)$, which contains it because $Q_{2} \le q_{2} < 4Q_{2}$.

\proofstep{The sum over $x$ and $y$} Fix $g, z, a_{1}, a_{2}$, and $X > Y \ge Z$. The values of the configurations with these parameters add up to $\mu(g) \mu(gz)^{2}/(\phi(g)^{3} \phi(z)^{2})$ times $\sigma_{R}(a_{1}, a_{2})$, in the notation before Lemma~\ref{lem-sigma-approximation}, where $R = R(a_{1})$ is the rectangle given by
\begin{equation*}
\begin{gathered}
x \in [X, 2X) \cap \left(\max\{zT^{4}, 2HT/(gz)\}, HT/g\right], \\
y \in I(g, z, Y), \\
\frac{16}{HT} < \frac{|a_{1}|}{gyz} \le \frac{T}{64H},
\end{gathered}
\end{equation*}
with
\begin{equation*}
I(g, z, Y) := [Y, 2Y) \cap [z, \infty) \cap \left(\frac{H}{gzT}, \frac{HT}{gz}\right].
\end{equation*}
The conditions of Lemma~\ref{lem-sigma-approximation} hold:
\begin{equation*}
\begin{aligned}
g &\le T \le HT, \\
X &\le HT/g \le HT, \\
z &\le gyz \le HT, \\
X &> zT^{4}/2, \\
Y &\ge Z > z/2.
\end{aligned}
\end{equation*}
Since $z < 2Z \le 2Y$ and $y > H/(gzT)$, we have $2Y^{2} > Yz > H/(2gT)$, so $Y^{2} > H/(4T^{2})$ as $g \le T$. Finally, $|a_{1}| \le T gyz/(64H) < Q_{1} T/H$, because $gyz < 4Q_{1}$, and $|a_{2}| \le Q_{2} T/(4H)$. The quadruples $(g, z, X, Y)$ that occur are distinct, so by Lemma~\ref{lem-sigma-approximation} we may replace $\sigma_{R}$ by
\begin{equation*}
\sigma_{M}(g, z, a_{1}, a_{2}) := \frac{\zeta(2)}{\zeta(4)} \frac{w^{*}(g, z, a_{1}, a_{2})}{\phi(z)} \iint_{R} \Phi(v_{1}, v_{2}) \, dv_{2} \, dv_{1}
\end{equation*}
at a total cost
\begin{equation*}
O(H (\log H)^{12}/T + H (\log H)^{11} \mathcal{L}(T)^{-\sqrt{2}}),
\end{equation*}
which is $O(H (\log H)^{12}/T + H (\log H)^{10}/\mathcal{L}(T))$ as $\mathcal{L}(T)^{\sqrt{2} - 1} \ge \log H$.

\proofstep{The sum over $a_{2}$} Fix $g, z, a_{1}, X, Y$, and the sign $\eta_{2}$ of $a_{2}$, and write $a_{2} = \eta_{2} \alpha_{2}$. The rectangle $R$ does not depend on $a_{2}$. Let
\begin{equation*}
\begin{aligned}
G(\alpha_{2}) &:= \iint_{R} \frac{1}{v_{1}^{2} v_{2}^{2}} \Psi\Big(\frac{a_{1}}{gzv_{2}}, \frac{\eta_{2} \alpha_{2}}{gzv_{1}}\Big) \, dv_{2} \, dv_{1}, \\
\Psi(\beta_{1}, \beta_{2}) &:= E(\beta_{1}) E(\beta_{2}) E(-\beta_{1} - \beta_{2}),
\end{aligned}
\end{equation*}
so that
\begin{equation*}
\sigma_{M} = \frac{\zeta(2)}{\zeta(4)} \frac{w^{*}(g, z, a_{1}, a_{2})}{\phi(z)} \, G(\alpha_{2}).
\end{equation*}
We sum over $B < \alpha_{2} \le B'$ with $(\alpha_{2}, gz) = 1$, where $B := Q_{2}/(HT)$ and $B' := Q_{2} T/(4H)$. By Lemma~\ref{lem-w-star-sum-one},
\begin{equation*}
N(t) := \sum_{\alpha_{2} \le t, \, (\alpha_{2}, gz) = 1} w^{*}(g, z, a_{1}, \alpha_{2}) = \theta_{1} t + O(\psi_{1/2}(gz) t^{1/2}),
\end{equation*}
where
\begin{equation*}
\theta_{1} := \frac{\zeta(4)}{\zeta(2)} \frac{\phi_{1}(gz)^{3} \phi_{1}(a_{1}) \phi_{2}(g)}{\phi_{1}(g)}.
\end{equation*}
(Here $w^{*}$ depends on $a_{1}$ only through $|a_{1}|$; the estimate also holds for $0 \le t < 1$, where $N(t) = 0$ and $0 \le \theta_{1} t \le t^{1/2}$.) Partial summation gives
\begin{equation*}
\sum_{\substack{B \, < \, \alpha_{2} \, \le \, B' \\ (\alpha_{2}, gz) \, = \, 1}} w^{*} G(\alpha_{2}) = \theta_{1} \int_{B}^{B'} G + O\Big(\psi_{1/2}(gz) \Big(B'^{1/2} |G(B')| + B^{1/2} |G(B)| + \int_{B}^{B'} t^{1/2} |G'(t)| \, dt\Big)\Big).
\end{equation*}
Put
\begin{equation*}
\begin{aligned}
\beta_{1} &:= \frac{a_{1}}{gzv_{2}}, \\
b_{1} &:= \frac{|a_{1}|}{gzY}, \\
\beta_{2} &:= \frac{\eta_{2} \alpha_{2}}{gzv_{1}},
\end{aligned}
\end{equation*}
so that $E^{+}(\beta_{1}) \le 2E^{+}(b_{1})$ on $R$; as $gzv_{1} \in [Q_{2}, 4Q_{2})$, we have $|\beta_{2}| \in (1/(4HT), T/(4H)]$ on the range. Since
\begin{equation*}
\begin{aligned}
\partial_{\beta_{2}} \Psi &\ll H E^{+}(\beta_{1}) E^{+}(\beta_{2}) E^{+}(\beta_{1} + \beta_{2}), \\
|\beta_{2}|^{1/2} E^{+}(\beta_{2}) &\le H^{1/2}, \\
\int E^{+}(\beta_{1} + \beta_{2}) \, d\beta_{2} &\ll \log H, \\
\iint_{R} \frac{dv_{1} \, dv_{2}}{v_{1}^{2} v_{2}^{2}} &\le \frac{1}{XY},
\end{aligned}
\end{equation*}
the substitution $t = gzv_{1} |\beta_{2}|$ gives
\begin{equation*}
\int_{B}^{B'} t^{1/2} |G'(t)| \, dt \le \iint_{R} \frac{(gzv_{1})^{1/2}}{v_{1}^{2} v_{2}^{2}} \int |\beta_{2}|^{1/2} |\partial_{\beta_{2}} \Psi| \, d\beta_{2} \, dv_{2} \, dv_{1} \ll \frac{Q_{2}^{1/2} H^{3/2} \log H}{XY} E^{+}(b_{1}).
\end{equation*}
Also
\begin{equation*}
|G(t)| \le \frac{2H \sup E^{+}(\beta_{2}) E^{+}(b_{1})}{XY},
\end{equation*}
with $\sup E^{+}(\beta_{2}) \le H$ at $t = B$ and $\le 16H/T$ at $t = B'$; so both boundary terms are
\begin{equation*}
\ll \frac{Q_{2}^{1/2} H^{3/2} T^{-1/2} E^{+}(b_{1})}{XY}.
\end{equation*}

Next sum over $a_{1}$: as $gzY < 2Q_{1}$ and $|a_{1}| \le Q_{1} T/H$,
\begin{equation*}
\sum_{a_{1}} E^{+}(b_{1}) \le \sum_{a_{1}} \min\{H, 2Q_{1}/|a_{1}|\} \ll Q_{1} \log H.
\end{equation*}
Multiply by $\zeta(2)/(\zeta(4) \phi(z))$ and by the weight $\phi(g)^{-3} \phi(z)^{-2}$, and use $Q_{1} Q_{2}^{1/2} \le (gz)^{3/2} X^{1/2} Y$. With $n := gz$, the error for given $(g, z, X, Y)$ is then
\begin{equation*}
\ll \psi_{1/2}(n) \Big(\frac{n}{\phi(n)}\Big)^{3} \frac{H^{3/2} (\log H)^{2}}{n^{3/2} X^{1/2}} \ll \psi_{1/2}(n) \Big(\frac{n}{\phi(n)}\Big)^{3} \frac{H (\log H)^{2}}{n T^{1/2}},
\end{equation*}
because $gxz > 2HT$ and $x < 2X$ give $X > HT/n$. There are $O(\log H)$ values of $X$ and, for given $(g, Z)$, $O(\log T)$ values of $Y$. The factor $\psi_{1/2}(n) (n/\phi(n))^{3}/n$ is the product of its values at $g$ and at $z$, and
\begin{equation*}
\sum_{n \le N} \mu(n)^{2} \psi_{1/2}(n) \left(\frac{n}{\phi(n)}\right)^{3} \frac{1}{n} \ll \log N \qquad (N \ge 2)
\end{equation*}
by Lemma~\ref{lem-convolution-mean-values}(d) with $a(p) = \psi_{1/2}(p) (p/(p - 1))^{3}$. Summing over these values of $X$ and $Y$ and over $g \le T$ and $z \le HT$, we find that the partial summation over $a_{2}$ costs
\begin{equation*}
O\left(H (\log H)^{4} (\log T)^{2} T^{-1/2}\right)
\end{equation*}
in all.

Since $\phi(z) = z \phi_{1}(z)$ and $\phi_{1}(gz) = \phi_{1}(g) \phi_{1}(z)$, the main term is
\begin{equation*}
\frac{\phi_{2}(g) \phi_{1}(gz)^{2} \phi_{1}(a_{1})}{z} \int_{\mathcal{A}} \iint \frac{1}{v_{1}^{2} v_{2}^{2}} E\left(-\frac{\alpha_{2}}{gzv_{1}} - \alpha_{1}\right) E\left(\frac{\alpha_{2}}{gzv_{1}}\right) E(\alpha_{1}) \, dv_{2} \, dv_{1} \, d\alpha_{2},
\end{equation*}
where
\begin{equation*}
\begin{aligned}
\alpha_{1} = \alpha_{1}(v_{2}) &:= \frac{a_{1}}{gzv_{2}}, \\
\mathcal{A} &= \left\{\alpha_{2} : \frac{Q_{2}}{HT} < |\alpha_{2}| \le \frac{Q_{2} T}{4H}\right\}.
\end{aligned}
\end{equation*}

\proofstep{Completing the integral over $\alpha_{2}$} Substitute $\alpha_{2} = gzv_{1} \beta$. With $r := Q_{2}/(gzv_{1}) \in (1/4, 1]$, the range of $\beta$ is $r u_{-} < |\beta| \le r u_{+}$, with $u_{-} = 1/(HT)$ and $u_{+} = T/(4H)$ as in~\eqref{eq-completion-bound}; it lies in $[-1/2, 1/2]$, and its complement there is contained in
\begin{equation*}
\{|\beta| \le u_{-}\} \cup \{u_{+} \le |\beta| \le 1/2\} \cup \{r u_{+} < |\beta| < u_{+}\}.
\end{equation*}
As $q_{1} = gyz$ and $gzv_{2}$ are both in $[Q_{1}, 4Q_{1})$, with $Q_{1} = gYZ$, the restricted range of $\rho_{1}$ gives $4 u_{-} < |\alpha_{1}| \le u_{+}/4$. Since
\begin{equation*}
\int_{-1/2}^{1/2} E(-\beta - \alpha_{1}) E(\beta) \, d\beta = E(-\alpha_{1}),
\end{equation*}
completing the $\beta$-integral to $[-1/2, 1/2]$ gives the main term
\begin{equation*}
g \phi_{2}(g) \phi_{1}(gz)^{2} \phi_{1}(a_{1}) \int \frac{dv_{1}}{v_{1}} \int_{I(g, z, Y)} |E(a_{1}/(gzv_{2}))|^{2} \, \frac{dv_{2}}{v_{2}^{2}},
\end{equation*}
and an error; here, until the range of $a_{1}$ is changed below, $v_{2}$ is also subject to the condition $16/(HT) < |a_{1}|/(gzv_{2}) \le T/(64H)$ of $R(a_{1})$. On the band $r u_{+} < |\beta| < u_{+}$ we have the bound $F(\beta) \le 1/(r u_{+})$, which is at most $16H/T$, and
\begin{equation*}
\int_{-1/2}^{1/2} F(\alpha_{1} + \beta) \, d\beta \le 2(1 + \log H)
\end{equation*}
by Lemma~\ref{lem-majorant-integrals}(b); so, by~\eqref{eq-completion-bound} with $|E| \le F$, the error is at most
\begin{equation*}
g \int \frac{dv_{1}}{v_{1}} \int \left(\frac{6F(\alpha_{1})^{2}}{T} + \frac{(80 + 32 \log H) H F(\alpha_{1})}{T}\right) \frac{dv_{2}}{v_{2}^{2}}.
\end{equation*}
For fixed $v_{2}$, with $q = gzv_{2}$,
\begin{equation*}
\begin{aligned}
\sum_{0 \, < \, |a_{1}| \, \le \, q/2} F(a_{1}/q)^{2} &\le 4qH, \\
\sum_{0 \, < \, |a_{1}| \, \le \, qT/H} F(a_{1}/q) &\le 2q(1 + 2 \log T) \le 6 q \log T,
\end{aligned}
\end{equation*}
since $q = gzv_{2}$ is at most $HT$, and so $qT/H \le T^{2}$. So, for each dyadic $X$, the error summed over $a_{1}$ is $\ll g \cdot gz H (\log H \log T)/T$. With the weight $\kappa(g)^{3} \kappa(z)^{2}/(g^{3} z^{2})$, and summing over $O(\log H)$ values of $X$, $O(\log T)$ values of $Y$ for given $(g, z)$, $z \le HT$, and $g \le T$, the completion costs $O(H (\log H)^{3} (\log T)^{3}/T)$.

\proofstep{The sum over $X$} Summed over $X$, the integral over $v_{1}$ is
\begin{equation*}
\Upsilon(g, z) := \max\{0, \min\{\log(H/(gzT^{3})), \log(z/2)\}\}.
\end{equation*}
For $v_{2} \in I(g, z, Y)$ we have $H/(gz) \in (Y/T, 2YT]$, so
\begin{equation*}
\begin{aligned}
\log(H/(gzT^{3})) &= \log Y + O(\log T), \\
\log(z/2) &= \log(H/Y) + O(\log T);
\end{aligned}
\end{equation*}
and $Y^{2} \ge YZ > H/(4gT) \ge H/(4T^{2})$ gives
\begin{equation*}
\log Y \ge \log(H/Y) - O(\log T),
\end{equation*}
while $Y \le HT$ gives $\log(H/Y) \ge -\log T$. Hence $\Upsilon(g, z) = \log(H/Y) + O(\log T)$. Since
\begin{equation*}
\sum_{a_{1}} |E(a_{1}/(gzv_{2}))|^{2} \le 4gzv_{2} H,
\end{equation*}
the main term above, summed over $a_{1}$ and multiplied by the weight, is at most
\begin{equation*}
\frac{4 \zeta(2) (\log 2) H \kappa(g)^{3} \kappa(z)^{2}}{gz}
\end{equation*}
times $\Upsilon(g, z)$, or $|\log(H/Y)|$ after the replacement. So to replace $\Upsilon(g, z)$ by $\log(H/Y)$ costs $O(H \log H (\log T)^{3})$, and so does discarding the terms with $z \le T$: for them $\Upsilon(g, z) \le \log H$, and we sum over $z \le T$, $g \le T$, and $O(\log T)$ values of $Y$.

\proofstep{The range of $a_{1}$} With $w = gzv_{2}$, the range of $a_{1}$ is $16 w/(HT) < |a_{1}| \le T w/(64H)$, which depends on $v_{2}$ and $z$. Before summing over $z$ we replace it by $1 \le |a_{1}| \le T^{2}$, uniformly in $(g, Y, Z)$; as $H/T < w \le HT$, the new range contains the old one, and $T^{2} \le w/2$. The terms with $|a_{1}| > T w/(64H)$ have
\begin{equation*}
\begin{aligned}
F(a_{1}/w) &\le \frac{64 H}{T}, \\
\sum_{A \, < \, |a_{1}| \, \le \, w/2} F(a_{1}/w)^{2} &\le \frac{4w^{2}}{A} \qquad (A := Tw/(64H));
\end{aligned}
\end{equation*}
as in the remark after Lemma~\ref{lem-short-and-long-a}, the terms with $|a_{1}| \le 16 w/(HT)$ exist only if $w \ge HT/16$, number at most $32$, and have $F \le H$. In both cases the sum of $F(a_{1}/w)^{2}$ over the new terms is $\ll wH/T$, so, by the absolute bounds of the previous step, the change costs
\begin{equation*}
O\left(\frac{H (\log H)^{2} (\log T)^{2}}{T}\right).
\end{equation*}
From now on $a_{1}$ runs over $1 \le |a_{1}| \le T^{2}$ with $(a_{1}, gz) = 1$.

\proofstep{The sum over $z$} Fix $g \le T$, $a_{1}$, and $Y$, and let $m = |a_{1}| g$. The remaining main term is $\log(H/Y)$ times
\begin{equation*}
\frac{\mu(g) \phi_{2}(g) \phi_{1}(a_{1})}{g \phi(g)} \sum_{\substack{z \, > \, T \\ (z, m) = 1}} \mu(z)^{2} \frac{f(z)}{z^{2}},
\end{equation*}
with
\begin{equation*}
f(t) := \int_{I(g, t, Y)} |E(a_{1}/(gtv_{2}))|^{2} \, \frac{dv_{2}}{v_{2}^{2}};
\end{equation*}
here we used $g \phi_{1}(g)^{2}/\phi(g)^{3} = 1/(g \phi(g))$ and $\phi_{1}(z)^{2}/\phi(z)^{2} = 1/z^{2}$; note that $(z, a_{1}) = 1$, as $(a_{1}, gz) = 1$. By Lemma~\ref{lem-squarefree-coprime-count}, with $B = 1$, the number of squarefree $n \le t$ coprime to $m$ is $c(m) t + O(\psi_{1/3}(m)^{2} t^{1/2})$ for $t \ge 1$, where
\begin{equation*}
c(m) := \frac{6}{\pi^{2} \phi_{-1}(m)} = \frac{1}{\zeta(2) \phi_{-1}(m)}.
\end{equation*}
By partial summation over $z \in [Z, 2Z)$ with $Z > T/2$, the sum over $z$ is $c(m) \int f(t) \, dt/t^{2}$ plus an error
\begin{equation*}
\ll \psi_{1/3}(m)^{2} \left(Z^{1/2} \sup \frac{f}{Z^{2}} + \int_{Z}^{2Z} t^{1/2} \left|\frac{d}{dt} \frac{f(t)}{t^{2}}\right| dt\right) \ll \psi_{1/3}(m)^{2} \frac{g H}{|a_{1}| Z^{1/2}}.
\end{equation*}
Here we used, with $s = a_{1}/(gtv_{2})$, that
\begin{equation*}
\begin{aligned}
f(t) &\le \frac{gt}{|a_{1}|} \int F(s)^{2} \, ds \le \frac{2gtH}{|a_{1}|}, \\
\left|\partial_{t} |E(a_{1}/(gtv_{2}))|^{2}\right| &\le \frac{8\pi H F(s)^{2} |s|}{t} \le \frac{8\pi H F(s)}{t},
\end{aligned}
\end{equation*}
so that
\begin{equation*}
\int_{I(g, t, Y)} \left|\partial_{t} |E(a_{1}/(gtv_{2}))|^{2}\right| \frac{dv_{2}}{v_{2}^{2}} \le \frac{8\pi H}{t} \cdot \frac{gt}{|a_{1}|} \int F(s) \, ds \ll \frac{gH}{|a_{1}|},
\end{equation*}
the $s$-range having ratio at most $2$; this bounds the part of $f'(t)$ that comes from differentiating under the integral sign. An end $v$ of $I(g, t, Y)$ that moves with $t$ is $t$ or a constant divided by $t$, so $|dv/dt| \le v/t$, and it adds at most $F(s)^{2}/(tv) \le gH/|a_{1}|$ to $|f'(t)|$, as $F(s) \le H$ and $F(s) \le 1/|s| = gtv/|a_{1}|$; so $|f'(t)| \ll gH/|a_{1}|$ wherever $f'(t)$ exists, $f$ being continuous and piecewise smooth. Since $\psi_{1/3}(m) \le \psi_{1/3}(a_{1}) \psi_{1/3}(g)$, and $\sum_{1 \le |a_{1}| \le T^{2}} \psi_{1/3}(a_{1})^{2}/|a_{1}| \ll \log T$ by~\eqref{eq-sigma-approximation-psi-sum} and partial summation, the error, summed over $a_{1}$, $Z > T/2$, $O(\log T)$ values of $Y$, and $g \le T$, with the factor
\begin{equation*}
\frac{\log(H/Y)}{g \phi(g)} \le \frac{\log(H/Y)}{\phi(g)^{2}},
\end{equation*}
is $O(H \log H (\log T)^{3} T^{-1/2})$.

For the main term, put $w = gtv_{2}$ and keep $v_{2}$: as $dt/t^{2} = gv_{2} \, dw/w^{2}$, the main term is
\begin{equation*}
c(m) \cdot g \int \frac{dv_{2}}{v_{2}} \int |E(a_{1}/w)|^{2} \, \frac{dw}{w^{2}},
\end{equation*}
over $v_{2} \in [Y, 2Y)$, $t = w/(gv_{2}) \in [\max\{Z, T\}, 2Z)$, $t \le v_{2}$, and $H/T < w \le HT$. Adding back the range $1 \le t \le T$ costs $O(H \log H (\log T)^{3})$ by the absolute bound used above. Summing over $Z$, the region becomes $\{1 \le t \le v_{2}, \ H/T < w \le HT\}$.

\proofstep{The range of $Y$} The conditions $t \le v_{2}$ and $gtv_{2} > H/T$ give $v_{2} > (H/(gT))^{1/2} \ge H^{1/2}/T$, and $v_{2} \le HT$. If $Y \ge (HT)^{1/2}$, then $t \le HT/(gv_{2}) \le v_{2}$ holds automatically; if moreover $2Y \le H/(gT)$, then $t \ge 1$ holds automatically too, since $w > H/T \ge gv_{2}$. For such $Y$ the region is $v_{2} \in [Y, 2Y)$, $H/T < w \le HT$, and the main term is $(\log 2) \, c(m) \, g \, J(a_{1})$, where
\begin{equation*}
J(a) := \int_{H/T}^{HT} |E(a/w)|^{2} \, \frac{dw}{w^{2}} \le \frac{H}{|a|}
\end{equation*}
by~\eqref{eq-parseval-in-w} (note $T^{2} \cdot T/H \le 1/2$). The other values of $Y$, of which there are $O(\log T)$, have $\log(H/Y) \le \log H$; by~\eqref{eq-parseval-in-w} each contributes $\ll (\log H) H (\log T)/g$ after summation over $a_{1}$, so together $O(H \log H (\log T)^{3})$ after summation over $g$.

\proofstep{The sum over $Y$ and the M\"obius step} As $(a_{1}, g) = 1$, $c(m) = 1/(\zeta(2) \phi_{-1}(a_{1}) \phi_{-1}(g))$, and the coefficient of $J(a_{1})$ is
\begin{equation*}
\frac{\mu(g) \phi_{2}(g) \phi_{1}(a_{1})}{g \phi(g)} \cdot g \, c(m) = \frac{\phi_{1}(a_{1})}{\zeta(2) \phi_{-1}(a_{1})} \cdot \frac{\mu(g) f_{0}(g)}{g},
\end{equation*}
with $f_{0} := \phi_{2}/(\phi_{1} \phi_{-1})$, times $(\log 2) \sum_{Y} \log(H/Y)$, the sum over the powers of two $Y$ in $[(HT)^{1/2}, H/(2gT)]$; this is
\begin{equation*}
\frac{(\log H)^{2}}{8} + O(\log H \log T).
\end{equation*}
The error $O(\log H \log T)$ contributes $O(H \log H (\log T)^{3})$. So the main term is
\begin{equation*}
\frac{(\log H)^{2}}{8 \zeta(2)} \sum_{1 \le |a_{1}| \le T^{2}} \frac{\phi_{1}(a_{1})}{\phi_{-1}(a_{1})} J(a_{1}) \sum_{\substack{g \le T \\ (g, a_{1}) = 1}} \frac{\mu(g) f_{0}(g)}{g}.
\end{equation*}

The inner sum is small: $|f_{0}(p) - 1| \le 3/p$, as $f_{0}(p) = (1 - 2/p)/(1 - 1/p^{2})$, and Lemma~\ref{lem-twisted-mobius-sums}(b) with $m = |a_{1}|$ and $A = 2$ bounds it by $\ll \psi_{1/2}(a_{1}) \mathcal{L}(T)^{-2}$. As $0 < \phi_{1}(a_{1})/\phi_{-1}(a_{1}) \le 1$, and as $J(a_{1}) \le H/|a_{1}|$ and $\sum_{1 \le |a| \le T^{2}} \psi_{1/2}(a)/|a| \ll \log T$, the main term is $O(H (\log H)^{2} (\log T) \mathcal{L}(T)^{-2})$. Collecting the errors, all of which are within the bound of the lemma, completes the proof.
\end{proof}

\begin{lemma}
\label{lem-middle-range-large-gx}
Let $H$ be large and $T = \exp(150 (\log_{2} H)^{2})$. The sum of the values of the configurations with $g \le T$, $H/T < gyz \le HT$, $gx > HT$, $\rho_{1}$ in the range $16/(HT) < \|\rho_{1}\| \le T/(64H)$, and $\rho_{2}$ arbitrary is
\begin{equation*}
\ll \frac{H (\log H)^{2}}{\mathcal{L}(T)} + H \log H (\log T)^{3} + \frac{H (\log H)^{8}}{T}.
\end{equation*}
By Lemma~\ref{lem-short-and-long-a}, the remark after it, and Lemma~\ref{lem-large-g}, the same bound, with $H (\log H)^{4}/\mathcal{L}(T)$ in place of $H (\log H)^{2}/\mathcal{L}(T)$, holds for the configurations with $H/T < gyz \le HT$, $gx > HT$, and $\rho_{1}, \rho_{2}$ in their natural ranges.
\end{lemma}

This is~\cite[Lemme~4.6]{DEL2026}, there with $(\log T)^{2}$ in the second term.

\begin{proof}
\proofstep{Counting $a_{2}$} Fix $g, x, y, z$, and $\rho_{1} = a_{1}/q_{1}$, with $(a_{1}, q_{1}) = 1$. By the first step of the proof of Lemma~\ref{lem-inner-sum-range-a}, the admissible $\rho_{2} = a_{2}/q_{2}$, with $-q_{2}/2 < a_{2} \le q_{2}/2$, are those for which $(a_{1}, a_{2})$ satisfies~\eqref{eq-inner-sum-range-a-conditions}: $(a_{2}, gx) = 1$, $a_{1} x + a_{2} y \equiv 0 \bmod{z}$, and $(a_{1} x + a_{2} y, g) = 1$. The congruence fixes $a_{2}$ modulo $z$, say $a_{2} \equiv c \bmod{z}$, as $(y, z) = 1$. By M\"obius inversion over $k_{2} \mid (a_{2}, gx)$ and $k_{1} \mid (a_{1} x + a_{2} y, g)$, the number of admissible $a_{2}$ in an interval of length $\ell$ is
\begin{equation*}
\sum_{\substack{k_{2} \, \mid \, gx, \ k_{1} \, \mid \, g \\ (k_{1}, k_{2}) = 1}} \mu(k_{1}) \mu(k_{2}) \left(\frac{\ell}{k_{1} k_{2} z} + O(1)\right) = \frac{\phi_{2}(g) \phi_{1}(x)}{z} \ell + O(2^{\omega(x)} 3^{\omega(g)}).
\end{equation*}
Here a prime dividing $k_{1}$ and $k_{2}$ would divide $a_{2}$ and $a_{1} x + a_{2} y$, hence $a_{1} x$, which is impossible; for $(k_{1}, k_{2}) = 1$ the three conditions $k_{2} \mid a_{2}$, $a_{2} \equiv -a_{1} x y^{-1} \bmod{k_{1}}$, $a_{2} \equiv c \bmod{z}$ define one class modulo $k_{1} k_{2} z$; and each prime of $g$ contributes the factor $1 - 2/p$ and three choices, each prime of $x$ the factor $1 - 1/p$ and two choices.

\proofstep{Partial summation in $a_{2}$} Put
\begin{equation*}
\begin{aligned}
K_{0} &= 2^{\omega(x)} 3^{\omega(g)}, \\
\theta_{2} &= \frac{\phi_{2}(g) \phi_{1}(x)}{z}, \\
\alpha_{1} &= \frac{a_{1}}{q_{1}} \qquad (|a_{1}| < q_{1}/2), \\
f(t) &= E(t/q_{2}) E(-\alpha_{1} - t/q_{2}).
\end{aligned}
\end{equation*}
Partial summation with the count above gives
\begin{equation*}
\sum_{a_{2}} E(\rho_{2}) E(\rho_{3}) = \theta_{2} \int_{-q_{2}/2}^{q_{2}/2} f(t) \, dt + O\left(K_{0} \left(|f(q_{2}/2)| + \int_{-q_{2}/2}^{q_{2}/2} |f'(t)| \, dt\right)\right).
\end{equation*}
The main term is
\begin{equation*}
\theta_{2} q_{2} \int_{-1/2}^{1/2} E(\beta) E(-\alpha_{1} - \beta) \, d\beta = \theta_{2} q_{2} E(-\alpha_{1}).
\end{equation*}
In the error, $|f(q_{2}/2)| \le 2H$, and with $|E'| \le 4\pi H F$,
\begin{equation*}
\int |f'(t)| \, dt \le 8\pi H \int_{-1/2}^{1/2} F(\beta) F(\alpha_{1} + \beta) \, d\beta \ll H F(\alpha_{1}) \log H
\end{equation*}
by Lemma~\ref{lem-majorant-integrals}. Multiplying by $E(\rho_{1})$, the sum of $E(\rho_{1}) E(\rho_{2}) E(\rho_{3})$ over the configurations with given $(g, x, y, z, \rho_{1})$ is
\begin{equation*}
\theta_{2} q_{2} |E(\alpha_{1})|^{2} + O\left(K_{0} H F(\alpha_{1})^{2} \log H\right).
\end{equation*}

\proofstep{The error term} Summed over $\rho_{1}$, the error is
\begin{equation*}
\ll K_{0} H \log H \sum_{a_{1}} F(a_{1}/q_{1})^{2} \le 4 K_{0} H^{2} q_{1} \log H,
\end{equation*}
and $H < gx/T$ gives $H^{2} q_{1} \le H g^{2} xyz/T$. With the weight
\begin{equation*}
\frac{\kappa(g)^{3} \kappa(x)^{2} \kappa(y)^{2} \kappa(z)^{2}}{g^{3} x^{2} y^{2} z^{2}}
\end{equation*}
the error is
\begin{equation*}
\ll \frac{H \log H}{T} \sum_{g \mid Q} \frac{3^{\omega(g)} \kappa(g)^{3}}{g} \sum_{x \mid Q} \frac{2^{\omega(x)} \kappa(x)^{2}}{x} \sum_{y \mid Q} \frac{\kappa(y)^{2}}{y} \sum_{z \mid Q} \frac{\kappa(z)^{2}}{z} \ll \frac{H (\log H)^{8}}{T},
\end{equation*}
since, for fixed integers $k, a \ge 1$, by~\eqref{eq-reciprocal-primes-upper-bound} and $\kappa(p)^{a} \le 1 + (2^{a} - 1)/(p - 1)$,
\begin{equation*}
\sum_{n \, \mid \, Q} \frac{k^{\omega(n)} \kappa(n)^{a}}{n} \le \prod_{p \, \le \, H^{3}} \left(1 + \frac{k \kappa(p)^{a}}{p}\right) \ll_{k, a} (\log H)^{k}.
\end{equation*}

\proofstep{The sum over $x$} The main term carries the weight
\begin{equation*}
\frac{\mu(g)}{\phi(g)^{3} \phi(x)^{2} \phi(yz)^{2}} \cdot \frac{\phi_{2}(g) \phi_{1}(x)}{z} \cdot gxz = \frac{\mu(g) \phi_{2}(g)}{\phi(g)^{2} \phi_{1}(g)} \cdot \frac{1}{\phi(x)} \cdot \frac{1}{\phi(yz)^{2}},
\end{equation*}
using $q_{2} = gxz$ and $g \phi_{1}(g) = \phi(g)$, $x \phi_{1}(x) = \phi(x)$. Recall that $q_{1} = gyz$. The condition $gx > HT$ implies $x > HT/g \ge HT/(gz) \ge y$, so the ordering imposes no condition on $x$, and $x$ runs over the divisors of $Q$ coprime to $q_{1}$ with $x > HT/g$. By~\eqref{eq-singular-sum-free-x}, the sum of $1/\phi(x)$ over all such $x$ without the condition $x > HT/g$ is $\kappa(Q) \phi_{1}(q_{1})$, and by Lemma~\ref{lem-convolution-mean-values}(d), with $a(p) = p/(p - 1)$, for which $c_{a}(q_{1}) = \phi_{1}(q_{1})$, as in~\eqref{eq-singular-sum-x-sum},
\begin{equation*}
\sum_{\substack{x \le HT/g \\ (x, q_{1}) = 1}} \frac{\mu(x)^{2}}{\phi(x)} = \phi_{1}(q_{1}) \log \frac{HT}{g} + O(\psi_{2/3}(q_{1})).
\end{equation*}
So the sum over $x$ is
\begin{equation*}
\phi_{1}(q_{1}) (\kappa(Q) - \log H) + O(\log T + \psi_{2/3}(q_{1})).
\end{equation*}
Since $\sum_{a_{1}} |E(a_{1}/q_{1})|^{2} \le 4 q_{1} H$, the error term contributes
\begin{equation*}
\ll H \sum_{g \le T} \sum_{H/(gT) < yz \le HT/g} \frac{\mu(gyz)^{2} \kappa(g)^{3} \kappa(yz)^{2} (\log T + \psi_{2/3}(gyz))}{g yz} \ll H \log H (\log T)^{3}.
\end{equation*}
Indeed, the summand is at most $1 + \log T$ times the product of $\kappa(g)^{3} \psi_{2/3}(g)/g$, $\kappa(y)^{2} \psi_{2/3}(y)/y$, and $\kappa(z)^{2} \psi_{2/3}(z)/z$, and $g$, $y$, $z$ are squarefree. By the last assertion of Lemma~\ref{lem-convolution-mean-values}(d), with $a(p) = \kappa(p)^{3} \psi_{2/3}(p)$ and with $a(p) = \kappa(p)^{2} \psi_{2/3}(p)$, the sum over $g \le T$ is $\ll \log T$, the sum over $y \le HT$ is $\ll \log H$, and, for given $g$ and $y$, the sum over $z$, which runs over a range of ratio $T^{2}$, is $\ll \log T$.

\proofstep{The ranges of $a_{1}$} Exactly as in the proof of Lemma~\ref{lem-middle-range-small-gx}, at a cost $O(H (\log H)^{3} (\log T)/T)$ we may replace the range of $a_{1}$ by $1 \le |a_{1}| \le T^{2}$, with $(a_{1}, gyz) = 1$. The main term is now
\begin{equation*}
(\kappa(Q) - \log H) \sum_{g \le T} \frac{\mu(g) \phi_{2}(g)}{\phi(g)^{2}} \sum_{\substack{1 \le |a_{1}| \le T^{2} \\ (a_{1}, g) = 1}} \sum_{\substack{y \ge z, \ (yz, a_{1} g) = 1 \\ H/T < gyz \le HT}} \frac{\mu(yz)^{2}}{yz \, \phi(yz)} \left|E\left(\frac{a_{1}}{gyz}\right)\right|^{2},
\end{equation*}
where we used $\phi_{1}(q_{1})/(\phi_{1}(g) \phi(yz)^{2}) = 1/(yz \phi(yz))$.

\proofstep{The sum over $y$ and $z$} The summand depends on $(y, z)$ only through $n = yz$, and a squarefree $n > 1$ is $yz$ with $y > z$ in exactly $2^{\omega(n) - 1}$ ways ($n = 1$ does not occur, as $T^{2} \le H$). So the inner sum is
\begin{equation*}
\sum_{H/(gT) \, < \, n \, \le \, HT/g} \frac{h(n) |E(a_{1}/(gn))|^{2}}{2n^{2}},
\end{equation*}
where
\begin{equation*}
h(n) := \mu(n)^{2} 2^{\omega(n)} \frac{n}{\phi(n)} \mathbf{1}_{(n, a_{1} g) = 1}.
\end{equation*}
Let $m = a_{1} g$. Then $h = 1 * 1 * \xi$ with $\xi$ multiplicative, where, for $p \nmid m$,
\begin{equation*}
\begin{aligned}
\xi(p) &= 2/(p - 1), \\
\xi(p^{2}) &= -3 - 4/(p - 1), \\
\xi(p^{3}) &= 2 + 2/(p - 1),
\end{aligned}
\end{equation*}
and $\xi(p) = -2$, $\xi(p^{2}) = 1$ for $p \mid m$; $\xi$ vanishes on the other prime powers. Since, for $u \ge 1$,
\begin{equation*}
\sum_{k \, \le \, u} \tau(k) = \sum_{d \, \le \, u} \lfloor u/d \rfloor = u \log u + O(u),
\end{equation*}
where $\tau(k)$ is the number of divisors of $k$,
\begin{equation*}
\begin{aligned}
\sum_{n \, \le \, N} h(n) &= \sum_{d \, \le \, N} \xi(d) \sum_{k \, \le \, N/d} \tau(k) = \tilde{h}(m) N \log N + O(B(m) N), \\
\tilde{h}(m) &:= \sum_{d} \frac{\xi(d)}{d} = \frac{\phi_{1}(m)}{\zeta(2) \phi_{-1}(m)},
\end{aligned}
\end{equation*}
where
\begin{equation*}
B(m) := \prod_{p \mid m} \left(1 + 4 (1 + \log p) p^{-3/4}\right) \gg \sum_{d} |\xi(d)| (1 + \log d) d^{-3/4};
\end{equation*}
the inequality holds because $1 + \log(d d') \le (1 + \log d)(1 + \log d')$, so that the sum is at most an Euler product, whose factor at $p \mid m$ is at most that of $B(m)$ and whose factors at the primes $p \nmid m$ are $1 + O((\log p) p^{-3/2})$. The tail $\sum_{d > N} |\xi(d)|/d$ is $\ll N^{-1/4} B(m)$. The value of $\tilde{h}$ follows from the local factors
\begin{equation*}
\left(1 - \frac{1}{p}\right)^{2} \left(1 + \frac{2}{p - 1}\right) = 1 - \frac{1}{p^{2}}
\end{equation*}
for $p \nmid m$ and $(1 - 1/p)^{2}$ for $p \mid m$.

Let $\Psi(t) = |E(a_{1}/(gt))|^{2}$. Partial summation gives
\begin{equation*}
\begin{aligned}
\sum_{H/(gT) < n \le HT/g} \frac{h(n) \Psi(n)}{n^{2}} &= \tilde{h}(m) \int_{H/(gT)}^{HT/g} (\log t + 1) \Psi(t) \, \frac{dt}{t^{2}} \\
&\quad + O\left(B(m) \left(\frac{g T \Psi(H/(gT))}{H} + \frac{g \Psi(HT/g)}{HT}\right)\right) \\
&\quad + O\left(B(m) \int \left(\frac{|\Psi'(t)|}{t} + \frac{2\Psi(t)}{t^{2}}\right) dt\right).
\end{aligned}
\end{equation*}
At the ends, $\Psi(H/(gT)) \le (H/(|a_{1}| T))^{2}$ and $\Psi(HT/g) = |E(a_{1}/(HT))|^{2}$, which is at most $\min\{H, HT/|a_{1}|\}^{2}$ as $|a_{1}| \le T^{2} \le HT/2$; so the end terms, apart from the factor $B(m)$, are at most
\begin{equation*}
\frac{gH}{a_{1}^{2} T} + gH \min\left\{\frac{1}{T}, \frac{T}{a_{1}^{2}}\right\} \le \frac{2gH}{|a_{1}|}.
\end{equation*}
As
\begin{equation*}
|\Psi'(t)| \le \frac{8\pi H F(s)^{2} |s|}{t} \le \frac{8\pi H F(s)}{t}
\end{equation*}
with $s = |a_{1}|/(gt)$ (as $F$ is even), and $|dt|/t^{2} = g \, |ds|/|a_{1}|$, the integral is
\begin{equation*}
\ll \frac{gH}{|a_{1}|} \int F(s) \, ds + \frac{gH}{|a_{1}|} \ll \frac{gH \log T}{|a_{1}|},
\end{equation*}
the range of $s$ being $(|a_{1}|/(HT), |a_{1}| T/H]$ with $|a_{1}| \le T^{2}$. Summing over $a_{1}$ with
\begin{equation*}
\begin{aligned}
B(a_{1} g) &\le B(a_{1}) B(g), \\
\sum_{1 \, \le \, |a| \, \le \, T^{2}} \frac{B(a)}{|a|} &\ll \log T,
\end{aligned}
\end{equation*}
the second on expanding $B(a)$ over the squarefree divisors of $a$, as $\sum_{p} (1 + \log p) p^{-7/4}$ converges, then over $g \le T$, where $\sum_{g \le T} \mu(g)^{2} \kappa(g)^{2} B(g)/g \ll \log T$ in the same way, with the factor
\begin{equation*}
\frac{|\kappa(Q) - \log H|}{\phi(g)^{2}} \ll \log H \cdot \frac{\kappa(g)^{2}}{g^{2}},
\end{equation*}
the error is $O(H \log H (\log T)^{3})$. In the main term, substitute $w = gt$: then
\begin{equation*}
\int (\log t + 1) \Psi(t) \, \frac{dt}{t^{2}} = g \int_{H/T}^{HT} (\log w + O(\log T)) |E(a_{1}/w)|^{2} \, \frac{dw}{w^{2}},
\end{equation*}
and $\log w = \log H + O(\log T)$. By~\eqref{eq-parseval-in-w}, the $O(\log T)$ contributes $O(H \log H (\log T)^{3})$ in the same way.

\proofstep{The M\"obius step} With $\tilde{h}(a_{1} g) = \zeta(2) \tilde{h}(a_{1}) \tilde{h}(g)$ and
\begin{equation*}
\frac{\mu(g) \phi_{2}(g) g \phi_{1}(g)}{\phi(g)^{2} \phi_{-1}(g)} = \frac{\mu(g) \phi_{2}(g)}{\phi(g) \phi_{-1}(g)},
\end{equation*}
the main term is
\begin{equation*}
\frac{(\kappa(Q) - \log H) \log H}{2 \zeta(2)} \sum_{1 \le |a_{1}| \le T^{2}} \frac{\phi_{1}(a_{1})}{\phi_{-1}(a_{1})} J(a_{1}) \sum_{\substack{g \le T \\ (g, a_{1}) = 1}} \frac{\mu(g) \phi_{2}(g)}{\phi(g) \phi_{-1}(g)},
\end{equation*}
with $J$ as in the proof of Lemma~\ref{lem-middle-range-small-gx}. Since $\phi(g) = g \phi_{1}(g)$, the inner sum is the sum over $g$ bounded at the end of the proof of Lemma~\ref{lem-middle-range-small-gx}, so it is $\ll \psi_{1/2}(a_{1}) \mathcal{L}(T)^{-2}$. With $J(a_{1}) \le H/|a_{1}|$, $\kappa(Q) \ll \log H$, and the bound $\sum_{1 \le |a| \le T^{2}} \psi_{1/2}(a)/|a| \ll \log T$, the main term is $O(H (\log H)^{2} (\log T) \mathcal{L}(T)^{-2})$.

For the last assertion: the configurations of the second set with $g > T$ are bounded by Lemma~\ref{lem-large-g}; the two sets of configurations with $g \le T$ differ by configurations in which $\rho_{1}$ or $\rho_{2}$ lies outside
\begin{equation*}
\frac{16}{HT} < \|\rho\| \le \frac{T}{64H},
\end{equation*}
which the remark after Lemma~\ref{lem-short-and-long-a} bounds by $O(H (\log H)^{6}/T)$.
\end{proof}

\clearpage

\section{AI assistance, provenance, and verification}
\label{app-ai-declaration}

Almost all of the text of this paper, its proofs included, was drafted by Claude Opus 5.5 (Anthropic) in December 2026, under the author's direction. Most of the mathematics is not new, and none of it is claimed as new because a model wrote it out: as the abstract says, the paper gathers results from the works cited and writes out their proofs in a common notation, and the credit for those results and arguments belongs to their authors. No language model is an author of this paper.

\subsection{The author's part}
\label{subsec-the-author-part}

The author conceived the project and its purpose: the sums $S_{k}(H)$ and $S_{0, k}(H)$ are the tools of a companion paper on primes in short intervals~\cite{FRE2026d}. The author chose the questions and the key references, drawing on earlier work on these sums~\cite{FRE2018, FKR2017}, and saw what could be done with them. The author set the plan of the paper, its conventions, and its style, read the drafts, questioned them, directed their revision, and made the decisions recorded with the project.

\subsection{What the models contributed}
\label{subsec-what-the-models-contributed}

Claude drafted the exposition and the proofs from the cited works, filling in the details the sources leave out and keeping the dependence on $k$ explicit where the sources do not. Each citation was checked against the work cited where a copy was available. This declaration was also drafted by Claude.

For two results the proof was also written independently by GPT 6.2 Astra (OpenAI) and by a second instance of Claude, and the arguments were compared: the elementary proof of Proposition~\ref{prop-weighted-pair-sum} and the second proof of Theorem~\ref{thm-pair-sums}(a) in Subsection~\ref{subsec-a-second-proof-of-part-a-by-contour-integration}, which follow their arguments, and Proposition~\ref{prop-centred-sum-bound}, whose bound for the sum over moduli follows GPT 6.2 Astra's. GPT 6.2 Astra also found some of the literature cited in Section~\ref{sec-sums-over-pairs}, and corrected a value in Remark~\ref{rem-pair-sum-numerics}.

Where the paper goes beyond its sources, the arguments were worked out by Claude: among them the uniform bound with $k^{2}$ in Theorem~\ref{thm-mean-one-loglog-error}, the exponent $10$ in Theorem~\ref{thm-third-reduced-residue-asymptotic}, the power $(\log H)^{5}$ in Theorem~\ref{thm-error-term-from-pairs}, Lemma~\ref{lem-sum-over-moduli} for every squarefree modulus, the mean values of the anchored sums in Section~\ref{sec-reduction-to-centered-sums}, and Remark~\ref{rem-anchored-no-third-term}. Several of these improvements were suggested by GPT 6.2 Astra and Fable 5.1 (Anthropic) on reading a draft; the author chose which to adopt.

Three more came from the final check described in Subsection~\ref{subsec-verification-and-responsibility}. Fable 5.2 (Anthropic) and GPT 6.3 Astra each found that Lemma~\ref{lem-sum-over-moduli} holds with the exponent $2^{r} - 1$, which gives the power $(\log H)^{7}$ in Corollaries~\ref{cor-montgomery-soundararajan-fixed-k} and~\ref{cor-montgomery-soundararajan-uniform}. GPT 6.3 Astra found that the argument of Appendix~\ref{app-the-third-centered-sum}, with one step added, proves Theorem~\ref{thm-third-centred-sum} without a factor $(1 + \log_{2} H)^{2}$, and that the exponent of Appendix~\ref{app-the-fourth-centered-sum} gives the error term of Theorem~\ref{thm-third-order-term}.

\subsection{Verification and responsibility}
\label{subsec-verification-and-responsibility}

Each proof drafted from a source was checked against that source, and each new argument line by line. For a final check the whole paper was read independently by Fable 5.2 and by GPT 6.3 Astra, each asked to find errors, gaps, and possible strengthenings. They found no result that fails. The problems they found, nearly all minor, were checked against the paper and its sources and corrected under the author's direction; the author chose which strengthenings to adopt.

Agreement by a model with an argument is not evidence that it is correct: the justification for each result is its proof in the paper, or the work cited for it. The author takes full responsibility for the paper, its mathematical claims, exposition, and citations included, as distinct from the attribution of their development above.


\begin{thebibliography}{99}

\bibitem{BH1962}
Bateman,~P.~T. and R.~A.~Horn.
``A heuristic asymptotic formula concerning the distribution of prime numbers.''
{\em Math.~Comput.}\ 16(79):363--367, 1962.
\DOI{10.2307/2004056}
\href{https://zbmath.org/0105.03302}{Zbl:0105.03302}

\bibitem{BK2025}
Bloom,~T.~F. and V.~Kuperberg.
``Odd moments and adding fractions.''
{\em Proc.~London Math.~Soc.~\textup{(}3\textup{)}}\ 131(1):Article e70068, 38~pp., 2025.
\DOI{10.1112/plms.70068}

\bibitem{BD1966}
Bombieri,~E. and H.~Davenport.
``Small differences between prime numbers.''
{\em Proc.~R.~Soc.~Lond.~A Math.~Phys.~Sci.}\ 293(1432):1--18, 1966.
\DOI{10.1098/rspa.1966.0155}
\href{https://zbmath.org/0151.04201}{Zbl:0151.04201}

\bibitem{CRA1936}
Cram\'er,~H.
``On the order of magnitude of the difference between consecutive prime numbers.''
{\em Acta Arith.}\ 2(1):23--46, 1936.
\DOI{10.4064/aa-2-1-23-46}
\href{https://zbmath.org/0015.19702}{Zbl:0015.19702}

\bibitem{CRO1975}
Croft,~M.~J.
``Square-free numbers in arithmetic progressions.''
{\em Proc.~London Math.~Soc.~\textup{(}3\textup{)}}\ 30(2):143--159, 1975.
\DOI{10.1112/plms/s3-30.2.143}
\href{https://zbmath.org/0296.10022}{Zbl:0296.10022}

\bibitem{DF2021}
de la Bret\`eche,~R. and D.~Fiorilli.
``On a conjecture of Montgomery and Soundararajan.''
{\em Math.~Ann.}\ 381(1--2):575--591, 2021.
\DOI{10.1007/s00208-021-02179-6}
\href{https://zbmath.org/1487.11084}{Zbl:1487.11084}

\bibitem{DEL2026}
de la Bret\`eche,~R.
``R\'epartition conjointe de trois nombres premiers et applications.''
Preprint, 50~pp., 2026.
\ARXIV{2410.02480}

\bibitem{FG2024}
Fazzari,~A. and M.~Gerspach.
``The third moment of the logarithm of zeta and a twisted pair correlation conjecture.''
Preprint, 50~pp., 2024.
\ARXIV{2412.20099}

\bibitem{FOR2016}
Ford,~K.
``Simple proof of Gallagher's singular series sum estimate.''
Preprint, 1~p., 2016.
\ARXIV{1108.3861}

\bibitem{FKR2017}
Freiberg,~T., P.~Kurlberg and L.~Rosenzweig.
``Poisson distribution for gaps between sums of two squares and level spacings for toral point scatterers.''
{\em Commun.~Number Theory Phys.}\ 11(4):837--877, 2017.
\DOI{10.4310/cntp.2017.v11.n4.a3}
\href{https://zbmath.org/1426.11096}{Zbl:1426.11096}

\bibitem{FRE2018}
Freiberg,~T.
``A note on the distribution of primes in intervals.''
In {\em Irregularities in the Distribution of Prime Numbers: From the Era of Helmut Maier's Matrix Method and Beyond},
J.~Pintz and M.~Th.~Rassias (eds.),
pp.~23--44. Springer, Cham, 2018.
\href{https://doi.org/10.1007/978-3-319-92777-0_2}%
     {doi:10.1007/978-3-319-92777-0\_2}
\href{https://zbmath.org/1441.11240}{Zbl:1441.11240}

\bibitem{FRE2026d}
Freiberg,~T.
``Biases in the distribution of primes in short intervals.''
Preprint, 55~pp., 2026.
\ARXIV{2609.33692}

\bibitem{FG1995}
Friedlander,~J.~B. and D.~A.~Goldston.
``Some singular series averages and the distribution of Goldbach numbers in short intervals.''
{\em Illinois J.~Math.}\ 39(1):158--180, 1995.
\DOI{10.1215/ijm/1255986635}
\href{https://zbmath.org/0814.11048}{Zbl:0814.11048}

\bibitem{GAL1976}
Gallagher,~P.~X.
``On the distribution of primes in short intervals.''
{\em Mathematika}\ 23(1):4--9, 1976.
\DOI{10.1112/S0025579300016442}
\href{https://zbmath.org/0346.10024}{Zbl:0346.10024}

\bibitem{GOL1984}
Goldston,~D.~A.
``The second moment for prime numbers.''
{\em Q.~J.~Math.~Oxf.~Ser.~\textup{(}2\textup{)}}\ 35(2):153--163, 1984.
\DOI{10.1093/qmath/35.2.153}
\href{https://zbmath.org/0532.10024}{Zbl:0532.10024}

\bibitem{GOL1990}
Goldston,~D.~A.
``Linnik's theorem on Goldbach numbers in short intervals.''
{\em Glasg.~Math.~J.}\ 32(3):285--297, 1990.
\DOI{10.1017/S001708950000937X}
\href{https://zbmath.org/0719.11065}{Zbl:0719.11065}

\bibitem{GZN2017}
Goldston,~D.~A., J.~Ziegler Hunts and T.~Ngotiaoco.
``The tail of the singular series for the prime pair and Goldbach problems.''
{\em Funct.~Approx.~Comment.~Math.}\ 56(1):117--141, 2017.
\DOI{10.7169/facm/1602}
\href{https://zbmath.org/1427.11087}{Zbl:1427.11087}

\bibitem{GS2021}
Goldston,~D.~A. and A.~I.~Suriajaya.
``The error term in the Ces\`aro mean of the prime pair singular series.''
{\em J.~Number Theory}\ 227:144--157, 2021.
\DOI{10.1016/j.jnt.2021.03.004}
\href{https://zbmath.org/1484.11186}{Zbl:1484.11186}

\bibitem{GS2021b}
Goldston,~D.~A. and A.~I.~Suriajaya.
``A singular series average and the zeros of the Riemann zeta-function.''
{\em Acta Arith.}\ 200(1):71--90, 2021.
\DOI{10.4064/aa200821-24-2}
\href{https://zbmath.org/1507.11084}{Zbl:1507.11084}

\bibitem{GRA1995}
Granville,~A.
``Harald Cram\'er and the distribution of prime numbers.''
{\em Scand.~Actuar.~J.}\ 1995(1):12--28, 1995.
\DOI{10.1080/03461238.1995.10413946}
\href{https://zbmath.org/0833.01018}{Zbl:0833.01018}

\bibitem{HL1923}
Hardy,~G.~H. and J.~E.~Littlewood.
``Some problems of `Partitio numerorum'; III: On the expression of a number as a sum of primes.''
{\em Acta Math.}\ 44:1--70, 1923.
\DOI{10.1007/BF02403921}
\href{https://zbmath.org/48.0143.04}{JFM:48.0143.04}

\bibitem{HEA1984}
Heath-Brown,~D.~R.
``Diophantine approximation with square-free numbers.''
{\em Math.~Z.}\ 187(3):335--344, 1984.
\DOI{10.1007/bf01161951}
\href{https://zbmath.org/0539.10026}{Zbl:0539.10026}

\bibitem{KOW2011}
Kowalski,~E.
``Averages of Euler products, distribution of singular series and the ubiquity of Poisson distribution.''
{\em Acta Arith.}\ 148(2):153--187, 2011.
\DOI{10.4064/aa148-2-4}
\href{https://zbmath.org/1232.11102}{Zbl:1232.11102}

\bibitem{KUP2023}
Kuperberg,~V.
``Sums of singular series with large sets and the tail of the distribution of primes.''
{\em Q.~J.~Math.}\ 74(4):1457--1479, 2023.
\DOI{10.1093/qmath/haad030}
\href{https://zbmath.org/1548.11117}{Zbl:1548.11117}

\bibitem{KUP2025}
Kuperberg,~V.
``Odd moments in the distribution of primes.''
{\em Algebra Number Theory}\ 19(4):617--666, 2025.
\DOI{10.2140/ant.2025.19.617}
\href{https://zbmath.org/1579.11149}{Zbl:1579.11149}

\bibitem{KUP2025b}
Kuperberg,~V.
``Sums of singular series along arithmetic progressions and with smooth weights.''
{\em Int.~J.~Number Theory}\ 21(1):53--74, 2025.
\DOI{10.1142/s1793042125500046}
\href{https://zbmath.org/1566.11089}{Zbl:1566.11089}

\bibitem{KR1999}
Kurlberg,~P. and Z.~Rudnick.
``The distribution of spacings between quadratic residues.''
{\em Duke Math.~J.}\ 100(2):211--242, 1999.
\DOI{10.1215/s0012-7094-99-10008-1}
\href{https://zbmath.org/0985.11038}{Zbl:0985.11038}

\bibitem{LEB2014}
Le Boudec,~P.
``Affine congruences and rational points on a certain cubic surface.''
{\em Algebra Number Theory}\ 8(5):1259--1296, 2014.
\DOI{10.2140/ant.2014.8.1259}
\href{https://zbmath.org/1369.11028}{Zbl:1369.11028}

\bibitem{LEB2018}
Le Boudec,~P.
``On the distribution of squarefree integers in arithmetic progressions.''
{\em Math.~Z.}\ 290(1--2):421--429, 2018.
\DOI{10.1007/s00209-017-2023-8}
\href{https://zbmath.org/1459.11185}{Zbl:1459.11185}

\bibitem{MON1970}
Montgomery,~H.~L.
``Primes in arithmetic progressions.''
{\em Michigan Math.~J.}\ 17(1):33--39, 1970.
\DOI{10.1307/mmj/1029000373}
\href{https://zbmath.org/0209.34804}{Zbl:0209.34804}

\bibitem{MV1986}
Montgomery,~H.~L. and R.~C.~Vaughan.
``On the distribution of reduced residues.''
{\em Ann.~Math.~\textup{(}2\textup{)}}\ 123(2):311--333, 1986.
\DOI{10.2307/1971274}
\href{https://zbmath.org/0591.10042}{Zbl:0591.10042}

\bibitem{MS2002}
Montgomery,~H.~L. and K.~Soundararajan.
``Beyond pair correlation.''
In {\em Paul Erd\H{o}s and his Mathematics I} (Budapest, 1999), G.~Hal\'asz, L.~Lov\'asz, M.~Simonovits and V.~T.~S\'os (eds.), Bolyai Soc.~Math.~Stud.\ 11:507--514. Springer, Berlin; J\'anos Bolyai Math.~Soc., Budapest, 2002.
\href{https://zbmath.org/1095.11043}{Zbl:1095.11043}

\bibitem{MS2004}
Montgomery,~H.~L. and K.~Soundararajan.
``Primes in short intervals.''
{\em Commun.~Math.~Phys.}\ 252(1--3):589--617, 2004.
\DOI{10.1007/s00220-004-1222-4}
\href{https://zbmath.org/1124.11048}{Zbl:1124.11048}

\bibitem{MON2010}
Montgomery,~H.~L.
``The combinatorics of moment calculations.''
{\em Hardy-Ramanujan J.}\ 33:2--22, 2010.
\DOI{10.46298/hrj.2010.168}
\href{https://zbmath.org/1223.11110}{Zbl:1223.11110}

\bibitem{PIN2010}
Pintz,~J.
``On the singular series in the prime $k$-tuple conjecture.''
Preprint, 4~pp., 2010.
\ARXIV{1004.1084}

\bibitem{POL1959}
P\'olya,~G.
``Heuristic reasoning in the theory of numbers.''
{\em Am.~Math.~Mon.}\ 66(5):375--384, 1959.
\DOI{10.2307/2308748}
\href{https://zbmath.org/0092.04901}{Zbl:0092.04901}

\bibitem{SOU2007}
Soundararajan,~K.
``The distribution of prime numbers.''
In {\em Equidistribution in Number Theory, An Introduction},
A.~Granville and Z.~Rudnick (eds.),
pp.~59--83. Springer, Dordrecht, 2007.
\href{https://doi.org/10.1007/978-1-4020-5404-4_4}%
     {doi:10.1007/978-1-4020-5404-4\_4}
\href{https://zbmath.org/1141.11043}{Zbl:1141.11043}

\bibitem{STA2012}
Stanley,~R.~P.
{\em Enumerative combinatorics}, vol.~1.
2nd ed. Cambridge Studies in Advanced Mathematics, vol.~49, Cambridge University Press, Cambridge, 2012.
\DOI{10.1017/CBO9781139058520}
\href{https://zbmath.org/1247.05003}{Zbl:1247.05003}

\bibitem{TAO2024}
Tao,~T.
``The convergence of an alternating series of Erd\H{o}s, assuming the Hardy--Littlewood prime tuples conjecture.''
{\em Commun.~Am.~Math.~Soc.}\ 4(3):80--96, 2024.
\DOI{10.1090/cams/29}
\href{https://zbmath.org/1557.11114}{Zbl:1557.11114}

\bibitem{TIT1986}
Titchmarsh,~E.~C.
{\em The theory of the Riemann zeta-function}.
2nd ed., edited and with a preface by D.~R.~Heath-Brown. The Clarendon Press, Oxford University Press, New York, 1986.
\href{https://zbmath.org/0601.10026}{Zbl:0601.10026}

\bibitem{VK2008}
van de Bult,~F. and J.~Korevaar.
``Mean value one of prime-pair constants.''
Preprint, 19~pp., 2008.
\ARXIV{0806.1667}

\bibitem{VAU2001}
Vaughan,~R.~C.
``On a variance associated with the distribution of primes in arithmetic progressions.''
{\em Proc.~London Math.~Soc.~\textup{(}3\textup{)}}\ 82(3):533--553, 2001.
\DOI{10.1112/plms/82.3.533}
\href{https://zbmath.org/1037.11060}{Zbl:1037.11060}

\bibitem{WAL1963}
Walfisz,~A.
{\em Weylsche Exponentialsummen in der neueren Zahlentheorie}.
Mathematische Forschungsberichte, vol.~15, VEB Deutscher Verlag der Wissenschaften, Berlin, 1963, 231~pp.
\href{https://archive.org/details/weylscheexponent0000arno}{archive.org:weylscheexponent0000arno}
\href{https://zbmath.org/0146.06003}{Zbl:0146.06003}

\end{thebibliography}
\end{document}